\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,mathtools,enumitem,booktabs,array}
\usepackage[a4paper,hmargin=26mm,vmargin=24mm,headheight=14pt]{geometry}
\usepackage[hidelinks,bookmarksdepth=2,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=0]{hyperref}

\usepackage[capitalize,nameinlink]{cleveref}
\usepackage{aliascnt,needspace}
\AddToHook{env/maintheorem/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/theorem/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/proposition/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/lemma/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/corollary/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/example/before}{\needspace{4.5\baselineskip}}
\AddToHook{env/remark/before}{\needspace{4.5\baselineskip}}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}\newtheorem{proposition}[proposition]{Proposition}\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}\newtheorem{lemma}[lemma]{Lemma}\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}\newtheorem{corollary}[corollary]{Corollary}\aliascntresetthe{corollary}
\newtheorem{maintheorem}{Theorem}
\theoremstyle{definition}
\newaliascnt{example}{theorem}\newtheorem{example}[example]{Example}\aliascntresetthe{example}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}\newtheorem{remark}[remark]{Remark}\aliascntresetthe{remark}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{appendix}{Appendix}{Appendices}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\g}{\mathfrak g}\newcommand{\h}{\mathfrak h}\newcommand{\gl}{\mathfrak{gl}}\newcommand{\osp}{\mathfrak{osp}}
\newcommand{\slL}{\mathfrak{sl}}\newcommand{\slt}{\mathfrak{sl}_2}\newcommand{\p}{\mathfrak p}
\newcommand{\cF}{\mathcal F}\newcommand{\cD}{\mathcal D}\newcommand{\cT}{\mathcal T}\newcommand{\cA}{\mathcal A}
\newcommand{\cFs}{\mathcal F^{\sharp}}\newcommand{\cO}{\mathcal O}\newcommand{\cM}{\mathcal M}\newcommand{\cX}{\mathcal X}
\newcommand{\KL}{\mathrm{KL}}\newcommand{\OS}{\mathcal{OS}}
\newcommand{\one}{\mathbf 1}\newcommand{\X}{X}\newcommand{\cK}{\mathcal K}
\DeclareMathOperator{\Hom}{Hom}\DeclareMathOperator{\End}{End}\DeclareMathOperator{\Ind}{Ind}\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ad}{ad}\DeclareMathOperator{\im}{im}\DeclareMathOperator{\coker}{coker}\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\ev}{ev}\DeclareMathOperator{\coev}{coev}\DeclareMathOperator{\Rep}{Rep}\DeclareMathOperator{\Ber}{Ber}
\newcommand{\QQ}{\mathcal Q}

\newcommand{\AC}{\mathcal C}
\newcommand{\HH}{\mathcal H}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\spc}{\par\smallskip\noindent}
\newcommand{\ox}{\boxtimes}
\hypersetup{pdftitle={The Kazhdan--Lusztig correspondence for gl(m|1) at negative rational shifted levels},pdfauthor={Kirill Oseledets},pdfsubject={affine Lie superalgebras, quantum supergroups, fusion, roots of unity, Knizhnik--Zamolodchikov equation}}
\allowdisplaybreaks[1]
\setlist[enumerate]{label=\textup{(\alph*)}}
\title[Kazhdan--Lusztig correspondence for $\gl(m|1)$]{The Kazhdan--Lusztig correspondence for $\gl(m|1)$ at negative rational shifted levels}
\author{Kirill Oseledets}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
For $m\ge2$ we construct a twist-preserving braided equivalence
for the integral-weight Kazhdan--Lusztig category of
$\widehat{\gl}(m|1)$ at every negative rational shifted level
$\kappa=-\ell/b$ in lowest terms. For $\ell>1$ the target is the
weight category of the quantum supergroup at $q=e^{\pi i/\kappa}$
with even divided powers. For $\ell=1$ we make the odd part
abelian, retain the even action and give the braiding and twist
on integral-weight modules with parity prescribed by the last
coordinate. An auxiliary Kac module controls specialization
when the braid image loses dimension. For $\ell=1$ we recover
coevaluations from powers of the twist minus the identity.

For $\kappa\in\C\setminus\Q$ we obtain the correspondence for
$\gl(m|n)$ in all positive ranks and identify the simple objects
by highest weight. In both ranges the image of an induction has
the ordinary character of its inducing module. In the rational case
the $r$th roots of the coinvariant dimensions of the $r$th fusion
powers converge to the ordinary dimension of the quantum image. The
coinvariant dimensions of the module and of one fusion power with an
explicit exponent recover this dimension and detect Weyl filtrations.

For every finite product of logarithmic intertwining operators in
these affine categories, the series for each matrix coefficient
converges absolutely in radial order. Its sum continues with regular
singular expansions along the simple normal crossings boundary of
a smooth compactification.
\end{abstract}
\maketitle

\begingroup
\setlength{\parskip}{0pt}
\normalsize
\pdfbookmark[1]{Contents}{article-contents}
\tableofcontents
\endgroup

\section{Introduction and Preliminaries}\label{sec:intro}

Let $\g=\gl(m|n)$ be the Lie superalgebra of endomorphisms of
$V=\C^{m|n}$, with $m,n\ge1$. For $(m,n)=(2,1)$ and $q=-i$,
the fourth tensor power of the natural $U_q(\g)$-module has a
$24$-dimensional endomorphism algebra when one retains the
integer weights and the even divided powers. The braids span only
$23$ dimensions. Divide the unnormalized Hecke antisymmetrizer at
variable parameter $z$ by $1+z^{-2}$. The quotient is regular at
$z=-i$, where its value supplies the missing direction
(\cref{sec:braid-results,sec:reconstruction}).
This discrepancy is the obstruction to specializing a comparison
based on tangle generators alone.

\subsection{The correspondence}\label{sec:main-results}
Put $N=m-n$. The affine extension $\widehat{\g}$ has central generator
$K$, which acts by $1$ on modules. For $k\in\C$ the extension is
defined by the invariant form
\begin{equation}\label{eq:level-conventions}
 \beta(a,b)=k\operatorname{str}(ab)+
 \operatorname{str}(a)\operatorname{str}(b),\qquad
 \kappa=k+N\ne0,\qquad q=e^{\pi i/\kappa}.
\end{equation}
We call $\kappa$ the \emph{shifted level} and use
\emph{irrational} for $\kappa\in\C\setminus\Q$.
The even and odd parts of $\g$ are $\g_0=\gl_m\oplus\gl_n$ and
$\g_{\bar1}$, respectively.
The category $\cF$ consists of finite-dimensional weight
$\g$-modules with integral weights, even maps and parity
$\sum_j\nu_j\bmod 2$ at weight
$\lambda=(\lambda_1,\ldots,\lambda_m\mid\nu_1,\ldots,\nu_n)$.
We also write $\lambda_{m+j}=\nu_j$ and use $|\lambda|$ for the
sum of \emph{all} coordinates.

Let $\KL_\kappa(\g)$ be the abelian category of smooth
$\widehat{\g}$-modules of finite length that are direct sums of
generalized eigenspaces of the Sugawara operator $L_0$. Each
such space belongs to $\cF$ as a $\g$-module, and the real parts of the eigenvalues are
bounded below.
Write $V_\kappa(M)$ for induction from the horizontal module $M$,
with positive modes acting trivially. Set
\[
 \one=V_\kappa(\C),\qquad X=V_\kappa(V),\qquad Y=V_\kappa(V^*).
\]
Fusion $\boxtimes$ represents the functor of maps that satisfy the
three-point current identities of \cref{sec:targets}. We take the counterclockwise half-turn for the
braiding, $\theta=e^{2\pi i L_0}$ for the twist and $D$ for the
restricted contragredient.

For $q^2\ne1$ let $\cF_q$ denote the finite-dimensional
integral-weight category of $U_q(\g)$ with the same parity rule.
We keep the full weight lattice and the even divided powers
(\cref{sec:models}). For $\gl(m|1)$ with $m\ge2$ at finite order $\operatorname{ord}(q^2)\ge2$, the conditions on objects are given at the beginning of \cref{sec:strand}. Write $V_q$ for the natural module.
For $n=1$ put
$\mathfrak d=\g_0\ltimes\g_{\bar1}^{\rm ab}$, retaining the even
action and setting all odd brackets to zero.
Write $\QQ_s$ for its finite-dimensional integral-weight category
with the same parity rule, the usual tensor product of modules and
associativity, and the braiding and twist of
\cref{sec:order-model}, $s=\pm1$.

\begin{maintheorem}\label{thm:A}
Let $m\ge2$, $\g=\gl(m|1)$ and $\kappa=-\ell/b$ for coprime
positive integers $\ell,b$. Thus $\ell=\operatorname{ord}(q^2)$.
Fusion makes $\KL_\kappa(\g)$ a rigid braided tensor category with
unit $\one$, duality $D$ and exact tensor products. There is a
twist-preserving braided equivalence
\[
 \Phi_\kappa:\KL_\kappa(\g)\xrightarrow{\ \sim\ }
 \begin{cases}
 \cF_q & \ell\ge2,\\
 \QQ_s,\quad s=(-1)^b & \ell=1 .
 \end{cases}
\]
\begin{enumerate}
\item At $\ell\ge2$, $\Phi_\kappa(X)\cong V_q$.
\item At $\ell=1$, $\Phi_\kappa(X)\cong V_{\rm deg}$, the natural
space with zero upper odd action and all remaining matrix units
acting as on $V$.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}\label{thm:B}
For $m,n\ge1$ and $\kappa\in\C\setminus\Q$, fusion makes
$\KL_\kappa(\gl(m|n))$ a rigid braided tensor category with twist.
There is a braided equivalence preserving the twist
\[
 \Phi_\kappa\colon\KL_\kappa(\gl(m|n))\xrightarrow{\ \sim\ }\cF_q,\qquad X\longmapsto V_q .
\]
\end{maintheorem}

At these levels every object is induced (\cref{thm:abelian}).

The comparison also controls induction. Write $\operatorname{ch}$
for the ordinary weight character, counting both parities positively.
For the upper triangular choice of positive roots write $L(\lambda)$
for the simple horizontal module of highest weight $\lambda$ and,
at infinite order, $L_q(\lambda)$ for its quantum counterpart.
\begin{maintheorem}[Characters of induced objects]\label{thm:char}
Let $\Phi_\kappa$ be the equivalence constructed under the
hypotheses of \cref{thm:A} or \cref{thm:B}. For every $M\in\cF$,
\[
          \operatorname{ch}\Phi_\kappa(V_\kappa(M))
                    =\operatorname{ch} M .
\]
Under the hypotheses of \cref{thm:B}, for every simple
$L(\lambda)\in\cF$ one has
\[
          \Phi_\kappa(V_\kappa(L(\lambda)))\cong L_q(\lambda).
\]
\end{maintheorem}
Both characters are finite sums. At irrational levels the induction
of a simple module is simple. The equality
$\operatorname{ch}L_q(\lambda)=\operatorname{ch}L(\lambda)$ for $q$ of
infinite order is due to R.~B.~Zhang \cite{Zhang93}. See also
\cite[Section~3.1 in the preprint]{Zhang97}. At negative rational shifted levels
the identity determines the character of the whole image, even
when the induction is reducible. The proof in \cref{sec:preservation}
is independent of the calculation of simple labels in the companion
paper \cite[Theorem~A]{Companion}.

Under the hypotheses of \cref{thm:A}, let $W\in\KL_\kappa(\g)$.
Its coinvariants are the quotient $\operatorname{Cov}(W)=
W/t^{-1}\g[t^{-1}]W$ by the images of all negative modes.
Their ordinary character is coefficientwise an upper bound for the
character of $\Phi_\kappa(W)$. Equality holds exactly when $W$ has a
Weyl filtration, that is, a finite filtration with quotients
$V_\kappa(M)$ for $M\in\cF$ (\cref{prop:weyl-test}). Even when the inequality is
strict, the $r$th roots of the coinvariant characters of
$W^{\boxtimes r}$ converge pointwise on the positive orthant to the
character of $\Phi_\kappa(W)$ (\cref{cor:coinvariant-growth}).

For dimensions there is an explicit finite test. Put
$d(W)=\dim\operatorname{Cov}(W)$. For $W\ne0$ and every integer
$r\ge d(W)\log(4^m\ell^{m(m-1)})$, \cref{cor:finite-recovery} gives
\[
 W\text{ admits a Weyl filtration}
 \quad\Longleftrightarrow\quad d(W^{\boxtimes r})=d(W)^r .
\]
For each such $r$, $\dim\Phi_\kappa(W)=\lfloor d(W^{\boxtimes r})^{1/r}\rfloor$.
Given the coinvariant character of $W$, one evaluation of the
coinvariant character of a suitably chosen fusion power determines
all weight multiplicities of $\Phi_\kappa(W)$
(\cref{cor:finite-character}).

\subsection{Level, weights and category conventions}\label{sec:related}
Pairing the adjoint Casimir in \eqref{eq:adjoint} with $b$ under
the supertrace form gives the Killing form
$2N\operatorname{str}(ab)-2\operatorname{str}(a)\operatorname{str}(b)$.
Thus \eqref{eq:level-conventions} is exactly the form
$c\operatorname{str}(ab)-\tfrac12\operatorname{Kill}_{\g}(a,b)$
of \cite[Section~1.6]{BFGT21}, with
\[
    c=\kappa,\qquad h=\kappa^{-1},\qquad q=e^{\pi i h}.
\]
In \cite[Conjecture~1.2.1]{TravkinYang23} the parameter denoted
by $\kappa$ in the formula for $q$ corresponds to $h$ here. We fix the indicated lift
of the exponent, since shifting it by one changes the sign of $q$.
The notation $\KL_c$ in \cite[Section~1.6]{BFGT21} refers to a
derived category of $\GL(m,\C[[t]])\times\GL(n,\C[[t]])$-equivariant
modules. Theorems~A and~B concern the abelian category above.
They make no derived equivariant identification.

We use the upper triangular Borel in the order
$\varepsilon_1,\ldots,\varepsilon_m,\delta_1,\ldots,\delta_n$,
with the even coordinates first. For $(m,n)=(r-1,r)$
the letters $\delta_i,\varepsilon_j$ of
\cite[Section~2.1]{BFT21} denote our $\varepsilon_i,\delta_j$,
respectively. Their mixed Borel has alternating order starting
with an odd coordinate and first root $\varepsilon_1-\delta_1$
in their notation. Comparing highest weights requires odd
reflections as well as relabelling. In our coordinates the highest weight of the natural module changes
from $\varepsilon_1$ to $\delta_1$. The definition of $\Rep_q$
there uses the full weight grading and a transcendental parameter.
We specify parity and the integral form separately.
In \cite[Section~2.1]{TravkinYang23}, $\Rep_q$ denotes a derived
category. Their first root is $\delta_1-\varepsilon_1$ in their
notation and their signatures are nondecreasing. Ours are
nonincreasing on each block.

At $q=1$ the vanishing odd bracket agrees with the degeneration
in \cite[Section~1.3]{BFT21}. The braided structure used here is
specified by \eqref{eq:target-c}--\eqref{eq:target-t}.

For affine vertex superalgebras, Creutzig, Lentner and Rupert
\cite[Section~1.2.4]{CLR23} propose a relative-center construction
for type~I and isolate rigidity as a difficulty.
In \cite[Example~2.12, part~2(b)]{CLR23} they write $V^k(\g)$
for the universal affine vertex superalgebra and $\ell$ for the
level of the even subalgebra. Here $V_\kappa(M)$ denotes induction
from $M$, and $\ell$ is the order of $q^2$. The full affine form
is fixed by \eqref{eq:level-conventions}.

Their result for $V^k(\gl(1|1))$ concerns weight representations
\cite[Corollary~10.8]{CLR23}. We impose integrality on horizontal
weights. Generalized conformal weights occur here, as they do for
$\gl(1|1)$ \cite[Proposition~2.4.1]{CMY22}. We prove rigidity
from growth of invariant forms. The fusion product of two objects of
our categories is also their tensor product among all generalized
modules of the affine vertex superalgebra, and the braided tensor
structure is that of \cite{HLZ} (\cref{prop:ambient}).
Theorems~A--C do not depend on this comparison.
For convergence and continuation with real conformal weights under
$C_1$-cofiniteness and quasi-finite-dimensionality, see
\cite[Part~VII, Theorem~11.8(2)]{HLZ} and the discussion in
\cref{sec:finite-products}. For $r$ logarithmic intertwining operators
in the affine categories considered here, \cref{thm:finite-products}
gives a geometric bound in the $r-1$ intermediate degrees when
$|z_1|>\cdots>|z_r|>0$. The resulting matrix coefficients continue
to distinct nonzero points and have regular singular expansions
even at simultaneous collisions (\cref{prop:boundary}).
\Cref{sec:finite-products} does not use
Sections~\ref{sec:projective}--\ref{sec:compare}. See the
\hyperref[par:fusion-scope]{scope of the comparison} for the
conditions that these estimates do not give.

\subsection{The first missing morphism}\label{sec:braid-results}
Let $(v_a)$ be the standard basis of $V$, with $|v_a|$ the
parity of $v_a$. For a variable $z$ in place of $q$ the natural crossing
has matrix
\[
 T(z)=\begin{pmatrix}0&\epsilon\\\epsilon&z-z^{-1}\end{pmatrix},
 \qquad \epsilon=(-1)^{|v_a||v_b|}
\]
in the ordered basis $v_a\otimes v_b,v_b\otimes v_a$ for $a<b$.
On $v_a\otimes v_a$ it acts by $z$ for $v_a$ even and $-z^{-1}$
for $v_a$ odd. At $q=-i$ and $(m,n)=(2,1)$ the two scalars
coincide, and $\epsilon=1$ on distinct letters. Thus the braid
matrices are those of the ordinary three-dimensional quantum
vector representation. Let $T_i$ act by $T(q)$ in positions
$i,i+1$. Quantum Schur--Weyl duality gives
\[
 \dim\langle T_1,T_2,T_3\rangle
   =\sum_{\lambda\vdash4,\ \lambda_4=0}(f^\lambda)^2=23
\]
for the algebra generated by the $T_i$, with $f^\lambda$ the number of
standard tableaux of shape $\lambda$. For surjectivity
and dimension invariance see
\cite[Theorem~3.4(b) and Proposition~2.3]{AST17}, where the proof
of surjectivity refers to \cite[Theorem~6.3]{DPS98}.
By \cref{cor:centralizers} the full commutant has the dimension of
$\End_\g(V^{\otimes4})$. This is the sum of the $(f^\lambda)^2$ over the
partitions with $\lambda_{m+1}\le n$ (the hook rule). For $(m,n)=(2,1)$
all partitions of four satisfy $\lambda_3\le1$, so the dimension is $24$. The calculation at the end of
\cref{sec:reconstruction} separates the extra map from the braid
image by two matrix entries. See also \cite[Proposition~5.2]{Companion}.

\subsection{The model at order one}\label{sec:order-model}
Let $n=1$, $\delta=\delta_1$ and $d=m+1$.
Write $\mathsf E_i,\mathsf F_i$ for the odd elements of
$\mathfrak d$ corresponding to $E_{i,m+1},E_{m+1,i}$.
For inputs of weights $\lambda,\mu$ and the super flip $P$,
the braiding and twist in $\QQ_s$ are
\begin{align}
 c&=P\,s^{|\lambda||\mu|}\exp\left(-\sum_{i=1}^m \mathsf{E}_i\otimes \mathsf{F}_i\right),
                                      \label{eq:target-c}\\
 \theta&=s^{N|\lambda|}\exp\left(\sum_{i=1}^m \mathsf{F}_i \mathsf{E}_i\right).
                                      \label{eq:target-t}
\end{align}
These are finite exponentials in the exterior algebra, with the
super tensor product convention. On $V_{\rm deg}$ all
$\mathsf E_i$ vanish, so its self-braiding is $sP$.

Even for $s=1$ the braiding is not symmetric.
Let $U$ be the $\mathfrak d$-module with basis $(u_a)$ obtained
from $V$ by setting the lower odd block to zero. For $1\le j\le m$,
\[
 c_{V_{\rm deg},U}\,c_{U,V_{\rm deg}}(u_d\otimes v_j)
   =u_d\otimes v_j+u_j\otimes v_d.
\]
Indeed, the first crossing contributes the term with $i=j$,
since passing $\mathsf F_j$ across $u_d$ cancels the minus sign
in the exponential.
The second crossing acts by $sP$.

Write $L_\kappa(\lambda)$ for the head of $V_\kappa(L(\lambda))$.
The odd line in $V_{\rm deg}$ has no invariant complement,
since $\mathsf F_i v_i=v_{m+1}$. On the affine side we obtain the
nonsplit sequence of \cref{sec:nat}
\begin{equation}\label{eq:natural-exact}
 0\longrightarrow L_\kappa(\delta)\longrightarrow X
     \longrightarrow L_\kappa(\varepsilon_1)\longrightarrow0 .
\end{equation}
The submodule starts in degree $bm>0$. Dually, the lowest space of $DX$
generates a proper submodule, whereas $Y$ is generated by its lowest space.
Thus $Y\not\cong DX$ at order one. For $\ell\ge2$ we have $Y\cong DX$ even when
$\ell\mid N$ (\cref{thm:rational-dual,rem:natural-dual}).

\subsection{Proof strategy}\label{sec:reading}
At irrational level the comparison factors through Drinfeld's
category. On mixed tensor words we identify the relations among
tangles and extend from projectives (\cref{sec:irrational}).
For rational $\kappa<0$ we first construct fusion by currents
and prove rigidity (\cref{sec:growth}). The rank restriction $n=1$
enters the finite-length argument, which uses that the second
diagonal block is one-dimensional (\cref{prop:finite,sec:open}).
The free field functor then supplies projectives. It leaves shifted
levels $\kappa,-\kappa$ on the two diagonal blocks
\cite[(3.6) and (3.23)]{QuellaSchomerus07} (\cref{sec:projective}).

\spc\emph{Orders $\ell\ge2$.}
Near the chosen level, two lattices of morphisms inside the same
meromorphic space replace the tangle spans. An auxiliary Kac
module of highest weight $x\delta$, $x\in i\R_{>0}$, distinguishes
the two filtration factors of its tensor product with $V_q$.
They are induced from the even submodule and the odd quotient of $V_q$
for the parabolic generated by the even algebra and the positive odd root vectors. The double-braiding eigenvalues on
these factors have absolute values $1$ and $|e^{-2\pi ix/\kappa}|$,
respectively (\cref{prop:quantum-strand}). Removing the auxiliary
strand gives the inclusion from quantum to affine lattices
(\cref{lem:inclusion}). The image of a nonzero projective
idempotent survives reduction. Indeed, an idempotent $e$ with zero
reduction at the chosen level $\kappa_0$ is divisible by $\kappa-\kappa_0$ and,
since $e=e^j$, by all its powers. It lies in an algebra that is finite and free
over the ring of germs of holomorphic functions at $\kappa_0$, so it is zero.
Projective detection and equality of ranks then give equality
of lattices. Descent along evaluation recovers fullness on
quantum words (\cref{sec:reconstruction}).

\spc\emph{Order one.}
The duality argument dividing by $q-q^{-1}$ is unavailable.
We enlarge the category by weights in $px\delta+\Z^{m+1}$, $p\in\Z$,
and call $p$ the sector (\cref{sec:sectors}). Sector zero is the original
category, and at order one the other sectors are semisimple.
We use the inductions of the Kac modules of highest weights
$x\delta,(x+1)\delta$ in sector one. For either
auxiliary object $L$ on the quantum side, the composite of
evaluation and coevaluation on $L\otimes DL$ is a nonzero scalar
multiple of $(\theta_{L\otimes DL}-\id)^m$.
Transporting this relation on invariant forms determines the
missing coevaluation (\cref{eq:test}). Restriction to sector
zero proves the assertion. This branch adapts the continuation
of forms in \cref{sec:affine-strand,sec:meromorphic} to order one
(\cref{lm:analytic}). It does not use the higher-order equivalence.

In \cref{sec:preservation} we prove \cref{thm:char} by multiplying
both sides by the same nonzero character and cancelling. The
multiplier comes from the projective of Step~3 in the proof of
\cref{thm:dk} at infinite order, from the projective of
\cref{lem:idempotent} at finite orders $\ell\ge2$ and from the
auxiliary sector at order one.

\subsection{Related results}
For the ordinary correspondence in type~$A$ at negative rational
shifted levels see \cite[Part~IV, Lemma~31.6, Sections~32--33 and
Theorem~38.1]{KL93}. We use in particular
\cite[Part~IV, Proposition~27.4 and its corollary]{KL93}.
For the dependence on type, see \cite[Section~7.1, Lemma~7.1(3),
its proof and Remark~7.2]{LiuWang26}. For types~$A$, $D$ and $E$, the lemma concerns the shifted levels
$-p/v$, with $p/v$ in lowest terms as in their (2.1). The numerator
$p$ is at least the dual Coxeter number, and in type~$E$ it is at
least that number plus two.
At irrational levels see \cite{KL93} for the ordinary affine case.
For the comparison of the Drinfeld and quantum group categories,
\cite[Theorem~3.3]{NeshveyevTuset11} treats generic parameters.
The second paragraph after the theorem gives references for all
nonrational parameters.
The formal super case is discussed in \cref{sec:dk}. Our comparison
holds at each individual shifted level $\kappa\in\C\setminus\Q$.

For affine $\gl(1|1)$ see
\cite[Theorems~2.3.1, 2.3.2 and~4.2.3]{CMY22} for tensor structures
and rigidity. For weight representations see the quantum comparison
in \cite[Corollary~10.8]{CLR23}. For the charge matrix $(1)$, Creutzig and Niu
\cite[Definition~2.2, Theorem~1.1 and Section~6.2]{CreutzigNiu25}
identify the category of all finite-length grading-restricted
generalized modules of their $V(\gl(1|1))$ with the category of
finite-dimensional modules over the unrolled quantum group $U^E_1$ of $\gl(1|1)$, as braided tensor categories. Babichenko treats the Drinfeld--Kohno comparison for $\gl(1|1)$
at generic level and weights \cite{Babichenko20}.
For the type~I programme see also
\cite[Section~2.3]{CreutzigLentner26}. In \cref{sec:growth} we apply
\cite[Theorem~3.5]{McRae26}. See also \cite[Sections~2.1--2.2]{EtingofPenneys26}
for the braid argument underlying the growth criterion.
The use of mixed words and projectives is related to Etingof's proof
of \cite[Lemma~4.3.2]{BFT21}. Compare the reconstruction of tensor
categories in \cite{KazhdanWenzl93} and the abelian envelopes in
\cite[Theorems~9.2.1 and~9.2.2]{EHS20} and
\cite[Theorem~3.2.1]{CEOP23}.

For the geometric comparison see
\cite[Section~1.5 and Theorem~4.5.2]{BFT21} and
\cite[Theorem~10.1.8]{TravkinYang23}.
Finkelberg, Travkin, Wan and Yang
\cite[Theorem~A(3)]{FTWY26} identify, over $\Z[1/2]$, the
specialization at $1$ of their modified form with the modified Kostant
form of the degenerate Lie superalgebra. A Drinfeld twist makes
the coproducts compatible. For the unital form the corresponding
statement imposes $K_\lambda=1$ for every $\lambda$ in the toral
lattice \cite[Corollary~8.11]{FTWY26}. For the lattice Cartan
algebras of \cite[Section~8.3]{FTWY26} these relations already hold
after specialization. In
\cref{sec:q,sec:nat} we track the braiding, twist and image of
the natural induction under specialization.
\section{Conventions and reconstruction}\label{sec:notation}
\subsection{Currents and induction}\label{sec:currents}
Use the block grading $\g=\g_{-1}\oplus\g_0\oplus\g_1$ with
$\g_0=\gl_m\oplus\gl_n$, $\g_1$ upper right and $\g_{-1}$
lower left. Thus $\g_{\bar1}=\g_1\oplus\g_{-1}$.
In the standard basis $(v_a)$ write $p_a=|v_a|$, $\bar j=m+j$
and $\delta=\delta_1$, $\lambda_\delta=\lambda_{m+1}$ for $n=1$. We use Koszul signs throughout.
For $a[r]=at^r$ the affine bracket is
\begin{equation}\label{eq:cocycle}
 [a[r],b[s]]=[a,b]t^{r+s}+r\delta_{r+s,0}\beta(a,b)K,
\end{equation}
with $\beta$ as in \eqref{eq:level-conventions}.
The zero modes act horizontally. A module is smooth if
$t^j\g[t]$ kills each fixed vector for $j$ large enough.
For $M\in\cF$, extended trivially over $t\g[t]$ and with $K=1$,
the Poincar\'e--Birkhoff--Witt theorem (PBW) gives
\[
 V_\kappa(M)=\Ind_{\g[t]\oplus\C K}^{\widehat{\g}}M
       \cong U(t^{-1}\g[t^{-1}])\otimes M .
\]
This is smooth, with finite-dimensional homogeneous components
for $\deg M=0$ and $\deg a[-r]=r$ for $r>0$.

\subsection{Conformal grading and fusion}\label{sec:targets}
On smooth modules the Sugawara operator is
\[
 L_0=\frac{1}{2\kappa}\sum_{a,b}(-1)^{p_b}
 \left(E_{ab}[0]E_{ba}[0]+2\sum_{r>0}E_{ab}[-r]E_{ba}[r]\right).
\]
It satisfies $[L_0,a[r]]=-r a[r]$ (\cref{lem:sugawara}).
For $W\in\KL_\kappa(\g)$ let $W_\eta$ be its generalized
$\eta$-eigenspace, $\overline W=\prod_\eta W_\eta$ and
$DW=\bigoplus_\eta W_\eta^*$, with action
$(a[r]\varphi)(w)=-(-1)^{|a||\varphi|}\varphi(a[-r]w)$.

At $1,0,\infty$ the fusion product $U\boxtimes W$ represents
even maps $I:U\otimes W\to\overline M$ satisfying
\[
 (af)_\infty I(u,w)=I((af)_1u,w)+(-1)^{|a||u|}I(u,(af)_0w).
\]
Here $f\in\C[t,t^{-1},(t-1)^{-1}]$, and $(af)_p$ acts by
the modes of the Laurent expansion in $t-1$ at $1$ and in
$t$ at $0,\infty$. Smoothness and the lower conformal bound
make the identity componentwise finite. We use left duals
$Z^\vee$ with evaluation $Z^\vee\otimes Z\to\one$.
The comparison with $P(1)$-tensor products is given in
\cref{prop:vertex,prop:vertex-structure}.

\subsection{Quantum conventions}\label{sec:models}
For $q^2\ne1$ use $z$ before specialization, $d_a=(-1)^{p_a}$
and $K_i|_\lambda=z^{d_i\lambda_i-d_{i+1}\lambda_{i+1}}$.
On $V$, $E_i,F_i$ are the adjacent matrix units
$E_{i,i+1},E_{i+1,i}$. Only $E_m=e_m,F_m=f_m$ are odd. In this normalization
\[
 [E_i,F_j]=\delta_{ij}d_i\,\frac{K_i-K_i^{-1}}{z-z^{-1}},
\]
with the super commutator on the left.
Our coproduct and antipode are
\[
 \begin{aligned}
 \Delta E_i&=E_i\otimes K_i+1\otimes E_i,&
 S(E_i)&=-E_iK_i^{-1},\\
 \Delta F_i&=F_i\otimes1+K_i^{-1}\otimes F_i,&
 S(F_i)&=-K_iF_i .
 \end{aligned}
\]
A word is a tensor product of copies of $V,V^*$, including the
empty word. For even $G=E_i,F_i$ specialize the operators
\[
 G^{(r)}=G^r/[r]_z!,\qquad [r]_z!=\prod_{j=1}^r[j]_z,\qquad
 [j]_z=(z^j-z^{-j})/(z-z^{-1}),\qquad [j]=[j]_q .
\]
Their entries on words are Laurent polynomials. The single-site
terms square to zero and commute up to $z^{\pm2}$, so summing
over the orders of $r$ distinct sites supplies $[r]_z!$ up to a
monomial. At $q=-i$, for example, $E_1^2=0$ on $V^{\otimes2}$
but $E_1^{(2)}v_2^{\otimes2}=v_1^{\otimes2}$ for $m\ge2$.

The statements in this paragraph concern $q$ of infinite order and
the finite-order case $\g=\gl(m|1)$ with $m\ge2$ and
$\operatorname{ord}(q^2)=\ell\ge2$. In each case every object of $\cF_q$
is a quotient of a finite sum of specialized words (Step~5 of
\cref{thm:dk} and the paragraph following \cref{lem:qsimples}).
Morphisms preserve weights and commute with the specialized
generators, including the even divided powers. No lifting condition
is imposed. The braiding on $V_q^{\otimes2}$ is $T(q)$ of
\cref{sec:braid-results}, and $V_q,V_q^*$ have twist $q^N$.
Duality, the hexagons and balancing determine the remaining
crossings and twists (\cref{thm:dk,prop:ribbon}).

\subsection{Horizontal modules}\label{sec:horizontal}
We take the diagonal Cartan subalgebra $\h$ with coordinate weights
as in \cref{sec:related}. For $(a,b)=\operatorname{str}(ab)$ the
weights $\varepsilon_i,\delta_j$ are orthogonal of squares
$1,-1$, respectively. For the distinguished Borel,
\[
 2\rho=\sum_{i=1}^m(N+1-2i)\varepsilon_i
       +\sum_{j=1}^n(m+n+1-2j)\delta_j.
\]

Write $\Omega=\sum_a x_a\otimes x^a$ for the canonical tensor, with
$(x^a,x_b)=\delta^a_b$, and $C=\sum_a x_ax^a$ for the Casimir.
Our normalizations give
\[
 2\Omega_{M,M'}=C_{M\otimes M'}-C_M\otimes1-1\otimes C_{M'},
 \qquad C_V=N\,\id_V,\qquad \Omega_{V,V}=P,
\]
where $P$ is the super flip. On a highest weight module of highest
weight $\lambda$ the Casimir acts by $C(\lambda)=(\lambda,\lambda+2\rho)$.

Write $\Pi$ for parity reversal. Allowing both parities gives
$\cF^\pm=\cF\oplus\Pi\cF$ as abelian categories, since root
operators preserve the difference between actual and prescribed
parity. Coevaluation sends $1$ to $\sum_a v_a\otimes v^a$ for
a homogeneous basis and its dual.
A weight is dominant integral on the even roots if successive
differences within each diagonal block are nonnegative integers.
This condition permits a common nonintegral shift in a block.
When all coordinates are integral we call it dominant integral.
For $n=1$, $\C_{a\delta}$ denotes the horizontal even-algebra
line of last weight $a$. For integral $a$ its parity is $a\bmod2$
when regarded as a supermodule. For nonintegral shifts we specify
the parity separately, as in \cref{sec:sectors}.

\spc\emph{Kac modules.}
The two odd blocks are separately abelian. Thus $\Lambda(\g_{-1})$
in induction is the ordinary exterior algebra, with parity by degree.
$\Lambda^r V$ is the alternating subspace for the
super flips, allowing repeated odd basis vectors.
Put $\p_\pm=\g_0\oplus\g_{\pm1}$. For a weight $\lambda$ dominant integral
on the even roots, let $L^0(\lambda)$ be the simple $\g_0$-module of that
highest weight. Extend it to $\p_+$ by zero on $\g_1$. The Kac module and its simple head are denoted by
\[
     K(\lambda)=\Ind_{\p_+}^{\g}L^0(\lambda)
        \twoheadrightarrow L(\lambda).
\]
The inducing space generates $K(\lambda)$ and is simple over
$\g_0$. The sum of the diagonal elements in the second block acts there
by a scalar $c$. On exterior degree $d$ in the negative odd block
it acts by $c+d$, by PBW.
Each proper submodule has zero intersection with the generating
space and hence has zero component of eigenvalue $c$. Their sum
is proper, which proves uniqueness of the simple quotient.

A weight is \emph{typical} if $(\lambda+\rho,\beta)\ne0$ for every root
$\beta$ of $\g_1$. For such a weight $K(\lambda)$ is simple
\cite{Kac78}. The proof below also describes the change of a highest
vector under a classical odd reflection. Compare the quantum
calculation in \cite[Lemma~3.2]{Companion}.

Let $\lambda=\sum_i\lambda_i\varepsilon_i+\sum_j\nu_j\delta_j$ be typical
and let $v$ be a highest weight vector of $K(\lambda)$.
A total order on the basis specifies a Borel by upper triangularity
in that order. Swapping neighboring indices of opposite parity
is called an \emph{odd reflection}. In the ordered basis of $V$,
move the odd indices $\bar j=m+j$, one at a time in increasing
order of $j$, to the left of all the even indices.
Each time $\bar j$ passes $i$, apply $E_{\bar j,i}$ to the current
vector. The resulting vector is highest for the new order.
Indeed, $E_{\bar j,i}^2=0$, and the bracket of any other new
positive matrix unit with $E_{\bar j,i}$ is zero or positive for
the old order.

The reverse operator $E_{i,\bar j}$ recovers the preceding vector
up to the eigenvalue of $E_{ii}+E_{\bar j,\bar j}$. At this step
$i$ has already passed $j-1$ odd indices and $\bar j$ has passed
$m-i$ even ones. The resulting eigenvalue is
\[
     \lambda_i-(j-1)+\nu_j+(m-i)
       =(\lambda+\rho,\varepsilon_i-\delta_j)\ne0 .
\]
This nonzero eigenvalue makes the reflection reversible.

By PBW,
$K(\lambda)=\Lambda(\g_{-1})\otimes L^0(\lambda)$ as a $\g_0$-module.
Every nonzero submodule meets the top exterior degree. Indeed, choose
a nonzero vector in it, take a monomial of least degree with nonzero
coefficient, and multiply by the complementary monomial. All other
terms vanish. The top degree is simple over $\g_0$, since the top
exterior power is a line. The submodule therefore contains the
vector at the end of the swaps. Reversing them recovers $v$.

\spc\emph{Induction and projectivity.}
For an inclusion $\mathfrak b\subseteq\mathfrak a$ we use
$\Ind_{\mathfrak b}^{\mathfrak a}R
=U(\mathfrak a)\otimes_{U(\mathfrak b)}R$.
Restriction to $1\otimes R$ identifies maps from this module to
$M$ with $\mathfrak b$-maps $R\to\Res_{\mathfrak b}^{\mathfrak a}M$
(Frobenius reciprocity). The tensor identity is
\[
 \Ind_{\mathfrak b}^{\mathfrak a}(R\otimes\Res M)
       \cong (\Ind_{\mathfrak b}^{\mathfrak a}R)\otimes M
\]
for a finite-dimensional $\mathfrak a$-module $M$. Indeed, maps
from either side to $Z$ identify naturally, by adjunction and
duality, with $\mathfrak b$-maps $R\to\Res(Z\otimes M^*)$.

Suppose $K=K(\lambda)$ is simple and write $R=L^0(\lambda)$.
The quotient of $K$ by $\g_{-1}K$ is the degree-zero space $R$.
Dually, the subspace of $K^*$ annihilated by $\g_{-1}$ is $R^*$.
It generates $K^*$ by simplicity, so dimension comparison gives
$K^*\cong\Ind_{\p_-}^\g R^*$. Ordering the PBW factors with
$\g_1$ first gives $\Res_{\p_+}^\g K^*\cong\Ind_{\g_0}^{\p_+}R^*$.
The tensor identity and transitivity of induction give
\[
  K\otimes K^*
  \cong\Ind_{\p_+}^{\g}\bigl(R\otimes\Ind_{\g_0}^{\p_+}R^*\bigr)
  \cong\Ind_{\g_0}^{\g}(R\otimes R^*).
\]
The last module is projective. Restriction is exact and the
$\g_0$-modules here are completely reducible, since the semisimple
part acts completely reducibly and the center acts diagonally.
Tensoring preserves projectives since tensoring with the dual is
an exact right adjoint.
The triangle identities exhibit $K$ as a summand of
$K\otimes K^*\otimes K$. Hence every simple Kac module is projective.
This argument applies also to the weight
sectors in \cref{sec:sectors}.

\spc\emph{Quantum modules.}
For the universal $R$-matrix see
\cite{KhoroshkinTolstoy91} and \cite[Theorem~10.6.1]{Yamane94}.
For the additional defining relations see
\cite[Sections~0.5 and~11]{Yamane94}. For the general linear
presentation and an integral PBW basis see
\cite[Section~3]{LZZ20} and \cite[Section~3.10]{ElTurkeyKujawa13}.
The subalgebras $U_q(\g_0)$ and $U_q(\p_\pm)$ are Hopf subalgebras.
By PBW, $U_q(\g)$ is free over each of them, with each odd PBW
factor of dimension $2^{mn}$.

\subsection{A calculation for two Kac modules}
\label{sec:paircalc}
For $\gl(m|1)$ put $K_a=K(a\delta)$. The individual modules
$K_a^*$ and $K_{a+t}$ depend on $a$, but the Casimir spectrum of
their tensor product depends only on $t$. The cases $t=0$ and
$t=1$ enter respectively in the evaluation of a dual pair and in
the determination of a projective head at order one.

\begin{lemma}[The Casimir on a pair of Kac modules]\label{lem:paircalc}
Let $\g=\gl(m|1)$, $a\in\C$, $t\in\{0,1\}$ and $K_a=K(a\delta)$.
Choose the parities of the highest lines of $K_a$ and $K_{a+t}$ to
differ by $t$ modulo two. For every $a$ the module $K_a^*\otimes K_{a+t}$
has a filtration with one Kac quotient of each highest weight
\[
 \mu_i(t)=\varepsilon_1+\cdots+\varepsilon_i+(t-i)\delta,
                 \qquad 0\le i\le m .
\]
The characteristic polynomial of the Casimir on this tensor product is
\begin{equation}\label{eq:pairpoly}
 \prod_{i=0}^m\bigl(T-c_i(t)\bigr)^{2^m\binom mi},
 \qquad c_i(t)=2i(m+t-i)-t(t+m).
\end{equation}
\end{lemma}

\begin{proof}
The tensor identity for induction gives
\[
 K_a^*\otimes K_{a+t}
 \cong\Ind_{\p_+}^{\g}
       \bigl(\Res_{\p_+}^{\g}K_a^*\otimes\C_{(a+t)\delta}\bigr).
\]
By PBW, the inducing space restricts to $\g_0$ as
$\bigoplus_{i=0}^m\Lambda^i\g_1\otimes\C_{t\delta}$.
Its $i$th summand has last weight $t-i$. Each element of $\g_1$
lowers the last weight by one, so the sums of degrees $\ge i$ are
$\p_+$-submodules. Their successive quotients are simple over $\g_0$,
of highest weights $\mu_i(t)$, with trivial $\g_1$-action.
Induction is exact by PBW. The resulting Kac quotients have dimensions
$2^m\binom mi$, and $C$ acts on each by $C(\mu_i(t))=c_i(t)$, since the
highest vector generates it. This gives \eqref{eq:pairpoly}, including at
atypical values of $a$.
\end{proof}

\subsection{Drinfeld's categories}\label{sec:kz-categories}

For the Knizhnik--Zamolodchikov (KZ) equation \cite{KZ84}
we use the following normalization of the associator.
Let $A,B$ be endomorphisms of a finite-dimensional space. Assume that
no two eigenvalues of $A$ differ by a nonzero integer, and likewise
for $B$. On $0<x<1$ the equation
\[
    G'=\left(\frac Ax+\frac B{x-1}\right)G
\]
has unique normalized solutions at its two endpoints,
\[
   G_0=H_0(x)x^A,\qquad G_1=H_1(1-x)(1-x)^B.
\]
Here the $H_i$ are holomorphic at zero, $H_i(0)=1$, and matrix
powers use the real logarithm. In the recursion for $H_0$ we invert
$n-\ad A$ for $n\ge1$, and for $H_1$ we invert $n-\ad B$.
The spectral assumption gives invertibility even in the presence of
Jordan blocks. The inverses have norm $O(1/n)$, giving convergent
series locally uniformly in the nonresonant parameters.
Since $G_0,G_1$ solve the same left differential equation,
the derivative of $G_1^{-1}G_0$ vanishes. Denote this constant
matrix by $\Phi_{\mathrm{KZ}}(A,B)$.

For $\kappa\notin\Q$ put $h=1/\kappa$. Drinfeld's category
$\cD(\g,\kappa)$ has underlying category $\cF$, ordinary tensor product
and the following associator, braiding and twist,
\[
 \Phi_{\mathrm{KZ}}(h\Omega_{12},h\Omega_{23}),\qquad
 P\,e^{\pi i h\Omega},\qquad e^{\pi i h C}.
\]
The three Casimir operators defining $2\Omega_{M,M'}$ commute. Their
spectra are integral, since every simple subquotient has an integral
highest weight. Thus $\Omega_{M,M'}$ has rational spectrum and
the associator is defined. The same Casimir identity gives
the balancing relation
\[
  \theta_{X\otimes Y}
  =c_{Y,X}c_{X,Y}(\theta_X\otimes\theta_Y).
\]

For formal $h$ the pentagon and hexagons follow from Drinfeld's
construction \cite[Section~2]{Drinfeld91}. For the super case use
\cite[Theorem~9 and (26)]{Geer06} with formal parameter $2\pi i h$.
The argument uses the infinitesimal braid
relations and the permutation of the $\Omega_{ij}$ by super flips.
For a fixed identity on given modules only finitely many residues occur.
Remove from the $h$-plane the values where $h$ times a difference of
eigenvalues of one of the unscaled residues belongs to $\Z\setminus\{0\}$.
This is a closed discrete subset of $\Q\setminus\{0\}$. On its connected
complement both sides are analytic, and the recursion identifies their
Taylor series at zero with the formal ones. The identity theorem
therefore gives the required equations for every $h\notin\Q$.

We also need $\cD'(\g,\kappa)$, with associator
$\Phi_{\mathrm{KZ}}(-h\Omega_{12},-h\Omega_{23})$ and the same
braiding and twist as $\cD(\g,\kappa)$. Equivalently, start with
$\cD(\g,-\kappa)$ and replace $c_{X,Y}$ by $c_{Y,X}^{-1}$ and the twist
by its inverse. The signs in this associator will follow from the
differential equation for intertwining maps in \cref{sec:fusion}.

A factorization of the double braiding can provide the duality
maps before rigidity is known. The following criterion uses only
an epimorphism and a relation on the self-braiding. We suppress
associativity and unit isomorphisms.

\begin{lemma}[Duality from the Hecke relation]\label{lem:zigzag}
Let $X\ne0$ and $Y$ be objects of a $\C$-linear braided monoidal category with $\End(Y)=\C$.
Suppose $c=c_{X,X}$ satisfies $c-c^{-1}=\Delta\,\id$ with $\Delta\in\C^\times$.
Given $e\colon Y\otimes X\to\one$ and $t\in\C^\times$, put
\[
       p=t\,e\,c_{X,Y},\qquad M=c_{Y,X}c_{X,Y}.
\]
Suppose $p\otimes\id_X$ is an epimorphism and there is a map $u\colon\one\to X\otimes Y$ such that
\[
                       u p=\frac{t}{\Delta}(\id-M).
\]
Then $Y$ is a left dual of $X$ with evaluation $e$ and coevaluation $u$.
If $p$ is epic and the category has a twist with $\theta_X=t\,\id_X$ and $\theta_Y=t\,\id_Y$, then $p u=(t-t^{-1})\id_\one/\Delta$.
\end{lemma}

\begin{proof}
Naturality of the braiding for $e$ and the two hexagons give maps $Y\otimes X\otimes X\to X$,
\[
 \begin{aligned}
 (\id_X\otimes e)(c_{X,Y}^{-1}\otimes\id_X)
       &=(e\otimes\id_X)(\id_Y\otimes c),\\
 (\id_X\otimes e)(c_{Y,X}\otimes\id_X)
       &=(e\otimes\id_X)(\id_Y\otimes c^{-1}).
 \end{aligned}
\]
Indeed, expand $c_{X,Y\otimes X}$ in the first identity and $c_{Y\otimes X,X}$ in the second.
Subtracting the second identity from the first and precomposing
with $c_{X,Y}\otimes\id_X$ produces $(\id-M)\otimes\id_X$ on
the left and the factor $c-c^{-1}$ on the right.
Multiplication by $t/\Delta$ therefore gives
\[
 (\id_X\otimes e)(u\otimes\id_X)(p\otimes\id_X)=p\otimes\id_X .
\]
Cancellation gives the first triangle. For $f=(e\otimes\id_Y)(\id_Y\otimes u)$ the first triangle implies $e(f\otimes\id_X)=e$.
Since $e\ne0$ and $f$ is scalar, $f=\id_Y$.
Finally balancing and naturality give $pM=t^{-2}p$. Thus $(p u)p=(t-t^{-1})p/\Delta$, and cancellation proves the assertion.
\end{proof}

\subsection{Projective objects}\label{sec:projobj}
The next lemma only requires fullness on maps out of projectives.
All monoidal functors below are strong.
\begin{lemma}[Extension from projectives]\label{lem:recon}
Let $\mathcal A,\mathcal B$ be abelian braided monoidal categories with twist whose tensor products are right exact in each variable, and let $\mathcal A$ have enough projectives.
Let $\mathcal W\subset\mathcal A$ be a monoidal subcategory that contains the braidings and twists of its objects, all projectives, and all morphisms from a projective to an object of $\mathcal W$. Let $F:\mathcal W\to\mathcal B$ be an additive braided tensor functor that preserves twists. Suppose that
\begin{enumerate}
\item tensoring a projective with an object of $\mathcal W$ gives a projective,
\item there is an epimorphism $a:T\to\one$ from a projective such that $F(a)$ is epic.
\end{enumerate}
Then $F$ extends to a right exact braided tensor functor with twist $\mathcal A\to\mathcal B$.
If moreover $\mathcal B$ has enough projectives and $F$ restricts to an equivalence between the projectives of $\mathcal A$ and those of $\mathcal B$, then the extension is an equivalence.
\end{lemma}

\begin{proof}
For a projective presentation $P_1\to P_0\to X\to0$ define
$\overline F(X)=\coker(F(P_1)\to F(P_0))$. Projectivity lifts a map
of objects to their presentations. The difference of two degree-zero lifts lands in the kernel
of the target augmentation. Since the degree-zero source is projective, this difference lifts
through the degree-one term of the target. The two lifts therefore
induce the same map on cokernels. Applying this to the identity gives
independence of the presentation.

To see right exactness, lift $X\to Y$ to a map of presentations
$P_\bullet\to Q_\bullet$. The cokernel of $X\to Y$ has a presentation
$Q_1\oplus P_0\to Q_0$, which computes the cokernel of
$\overline F(X)\to\overline F(Y)$ after applying $F$. If $F$ induces
an equivalence on projectives and $\mathcal B$ has enough of them,
the same construction for a quasi-inverse gives an inverse to
$\overline F$.

For a second presentation $Q_1\to Q_0\to Y\to0$ right exactness gives the presentation
\[
 (P_1\otimes Q_0)\oplus(P_0\otimes Q_1)
 \longrightarrow P_0\otimes Q_0\longrightarrow X\otimes Y\longrightarrow0 .
\]
This extends the tensor isomorphisms naturally. The associativity, braiding and twist identities can be checked after precomposition by epimorphisms from products of projectives.

To identify the extension on $\mathcal W$, use the presentation
\begin{equation}\label{eq:projpres}
 T\otimes T\otimes Y
 \xrightarrow{(a\otimes\id-\id\otimes a)\otimes\id_Y}
 T\otimes Y\xrightarrow{a\otimes\id_Y}Y\longrightarrow0 .
\end{equation}
Exactness of this sequence holds for \emph{any} epimorphism
$a:T\to\one$. This observation will be used in
\cref{sec:reconstruction} before projectivity of the image of $T$
is known. For $Y=\one$, write $d=a\otimes\id-\id\otimes a$ and
$i:\ker a\hookrightarrow T$. Then $ad=0$ and
\[
        d(\id_T\otimes i)=i(a\otimes\id_{\ker a}).
\]
The map in parentheses on the right is epic by right exactness.
Thus $\im d=\ker a$. Tensoring proves \eqref{eq:projpres} for all
$Y$. Under the hypotheses of the lemma, for $Y\in\mathcal W$ both
terms to its left are projective.

The calculation with $F(a)$ shows that $F(Y)$ is the cokernel
of the image of the first arrow. This identifies $\overline F(Y)$
with $F(Y)$ naturally, since $\id_T\otimes f$ lifts every morphism $f$
of $\mathcal W$. Compatibility with products follows by precomposing
with the epimorphisms from $T\otimes Y$ and their tensor products.
Taking $Y=\one$ supplies the unit isomorphism. Its constraints hold
on projectives and hence on all objects.
\end{proof}

The next lemma produces all projective objects from a single one.
We apply it on both sides of the comparison, first for $\ell\ge2$
and then at order one.

\begin{lemma}[Generating projectives from one simple object]\label{lem:oneproj}
Let $\mathcal A$ be a rigid braided abelian category with simple unit in which every object has finite length.
Let $\mathcal W$ be a class of objects that is closed under tensor products and duals, such that every simple object of $\mathcal A$ is a composition factor of an object of $\mathcal W$.
Let $P$ be a simple projective object that is a direct summand of an object of $\mathcal W$.
Then every simple object is a quotient of $P\otimes W$ for some $W\in\mathcal W$.
In particular $\mathcal A$ has enough projectives. Each projective is a
summand of a finite sum of objects $P\otimes W$, hence of a finite
sum of objects of $\mathcal W$. Every projective is also injective.
\end{lemma}

\begin{proof}
Let $Z$ be simple. The coevaluation $\one\to Z\otimes Z^\vee$ is injective, since $\one$ is simple, and $\otimes$ is exact by rigidity. So $P$ is a subobject of $Z\otimes(Z^\vee\otimes P)$.
Exactness of tensoring shows that $P$ occurs in $Z\otimes L$ for some
composition factor $L$ of $Z^\vee\otimes P$. Choose $W\in\mathcal W$
having $L$ as a factor. Then $P$ is a quotient of a
subobject $S$ of $Z\otimes W$. Since $P$ is projective, the map
$S\to P$ splits, so $P$ embeds in $Z\otimes W$. This gives
\[
  \Hom(P\otimes W^\vee,Z)\cong\Hom(P,Z\otimes W)\ne0 .
\]
Since $Z$ is simple, any nonzero map to it is epic.

Tensoring a projective with any object preserves projectivity by
the exact adjunction from rigidity. Thus each $P\otimes W$ is
projective. Induction on length now gives an epimorphism from a
finite sum of these objects to any given object. It splits if the
target is projective. If $P$ is a summand of $W_0\in\mathcal W$,
then $P\otimes W$ is a summand of $W_0\otimes W\in\mathcal W$.

Finally let $Q$ be projective. Its dual $Q^\vee$ is a direct
summand of the projective $Q^\vee\otimes Q\otimes Q^\vee$ by
the triangle identities. Hence $Q^\vee$ is projective, so $Q$ is
injective by duality.
\end{proof}

The following criterion for faithfulness uses morphisms from a
single projective. The functor $\mathcal W\to\mathcal A$ in the lemma may fail to be
full. In \cref{sec:reconstruction}, for example, an object is presented
by an idempotent on a finite sum of words, and a morphism is a matrix
of liftable word maps satisfying the source and target idempotent
conditions.

\begin{lemma}[A test for faithfulness]\label{lem:detect}
Let $\mathcal A$ be a rigid $\C$-linear abelian monoidal category
with simple unit. Let $\mathcal W$ be an additive rigid monoidal
category with a faithful additive monoidal functor to $\mathcal A$.
Use the same notation for objects and maps and their images in
$\mathcal A$. Suppose $P\in\mathcal W$ is projective in $\mathcal A$
and the map
\[
   \Hom_{\mathcal W}(P,Y)\longrightarrow\Hom_{\mathcal A}(P,Y)
\]
is surjective for every $Y\in\mathcal W$.

Let $\Psi$ be an additive monoidal functor from $\mathcal W$ to an
additive monoidal category with biadditive tensor product.
If $\Psi(P)\ne0$, then $\Psi$ is faithful.
\end{lemma}

\begin{proof}
Suppose $\Psi(f)=0$ for a nonzero map $f:Y\to Y'$. Duality gives a
nonzero map $g:U\to\one$ with $U=(Y')^\vee\otimes Y$ and $\Psi(g)=0$.
Its image in $\mathcal A$ is nonzero by faithfulness, hence epic
by simplicity of the unit. Thus $g\otimes\id_P:U\otimes P\to P$
is epic in $\mathcal A$. Projectivity gives a section there.
By surjectivity it lifts to a map in $\mathcal W$, and faithfulness
makes this lift a section. Applying $\Psi$ gives
$\id_{\Psi(P)}=0$, a contradiction.
\end{proof}

\section{The correspondence at irrational level}\label{sec:irrational}
Induction identifies the abelian categories. To recover the tensor
structure we compute insertion on degree zero, keeping track of
the sign of the associator. The horizontal comparison in
\cref{sec:dk} is independent of fusion.

\subsection{The abelian category}\label{sec:abelian}
For a simple Lie superalgebra with invariant form $(\, ,\, )$
we use central term $r\delta_{r+s,0}(a,b)K$ with $K$ acting by
$k=\kappa-h^\vee$. For $\gl(m|n)$ use \eqref{eq:cocycle}.
The second summand of $\beta$ cancels the nonscalar part of
the adjoint Casimir.
Using $\Omega=\sum_{i,j}(-1)^{|v_j|}E_{ij}\otimes E_{ji}$ in a
homogeneous basis $(v_i)$ of $V$ gives
\begin{equation}\label{eq:adjoint}
       C_{\mathrm{ad}}(a)=2Na-2\operatorname{str}(a)\id_V .
\end{equation}
Indeed, the two outer terms of the double commutator each give $Na$,
and each middle term gives $-\operatorname{str}(a)\id_V$. Relative
to the supertrace form define $\beta^\sharp$ by
$(\beta^\sharp a,b)=\beta(a,b)$. Then
\[
  \beta^\sharp a=ka+\operatorname{str}(a)\id_V,\qquad
  \beta^\sharp+\tfrac12 C_{\mathrm{ad}}=\kappa\,\id_{\g}.
\]
For $\kappa\ne0$ this makes the Sugawara operator on vectors killed by
$t\g[t]$ simply $L_0=C/(2\kappa)$, see \cref{lem:sugawara}.

For comparison, with only $k\operatorname{str}(ab)$ and $k\kappa\ne0$
one would obtain $(C+\id_V^2/k)/(2\kappa)$ on these vectors.
Here $\id_V^2$ denotes a product in $U(\g)$. On modules where $\id_V$ acts by the scalars
$a$ and $b$ the braiding would acquire the factor
$e^{\pi iab/(k\kappa)}$, and the twist on the first module the factor
$e^{\pi ia^2/(k\kappa)}$. The two forms agree on $\slL(m|n)$.

\begin{theorem}[Induction at irrational level]\label{thm:abelian}
Let $\kappa\in\C\setminus\Q$.
Then $M\mapsto V_\kappa(M)$ is an equivalence of abelian categories $\cF\to\KL_\kappa(\g)$.
The inverse functor is $W\mapsto W^{t\g[t]}$.
In particular $V_\kappa(L(\lambda))$ is simple for every
simple $L(\lambda)\in\cF$.
\end{theorem}

\begin{proof}
We first isolate the grading that recovers $M$. The commutator
$[L_0,at^r]=-r\,at^r$ from \cref{lem:sugawara} holds on every smooth
module, independently of finite length. The eigenspaces in a single
coset of $\Z$ therefore form a submodule. In any nonzero such coset
there is a unique eigenvalue of least real part. Its generalized
eigenspace is killed by $t\g[t]$, so on it $L_0=C/(2\kappa)$.
All Casimir eigenvalues in $\cF$ are integral. Thus every coset that
occurs starts at some $c/(2\kappa)$ with $c\in\Z$.

For $\kappa\notin\Q$ the expression
\[
                    \eta=c/(2\kappa)+n,\qquad c,n\in\Z ,
\]
is unique. Let $W[n]$ be the sum of the spaces with second entry $n$.
Then $n\ge0$, and $at^r$ carries $W[n]$ to $W[n-r]$. Any vector killed
by the positive modes has only degree-zero components, by the same
Casimir calculation. Hence
\[
       W[0]=W^{t\g[t]},\qquad W[0]=0\ \Longrightarrow\ W=0 .
\]
Taking $W[0]$ is exact, since it selects generalized eigenspaces.
There are only finitely many cosets for $W$ of finite length, so
$W[0]\in\cF$.

For an induction $V_\kappa(M)$ the PBW grading by total negative
mode degree has precisely these eigenvalues, by the commutator.
Each degree is a horizontal module in $\cF$, and the eigenvalues
are bounded below in real part. Submodules are stable under $L_0$,
so the same grading argument applies to all subquotients before
finite length is known. When $M$ is simple a nonzero
submodule must meet degree zero, hence contain $M$ and generate the
whole induction. Exactness of induction now gives finite length for
all $M\in\cF$.

Finally, the natural map $V_\kappa(W[0])\to W$ is an isomorphism in
degree zero. Its kernel and cokernel vanish by the detection property
above. Conversely $V_\kappa(M)[0]=M$, proving the equivalence.
\end{proof}

The same proof applies to a simple basic classical $\g$. Choose a lattice $\Lambda$
containing the root lattice and satisfying $C(\lambda)\in\Q$ for all
$\lambda\in\Lambda$. In place of $\cF$ take the finite-dimensional modules with
diagonalizable Cartan action and all weights in $\Lambda$. Then use $c\in\Q$ in the grading argument.
Examples include $\osp(m|2n)$ in the simple cases, $F(4)$ and $G(3)$.

\subsection{Drinfeld's category and the quantum supergroup}\label{sec:dk}
Here $q$ has infinite order. In type~$1$, $q^{E_{jj}}$ acts
on weight $\mu$ by $q^{\mu_j}$, so the toral eigenvalues determine
the weight.

\begin{theorem}[The horizontal comparison]\label{thm:dk}
Let $\kappa\in\C\setminus\Q$ and $q=e^{\pi i/\kappa}$.
There are equivalences of braided tensor categories with twist
\[
\cD(\gl(m|n),\kappa)\ \simeq\ \cF_q\ \simeq\ \cD'(\gl(m|n),\kappa)
\]
that map $V$ to the natural module $V_q$.
In particular every object of these categories has a dual.
\end{theorem}

For the quantization of Lie bialgebras see \cite{EtingofKazhdan96}.
For the formal braided equivalence in classical super types see
\cite[Theorem~5.2]{Geer07}, and for the general linear case see
\cite[Theorem~3.1(2), Theorem~2.1 and Corollary~2.1]{LZZ20}.
We use the mixed-word argument of \cite[Lemma~4.3.2]{BFT21}
at a fixed complex parameter. Compare the skein construction
in \cite[Theorem~6.1]{EMVZ26} for Deligne categories of nonintegral rank $t$ under the additional
hypothesis that $q$ and $q^t=e^{\pi i h t}$ are multiplicatively
independent, where $h=1/\kappa$. (In the proof below $t$ denotes $q^N$, the analogue of $q^t$ here.) For the underlying symmetric category $\Rep(\GL_t)$ and its
universal property see \cite[Definition~10.2 and Proposition~10.3]{Deligne07}.

\begin{proof}
Write $\cD$ for either $\cD(\g,\kappa)$ or $\cD'(\g,\kappa)$.
For either associator, Step~1 uses the hexagons, while Step~2 uses
analytic dependence on $h$ and the ordinary associator at $h=0$. For $h=1/\kappa$ use the
quantum integers of \cref{sec:models}, evaluated as Laurent
polynomials also at $q=\pm1$.

\subsubsection*{Step 1. A dual of the natural module}
Write $e\colon V^*\otimes V\to\one$ for evaluation and
$b\colon\one\to V\otimes V^*$ for the ordinary coevaluation.
Under $v\otimes f\mapsto(w\mapsto f(w)v)$, the vector $b(1)$ is
the identity matrix and $p_0=eP_{V,V^*}$ is the supertrace.
Put $t=q^N$ and $\Delta=q-q^{-1}$.
On $V\otimes V$ the braiding $c=P e^{\pi ihP}$ satisfies $c-c^{-1}=\Delta\,\id$.
On $V\otimes V^*\cong\gl(m|n)$, \eqref{eq:adjoint} gives $\Omega=-b p_0$ and $p_0 b=N$.
Thus $t\,e\,c_{V,V^*}=p_0$ and
\[
  \frac{t}{\Delta}\bigl(\id-c_{V^*,V}c_{V,V^*}\bigr)
       =\frac{t}{\Delta}\bigl(\id-\exp(-2\pi ih b p_0)\bigr)
       =s_N(h)^{-1}b p_0,
\]
where
\begin{equation}\label{eq:scalar}
 s_N(h)=\frac{\sin(\pi h)}{\pi h}\cdot\frac{\pi hN}{\sin(\pi hN)} ,
\end{equation}
with the second factor interpreted as $1$ when $N=0$.
Indeed, $(b p_0)^2=N b p_0$. For $N\ne0$ this gives $s_N(h)^{-1}=[N]/N$, and for $N=0$ it gives $s_0(h)^{-1}=2\pi ih/\Delta$.
The scalar is finite and nonzero for $h\notin\Q$.
The tensor product is exact, $p_0$ is surjective, $\End(V^*)=\C$ and both twists equal $t$.
By \cref{lem:zigzag}, $V^*$ is a dual with maps $e$ and $s_N(h)^{-1}b$. The dimension is $[N]$.
In particular the triangle composite with the unscaled $b$ is $s_N(h)\id_V$ for either associator.

\subsubsection*{Step 2. The oriented skein category}
Let $\OS$ be the framed oriented skein category with parameters $q$
and $t=q^N$. This linear ribbon category is generated by an object
$\uparrow$ with $c-c^{-1}=(q-q^{-1})\id$, twist $t$, and dimension
$(t-t^{-1})/(q-q^{-1})=[N]$ \cite[Sections~1.1--1.2 and Theorem~1.1]{Brundan17}.
For the earlier Hecke category see \cite[Section~5.2]{Turaev90}.
The objects of $\OS$ are words in $\uparrow$ and its dual $\downarrow$.
Morphisms are linear combinations of oriented framed tangles modulo
the skein, twist and circle relations above. Composition joins
tangles end to end, and tensor product places them side by side.
In particular $\End(\uparrow^r)$ is the Hecke algebra $H_r(q)$
\cite[Section~1.4, (1.3) and Theorem~1.2]{Brundan17}. We use
generators $T_i$ given by positive crossings of strands $i,i+1$.
They satisfy the braid relations and $(T_i-q)(T_i+q^{-1})=0$.

\spc\emph{Specialization on words.}
We first construct the quantum tangle maps on the natural module
and its dual. Step~4 will give naturality for every intertwiner between the
specialized words.

Write $z$ for the variable quantum parameter. In the formal
construction of \cite[Section~3.2, display before (3.5)]{LZZ20}, $z=\exp(u/2)$
with $u$ formal. The Cartan factor on weights $\lambda,\mu$ is
$z^{(\lambda,\mu)}$, and every nonconstant term in the remaining
factor raises the first weight and lowers the second.
The general linear pairing here is the supertrace pairing, also
when $m=n$.

Let $\iota_M:M\to M^{**}$ be the signed bidual isomorphism of
super vector spaces. Since $(2\rho,\alpha)=(\alpha,\alpha)$
for each simple root, the square of the antipode is conjugation
by $K_{2\rho}=z^{(2\rho,\cdot)}$. Thus $\iota_M K_{2\rho}$ is
a monoidal identification with the bidual, called a pivotal
structure. We call $K_{2\rho}$ the pivot. With
\[
 u_M=(\ev_M\otimes\id)(c_{M,M^*}\otimes\id)
                          (\id_M\otimes\coev_{M^*})
       \colon M\longrightarrow M^{**}
\]
the Drinfeld isomorphism, the twist is $u_M^{-1}\iota_M K_{2\rho}$.
On a highest vector $v_\mu$ only the Cartan term contributes, so
$u_M(v_\mu)=z^{-(\mu,\mu)}\iota_M(v_\mu)$ and the twist acts by
$z^{C(\mu)}$. In particular it acts by $z^N$ on both letters,
of highest weights $\varepsilon_1$ and $-\delta_n$.

By the triangular form of the $R$-matrix the crossing on
$v_i\otimes v_j$ for $i<j$ is the signed exchange. The same
form gives the diagonal entries on equal letters. Commuting
the crossing with $F_i$ on $v_i\otimes v_i$ determines it on
$v_{i+1}\otimes v_i$. Applying $F_{i+1},\ldots,F_{j-1}$ then
gives the formula on $v_j\otimes v_i$.
Thus on the ordered basis $v_i\otimes v_j,v_j\otimes v_i$ for $i<j$
the crossing $T(z)$ has matrix
\[
  \begin{pmatrix}0&\epsilon\\ \epsilon&z-z^{-1}\end{pmatrix},
  \qquad \epsilon=(-1)^{|v_i||v_j|}.
\]
It acts on $v_i\otimes v_i$ by $z$ for even $v_i$ and by $-z^{-1}$
for odd $v_i$. In particular $T(z)^{-1}=T(z)-(z-z^{-1})\id$.
The categorical dimension is the supertrace of the pivot,
\[
  \sum_{i=1}^m z^{N+1-2i}-\sum_{j=1}^n z^{-m-n-1+2j}
            =\frac{z^N-z^{-N}}{z-z^{-1}} .
\]

Both $T(z)$ and its inverse have Laurent polynomial entries.
The evaluation and coevaluation in dual bases are constant, and
the pivotal correction acts by Laurent monomials. Bending strands
by these duality maps gives all other orientations of a crossing.
Thus every fixed tangle has Laurent polynomial entries. The same
holds for the generating actions on words by \cref{sec:models}.
The intertwining and tangle identities hold formally and hence
as Laurent polynomial identities, since substitution of $\exp(u/2)$
for $z$ is injective. Indeed a nonzero Laurent polynomial has only
a finite order of vanishing at $1$.

We may therefore evaluate at our given $q$. Equal twists on the
two letters give compatibility with duals, first on the letters
and then by balancing on words. Together with Step~1 we obtain
tensor functors
\[
 G:\OS\longrightarrow\cD,\qquad G_q:\OS\longrightarrow\cF_q,
 \qquad G(\uparrow)=V,\quad G_q(\uparrow)=V_q.
\]
The images of the tangle maps carry the indicated ribbon structure.

\emph{The two kernels coincide, and $G$ is full.}
By moving all downward strands across the source or target using
duality, we reduce any space of morphisms to
$\Hom(\uparrow^a,\uparrow^b)$. If $a\ne b$ no oriented tangle
matches the endpoints. On both module sides the total weights
are $a$ and $b$, so all three spaces vanish. It remains to
compare the actions of $H_r(q)$ for $a=b=r$.

For $[r]!\ne0$ the Hecke algebra is split semisimple by Ariki's
criterion \cite[Theorem~4.2]{ChlouverakiJacon12}, with one
component, parameter $q^2$ and generators $qT_i$. Write
$S^\lambda$ for its Specht module of shape $\lambda\vdash r$,
labelled so that every $T_i$ acts by $q$ on $S^{(r)}$,
and $z_\lambda$ for the corresponding central primitive
idempotent. The $(m|n)$-hook condition is $\lambda_{m+1}\le n$.

For fixed $r$ remove from the complex $h$-plane the zeros of $[r]!$
and the resonance sets for the finitely many reassociations used by
the braid generators on $V^{\otimes r}$. These sets are closed
discrete subsets of $\Q\setminus\{0\}$. The complement $U$ is
connected and contains $0$ and every $h\notin\Q$.

On $U$ the $z_\lambda$ depend holomorphically on $h$. Indeed, the
Specht modules have bases over the Laurent polynomial ring in $q$
indexed by standard tableaux. See
\cite[Theorem~3.8 and the second paragraph after Definition~3.10]{Mathas04}
in the one-component case, using the anti-involution fixing the
generators to pass from right to left modules.
The simultaneous action map
\[
           H_r(q)\longrightarrow
              \bigoplus_{\lambda\vdash r}\End(S^\lambda)
\]
therefore has a holomorphic matrix in these bases and the usual
basis of $H_r(q)$ indexed by permutations. It is invertible on $U$
by semisimplicity. Applying its inverse to the identity of one
block gives $z_\lambda$.

On $U$ the braid matrices for $G$ are analytic by the construction of
the associators in \cref{sec:kz-categories}. Those for $G_q$ are analytic
by the displayed crossing formula. Both sets of matrices satisfy the
braid and quadratic Hecke relations on the dense subset $U\setminus\Q$,
hence on all of $U$ by continuity. In both representations the
ordinary traces of the $z_\lambda$ are integers, being ranks.
Hence they are constant on $U$.
At $h=0$ both actions reduce to the super permutation action of $S_r$.
Sergeev's commutant theorem \cite[Theorem~1]{Sergeev84} and the
double-commutant theorem for the semisimple image of $\C[S_r]$
give $\End_\g(V^{\otimes r})$ as the image of this action.
The constituents $S^\lambda$ are exactly those with
$\lambda_{m+1}\le n$ by \cite[Proposition~6]{Sergeev84}, with
the rank letters interchanged. See also \cite{BereleRegev87}.
A matrix block acts faithfully whenever its central idempotent has
positive rank. Thus the kernel in either representation is the sum
of the blocks outside the hook. The image in $\cD$ has the dimension of
$\End_\g(V^{\otimes r})$ and lies in that space, proving fullness.
Denote the common kernel on the whole skein category by $J$.

For the corresponding duality at generic $q$ see
\cite[Theorem~3.11]{Moon03} and \cite[Theorem~4.4]{Mitsuhashi06}.
For the hook crystals see \cite[Theorems~4.15 and~5.1]{BKK00}.
For fullness on words over the rational function field see
\cite[Section~3.5, Theorem~3.3]{LZZ20}, and for polynomial
invariant theory see \cite[Theorems~4.21 and~5.15]{ZhangY17}.

Adjoin finite sums to $\OS/J$ and split idempotents. In the resulting
category $\cT$ an object $(Y,e)$ records the image of an idempotent
$e$ on a sum $Y$ of words. A morphism to $(Z,f)$ is a map $a:Y\to Z$
with $a=fae$. Thus $G$ induces a fully faithful ribbon functor
$\cT\to\cD$ and $G_q$ a faithful tensor functor
$\cT\to\cF_q$ carrying the ribbon maps to the matrices of Step~2.

\subsubsection*{Step 3. The rectangle and a projective object}
Let $X$ be the image in $\cT$ of a primitive idempotent of
$H_{mn}(q)$ indexed by the rectangle $(n^m)$. Set $P=X\otimes X^\vee$
and let $\ev_X:P\to\one$ be right evaluation. We claim that the two images of $P$ are
\begin{equation}\label{eq:P}
 G(P)\cong\Ind_{\g_0}^{\g}\one,\qquad
 G_q(P)\cong\Ind_{U_q(\g_0)}^{U_q(\g)}\one .
\end{equation}

The rectangle $(n^m)$ has $m$ rows of length $n$. Its highest
weight in classical super Schur--Weyl duality is
$\lambda=(n^m|0^n)$.
On each weight space of $V^{\otimes mn}$, the rank of a primitive
idempotent of type $\lambda$ is the trace of $z_\lambda$ divided by
$\dim S^\lambda$. Indeed, a primitive idempotent has rank one on the simple
Hecke module of that type and zero on all others. The central trace is
constant on $U$ by Step~2 applied weight by weight. Thus $X$ has its
classical character on both sides.
The classical summand is $L(\lambda)$. Its odd pairings are
$m+n+1-i-j>0$, so it equals $K(\lambda)$. Writing
$x_i=e^{\varepsilon_i}$ and $y_j=e^{\delta_j}$, its PBW basis gives
the rectangular hook Schur function
\[
       \operatorname{ch}X
        =\prod_{i=1}^m x_i^n
           \prod_{i=1}^m\prod_{j=1}^n(1+y_j/x_i)
        =\prod_{i=1}^m\prod_{j=1}^n(x_i+y_j).
\]
Both images have dimension $2^{mn}$. In each, the character formula
shows that the highest line is the whole space of total second-block
weight zero. The even algebra preserves this weight, and positive odd
generators lower it to the absent weight $-1$. The highest line thus
induces a nonzero map from the corresponding Kac module into the image.

For the quantum Kac module, induced from the same highest
weight line with trivial positive odd action, we use
\cite[Proposition~5.9 and Theorem~6.2]{ZhangC14} for the criterion
of \cite{Zhang93}. Its decisive scalar is the product
\[
 \prod_{i=1}^m\prod_{j=1}^n[(\lambda+\rho,\varepsilon_i-\delta_j)]
       =\prod_{i=1}^m\prod_{j=1}^n[m+n+1-i-j]\ne0 .
\]
To specialize the argument over $\C(z)$ at $z=q$, use the free integral PBW
basis of \cite[Section~3.10, journal (29), preprint (3.10.1)]{ElTurkeyKujawa13}.
Base change preserves this basis. For a module induced from $U_q(\p_+)$ the negative odd
factors must stand on the left. We obtain this order over
$A=\C[z,z^{-1},(z-z^{-1})^{-1}]$. Let $U_A$ be the $A$-subalgebra of
the algebra over $\C(z)$ generated by the Chevalley generators and by the
toral generators with their inverses. Now also invert $z^d-z^{-d}$ for
all $d\ge1$. Over this larger ring the divided powers and the toral
binomials are polynomials in the generators of $U_A$, and these
generators belong to the form with divided powers. The two forms
therefore coincide there, and so do those of the parabolic subalgebras.
Evaluation at $z=q$ factors through this ring since $q$ has infinite
order. We return to the ring $A$. Use the root vectors and the order of
\cite[Sections~3 and~5]{ZhangC14} and compare
\cite[journal Theorem~4.1]{HolmesZhang20}. Their toral generator at $j$
acts by $z^{d_j\mu_j}$ on weight $\mu$
(our $K_i$ is the ratio of two consecutive generators).
The straightening coefficients lie in $A$, so the ordered monomials with the
negative odd factors on the left span $U_A$. They are independent over
$\C(z)$ and hence form a basis over $A$, as in
\cite[Corollary~7.1]{ZhangC14} for another ring.
After base change to $z=q$, the negative odd monomials on the
inducing line therefore form a basis, indexed by subsets of the
$mn$ odd positive roots. We spell out the argument of
\cite[journal Lemma~5.2]{HolmesZhang20} in this case.
Compare the straightening argument in
\cite[Proposition~5.4, Corollary~5.5 and Lemma~5.6]{ZhangC14}.
Multiply a nonzero vector by the first
negative odd root vector missing from at least one monomial in its support.
Every preceding factor is therefore present in all the monomials.
An odd root vector passes the product of all its predecessors with a
coefficient $\pm z^j$, since the further terms of the straightening
relations vanish on this product \cite[Proposition~5.4]{ZhangC14}. Its square
is zero. Thus the monomials already containing the new factor vanish. Each other
monomial acquires that factor with coefficient $\pm q^j$ for some $j$, and
the surviving monomials remain distinct. Repeating reaches the
product of all negative odd root vectors on the highest line.
The reverse product of positive odd root vectors returns the
displayed nonzero multiple of the highest vector. Indeed, the
Cartan coefficient of \cite[journal Theorem~6.4]{HolmesZhang20}
at the indeterminate $z$ gives the same product as
\cite[Theorem~6.2]{ZhangC14}. Its identity on the inducing line
holds over $A$ because the induced module is free there and the
identity holds over $\C(z)$. The product is nonzero at $z=q$
since all its arguments are positive integers and $q$ has infinite order. Every nonzero submodule
thus contains the generating line. In both categories the Kac module
is simple of dimension $2^{mn}$, so the map to $X$ is an isomorphism.

In $\cD$ the dual $X^\vee$ is isomorphic as a $\g$-module to $X^*$.
Indeed, using the right evaluation of $X$ in $\cD$ and then
ordinary tensor duality gives
\[
  \Hom_\g(Y,X)\cong\Hom_\g(Y\otimes X^\vee,\one)
                \cong\Hom_\g(Y,(X^\vee)^*).
\]
These isomorphisms are natural in every $Y\in\cF$, so
$X\cong(X^\vee)^*$.
We may now use the induction calculation of \cref{sec:horizontal}
with $R$ the one-dimensional even inducing module. The same calculation
works for the Hopf subalgebras on the quantum side. Indeed, the
dual of the highest line, extended by zero to the terms of positive
degree in the negative odd root vectors, is killed by these root
vectors in the action on $X^*$.
It generates $X^*$ by simplicity. The dimension and PBW then give
$\Res_{U_q(\p_+)}X^*\cong\Ind_{U_q(\g_0)}^{U_q(\p_+)}R^*$.
Apply the tensor identity first with $X$ induced on the left and
then with this restriction induced on the right. Since
$R\otimes R^*=\one$, this proves \eqref{eq:P}.

We use classical notation on either side, writing $\Res$ for
restriction to the even subalgebra.
The even integral-weight categories are semisimple at these
parameters. On the quantum side apply \cite[Theorem~5.6]{Tanisaki18}
to the semisimple part, with the central weights fixed. Thus $P\otimes Y\cong\Ind_{\g_0}^\g\Res Y$ is projective,
and Frobenius reciprocity gives
\begin{equation}\label{eq:homP}
\Hom(P\otimes Y,Z)=\Hom_{\g_0}(Y,Z).
\end{equation}

\subsubsection*{Step 4. Fullness on the quantum side}
Let $Y$ and $Z$ be words in $V$ and $V^*$.
The restrictions of the two words to the even subalgebra have the same
characters on the quantum and the classical side, and the same holds
for the even simple modules by the Weyl character formula at $q$ of
infinite order. Apply
\cite[Theorem~5.5]{Tanisaki18} to the semisimple part, keeping
the central weights fixed. For finite type the introduction of \cite{Tanisaki18}
credits this character formula to \cite{APW91}. Thus \eqref{eq:homP}
gives equal dimensions on the two sides. Full faithfulness of $G$
on $\cT$ and faithfulness of $G_q$ imply that
\[
    \Hom_\cT(P\otimes Y,Z)\longrightarrow
    \Hom_{\cF_q}(P\otimes Y,Z)
\]
is bijective. To remove $P$, use the fact that $\ev_X$ is epic in
both categories since it is nonzero and the unit is simple.
Equation~\eqref{eq:projpres} gives an exact sequence
\begin{equation}\label{eq:presentation}
P\otimes P\otimes Y\xrightarrow{\ (\ev_X\otimes\id-\id\otimes\ev_X)\otimes\id_Y\ }P\otimes Y\xrightarrow{\ \ev_X\otimes\id_Y\ }Y\to0
\end{equation}
on both sides.
Applying $\Hom(-,Z)$ identifies maps out of $Y$ with the kernel
of precomposition by the first arrow. On $\Hom(P\otimes Y,Z)$ the functor
$G_q$ is bijective, and on $\Hom(P\otimes P\otimes Y,Z)$ it is injective.
It thus gives a bijection on these kernels, since exactness on
the classical side computes the kernel in $\cT$ by fullness of $G$.
This proves fullness of $G_q$ on words, hence on their sums
and summands. In particular every intertwiner between such objects
comes from $\cT$. The specialized braidings and twists are therefore
natural for all these intertwiners.

\subsubsection*{Step 5. Passage to the abelian categories}
In either $\cA=\cD$ or $\cA=\cF_q$, the full word category
$\cT$ now has its ribbon structure. The counit
$\Ind_{\g_0}^\g\Res Y\twoheadrightarrow Y$ supplies enough
projectives. The restrictions of $V,V^*$ contain the natural
modules of both even factors and their duals, with prescribed
parities. Polynomial representations and inverse determinant
twists therefore realize every simple of the even algebra as
a summand of a restricted word, also on the quantum side.
By complete reducibility, $\Res Y$ is a summand of a finite sum
of such restrictions. Induce and split the counit for projective
$Y$ to realize it as a summand of a sum of $P\otimes W$ with
$W$ a word. Compare \cite[Theorem~1.1]{Heidersdorf17}.

For $Y\in\cT$ projectivity in $\cA$ is now equivalent to the
splitting of $\ev_X\otimes\id_Y:P\otimes Y\to Y$ in $\cT$.
This condition is intrinsic to $\cT$, so the two categories have
the same full subcategory of projectives.

\spc\emph{Extension of the quantum braiding.}
Choose projective presentations $P_1\to P_0\to M\to0$ and
$Q_1\to Q_0\to L\to0$ in $\cF_q$. The braiding on
$P_0\otimes Q_0$ carries the image of
\[
   (P_1\otimes Q_0)\oplus(P_0\otimes Q_1)
                      \longrightarrow P_0\otimes Q_0
\]
onto the corresponding image with the factors reversed, by
naturality on projectives. Right exactness gives an isomorphism
$M\otimes L\to L\otimes M$. Lifting maps to the two presentations
proves naturality on the quotients. Applying this to identity maps
proves independence of the presentations. The same argument with
one presentation extends the twist. The extensions agree with the
maps on $\cT$ by naturality for projective epimorphisms onto
objects of $\cT$.

The hexagons and balancing follow after precomposition with tensor
products of projective epimorphisms. For the dual of $M$, use the
monomorphism $M^*\to P_0^*$. The twist on $M^*$ and the dual of the twist on $M$ agree
after this inclusion since the dual identity holds on $\cT$.
This also proves uniqueness of the ribbon structure with the given
maps on words.

We can now apply \cref{lem:recon} with $T=P$ and $a=\ev_X$.
Tensoring by a word or its summand preserves projectives by
exactness and duality on words. The resulting equivalence agrees
with the prescribed functor on $V$.
\end{proof}

\begin{remark}\label{rem:parity}
Allowing the other parity amounts to adjoining the odd trivial
line on each side. Its self-braiding is $-\id$ and its twist is the
identity. Thus tensoring with the category of super vector spaces
extends the equivalence to $\cF^\pm$ and the corresponding category
for $U_q$.
\end{remark}

\subsection{Intertwining maps}\label{sec:intertwining}

For this subsection and \cref{sec:insertion} we assume $\kappa\ne0$
and, except in the Sugawara calculation,
\begin{equation}\label{eq:finite-length}
 V_\kappa(M)\ \text{has finite length for every }M\in\cF .
\end{equation}
This holds by \cref{thm:abelian} in the range of \cref{thm:B}
and by \cref{prop:finite} in the range of \cref{thm:A}. We follow the current construction
of \cite{KL93}. The superscript $(i)$ indicates action in
the $i$th slot with the Koszul sign.
\subsubsection*{Modules}
Grade $U_+=U(t\g[t])$ by total $t$-degree. Let $\cF_t$ consist
of finite-dimensional $\g[t]$-modules $U$ with $U|_\g\in\cF$
and $U_+^{\ge n}U=0$ for $n\gg0$. The filtration
$U_+^{\ge j}U$ has trivial positive-mode action on successive
quotients. For $U\in\cF_t$ write $V_\kappa(U)$ for the module induced from $U$
with $K=1$. By PBW, induction is exact. Thus
\eqref{eq:finite-length} implies $V_\kappa(U)\in\KL_\kappa(\g)$.
Indeed local finiteness of $L_0$ passes to extensions by
multiplying annihilating polynomials, and the conformal bounds
pass to extensions as well.

Every $W\in\KL_\kappa(\g)$ is a quotient of such an induction.
Finite length gives finitely many generalized eigenvectors generating
$W$. Positive modes lower conformal weights by their degrees,
so their $\g[t]$-span lies in finitely many conformal spaces
and is killed by $U_+^{\ge n}$ for $n\gg0$.

For $D$ of \cref{sec:targets}, index reversal and the minus sign
in supertransposition preserve the central term. Supersymmetry
of the Casimir tensor gives $D(W)_\eta=W_\eta^*$ and the lower
bound gives smoothness. The signed bidual identifies $D^2$ with
the identity. Annihilators reverse strict inclusions of graded
submodules, so $D$ is exact and preserves length. All identities
and convergence in $\overline W=D(W)^*$ are tested against $D(W)$.

Each spectral coset modulo $\Z$ gives a submodule, hence only
finitely many occur. The nilpotent part of $L_0$ commutes with
all modes and vanishes on simples. Its nilpotence index is
bounded by the length of $W$. Thus on $W_\eta$,
\[
 s^{L_0}=s^\eta\sum_{j\ge0}(\log s)^j(L_0-\eta)^j/j!
\]
has uniformly bounded logarithmic degree on each branch.

\subsubsection*{Sugawara operators}
Let $\beta$ be the form \eqref{eq:level-conventions}, so that $[at^r,bt^s]=[a,b]t^{r+s}+r\delta_{r+s,0}\,\beta(a,b)$, and write $\Omega=\sum_ax_a\otimes x^a$.

\begin{lemma}[Sugawara commutators]\label{lem:sugawara}
On every smooth $\widehat\g$-module of this level, in particular on the modules in $\KL_\kappa(\g)$, the operators
\[
L_{-1}=\frac1\kappa\sum_{j\ge0}\sum_a(x_at^{-1-j})(x^at^j),\qquad
L_0=\frac1{2\kappa}\,C+\frac1\kappa\sum_{j\ge1}\sum_a(x_at^{-j})(x^at^j)
\]
satisfy $[L_{-1},yt^r]=-r\,yt^{r-1}$ and $[L_0,yt^r]=-r\,yt^r$ for $y\in\g$.
\end{lemma}

\begin{proof}
Fix $y\in\g$ and set
\[
 \Theta(p,q)=\sum_a([y,x_a]t^p)(x^at^q),
 \qquad \beta^\sharp(y)=ky+\operatorname{str}(y)\id_V .
\]
Invariance of $\Omega$ gives
\[
\begin{aligned}
 \Bigl[yt^r,\sum_a(x_at^p)(x^at^q)\Bigr]
  &=\Theta(p+r,q)-\Theta(p,q+r)\\
  &\quad +r\bigl(\delta_{p+r,0}\,\beta^\sharp(y)t^q
            +\delta_{q+r,0}\,\beta^\sharp(y)t^p\bigr).
\end{aligned}
\]
The tensor $\sum_a[y,x_a]\otimes x^a$ is skew under the super
flip, by invariance and supersymmetry of $\Omega$. Interchanging
the factors in $\Theta(p,q)$ thus gives, for $p+q\ne0$ or $p=q=0$,
\[
 \Theta(p,q)+\Theta(q,p)
  =\sum_a [[y,x_a],x^a]t^{p+q}=C(y)t^{p+q}.
\]
There is no central term under these conditions, and
$C(y)=C_{\mathrm{ad}}(y)$ is the adjoint action in \eqref{eq:adjoint}.

For $\kappa L_{-1}$ shift the summation index in the second $\Theta$
term by $r$. For $r>0$ the surviving terms are
$\Theta(r-1-j,j)$ with $0\le j<r$. For $r<0$ they are the negatives
of those terms with $r\le j<0$. Pairing $j$ with $r-1-j$ gives
$rC(y)t^{r-1}/2$ in both cases. The central term gives
$r\beta^\sharp(y)t^{r-1}$.

For $\kappa L_0$ the zero-mode term contributes
$\tfrac12(\Theta(r,0)-\Theta(0,r))$. The surviving sum for $r>0$ is
\[
 \tfrac12\Theta(r,0)+\sum_{0<j<r}\Theta(r-j,j)
   +\tfrac12\Theta(0,r)=\tfrac r2 C(y)t^r.
\]
For $r<0$ take the negative sum over $r\le j\le0$, with the same
half weights at its ends. This again gives $rC(y)t^r/2$.
The central term is $r\beta^\sharp(y)t^r$. When $r=0$ both commutators
vanish. Now \eqref{eq:adjoint} gives
$\tfrac12 C(y)+\beta^\sharp(y)=\kappa y$ as required.
\end{proof}

The same cancellation controls translation and dilation. With the
form $k\operatorname{str}(ab)$ alone one would need a correction to
$L_{-1}$, changing the differential equation \eqref{eq:insertion}.

\subsubsection*{Intertwining maps and coinvariants}
Let $A(z)$ consist of rational functions with poles confined
to distinct $z_1,\ldots,z_r$ and $\infty$. For inputs
$W_i\in\KL_\kappa(\g)$ at $z_i$ and output $M$ at infinity
let $f_{i,n},f_{\infty,n}$ be the Laurent coefficients of
$f\in A(z)$ in $t-z_i,t$, respectively. The input and output
actions
\[
 af=\sum_{i,n} f_{i,n}(at^n)^{(i)},\qquad
 (af)_\infty=\sum_n f_{\infty,n}at^n
\]
have identical central terms by
$\sum_i\Res_{z_i}g\,df=-\Res_\infty g\,df$.
An intertwining map of type $(M;W_1,\ldots,W_r)$ is an even map
\[
 \Phi:\bigotimes_i W_i\to\overline M,\qquad
 \Phi(af\cdot w)=(af)_\infty\Phi(w) .
\]
A map to $\overline P$ is universal if composition induces a
bijection from $\Hom(P,M)$ to these maps, naturally in $M$.
We use the same notation for the maps on completions.
There is an equivalent description by scalar forms. For distinct
$p_i\in\C\cup\{\infty\}$ let $R(p)$ be the rational functions with
poles allowed only at the $p_i$. Regard every point as an input,
using $1/t$ as the local coordinate at $\infty$. The residue theorem
then cancels all central terms. Write
\[
 \langle W_1,\dots,W_r\rangle=
   \left(\bigotimes_i W_i\right)_{\g\otimes R(p)}
\]
for the coinvariants, the quotient by the span of the current actions.
Placing $D(M)$ at $\infty$ identifies intertwining maps with linear
functionals on $\langle W_1,\dots,W_r,D(M)\rangle$, via
\[
     w\otimes m'\longmapsto(-1)^{|w||m'|}m'(\Phi(w)).
\]
Indeed, the coefficient of $t^n$ in the output expansion now acts
by mode $-n$ on $D(M)$, so invariance is precisely the condition
that this form kill the diagonal current action. Conversely the
form determines $\Phi$ because $\overline M=D(M)^*$. Only weight
zero survives in the quotient by constant Cartan currents, so
the coinvariants are purely even.

Let $A^\circ\subset A(z)$ be the functions that vanish at $\infty$, and let $\mathfrak a=\g\otimes A^\circ$.
It acts without central terms, because $\Res_\infty(g\,df)=0$ for $f,g\in A^\circ$.

\begin{lemma}[Coinvariants of induced modules]\label{lem:coinv}
Let $U_1,\dots,U_r\in\cF_t$.
\begin{enumerate}
\item For distinct points $p_1,\dots,p_r$ of $\C\cup\{\infty\}$ the $\g\otimes R(p)$-module $V_\kappa(U_1)\otimes\dots\otimes V_\kappa(U_r)$ is induced from the module $U_1\otimes\dots\otimes U_r$ of the subalgebra $\g$ of constant currents.
So
\[
\langle V_\kappa(U_1),\dots,V_\kappa(U_r)\rangle=(U_1\otimes\dots\otimes U_r)_\g .
\]
\item At points $z_1,\dots,z_r\in\C$ the module $V_\kappa(U_1)\otimes\dots\otimes V_\kappa(U_r)$ is free over $U(\mathfrak a)$ on $U_1\otimes\dots\otimes U_r$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $p_0$ away from the marked points. Let $R_0\subset R(p)$ be
the functions vanishing there and put $\mathfrak c_0=\g\otimes R_0$.
The constants split the evaluation at $p_0$, giving a vector space
decomposition $\g\otimes R(p)=\g\oplus\mathfrak c_0$. We claim that
the action map
\[
 U(\mathfrak c_0)\otimes\bigotimes_i U_i
              \longrightarrow\bigotimes_i V_\kappa(U_i)
\]
is bijective. This gives (a) by PBW and (b) by taking $p_0=\infty$.

By partial fractions $R_0$ has a basis $f_{i,n}$, $n\ge1$, each with
principal part the negative $n$th power of the local coordinate at
$p_i$ and no other pole. Subtracting the value at $p_0$ achieves the
normalization. Filter the left side by PBW length and the right side
by the total number of negative modes. A nonnegative mode preserves
the latter filtration by commuting it past the negative modes.
Thus the leading action of $af_{i,n}$ is exactly $at^{-n}$ on the
$i$th input. By PBW the associated graded map is the isomorphism of
supersymmetric algebras on these generators tensored with
$\bigotimes_i U_i$.
\end{proof}

\subsubsection*{Moving the points}
We first compute infinitesimal translation and dilation. The two
identities below apply to a single intertwining map at fixed points,
before we impose any differential equation.

\begin{lemma}[Translation and dilation]\label{lem:covariance}
Every intertwining map $\Phi$ at $z$ satisfies
\[
L_{-1}\Phi=\Phi\circ\sum_iL_{-1}^{(i)},\qquad L_0\Phi=\Phi\circ\sum_i\bigl(L_0^{(i)}+z_iL_{-1}^{(i)}\bigr).
\]
\end{lemma}

\begin{proof}
Put $f_{ij}=(t-z_i)^{-1-j}$ for $j\ge0$, and let $c^{il}_{jk}$
be its coefficient of $(t-z_l)^k$ at $z_l$, $l\ne i$. Apply
invariance for $x_af_{ij}$ to $(x^at^j)^{(i)}w$ and sum. This gives
\[
\begin{aligned}
 \kappa\,\Phi\Bigl(\sum_iL_{-1}^{(i)}w\Bigr)
     &=\sum_{i,j,a}(x_af_{ij})_\infty\Phi\bigl((x^at^j)^{(i)}w\bigr)\\
     &\quad-\sum_{i\ne l}\sum_{j,k,a}c^{il}_{jk}
               \Phi\bigl((x_at^k)^{(l)}(x^at^j)^{(i)}w\bigr).
\end{aligned}
\]
Two expansions of the same kernel evaluate the sums. For the second,
\[
  \sum_{j,k\ge0}c^{il}_{jk}\alpha^j\beta^k
                 =(z_l+\beta-z_i-\alpha)^{-1}
\]
is antisymmetric under exchange of $(i,\alpha)$ and $(l,\beta)$.
Supersymmetry of $\Omega$ therefore cancels this sum. For the first,
\[
 \sum_{j\ge0} f_{ij}(t)(u-z_i)^j=\frac1{t-u}
                   =\sum_{n\ge0}t^{-1-n}u^n .
\]
Expanding $u^n$ at each $z_i$ gives exactly the action of the
polynomial current $x^at^n$ on the inputs. Hence the first sum is
$\sum_{n,a}(x_at^{-1-n})\Phi(x^at^n\cdot w)=\kappa L_{-1}\Phi(w)$
by invariance for $t^n$. In each output component only finitely many
$n$ contribute, by the lower bound on conformal weights.

For dilation multiply the kernel by $t$. Since
$t f_{ij}=(t-z_i)^{-j}+z_i f_{ij}$, the left side becomes
\[
 \kappa\Phi\Bigl(\sum_i(L_0^{(i)}+z_iL_{-1}^{(i)})w\Bigr)
              +\tfrac12\Phi\Bigl(\sum_i C^{(i)}w\Bigr).
\]
Now the generating functions for $(i,l)$ and $(l,i)$ sum to $1$,
giving the correction $-\sum_{i<l}\Phi(\Omega_{il}w)$ on the right.
The expansion of $t/(t-u)$ gives $\kappa L_0\Phi(w)+\tfrac12 C\Phi(w)$
for the first sum. The remaining terms cancel by
$C\Phi=\Phi(\sum_i C^{(i)}+2\sum_{i<l}\Omega_{il})$.
\end{proof}

For $W_i=V_\kappa(M_i)$ and $M=V_\kappa(M_0)$ with $M_i\in\cF$
put $U=M_1\otimes\cdots\otimes M_r$. Write
$\pi_0:\overline M\to M_0$ for projection to PBW degree zero.
This extends to the completion since $L_0$ preserves the grading
and has only finitely many eigenvalues on $M_0$. At a rational
level a generalized eigenspace can meet several PBW degrees.
We call $\varphi=\pi_0\circ\Phi|_U$ the \emph{lowest component} of $\Phi$.
Since $\kappa L_{-1}=\sum_a(x_at^{-1})x^a$ on $M_i$ and $\pi_0\circ(af)_\infty=0$ for $f\in A^\circ$, the invariance for the function $(t-z_i)^{-1}$ gives
\begin{equation}\label{eq:Lminus}
\pi_0\Phi(L_{-1}^{(i)}u)=\frac1\kappa\sum_{j\ne i}\frac1{z_i-z_j}\,\varphi(\Omega_{ij}u),\qquad u\in U .
\end{equation}

We call a componentwise holomorphic family $\Phi_z$ \emph{flat} if
\[
       (\nabla_i\Phi)_z(w)
          :=\partial_{z_i}\Phi_z(w)-\Phi_z(L_{-1}^{(i)}w)=0
                    \quad\text{for each }i .
\]
For the induced modules above, \eqref{eq:Lminus} gives the
KZ equation for the lowest component of
a flat family,
\[
 \partial_{z_i}\varphi_z
     =\frac1\kappa\,\varphi_z\circ
                        \sum_{j\ne i}\frac{\Omega_{ij}}{z_i-z_j}.
\]
The residues act by precomposition. This order of multiplication
will determine the signs in the associator.

For any holomorphic family of intertwining maps, $\nabla_i\Phi$ is
again a family of intertwining maps. Differentiate the invariance
identity allowing $f$ to depend on $z$. Invariance for
$\partial_{z_i}f$ cancels the derivative of the rational function.
Differentiating the moving local coordinate contributes $af'$ on
the $i$th factor, canceled by $[L_{-1},af]=-af'$.

On a simply connected configuration domain every intertwining map
at one point extends uniquely to a flat family. First take
$W_i=V_\kappa(U_i)$ and $D(M)=V_\kappa(U)$. By \cref{lem:coinv}(a)
restriction identifies the fibers with the fixed finite-dimensional
dual of $(\bigotimes_i U_i\otimes U)_\g$. The reduction in the proof
of \cref{lem:coinv} expresses the value of a form on any vector by its
values on the inducing spaces. Here we can use the functions
$(t-z_i)^{-n}$ and $t^n$, $n\ge1$, without subtracting constants, since
constant currents act by zero on the coinvariants. Their Laurent
coefficients at the other marked points are rational functions of
$z_1,\ldots,z_r$ with poles only at collisions.
The operators $\nabla_i$ thus give a holomorphic connection on this
space, and commute since the $L_{-1}^{(i)}$ commute. This proves
existence and uniqueness for these inductions.

For general inputs and $D(M)$ take surjections from such
inductions. Pull the scalar form at the given configuration back
to the inductions and extend it by flatness. On a kernel in any
one slot the extension vanishes there with all derivatives.
Indeed, the derivatives act on the moving inputs by the
$L_{-1}^{(i)}$, which preserve those kernels, and leave the slot
at infinity fixed. Holomorphicity gives vanishing everywhere.
This proves existence on the quotients, and pullback gives
uniqueness.

\begin{lemma}[Affine changes of coordinate]\label{lem:standard}
\begin{enumerate}
\item Let $\Phi$ be an intertwining map of type $(M;W_1,\dots,W_r)$ at $z$, and let $b,\vartheta\in\C$ and $\lambda=e^\vartheta$.
Then $e^{bL_{-1}}e^{\vartheta L_0}\,\Phi\circ(e^{-\vartheta L_0})^{\otimes r}$ is an intertwining map at $(\lambda z_1+b,\dots,\lambda z_r+b)$, and it is obtained from $\Phi$ by continuation in a flat family.
\item The intertwining maps of type $(M;W)$ at one point $z$ are the maps $e^{zL_{-1}}\circ g$ with $g\in\Hom(W,M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The operators $e^{bL_{-1}}$ and $e^{\vartheta L_0}$ are defined on $\overline M$, since every component of the result depends on finitely many components.
From \cref{lem:sugawara} we get $e^{bL_{-1}}(af(t))_\infty=(af(t-b))_\infty e^{bL_{-1}}$ and $e^{\vartheta L_0}\,af(t)=af(\lambda^{-1}t)\,e^{\vartheta L_0}$.
If $f$ has poles in the $z_i$ and $\infty$, then $f(\lambda^{-1}(t-b))$ has poles in the $\lambda z_i+b$ and $\infty$, and its coefficient of $(t-\lambda z_i-b)^n$ is $\lambda^{-n}$ times the coefficient of $(t-z_i)^n$ in $f$.
So the map in (a) is an intertwining map.
Its derivatives with respect to $b$ and $\vartheta$ are those of a flat family by \cref{lem:covariance}, and as above the values of a flat family along a path are determined by one of them.
For (b) let $\Phi$ be an intertwining map at $z$.
Then $e^{-zL_{-1}}\Phi$ is one at $0$, that is, a linear map $W\to\overline M$ that commutes with $\widehat\g$.
By \cref{lem:covariance} it commutes with $L_0$, so it has values in $M$.
\end{proof}

\subsection{Inserting one intertwining map into another}\label{sec:insertion}
We keep \eqref{eq:finite-length}. The value of an intertwining
map generally belongs only to a completion. Inserting it at another
marked point therefore requires a convergence argument. We introduce
a scale $s$ for the inner points. The current relations give a finite
system with a regular singularity at $s=0$, whose other possible
singularities are collisions with the outer points.

\begin{proposition}[Convergence of an insertion]\label{prop:rational-insertion}
Let $\Psi$ have type $(L;L_1,\dots,L_l)$ at $\zeta_1,\dots,\zeta_l$,
and let $\Phi$ have type $(M;M_1,\dots,M_n)$ at $z_1,\dots,z_n$.
Assume $M_k=L$ and $|\zeta_j|<|z_i-z_k|$ for every $j$ and $i\ne k$.
Then
\[
     \sum_\eta\Phi(\ldots,\Psi(y)_\eta,\ldots)
\]
converges absolutely in each component of $\overline M$, where
$y\in\bigotimes_jL_j$ and $\Psi(y)_\eta$ is the generalized
$L_0$-component at $\eta$, placed in slot $k$.
Its sum intertwines the modules $M_i$ at $z_i$ for $i\ne k$
and $L_j$ at $z_k+\zeta_j$.
For holomorphic families of $\Phi$ and $\Psi$ the convergence is locally
uniform in the points, component by component. If both families are flat,
the inserted family is flat.
\end{proposition}

\begin{proof}
Put $R=\min_{i\ne k,\ \zeta_j\ne0}|z_i-z_k|/|\zeta_j|$, taking
$R=\infty$ for the empty minimum. Thus $R>1$. Denote the other
inputs by $v$ and consider
\[
     T_s(v,y)=\sum_\eta\Phi(\ldots,s^{L_0}\Psi(y)_\eta,\ldots).
\]
Pair with $m'\in D(M)$, using the scalar form convention at
infinity. The desired value is at $s=1$, $\log 1=0$. The bounds
on the spectrum and nilpotent part of $L_0$ on $L$ give a formal
expansion
\[
    \sum_{c\in\Gamma}\sum_{j=0}^J s^c(\log s)^j p_{c,j}(s)
\]
where $\Gamma$ consists of the least eigenvalue in each of the
finitely many cosets modulo $\Z$ and $p_{c,j}$ are power series.
All identities through Step~3 are coefficientwise.

\emph{Step 1. Invariance at scale $s$.}
We use $at^n\,s^{L_0}=s^n\,s^{L_0}\,at^n$ for all $n\in\Z$.
Let $f$ be a rational function with poles only in the points $z_i$, $i\ne k$, and at $\infty$.
At $z_k$ it acts by its Taylor series $f(z_k+u)=\sum_{d\ge0}f_du^d$, and $af_dt^d\,s^{L_0}\Psi(y)=s^{L_0}\Psi(af_ds^dt^d\cdot y)$ by the invariance of $\Psi$ for the polynomial $t^d$.
So in the invariance of $T_s$ for $af$ the element $a$ acts on the factor $L_j$ by the expansion of $f(z_k+su)=\sum_df_ds^du^d$ at $u=\zeta_j$, that is, by
\begin{equation}\label{eq:insertion-regular}
\sum_{n\ge0}\frac{s^n}{n!}\,f^{(n)}(z_k+s\zeta_j)\,at^n ,
\end{equation}
and on the other modules as usual.

Now let $f=(t-\zeta_j)^{-n}$ with $n\ge1$.
Its expansion at $\infty$ is $\sum_{d\ge0}\binom{n+d-1}d\zeta_j^dt^{-n-d}$, so
\begin{equation}\label{eq:insertion-pole}
s^{L_0}\Psi(af\cdot y)=\sum_{d\ge0}\binom{n+d-1}d\,\zeta_j^d\,s^{n+d}\,at^{-n-d}\,s^{L_0}\Psi(y).
\end{equation}
The function $(t-z_k)^{-n-d}$ is allowed in the invariance of $\Phi$.
So every term on the right can be replaced by minus the action of $(t-z_k)^{-n-d}$ on the modules $M_i$, $i\ne k$, and on $D(M)$, with the signs of the super rule.
The sum over $d$ of these functions, with the coefficients in \eqref{eq:insertion-pole}, is the expansion of
\[
s^n(t-z_k-s\zeta_j)^{-n}
\]
in powers of $s$, and its Taylor coefficients at the points $z_i$, $i\ne k$, and at $\infty$ are power series in $s$ that converge for $|s|<R$, because $|s\zeta_j|<|z_i-z_k|$ there.
On the left side of \eqref{eq:insertion-pole} the element $af$ acts on $L_j$ as $at^{-n}$, and on the other $L_{j'}$ by operators $at^d$ with $d\ge0$ that do not depend on $s$.

\emph{Step 2. Reduction to finitely many values.}
Pull the scalar form back along surjections from inductions
$V_\kappa(U)$, $U\in\cF_t$, in all external slots $M_i$ for $i\ne k$,
$L_j$ and $D(M)$. No presentation of the intermediate module $L$
is required. We claim that every value is a linear combination of
values on the tensor product of the inducing spaces, with coefficients
holomorphic for $|s|<R$.

For a negative mode $at^{-n}$ on $L_j$, use
\eqref{eq:insertion-pole} to transfer it to the other slots.
For one on $M_i$ or $D(M)$, use \eqref{eq:insertion-regular}
with $f=(t-z_i)^{-n}$ or $f=t^n$, respectively. In each case the
transferred modes are nonnegative. They preserve the filtration by
total negative-mode degree, and smoothness leaves only finitely many
terms on a given input. Removing the original mode therefore decreases
the sum of PBW degrees by at least $n$. Induction proves the claim.

\emph{Step 3. A regular singular equation.}
By \cref{lem:covariance},
\[
 s\frac d{ds}T_s(v,y)=T_s(v,y'),\qquad
 y'=\sum_j(L_0^{(j)}+\zeta_jL_{-1}^{(j)})y .
\]
On vectors from the finite-dimensional inducing spaces, $y'$ is
a finite sum of vectors of finite degree. Step~2 therefore gives
a system $sF'=b(s)F$ for the vector of the finitely many restricted
values, with $b$ holomorphic on $|s|<R$.

\emph{Step 4. Convergence.}
For each $c\in\Gamma$ put
$p=(p_{c,0},\ldots,p_{c,J})^{\mathsf t}$, taking coefficients
in all entries of $F$. Then $sp'=B(s)p$, with diagonal
blocks $b(s)-c\,\id$ and superdiagonal blocks $-(j+1)\id$
in rows $j=0,\ldots,J-1$. Writing $B(s)=\sum_{n\ge0}B_ns^n$
and $p(s)=\sum_{n\ge0}p_ns^n$ gives
\[
 (n-B_0)p_n=\sum_{j=1}^n B_jp_{n-j},\qquad
 \|(n-B_0)^{-1}\|\le2/n\quad\text{for large }n.
\]
Only the large indices require an inverse. The finitely many lower
coefficients are already given by the original formal sum.

For holomorphic input families restrict to a compact neighborhood
and choose $1<r<R'<\inf R$. For fixed inputs use any $1<r<R'<R$.
Cauchy's estimate gives $\|B_j\|\le M_0(R')^{-j}$ uniformly, and the
low coefficients are bounded. With $u_n=r^n\|p_n\|$ we obtain
\[
 u_n\le\frac{2M_0}{n}\sum_{j=1}^n (r/R')^j u_{n-j}
     \le\frac{2M_0r}{n(R'-r)}\max_{k<n}u_k
\]
for all sufficiently large $n$. Hence the $u_n$ are uniformly bounded.
The expansions converge on the logarithm cover of $0<|s|<R$,
and Step~2 gives the same conclusion for every input. In particular
the sum at $s=1$ has a locally uniform geometric majorant.

The identities of Step~1 now hold as identities of functions.
At $s=1$ they give invariance for all rational functions regular at
the inner points and allowed at the remaining marked points, and
for every $(t-z_k-\zeta_j)^{-n}$. Partial fractions give the full
intertwining property.

For flat families we may differentiate on smaller neighborhoods.
The derivatives in $\zeta_j$ and in $z_i$ for $i\ne k$ give flatness
in the corresponding individual coordinates. Differentiation in
$z_k$ gives $\Phi(\ldots,L_{-1}\Psi(y),\ldots)$, which is the sum
of the inner derivatives by \cref{lem:covariance}. Thus the family
also descends locally from the choice of center to the marked points.
\end{proof}

For iterated insertions we will need to extract coefficients
from a locally uniformly convergent sum on the logarithm cover.
The finite bound on logarithmic degrees is essential in the
following argument.

\begin{lemma}[Extracting logarithmic coefficients]\label{lem:coefficients}
Let $\Gamma\subset\C$ be finite, with distinct elements modulo
$\Z$, and let $J\in\Z_{\ge0}$ and $\rho>0$. On the logarithm
cover of $0<|s|<\rho$, consider functions $G_i(s)$, $i\ge0$, of
the form
\[
\sum_{c\in\Gamma}\sum_{j=0}^Js^c(\log s)^jp^{(i)}_{c,j}(s)
\]
with $p^{(i)}_{c,j}$ holomorphic for $|s|<\rho$.
If $\sum_iG_i$ converges locally uniformly to $G$, then $G$ is of the same form, and every coefficient of $G$ is the sum of the corresponding coefficients of the $G_i$.

For $0<r<\rho$ there are a compact set $K_r$ on the cover above
$|s|=r$ and a constant $C_r$ such that every function $H$ of this form satisfies
\begin{equation}\label{eq:log-coeff-bound}
  \bigl|[s^{c+n}(\log s)^j]H\bigr|
    \le C_r r^{-n}\sup_{K_r}|H|
    \qquad(c\in\Gamma,\ n\ge0,\ 0\le j\le J).
\end{equation}
Here the brackets denote the Taylor coefficient of degree $n$ in
the holomorphic factor of $s^c(\log s)^j$. The set and constant
may be chosen in terms of $r,\Gamma,J$ alone.
\end{lemma}

\begin{proof}
Let $\mathsf M$ be the monodromy operator $(\mathsf MG)(s)=G(e^{2\pi i}s)$.
On functions of this form $\prod_{c\in\Gamma}(\mathsf M-e^{2\pi ic})^{J+1}=0$.
Hence the projection $P_c$ to the generalized eigenspace of
$\lambda_c=e^{2\pi ic}$ is a polynomial in $\mathsf M$.
For each partial sum $F$ the top logarithmic coefficient in this
class is
\[
       p_{c,J}=
        \frac{s^{-c}(\mathsf M-\lambda_c)^J P_cF}
             {J!\,(2\pi i\lambda_c)^J}.
\]
Indeed, each difference replaces $\log s$ by $\log s+2\pi i$ and
subtracts the original polynomial, with a factor $\lambda_c$.
Subtract $s^c(\log s)^Jp_{c,J}$ and repeat for the lower powers.
These operations preserve locally uniform convergence on the cover.
The resulting single-valued functions therefore converge locally
uniformly on the punctured disk. On any circle $|s|=\rho'<\rho$
we may pass to the limit in their Laurent coefficient integrals.
All negative coefficients remain zero. This proves the assertion
about sums.

For the estimate, take the lift of $|s|=r$ with argument in
$[0,2\pi]$. Each $p_{c,j}$ on this arc is a linear combination of
finitely many monodromy translates of $H$ by the same descending
calculation. The coefficients involve only fixed constants,
$s^{-c}$ and powers of $\log s$, and are bounded on the arc.
Take $K_r$ to be the union of this arc and the translates used.
Cauchy's coefficient estimate for $p_{c,j}$ gives
\eqref{eq:log-coeff-bound}.
\end{proof}

\subsection{The fusion product at irrational level}\label{sec:fusion}
Return to $\kappa\notin\Q$ and $\g=\gl(m|n)$.
In the grading of \cref{thm:abelian}, $at^r$ carries $W[n]$ to
$W[n-r]$ and $W[0]=W^{t\g[t]}$. Thus $W=V_\kappa(W[0])$ and
$D(W)=V_\kappa(W[0]^*)$. This identifies all intertwining maps
by their lowest components.

\begin{proposition}[Restriction to degree zero]\label{prop:lowest}
Let $W_1,\dots,W_r,M\in\KL_\kappa(\g)$ and $U=W_1[0]\otimes\dots\otimes W_r[0]$.
The map from $\Phi$ to its lowest component is a bijection from the space of intertwining maps of type $(M;W_1,\dots,W_r)$ at $z$ to $\Hom_\g(U,M[0])$.
\end{proposition}

\begin{proof}
By \cref{lem:coinv}(a) the intertwining maps are the linear functionals on
\[
\langle W_1,\dots,W_r,D(M)\rangle=\bigl(U\otimes M[0]^*\bigr)_\g ,
\]
that is, the elements of $\Hom_\g(U,M[0])$.
By construction $\Phi$ corresponds to its lowest component.
\end{proof}

\begin{corollary}\label{cor:universal}
An intertwining map $\Phi$ is universal if and only if its lowest component $\varphi$ is bijective.
In particular, for all $z$ there is a universal map with $P=V_\kappa(W_1[0]\otimes\dots\otimes W_r[0])$.
\end{corollary}

\begin{proof}
By \cref{thm:abelian}, $\Hom(P,M)=\Hom_\g(P[0],M[0])$, and the lowest component of $g\circ\Phi$ is $g[0]\circ\varphi$.
Thus $\Phi$ is universal exactly when composition with $\varphi$
gives a bijection $\Hom_\g(P[0],M_0)\to\Hom_\g(U,M_0)$ for every
$M_0\in\cF$. By Yoneda this is equivalent to invertibility of
$\varphi$. Taking $P[0]=U$ and $\varphi=\id_U$ gives existence.
\end{proof}

For $X,Y\in\KL_\kappa(\g)$ let
\[
X\boxtimes Y=V_\kappa(X[0]\otimes Y[0]).
\]
Choose a logarithm $\vartheta$ of $z_1-z_2\ne0$. By
\cref{prop:lowest} there is exactly one intertwining map
\[
  \Phi^{XY}_{z_1,z_2;\vartheta}:X\otimes Y\longrightarrow
                  \overline{X\boxtimes Y}
  \qquad\text{with lowest component } e^{\vartheta\Omega/\kappa}.
\]
We call it the \emph{standard map}. It is universal by
\cref{cor:universal}, making $X\boxtimes Y$ the \emph{fusion product}.
For real $z_1>z_2$ we choose the real logarithm and omit $\vartheta$.
The right side of the following identity is an intertwining map
at $(z_1,z_2)$ by \cref{lem:standard}(a). Since $L_0=C/(2\kappa)$ on
degree zero, both sides have the same lowest component, so they
agree by \cref{prop:lowest}.
\[
\Phi^{XY}_{z_1,z_2;\vartheta}=e^{z_2L_{-1}}e^{\vartheta L_0}\,\Phi^{XY}_{1,0}\circ(e^{-\vartheta L_0}\otimes e^{-\vartheta L_0}).
\]
The standard maps form a flat family by \cref{lem:standard}(a).
For homomorphisms $f,g$ define $f\boxtimes g$ by
$(f\boxtimes g)\Phi^{XY}=\Phi^{X'Y'}(f\otimes g)$. On degree zero
this is $f[0]\otimes g[0]$.

The associator depends on the normalization of the solution
obtained by insertion. The PBW degree determines its leading
coefficient.

\begin{proposition}[The normalized solution at a collision]\label{prop:insertion}
Let $X,Y,Z,M\in\KL_\kappa(\g)$. Let $\Phi$ have type
$(M;X\boxtimes Y,Z)$ at $(w,p)$, with $R=|w-p|>0$ and lowest
component $\varphi$. Insert $\Phi^{XY}_{s,0}$ into $\Phi$ for $0<s<R$,
giving a map $T_s$ at $(w+s,w,p)$. Put $A=\Omega_{XY}/\kappa$.

The lowest component of $T_s$ is $\varphi\circ F(s)$, where
$F(s)=s^A H(s)$ and $H$ is the unique holomorphic function on
$|s|<R$ with values in $\End(X[0]\otimes Y[0]\otimes Z[0])$ such
that $H(0)=1$ and
\begin{equation}\label{eq:insertion}
s\,\frac{dF}{ds}=F\circ\frac1\kappa\Bigl(\Omega_{XY}+\frac s{w+s-p}\,\Omega_{XZ}\Bigr).
\end{equation}
The values of $H$ are invertible.
The same holds, with the factor $Z$ in the first place, for a map $\Phi$ of type $(M;Z,X\boxtimes Y)$ at $(p,w)$.
\end{proposition}

\begin{proof}
Write $G(s)$ for the lowest component of $T_s$.
Extend the outer map locally by flatness and keep $w,p$ fixed.
By \cref{prop:rational-insertion}, $T_s'=T_s\circ L_{-1}^{(1)}$.
Equation~\eqref{eq:Lminus} therefore gives \eqref{eq:insertion}
with $G$ in place of $F$.

Write $a(s)$ for the coefficient on the right of \eqref{eq:insertion}.
The equation for $H$ is $sH'=Ha(s)-AH$, with $a(0)=A$.
Its degree-$n$ recursion for $n\ge1$ requires inverting
$D\mapsto nD+AD-DA$. No two eigenvalues of $A$ differ by a nonzero
integer, so this operator is invertible. The inverse has norm $O(1/n)$.
The argument of Step~4 in \cref{prop:rational-insertion} gives
convergence on $|s|<R$. Since
$s(\det H)'=\operatorname{tr}(a(s)-A)\det H$ and $\det H(0)=1$,
the determinant never vanishes there.
Now $s(d/ds)(G H^{-1}s^{-A})=0$, so $G=G_0s^AH$ for a constant $G_0$.

It remains to determine $G_0$. On degree-zero inputs the
degree-$n$ component of $\Phi^{XY}_{s,0}$ has exponents $c+n$
with $c\in(2\kappa)^{-1}\Z$. Indeed, dilation contributes the
output conformal weight minus the two input weights. The output
degree contributes $n$ and all Casimir eigenvalues are integral.

Since $\kappa\notin\Q$, distinct $c$ in this lattice are distinct
modulo $\Z$. Retain only exponents in $(2\kappa)^{-1}\Z$, with
all their logarithmic powers. This is legitimate by
\cref{lem:coefficients}. In the insertion only degree zero remains,
giving $\varphi\circ s^A$. In $G_0s^AH(s)$ only $H(0)$ contributes,
giving $G_0s^A$. Thus $G_0=\varphi$. The same proof with $Z$ first
uses the derivative in the slot occupied by $X$.
\end{proof}

\subsubsection*{The braided tensor category}
For real numbers $z_1>z_2>z_3$ with $z_1-z_2<z_2-z_3$ both compositions
\begin{align*}
\Pi^{(XY)Z}_z(x\otimes y\otimes w)&=\Phi^{X\boxtimes Y,Z}_{z_2,z_3}\bigl(\Phi^{XY}_{z_1-z_2,0}(x\otimes y)\otimes w\bigr),\\
\Pi^{X(YZ)}_z(x\otimes y\otimes w)&=\Phi^{X,Y\boxtimes Z}_{z_1,z_3}\bigl(x\otimes\Phi^{YZ}_{z_2-z_3,0}(y\otimes w)\bigr)
\end{align*}
converge by \cref{prop:rational-insertion}. By \cref{prop:insertion}
their lowest components are invertible, so both are universal by
\cref{cor:universal}. There is consequently a unique isomorphism
\[
a_{X,Y,Z}\colon(X\boxtimes Y)\boxtimes Z\to X\boxtimes(Y\boxtimes Z)\qquad\text{with}\qquad a_{X,Y,Z}\circ\Pi^{(XY)Z}_z=\Pi^{X(YZ)}_z .
\]
Independence of $z$ follows from flatness, as verified below.

A counterclockwise half turn defines
$c_{X,Y}:X\boxtimes Y\to Y\boxtimes X$. For $z_1>z_2$ and
$\vartheta=\log(z_1-z_2)+\pi i$ it is characterized by
\[
c_{X,Y}\bigl(\Phi^{XY}_{z_1,z_2}(x\otimes y)\bigr)
      =(-1)^{|x||y|}\Phi^{YX}_{z_2,z_1;\vartheta}(y\otimes x).
\]
Here the right side is an intertwining map for $X$ at $z_1$ and $Y$ at $z_2$, and it is universal.
The unit object is $\one=V_\kappa(\C)$ with the vector $v_0=1\in\one[0]$, and its isomorphisms are determined by
\[
l_Y\bigl(\Phi^{\one Y}_{z_1,z_2}(v_0\otimes y)\bigr)=e^{z_2L_{-1}}y,\qquad r_X\bigl(\Phi^{X\one}_{z_1,z_2}(x\otimes v_0)\bigr)=e^{z_1L_{-1}}x .
\]
The twist is $\theta_X=e^{2\pi iL_0}$, which commutes with $\widehat\g$.
We use the coordinate conventions of Huang, Lepowsky and Zhang
\cite[Part~VI, Theorem~10.3, (10.4)--(10.5)]{HLZ}, whose associativity isomorphism has the opposite direction
to $a_{X,Y,Z}$. For the Kazhdan--Lusztig category of an ordinary
affine Lie algebra see \cite[journal Theorem~5.12]{ZhangL08}.
Huang \cite[journal Proposition~4.1 and Remark~4.2]{Huang25} repairs the
argument involving Zhang's Proposition~5.8 and treats the issue of
complex weights. We compare the current
condition with the $P(z)$ Jacobi identity in \cref{sec:vertex}.

\begin{theorem}[Fusion at irrational level]\label{thm:fusion}
Let $\kappa\in\C\setminus\Q$ and $\g=\gl(m|n)$.
\begin{enumerate}
\item With $\boxtimes$, $\one$, $a$, $l$, $r$, $c$, and $\theta$ the category $\KL_\kappa(\g)$ is a braided tensor category with twist, and $M\mapsto V_\kappa(M)$ is an equivalence of such categories $\cD'(\g,\kappa)\to\KL_\kappa(\g)$, where $V_\kappa(M)\boxtimes V_\kappa(M')=V_\kappa(M\otimes M')$.
\item There are equivalences of braided tensor categories with twist
\[
\KL_\kappa(\gl(m|n))\ \simeq\ \cD(\gl(m|n),\kappa)\ \simeq\ \cF_q,\qquad q=e^{\pi i/\kappa},
\]
that map $V_\kappa(\C^{m|n})$ to $\C^{m|n}$ and to the natural module of $U_q(\gl(m|n))$.
In particular every object of $\KL_\kappa(\gl(m|n))$ has a dual, and the fusion product is exact.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \cref{thm:abelian} the functor $W\mapsto W[0]$ is an equivalence of abelian categories, and it maps $\boxtimes$ to $\otimes$.
Since $\cD'(\g,\kappa)$ is a braided tensor category with twist, it remains to show that the maps $a$, $c$, $\theta$, $l$, $r$ are on the lowest spaces the ones of $\cD'(\g,\kappa)$.

\emph{Associator.}
On $U=X[0]\otimes Y[0]\otimes Z[0]$ put
\[
    A=\Omega_{12}/\kappa,\qquad B=\Omega_{23}/\kappa,\qquad
    \Omega'=\Omega_{12}+\Omega_{13}+\Omega_{23}.
\]
The lowest component $G_z$ of either iterated map commutes with
the individual $C^{(i)}$ and with $\Omega'$. Indeed,
\cref{prop:insertion} constructs it from the $\Omega_{ij}$, each
of which commutes with these operators. For $\lambda>0$ and
$b\in\R$, \cref{lem:standard}(a) thus gives
\begin{equation}\label{eq:scaling}
           G_{\lambda z+b}=\lambda^{\Omega'/\kappa}G_z ,
\end{equation}
since $C=\sum C^{(i)}+2\Omega'$ on $U$. We can reduce to
$(z_1,z_2,z_3)=(1,1-x,0)$ with $0<x<\tfrac12$.

Let $P_0,P_1$ correspond respectively to $(XY)Z$ and $X(YZ)$
at these normalized points. Flatness in $z_2$, together with
\eqref{eq:Lminus} and $dz_2/dx=-1$, gives the same right-sided
equation for both,
\begin{equation}\label{eq:kz-maps}
             \frac{dP}{dx}=P\left(\frac Ax+\frac B{x-1}\right).
\end{equation}
The two bracketings correspond to the two endpoint
normalizations of this equation.

For $P_0$, divide the points by $1-x$ to obtain $(1+s,1,0)$,
where $s=x/(1-x)$. The outer map now has lowest component $1$.
Apply \cref{prop:insertion} at $w=1$, $p=0$ and scale back to get
\[
        P_0(x)=(1-x)^{\Omega'/\kappa}s^AH(s)=x^AH_0(x).
\]
Here $H_0$ is holomorphic at zero with $H_0(0)=1$, since $\Omega'$
commutes with $A$. For $P_1$, use \cref{prop:insertion} directly
with $w=0$, $p=1$, $s=1-x$. It gives
$P_1(x)=(1-x)^B H_1(1-x)$ with $H_1(0)=1$ and $H_1$ holomorphic at
zero. This second insertion converges throughout $0<x<1$.

Equation~\eqref{eq:kz-maps} makes $P_1P_0^{-1}$ constant.
It commutes with $\Omega'$, so by \eqref{eq:scaling} it gives
$a_{X,Y,Z}$ on $U$ at every admissible configuration.
Taking inverses moves the coefficients to the left and changes
their signs. Thus $G_i=P_i^{-1}$ are precisely the normalized
solutions from \cref{sec:kz-categories} for $(-A,-B)$, and
\[
            a_{X,Y,Z}|_U=G_1^{-1}G_0=\Phi_{\mathrm{KZ}}(-A,-B).
\]

\emph{Braiding, twist, unit.}
For $u=z_1-z_2>0$ the half-turn definition on degree zero reads
\[
 c_{X,Y}\,u^{\Omega_{X,Y}/\kappa}
       =P\,e^{(\log u+\pi i)\Omega_{X,Y}/\kappa}.
\]
Hence $c_{X,Y}=P\,e^{\pi i\Omega_{X,Y}/\kappa}$ there. Also
$L_0=C/(2\kappa)$ on $X[0]$, giving $\theta_X=e^{\pi iC/\kappa}$.
For the unit, $\Omega=0$ on $\C\otimes Y[0]$, so $\Phi^{\one Y}_{z_1,z_2}$ has the lowest component $\id$, where we identify $\C\otimes Y[0]$ with $Y[0]$ and $\one\boxtimes Y$ with $Y$.
Functions without a pole at $z_1$ annihilate $v_0$, so $y\mapsto\Phi^{\one Y}_{z_1,z_2}(v_0\otimes y)$ is an intertwining map at the point $z_2$.
By \cref{lem:standard}(b) it has the form
$y\mapsto e^{z_2L_{-1}}g(y)$. Its lowest component gives
$g[0]=\id$, so $g=\id$ by \cref{thm:abelian}. This constructs
$l_Y$ with the usual isomorphism on the lowest spaces.
The argument for $r_X$ is the same.

(b) follows from (a) and \cref{thm:dk}, which contains $\cD'(\gl(m|n),\kappa)\simeq\cF_q\simeq\cD(\gl(m|n),\kappa)$.
\end{proof}

\begin{remark}\label{rem:basic}
Part (a) and its proof extend to simple basic classical $\g$ satisfying the Casimir rationality condition below, including $\osp(m|2n)$ when simple, with the usual cocycle and with $\frac1\kappa\Q$ in place of $\frac1{2\kappa}\Z$.
Use finite-dimensional supermodules with diagonalizable Cartan action
and weights in a fixed lattice containing the root lattice on which
$(\lambda,\lambda+2\rho)$ is rational. Allow both parities and keep
morphisms even. For scalar forms take the even part of the dual of
the coinvariants.
In \cref{lem:sugawara} the Casimir element then acts on $\g$ by $2h^\vee$.
Only (b) uses \cref{thm:dk}.
\end{remark}

Thus the signs in $\cD'$ come from inverting solutions of the
equation acting on the right. The horizontal comparison gives the
equivalence with $\cD$ in part~(b).

\section{Fusion at negative shifted level}\label{sec:rational}
Fix $\g=\gl(m|1)$, $m\ge2$, $N=m-1$, $\kappa<0$ real.
At rational $\kappa$ distinct degrees can have equal conformal
weight. In place of the degree-zero argument in \cref{prop:lowest}
we use duality at infinity and the dimensions of invariant forms.
Only the explicit duality calculation in \cref{sec:dual-natural}
requires $q^2\ne1$.
\subsection{Sectors}\label{sec:sectors}
Fix $x\in i\R_{>0}$. Enlarge $\cF$ to $\cFs$ by allowing weights
$\lambda+px\delta$ for $\lambda\in\Z^{m+1}$ and $p\in\Z$,
of parity $\lambda_\delta\bmod2$. Call $p$ the sector and
$\lambda$ the integral part. Write $\cFs_t$ for the corresponding
enlargement of $\cF_t$. Define $\AC_p$ as in \cref{sec:main-results}
with conformal spaces in sector $p$ of $\cFs$. Currents preserve
sectors, so
\[
   \AC=\bigoplus_{p\in\Z}\AC_p,\qquad
   \AC_0=\KL_\kappa(\g),\qquad D\AC_p=\AC_{-p},
\]
with finite support for each object. By complete reducibility
over $\g_0$, the modules $\Ind_{\g_0}^\g M_0$ supply enough
projectives in $\cFs$.

A conformal weight $\eta$ is \emph{initial} if no $\eta-j$,
$j\in\Z_{>0}$, occurs. Then $t\g[t]$ kills its generalized
eigenspace. Once \eqref{eq:finite-length} holds for $\cFs$,
\cref{sec:intertwining,sec:insertion} apply to $\AC$, since
the coset and logarithmic bounds allow complex exponents.

\subsection{Finite length}\label{sec:finite}
\begin{proposition}[The charge bound and finite length]\label{prop:finite}
For every real $\kappa<0$ and $M\in\cFs$, the module $V_\kappa(M)$
has finite length.

More precisely, let $L(\lambda)\in\cFs$ be simple of sector $p$.
Call $a\in\Z$ the \emph{charge} of an $E_{\delta\delta}$-eigenvector
with eigenvalue $a+px$. Let $Q_-,Q_+$ be the least and greatest
charges on $L(\lambda)$. If $\mu$ is a highest weight in the lowest
degree of a nonzero subquotient of $V_\kappa(L(\lambda))$, its
charge $c$ satisfies
\[
                     Q_- -m\ \le\ c\ \le\ Q_+ .
\]
\end{proposition}

\begin{proof}
It suffices to prove the assertion for $M=L(\lambda)$, since induction is exact by the Poincar\'e--Birkhoff--Witt theorem.
Give $W=V_\kappa(L(\lambda))$ the PBW grading and write $W[d]$
for its degree-$d$ subspace. Thus $W[0]=L(\lambda)$ and $u[a]$, $u\in\g$,
shifts degree by $-a$.
Write $C(\nu)=(\nu,\nu+2\rho)$.
The Sugawara commutator holds on every smooth module at $\kappa\ne0$ and gives
\[
             L_0|_{W[d]}=\frac{C(\lambda)}{2\kappa}+d .
\]
Every submodule is stable under $L_0$, since its defining sum acts by a finite sum on each vector.
The eigenvalues for different $d$ are distinct, so every subquotient inherits the grading.

Take a nonzero subquotient and choose a highest weight vector $v$ of weight $\mu$ in its least degree $n$.
This is possible by taking a maximal weight in that finite-dimensional space.
Positive modes kill $v$, and $\mu_\delta=c+px$.
Only odd modes change the charge, by one in either direction.
We construct nonzero vectors with charges far above and below $c$.
The least PBW degree compatible with each of these charges gives
the desired bounds on $c$.

\smallskip
\noindent\emph{Step 1. Two sequences of odd operators.}
Put $x_i=E_{i\delta}$ and $y_i=E_{\delta i}$, $1\le i\le m$.
Their charges are $-1$ and $1$, respectively. We use
\[
 \{x_i[a],y_j[d]\}= E_{ij}[a+d]+\delta_{ij}E_{\delta\delta}[a+d]
                  +\delta_{ij}\delta_{a+d,0}\,a k,\qquad k=\kappa-(m-1).
\]
Operators of the same odd type anticommute. For Serganova's odd reflections see \cite[Appendix]{LSS86}. For the change of highest
weight and the two affine sequences below see
\cite[Lemma~10.2 and Section~12 following (17)]{Serganova11}.
For a positive integer $s$, start each row
independently at $v$. At each step replace the current vector by its
image if that image is nonzero. Otherwise keep the current vector and
call the step a \emph{failure}.
\[
\begin{array}{ccll}
 &\text{operator}&\text{successive rounds}&\text{order within a round}\\ \hline
 +&y_i[-r]&r=0,1,\ldots,s&i=m,m-1,\ldots,1\\
 -&x_i[-r]&r=1,2,\ldots,s&i=1,2,\ldots,m
\end{array}
\]
Throughout, the current vector is killed by $t\g_0[t]$, by $E_{ab}[0]$ for $1\le a<b\le m$, and by
\[
          x_j[u]\quad(u\ge d_j),\qquad y_j[u]\quad(u\ge1-d_j).
\]
Initially $d_j=0$. Increase $d_i$ by one at every $+$ step and decrease it by one at every $-$ step, including failures. Just before the indicated step the thresholds are
\[
        d_j=r+\mathbf1_{j>i}\quad(+),\qquad
        d_j=1-r-\mathbf1_{j<i}\quad(-).
\]

The newly required odd annihilator is the operator just tried.
Its square is zero, so it kills the new vector. In case of failure
all other required annihilators already kill the unchanged vector.
At a successful $+$ step, each retained $x_j[u]$ has $u>r$ or has $u=r$ and $j<i$.
Its bracket with $y_i[-r]$ is a positive even mode or $E_{ji}[0]$ with $j<i$.
Commuting a positive even mode past $y_i[-r]$ gives a combination of $y_j[u]$ with $u\ge1-r$, which already kill the vector.
An upper triangular raising operator at mode zero can give only $-y_b[-r]$ with $b>i$, also already an annihilator.
At a successful $-$ step the retained $y_j[u]$ have $u>r$ or $u=r$, $j>i$, giving positive even modes or $E_{ij}[0]$.
Positive even modes now give $x_j[u]$ with $u\ge1-r$, and the zero-mode raising operators can give only $x_a[-r]$ with $a<i$.
This proves the asserted annihilations in both rows.

\smallskip
\noindent\emph{Step 2. At most one failure per index in each row.}
Write $\nu$ for the weight immediately before a step. The opposite operator $x_i[r]$ in the first row or $y_i[r]$ in the second kills the current vector.
A failure therefore forces the corresponding scalar
\[
          a_i^+(r)=\nu_i+\nu_\delta+rk,\qquad
          a_i^-(r)=\nu_i+\nu_\delta-rk
\]
to vanish. Between consecutive tests of the same index $i$, a
successful move at $i$ leaves $\nu_i+\nu_\delta$ unchanged. Each
other index is tested once. A success there contributes $1$ in
the first row and $-1$ in the second. Consequently the differences
are real and satisfy
\[
 \begin{aligned}
 a_i^+(r+1)-a_i^+(r)&\le k+m-1=\kappa<0,\\
 a_i^-(r+1)-a_i^-(r)&\ge-k-(m-1)=-\kappa>0.
 \end{aligned}
\]
Thus at most $m$ steps in each row fail. The first row has
$m(s+1)$ steps and the second $ms$. Each success in round $r$ adds
$r$ to the degree. The final vectors therefore have charges
$c_+,c_-$ and degrees $d_+,d_-$ satisfying
\[
         c_+\ge c+ms,\qquad c_-\le c-ms+m,\qquad
         d_\pm\le n+\frac{ms(s+1)}2 .
\]

\smallskip
\noindent\emph{Step 3. Count the available modes.}
In any ordered PBW monomial of negative modes, at most $m$ factors
of degree $a$ can raise the charge. They are $y_i[-a]$, each used
at most once. The same bound holds for factors lowering it.
Consequently a nonzero homogeneous vector whose charge lies at least $ms+e$ beyond
either endpoint of $[Q_-,Q_+]$, with $e>0$, must have degree at least
\[
           m(1+2+\cdots+s)+(s+1)e .
\]
Indeed, the least possible degree is obtained by using the
lowest modes first. Even if all $ms$ factors in degrees $1$ through
$s$ occur, at least $e$ others are needed. The bound passes to subquotients
because degree and charge act semisimply.

If $c>Q_+$, apply this bound to the first vector of Step~2 with
$e=c-Q_+$. If $c<Q_--m$, use the second vector with $e=Q_--c-m$.
In either case comparison with the upper bound for $d_\pm$ gives
$n\ge(s+1)e$ for every positive integer $s$, a contradiction.

\smallskip
\noindent\emph{Step 4. Bound all strict chains.}
On $v$ the two formulas for $L_0$ give
\begin{equation}\label{eq:link}
              C(\mu)-C(\lambda)=2\kappa n .
\end{equation}
For $\mu=\sum_i a_i\varepsilon_i+(c+px)\delta$ we have, since $x$ is imaginary,
\[
       \operatorname{Re}C(\mu)=\sum_{i=1}^m\bigl(a_i^2+(m-2i)a_i\bigr)-c^2-mc+p^2|x|^2 .
\]
Completing squares in the $a_i$ and using the interval for $c$ gives a lower bound depending only on $\lambda$ and $m$.
Since $\kappa<0$, \eqref{eq:link} gives a common upper bound $n_0$ on the least degree of every nonzero subquotient.
Taking the sum of the components of degrees $0$ through $\lfloor n_0\rfloor$ is exact on subquotients of $W$ and detects every nonzero one.
Its dimension on $W$ therefore bounds the number of strict inclusions in any finite chain of submodules. This proves finite length.
\end{proof}

It follows that the simple objects of $\AC$ are precisely the
simple quotients $L_\kappa(\lambda)$ of $V_\kappa(L(\lambda))$.
Indeed, any proper submodule of such an induction misses degree
zero, so the sum of all proper submodules is proper. Conversely,
choose a simple horizontal submodule in an initial conformal space
of a simple object. Its positive modes vanish, so induction gives
a surjection onto that object. Its initial space recovers the
horizontal simple and hence the label $\lambda$.

\subsection{A finiteness test using singular vectors}
The construction of fusion first gives a smooth module
without a length bound. For such a module $W$ with $K=1$ put
\[
   W_{(n)}=\{w:U_+^{\ge n}w=0\},\qquad
   \operatorname{Cov}(W)=W/t^{-1}\g[t^{-1}]W .
\]
Here \emph{singular} means annihilated by $t\g[t]$, with no
horizontal highest weight condition. The filtration bounds total
positive degree, whereas smoothness bounds individual mode indices.
For $W\in\AC$, presentation by induction from $\cFs_t$ gives
finite-dimensional coinvariants. On them $L_0=C/(2\kappa)$, so
the full dual of the quotient lies in the restricted dual of $W$.
Transposing the modes gives
\[
             \operatorname{Cov}(W)^*\cong D(W)_{(1)} .
\]

\begin{proposition}[A finiteness test using singular vectors]\label{prop:vacuum}
Let $W$ be a smooth $\widehat\g$-module that is the union of the $W_{(n)}$ and, as a $\g$-module, a union of modules in $\cFs$.
If $W_{(1)}$ is finite-dimensional, then $W\in\AC$.
\end{proposition}

\begin{proof}
For $j>0$ we have $at^j W_{(n)}\subset W_{(n-j)}$ if $j<n$,
and $at^j W_{(n)}=0$ otherwise. Thus for $n>1$ the map
$w\mapsto(at^j\mapsto at^j w)$ embeds
$W_{(n)}/W_{(1)}$ into the space of linear maps
$\bigoplus_{0<j<n}\g t^j\to W_{(n-1)}$. Thus every $W_{(n)}$
is finite-dimensional. It is a $\g[t]$-submodule, so it generates a
submodule $W'$ of $W$ which is a quotient of $V_\kappa(W_{(n)})$.
Hence $W'\in\AC$. We need a length bound for $W'$ independent of $n$.

For each $E\in\AC$ we claim that
\[
      \operatorname{len}E\le
      \operatorname{len}V_\kappa\bigl(\operatorname{Cov}(E)\bigr).
\]
In fact, if $E\ne0$, take an initial eigenvalue $a$ of $L_0$ and its generalized eigenspace $E_a$.
The space $E_a$ is killed by positive modes and maps isomorphically onto $\operatorname{Cov}(E)_a$, since negative modes raise the eigenvalue by positive integers.
The submodule $H$ generated by $E_a$ is a quotient of $V_\kappa(E_a)$.
Its image in $\operatorname{Cov}(E)$ is precisely $E_a$, by the ordered decomposition of the enveloping algebra.
Thus $\operatorname{Cov}(E/H)=\operatorname{Cov}(E)/E_a$.
Induction on $\dim\operatorname{Cov}(E)$ and exactness of $V_\kappa$ prove the claim, including the base case since a nonzero object has nonzero coinvariants.

Apply this to $E=D(W')$. For $n\ge1$, $W'_{(1)}=W_{(1)}$ since $W_{(1)}\subset W_{(n)}\subset W'$.
Hence $\operatorname{Cov}(E)=W_{(1)}^*$ and
\[
           \operatorname{len}W'\le\operatorname{len}V_\kappa(W_{(1)}^*)<\infty
\]
by \cref{prop:finite}, independently of $n$.
The increasing sequence of these submodules stabilizes and its union is $W$.
\end{proof}

\begin{lemma}[Simplicity of the vacuum]\label{lem:vacuum-simple}
$V_\kappa(\C)$ is simple, so $D(V_\kappa(\C))\cong V_\kappa(\C)$.
\end{lemma}

\begin{proof}
Take a nonzero submodule and a highest weight vector in its least degree $n$, with weight $\mu=\sum_i a_i\varepsilon_i-j\delta$.
By \cref{prop:finite} with $Q_-=Q_+=0$, we have $0\le j\le m$.
The scalar matrix acts by zero, so $\sum_i a_i=j$. By this relation the linear
terms $\sum_i(m-2i)a_i+mj$ of the Casimir can be written as
$\sum_i(m+1-2i)a_i+(m-1)j$.
Dominance gives $\sum_i(m+1-2i)a_i=\sum_{i<d}(a_i-a_d)\ge0$.
Since $a_i$ is an integer, $a_i^2\ge a_i$. Thus \eqref{eq:link} gives
\[
 2\kappa n=C(\mu)
 =\sum_i a_i^2+\sum_i(m+1-2i)a_i-j^2+(m-1)j
 \ \ge\ j(m-j)\ \ge\ 0 .
\]
Thus $n=0$, and the submodule contains the vacuum generator.
Its restricted dual is also simple with lowest space the one-dimensional trivial $\g$-module, so induction identifies the two.
\end{proof}

\begin{remark}\label{rem:vacuum}
Gorelik and Kac give the full range of levels for vacuum simplicity.
The hypothesis $m\ge2$ makes the supertrace $m-1$ of the
identity nonzero. Hence $\gl(m|1)$ is the direct sum of $\slL(m|1)$ and $\C\id$.
The two summands are orthogonal for the form \eqref{eq:level-conventions}, whose value on $(\id,\id)$ is $k(m-1)+(m-1)^2=(m-1)\kappa$.
So for $\kappa\ne0$ the module $V_\kappa(\C)$ is the tensor product of the vacuum module of $\widehat{\slL}(m|1)$ of level $k$ with a simple module of a Heisenberg algebra.
By \cite[Theorem~0.2.4]{GorelikKac07} it is simple if and only if $\kappa$ is not a positive rational number.
The proof above also explains how the charge bound implies simplicity directly.
For $m=1$ the identity itself belongs to the supertrace-zero
algebra and the displayed Heisenberg level is zero. This
decomposition is then unavailable. For the tensor category of affine $\gl(1|1)$ see \cite{CMY22}. For the quantum comparisons on
weight representations and on all finite-length grading-restricted
generalized modules, respectively, see \cite[Corollary~10.8]{CLR23}
and \cite[Theorem~1.1 for the charge matrix $(1)$, and Section~6.2]{CreutzigNiu25}.
\end{remark}

\subsection{The fusion product at rational level}
For $X,Y\in\AC$ at $z_1\ne z_2$, set $W=X\otimes Y$.
Transposition takes an intertwining map $W\to\overline M$
to $D(M)\to W^*$. We construct the allowable image
$\mathcal S\subset W^*$ and take $D(\mathcal S)$ as the
product. We filter by total vanishing order at infinity.

Write $s=1/t$ and let $A_i\subset A(z)$ be the functions of order
at least $i\in\Z$ in $s$ at $s=0$. Thus $A_1=A^\circ$ and
$\mathfrak a=\g\otimes A_1$.
For two nonzero induced inputs $W$ is free over $U(\mathfrak a)$ by
\cref{lem:coinv}\textup{(b)}. Modulo the square of the augmentation
ideal, each free summand contains a copy of
$\mathfrak a/[\mathfrak a,\mathfrak a]$. Supertrace kills commutators
and $\operatorname{str}(\id)=m-1\ne0$, so this contains a copy of
$\id\otimes A_1$. The functions $(t-z_1)^{-j}$ for $j\ge1$ are linearly
independent in $A_1$, so the quotient is infinite-dimensional.
For $n>0$ let $G_nW$ be the span of
\[
  (a_1f_1)\cdots(a_rf_r)w,\qquad
       f_i\in A_{j_i},\quad j_i\ge1,\quad \sum_i j_i\ge n .
\]
Put $G_nW=W$ for $n\le0$. We have
\begin{equation}\label{eq:Gfiltration}
        af\cdot G_nW\subset G_{n+i}W
                   \qquad(f\in A_i,\ i,n\in\Z).
\end{equation}
For $i>0$ prepend the factor. Otherwise commute it to the right.
Each commutator with $bg$, $g\in A_j$, has current term in
$\g\otimes A_{i+j}$ and can have a central term only if $i+j\le0$.
Induction on the number of factors proves the inclusion.

Put $\mathcal S=\bigcup_{n\ge1}(W/G_nW)^*\subset W^*$.
By \eqref{eq:Gfiltration} it is stable under the action
\[
     (af\cdot\xi)(w)=-(-1)^{|a||\xi|}\xi(af\cdot w).
\]
On $(W/G_nW)^*$ this action depends only on the Laurent expansion
of $f$ modulo $s^n$. Every finite Laurent jet at infinity comes from
$A(z)$. Indeed, $t^j$ gives the nonpositive powers of $s$ and
$(t-z_1)^{-j}=s^j+O(s^{j+1})$ gives the positive powers successively.
For $\xi\in(W/G_nW)^*$ the action of $as^r$ is therefore
defined by choosing $f\in A(z)$ with $f=s^r+O(s^n)$ and setting
$as^r\,\xi=af\cdot\xi$. The result is independent of $f$, lies
in $\mathcal S$, and vanishes for $r\ge n$. To check a commutator
use higher orders of approximation, sufficient for both compositions
by \eqref{eq:Gfiltration}. In the input representation the central
term is $-\beta(a,b)\Res_\infty(g\,df)$. The supertranspose action
reverses this sign. For $f=s^r$ and $g=s^j$ the resulting residue
is $r\delta_{r+j,0}$, so $\mathcal S$ is smooth at the prescribed
level in the variable $s$.

More precisely,
\begin{equation}\label{eq:Sn}
                 \mathcal S_{(n)}=(W/G_nW)^* .
\end{equation}
A product of positive modes of total degree at least $n$ can be
represented on each fixed $\xi\in\mathcal S$ by a product of rational
currents of the same orders at infinity. On pairing with $w\in W$,
supertransposition applies these rational currents to $w$ in reverse
order, up to a sign, and the result lies in $G_nW$. Conversely, expanding the
factors defining $G_nW$ at infinity gives only products of at least
that total degree, proving the reverse inclusion.

\begin{proposition}[The two-point product]\label{prop:rational-fusion}
\begin{enumerate}
\item $\mathcal S$ is in $\AC$.
With $X\boxtimes_zY=D(\mathcal S)$, where $t=1/s$ is the variable again, the map
\[
\Phi_z\colon X\otimes Y\to\mathcal S^*=\overline{X\boxtimes_zY},\qquad\Phi_z(w)(\xi)=(-1)^{|w||\xi|}\,\xi(w),
\]
is a universal intertwining map at $z$.
\item The functor $\boxtimes_z$ is right exact in both variables.
\item $\operatorname{Cov}(X\boxtimes_zY)=W/\mathfrak aW$ as a $\g$-module.
For $X=V_\kappa(U_1)$ and $Y=V_\kappa(U_2)$ it is $U_1\otimes U_2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Choose surjections $V_\kappa(U_1)\to X$ and $V_\kappa(U_2)\to Y$
with $U_i\in\cFs_t$. By \cref{lem:coinv}(b) there is a surjection
\[
          U_1\otimes U_2\longrightarrow W/G_1W=W/\mathfrak aW,
\]
an isomorphism for the induced inputs themselves.
Thus $\mathcal S_{(1)}$ is finite-dimensional. The first argument
of \cref{prop:vacuum} uses only this finiteness to prove the same
for every $\mathcal S_{(n)}$. By \eqref{eq:Sn}, $W/G_nW$ is
therefore finite-dimensional. It is a horizontal quotient of $W$
and hence has diagonal Cartan action and the prescribed weights
and parities. Thus $W/G_nW$ and its dual $\mathcal S_{(n)}$ belong
to $\cFs$. Now \cref{prop:vacuum} gives $\mathcal S\in\AC$.
Duality yields
\[
    \operatorname{Cov}(D(\mathcal S))
       \cong\mathcal S_{(1)}^*\cong W/\mathfrak aW ,
\]
proving (c).

For homogeneous $a,w,\xi$ the signed bidual map $\Phi_z$ intertwines
the actions. Indeed, applying the supertranspose twice gives
\[
\begin{split}
(af\cdot\Phi_z(w))(\xi)&=-(-1)^{|a||w|}\,\Phi_z(w)(af\cdot\xi)\\
&=(-1)^{|a||w|+|w|(|a|+|\xi|)+|a||\xi|}\,\xi(af\cdot w)=\Phi_z(af\cdot w)(\xi).
\end{split}
\]
Here the exponent in the last line reduces to
$(|a|+|w|)|\xi|$ modulo two.

Given any intertwining map $\Phi':W\to\overline M$, take $m'\in D(M)$.
All products of sufficiently high positive degree kill $m'$. By
invariance $m'\circ\Phi'$ therefore vanishes on $G_nW$ for $n$ large,
so it belongs to $\mathcal S$. The assignment
$m'\mapsto m'\circ\Phi'$ is a homomorphism $D(M)\to\mathcal S$ by
the same invariance identity. Its restricted dual, with $D^2(M)$ identified with $M$
by the signed bidual, is the required $g:X\boxtimes_zY\to M$. Conversely $g\circ\Phi_z=\Phi'$ forces the
given formula for its transpose, proving uniqueness.

Finally, intertwining maps on $X/X'$ correspond to those on $X$
that vanish on $X'\otimes Y$. Thus $\Hom(-\boxtimes_z Y,M)$ sends
cokernels to kernels for every $M$, giving right exactness.
The argument in the second variable is identical.
\end{proof}

\subsection{Weyl filtrations}
Call a finite filtration of $W\in\AC$ with quotients $V_\kappa(M)$,
$M\in\cFs$, a \emph{Weyl filtration}. We first characterize it by
freeness over the negative modes and then show that fusion preserves
this freeness. For ordinary affine Lie algebras, Kazhdan and Lusztig
characterize Weyl filtrations by projectivity of the restriction to
the subalgebra generated by the nonpositive modes and the central
element, in their module category for that subalgebra
\cite[Part~IV, Proposition~27.1(1)--(2), pp.~389--390]{KL93}.

\begin{lemma}[Freeness over the negative modes]\label{lem:free}
An object $W\in\AC$ admits a Weyl filtration if and only if it is
free over $R=U(t^{-1}\g[t^{-1}])$. Equivalently, $W$ is projective
over $R$.
When these hold, the filtration can be chosen with quotients
$V_\kappa(\operatorname{Cov}(W)_h)$ indexed by the generalized
$L_0$-eigenvalues on $\operatorname{Cov}(W)$, in increasing order
of real part.
\end{lemma}

\begin{proof}
The algebra $R$ is graded by PBW degree. Its positive-degree
ideal is generated by the negative modes, so passing to
$\operatorname{Cov}$ amounts to taking the quotient by this ideal.
Inductions are $R$-free, and extensions of free modules split over
$R$. Thus a Weyl filtration implies freeness, which implies
projectivity.

Assume $W\ne0$ is projective over $R$. Choose a conformal eigenvalue
$h$ of least real part. Its generalized eigenspace $W_h$ is annihilated
by $t\g[t]$ and maps isomorphically onto $\operatorname{Cov}(W)_h$.
Lift a homogeneous basis of $\operatorname{Cov}(W)$ to a graded
subspace $T$ containing $W_h$, grading by generalized conformal
eigenvalues. The map
\[
                       R\otimes T\longrightarrow W
\]
is surjective by induction up each coset of $\Z$, since every
negative mode strictly raises the eigenvalue. It splits over $R$ by projectivity. On coinvariants the map
is the chosen isomorphism $T\to\operatorname{Cov}(W)$, so its
kernel has zero coinvariants. The kernel is graded and bounded
below, even though the splitting need not preserve the grading.
A nonzero component of least real part would survive in its
coinvariants. Hence the kernel is zero.

Consequently $W_h$ generates a copy of $V_\kappa(W_h)$ and the
quotient is free over $R$ on $T/W_h$. Its coinvariants are the
remaining eigenspaces of $\operatorname{Cov}(W)$. Induction on
$\dim T$ proves the assertion.
\end{proof}

\begin{proposition}[Fusion preserves Weyl filtrations]\label{prop:weyl-filtration}
If $X$ and $Y$ have Weyl filtrations with quotients $V_\kappa(M_i)$ and $V_\kappa(M'_j)$, then $X\boxtimes_zY$ has a Weyl filtration, and $\operatorname{Cov}(X\boxtimes_zY)$ has a filtration with the quotients $M_i\otimes M'_j$.
In particular $V_\kappa(M)\boxtimes_zV_\kappa(M')$ has a filtration with the quotients $V_\kappa((M\otimes M')_c)$, where $(M\otimes M')_c$ are the generalized eigenspaces of $C$.
\end{proposition}

\begin{proof}
Let $W=X\otimes Y$. For induced inputs this is free over
$U(\mathfrak a)$ on $M_i\otimes M'_j$ by \cref{lem:coinv}(b).
Filter the two inputs and take their ordinary tensor product.
Every extension in this filtration splits over $U(\mathfrak a)$.
Thus $W$ is free of rank $d=\sum_{i,j}\dim M_i\dim M'_j$.
The filtration descends to $W/\mathfrak aW$ with the stated
$\g$-module quotients, even though the splittings need only be
$U(\mathfrak a)$-linear.

\spc\emph{Comparison of jets.}
Give $U(\mathfrak a)$ the filtration $G_n$ defined by the same products
as for $W$. Expansion at infinity induces an isomorphism
\[
       U(\mathfrak a)/G_nU(\mathfrak a)
            \longrightarrow U_+/U_+^{\ge n},
\]
where $s$ replaces $t$ on the right. Surjectivity follows from the
Laurent jets used in \eqref{eq:Sn}. For the reverse dimension bound,
complete a basis of $A_n$ to a basis of $A_1$ by adjoining
$(t-z_1)^{-j}$ for $1\le j<n$. In the induced PBW basis, all
monomials of total order at least $n$ vanish in the quotient.
The remaining monomials are counted by the PBW basis on the right.
Since $W$ is free of rank $d$, \eqref{eq:Sn} gives
\[
         \dim\mathcal S_{(n)}=d\,\dim(U_+/U_+^{\ge n}).
\]

\spc\emph{Freeness after duality.}
Choose a projection $p:\mathcal S\to\mathcal S_{(1)}$ preserving
generalized conformal degree and parity. Consider
\[
 \mathcal S\longrightarrow
 \bigcup_n\Hom_\C(U_+/U_+^{\ge n},\mathcal S_{(1)}),\qquad
        \xi\longmapsto \bigl(u\longmapsto p(u\xi)\bigr).
\]
Here we take linear maps of both parities. The kernel is stable
under $U_+$ and meets $\mathcal S_{(1)}$ trivially. Any nonzero
$U_+$-submodule contains a nonzero singular vector, obtained by
applying a monomial of maximal degree acting nontrivially on a fixed
nonzero vector. Hence the map is injective. It carries
$\mathcal S_{(n)}$ onto the $n$th space on the right by the dimension
formula and $\dim\mathcal S_{(1)}=d$.

The action on the right is $(vF)(u)=F(uv)$ for $v\in U_+$ and
a linear map $F$.
For a homogeneous element $u$ of degree $j$, a vector $\xi$ of
conformal weight $\eta$ gives $p(u\xi)$ of weight $\eta-j$.
Consequently evaluation in degree $j$ has finite conformal support.
Conversely, each conformal weight involves only finitely many $j$,
since $\mathcal S_{(1)}$ is finite-dimensional.

Taking restricted duals thus gives the direct sum of the duals of
these degree spaces. Embed $\mathcal S_{(1)}^*$ by the transpose of
$p$. A PBW monomial of negative modes applied to such a generator
pairs with evaluation at the reversed positive-mode monomial, up to
the sign of the supertranspose. Reversal with the mode signs changed
identifies PBW bases in each degree, using opposite orders. Hence
the action map
\[
     R\otimes\mathcal S_{(1)}^*\longrightarrow D(\mathcal S)
\]
is an isomorphism of $R$-modules. Apply \cref{lem:free} and use
$L_0=C/(2\kappa)$ on the coinvariants.
\end{proof}

Coinvariants need not preserve all extensions. Projectivity in a
single horizontal factor suffices for additivity of their dimension.

\begin{lemma}[Additivity for projective inputs]\label{lem:coinv-projective}
Let $W_1,\dots,W_r$ have Weyl filtrations with quotients $V_\kappa(M_{ij})$, $j\in J_i$, such that all $M_{1j}$ are projective in $\cFs$.
Then $\dim\langle W_1,\dots,W_r\rangle=\sum\dim(M_{1j_1}\otimes\dots\otimes M_{rj_r})_\g$.
\end{lemma}

\begin{proof}
Let $\mathfrak c=\g\otimes R(p)$ and consider a tensor product
of filtration quotients. If $M_1$ is projective in $\cFs$, then
$\bigotimes_i M_i$ is projective by exact tensor adjunction.
It is therefore a summand of some $\Ind_{\g_0}^{\g}M_0$.
By \cref{lem:coinv}(a) the corresponding current module is
\[
    \bigotimes_i V_\kappa(M_i)
           \cong\Ind_\g^{\mathfrak c}\bigl(\bigotimes_i M_i\bigr),
\]
a summand of $\Ind_{\g_0}^{\mathfrak c} M_0$. The latter is
projective in the category of $\mathfrak c$-modules locally finite
and semisimple over $\g_0$, by adjunction. It belongs to that
category by PBW, since the current copies of $\g$ are themselves
semisimple over $\g_0$. Thus the tensor product filtration splits
as a filtration of current modules. Taking coinvariants gives the
formula by \cref{lem:coinv}(a).
\end{proof}

Every $X\in\AC$ is a quotient of $V_\kappa(U)$ for some
$U\in\cFs_t$ that is projective as a $\g$-module in $\cFs$.
Indeed, choose a generating $U'\subset X$ in $\cFs_t$ killed by
$U_+^{\ge n}$ and a surjection $Q\to U'$ with $Q$ projective in
$\cFs$.
Extend it by the positive-mode action to
\[
 U=\bigl(U(\g[t])/U(\g[t])U_+^{\ge n}\bigr)
                   \otimes_{U(\g)}Q\longrightarrow U' .
\]
This is surjective and $U\cong(U_+/U_+^{\ge n})\otimes Q$ as a
$\g$-module by PBW. In particular $U$ is finite-dimensional and
projective horizontally.

\subsection{Universality of iterated products}
Let $X\boxtimes Y=X\boxtimes_{(1,0)}Y$ with its universal map $\Phi^{XY}$, and for $\operatorname{Re}z_1>\operatorname{Re}z_2$ let
\[
\Phi^{XY}_{z_1,z_2}=e^{z_2L_{-1}}u^{L_0}\,\Phi^{XY}\circ(u^{-L_0}\otimes u^{-L_0}),\qquad u=z_1-z_2,
\]
with the principal value of $\log u$.
By \cref{lem:standard}(a) this is a universal intertwining map at $(z_1,z_2)$, and the family is flat. We again call these the \emph{standard maps}.
\spc\emph{A common domain for all bracketings.}
Let $\cX_n\subset\C^n$ be the convex domain defined by
$\Re z_1>\cdots>\Re z_n$. Start at real points in the convex region
\[
    z_1>\cdots>z_n,\qquad
    z_1-z_j<z_j-z_{j+1}\quad(1\le j<n).
\]
For example the successive gaps can be $1,2,4,\ldots$.
Center each consecutive block $[i,j]$ at its last point $z_j$,
with radius $R_{ij}=z_i-z_j$. If $j<k$, the gap condition gives
$R_{ij}<z_j-z_k$. Thus two disjoint blocks $[i,j]$ and $[k,l]$
with $j<k$ satisfy
\[
                  R_{ij}+R_{kl}<z_j-z_l .
\]
In particular each block lies strictly inside a disk about its
center that contains no exterior point. The same inequalities
hold after translation and on subsequences.

For each binary bracketing $\beta$ define
\[
 \Pi^\beta_z:\bigotimes_i X_i\longrightarrow
       \overline{\beta(X_1,\ldots,X_n)},\qquad z\in\cX_n .
\]
Start with $e^{zL_{-1}}$ for a single letter. At each vertex use
the standard map at the two centers, inserting first the left,
then the right block in coordinates relative to its center.
The disk inequalities allow both insertions by
\cref{prop:rational-insertion}. For each fixed bracketing the resulting maps form a flat family
near the connected real region. It continues uniquely to
the simply connected $\cX_n$.

\begin{proposition}[Universality for every bracketing]\label{prop:rational-universal}
For every $z\in \cX_n$ the map $\Pi^\beta_z$ is universal among the intertwining maps on $X_1\otimes\dots\otimes X_n$ at $z$.
\end{proposition}

\begin{proof}
We use induction on $n$, starting with \cref{lem:standard}(b).
Suppose the two top blocks have products $X',X''$ and corresponding
maps $\Pi',\Pi''$. For a target $M$ the map in question is
\[
     \Hom(X'\boxtimes X'',M)\longrightarrow
         \{\text{intertwining maps at }z\},
           \qquad g\longmapsto g\circ\Pi^\beta_z .
\]
Parallel transport identifies the target spaces and carries the
map at one configuration to the map at another. It therefore suffices
to work in the real region above.

\emph{Injectivity.}
If $g\circ\Pi^\beta_z=0$ then the same holds throughout $\cX_n$.
Shrink the two blocks independently toward their chosen centers
by real factors $0<\tau,\tau'\le1$. Each block retains its internal
inequalities and the gap between the blocks can only grow.
The two outer insertions remain admissible throughout. Even if
the contracted configuration leaves the common real region, these
insertions still give $\Pi^\beta$ by flatness along the contraction
path in $\cX_n$.

By \cref{lem:standard}(a) the first inner map changes to
$\tau^{L_0}\Pi'(\tau^{-L_0})^{\otimes p}$ for a block of $p$ letters.
Rescale the inputs by $\tau^{L_0}$ and do the same in the second block.
Only the output powers remain. With $\tau$ fixed, the second
insertion gives a convergent expansion in $\tau'$ by
\cref{prop:rational-insertion}. Select the coefficient of
$(\tau')^{\eta'}$ with no logarithm. It is the first insertion
with the second slot fixed at the $\eta'$-component. Now take
the coefficient of $\tau^\eta$ with no logarithm. At each step
\cref{lem:coefficients} gives uniqueness, and the constant term of
the nilpotent exponential is the identity. For all $v',v''$ we get
\[
  g\,\Phi^{X'X''}\bigl(\Pi'(v')_\eta\otimes\Pi''(v'')_{\eta'}\bigr)=0 ,
\]
where the outer standard map is taken at the two fixed centers.

The components of $\Pi'$ span $X'$. Indeed, the last inner point
is at the center, hence at coordinate zero in the inner map.
The function $t^r$ is therefore allowed for every $r\in\Z$.
Invariance gives
\[
    at^r\Pi'(v')_\eta=\Pi'(at^r\cdot v')_{\eta-r},
\]
so the span is a submodule. The quotient map kills $\Pi'$ and
therefore vanishes by the induction hypothesis. The same argument
applies to $\Pi''$. The preceding equality for $g\,\Phi^{X'X''}$
now holds on the whole input space. Universality of the outer map
gives $g=0$.

\emph{Surjectivity for induced inputs.}
First assume $X_i=V_\kappa(U_i)$, with $U_i\in\cFs_t$ projective in
$\cFs$, and $M=D(V_\kappa(U))$ with $U\in\cFs_t$. By
\cref{lem:coinv}(a) the dimension of the target is
\[
                \dim (U_1\otimes\cdots\otimes U_n\otimes U)_\g .
\]
We compute the same dimension on the left.

For each block the product has a Weyl filtration by
$V_\kappa(M_j)$ in which each $M_j$ is projective in $\cFs$ and
$\bigoplus_j M_j$ is isomorphic to the ordinary tensor product of
the corresponding $U_i$. For one letter this is \cref{lem:free},
since $\operatorname{Cov}(V_\kappa(U_i))=U_i$ and the generalized
Casimir spaces are direct summands. For a product of blocks,
\cref{prop:weyl-filtration} gives a filtration of its coinvariants
with horizontal quotients that are tensor products of projectives,
hence projective by exact tensor adjunction. It splits over $\g$,
and \cref{lem:free} again gives the assertion. For $V_\kappa(U)$ the same
single-letter argument gives inducing spaces with direct sum $U$,
without a projectivity assumption.

Now $\Hom(X'\boxtimes X'',M)$ is dual to
$\langle X',X'',V_\kappa(U)\rangle$. By \cref{lem:coinv-projective}
its dimension is exactly the displayed one. This proves surjectivity
for the chosen objects.

\emph{Passage to arbitrary inputs.}
Apply the construction preceding this subsection to $X_i$ and
then to the kernel of the resulting surjection. This presents each
$X_i$ by two inductions of the specified kind. By duality a general target admits an exact
sequence $0\to M\to D(V_\kappa(U^0))\to D(V_\kappa(U^1))$.
The two spaces being compared are left exact in $M$ and
contravariantly left exact in each $X_i$, by the intertwining
property and \cref{prop:rational-fusion}(b). The comparison is
natural in every variable. Taking kernels first in the target and
then in one input at a time proves bijectivity in general.
\end{proof}

For the vertex algebra approach see Creutzig and Yang
\cite[Theorems~3.3.5 and~3.4.3, Remark~3.4.4]{CreutzigYang21}.
Their criteria involve ordinary $C_1$-cofinite simple modules and
finite length for grading-restricted generalized Verma modules.
Remark~3.4.4 there treats quotients of affine vertex algebras.
For the proposed extension to vertex superalgebras see
\cite[Section~1.5]{CreutzigYang21}.
We give a direct construction because \cref{sec:strand} uses the
description of morphisms by solutions of the Knizhnik--Zamolodchikov
equation. In \cref{sec:vertex} we identify the resulting bifunctor
with the vertex algebra $P(1)$-tensor product relative to our category.

\begin{theorem}[Braiding at negative level]\label{thm:rational-braided}
For real $\kappa<0$ the category $\AC$ is a braided tensor category
with twist. Its product is right exact, with unit $V_\kappa(\C)$, and
\[
                 \AC_p\boxtimes\AC_r\subset\AC_{p+r}.
\]
In particular $\KL_\kappa(\gl(m|1))=\AC_0$ inherits this structure.
The associators satisfy $a\circ\Pi^\beta_z=\Pi^{\beta'}_z$, the
braiding is given by a counterclockwise half turn, and the twist is
$e^{2\pi iL_0}$.
\end{theorem}

\begin{proof}
By \cref{prop:rational-universal} any two bracketings determine a
unique isomorphism $a_{\beta'\beta}$ carrying $\Pi^\beta_z$ to
$\Pi^{\beta'}_z$. These isomorphisms are natural, independent of $z$
by flatness, and satisfy
\[
         a_{\beta''\beta'}a_{\beta'\beta}=a_{\beta''\beta}.
\]
The standard maps preserve weights by invariance under constant
currents. For inputs of sectors $p,r$ the projection onto any sector
other than $p+r$ therefore kills the standard map. By universality
the projection itself vanishes. Right exactness is
\cref{prop:rational-fusion}(b).

\emph{Pentagon.}
It remains to show that each arrow in the pentagon is the comparison
$a_{\beta'\beta}$ for four factors. If the associator acts inside a
three-letter block, this follows directly by inserting the defining
identity for that associator. If one argument of the associator is
itself a product, we must check a change of insertion order.

Consider, for instance, $a_{X\boxtimes X',Y,Z}$. We may insert the
pair $X,X'$ into the three-point family either before or after the
insertion that joins $X\boxtimes X'$ to $Y$. Work in the common real
region above, and multiply the offsets $\zeta$ of $X,X'$ from their
center by $s$. All insertions in question are allowed on the logarithm
cover of $0<|s|<1+\epsilon$ for some $\epsilon>0$. Indeed, for
$|s|\le1$ the triangle inequality bounds each enlarged block radius
by its original real span. The sum of the original radii of any two disjoint blocks is
strictly less than the distance between their centers. The finitely
many strict inequalities persist for $|s|<1+\epsilon$. When $s$ is
not positive real, the scaled inner map denotes its continuation
on the indicated logarithm cover.

Write $w_\eta$ for the generalized $L_0$-components of
$\Phi^{XX'}_\zeta(x\otimes x')$. By \cref{lem:standard}(a),
\[
      s^{L_0}\Phi^{XX'}_\zeta(x\otimes x')
       =\Phi^{XX'}_{s\zeta}(s^{L_0}x\otimes s^{L_0}x').
\]
For a fixed vector $\xi$ of the contragredient consider the terms
\[
   \bigl\langle\xi,\,
     \Phi_{\rm out}\bigl(
       \Phi_{\rm in}(s^{L_0}w_\eta\otimes y)_{\eta'}\otimes v
                      \bigr)\bigr\rangle ,
      \qquad y\in Y,\quad v\in Z ,
\]
where the two standard maps are at the fixed centers. At $s=1$ the
two orders of summation give exactly the two insertions to compare.

Sum first over $\eta$. The resulting sum over $\eta'$ is an insertion
of a holomorphic family, locally uniformly convergent by
\cref{prop:rational-insertion}. For each fixed $\eta'$ the sum over $\eta$ is a convergent
series on the same cover. Its exponents are the conformal weights
of $X\boxtimes X'$. The representatives modulo $\Z$ and the bound
on logarithmic degree can thus be chosen independently of $\eta'$. By \cref{lem:coefficients} we may
extract each coefficient of $s^c(\log s)^j$ before summing over
$\eta'$. Only $\eta=c$ contributes. This gives precisely the
coefficient obtained by summing first over $\eta'$ and then over
$\eta$, the latter series again converging by
\cref{prop:rational-insertion}. Thus the two expansions agree.
This argument uses only the two iterated sums. We prove absolute
convergence for radially ordered products separately in
\cref{sec:finite-products}.

The same argument applies with the pair in either other
position. For two disjoint pairs the terms instead have the form
\[
    \bigl\langle\xi,\,
      \Phi_{\rm out}(s^{L_0}w_\eta\otimes v_{\eta'})\bigr\rangle ,
\]
where $v_{\eta'}$ are the components of the second pair. The same
coefficient extraction interchanges the two insertions. We can therefore insert the
pair last on both sides of the three-point comparison. Every arrow
is the required four-point comparison, and the composition law
proves the pentagon.

\emph{Unit.}
Restrict an intertwining map on $V_\kappa(\C)\otimes Y$ to
$v_0\otimes Y$, where $v_0$ is the vacuum vector at $z_1$. Functions
regular at $z_1$ annihilate $v_0$, so restriction gives a one-point
map at $z_2$. This restriction is bijective. In the algebra of
global currents take the subalgebra of currents regular at $z_1$.
A vector space complement consists of the principal parts there.
Their leading actions on the vacuum factor are precisely its free
negative modes, as in \cref{lem:coinv}. Thus
$V_\kappa(\C)\otimes Y\otimes D(M)$ is induced from
$v_0\otimes Y\otimes D(M)$ over this subalgebra. Passing to
coinvariants removes the vacuum factor. The argument also applies
with additional marked points.
The one-point maps are $e^{z_2L_{-1}}g$ for $g\in\Hom(Y,M)$ by
\cref{lem:standard}(b). This gives $l_Y$ and, with the vacuum in
the other position, $r_Y$.

For the triangle, the same restriction permits us to test the two
sides on $x\otimes v_0\otimes y$. We obtain
\[
 \Phi^{XY}_{z_1,z_3}(x\otimes y)
    =\Phi^{XY}_{z_2,z_3}(e^{(z_1-z_2)L_{-1}}x\otimes y).
\]
This is Taylor expansion in the first point by flatness, convergent
in the common real region.

\emph{Hexagons and twist.}
Define $c_{X,Y}$ as in \cref{sec:fusion}, continuing $\Phi^{YX}$
through a counterclockwise half turn. After composition with
$\Pi^{(XY)Z}_z$, both routes around the first hexagon continue
$\Pi^{Y(ZX)}$ from the order $Y,Z,X$ to $X,Y,Z$, with the same
super permutation of inputs. One moves $Y,Z$ past $X$ as a pair,
the other moves them successively. For the first path we may take
the separation of the pair small, so insertion is valid throughout
the half turn. The same applies to each crossing of the second path,
using paths in the ordered real regions to adjust the separations.

Writing each letter also for its position, both paths lie in the
region
\[
   \Re Y>\Re Z,\qquad
   \Im(T-X)>0\ \text{whenever }\Re(T-X)=0,\quad T=Y,Z .
\]
At fixed real parts deform both relative imaginary parts linearly
to $1$, keeping $\Im X$ fixed. This retracts the region onto a convex
set, so the two paths are homotopic relative to their common
endpoints. Flatness and universality prove the first hexagon.
Clockwise turns give the corresponding identity for the reverse
braiding $c_{Y,X}^{-1}$. Inverting that identity gives the second
hexagon.

Finally $c_{Y,X}c_{X,Y}$ continues the standard map through a full
turn. Increasing the logarithm of the separation by $2\pi i$ gives
\[
         c_{Y,X}c_{X,Y}
         =\theta_{X\boxtimes Y}(\theta_X^{-1}\boxtimes\theta_Y^{-1})
\]
by \cref{lem:standard}(a).
\end{proof}

For negative real irrational $\kappa$ the category $\AC_0$
is the one of \cref{thm:fusion}.
Indeed, by \cref{cor:universal} the standard map $\Phi^{XY}_{1,0}$ of \cref{sec:fusion} is universal, so we can take it as $\Phi^{XY}$, and then all other data are determined by the same conditions.

\subsection{Rigidity from the growth of spaces of forms}\label{sec:growth}

\begin{proposition}[Rigidity and exactness]\label{prop:growth}
For every real $\kappa<0$ the category $\AC$ of \cref{thm:rational-braided} is rigid with dual $D$, and fusion is exact in both variables. In particular this holds for $\KL_\kappa(\gl(m|1))$.
\end{proposition}

We use the first alternative of \cite[Theorem~3.5]{McRae26}.
In a $\C$-linear abelian pivotal braided $r$-category with
simple unit, $W$ has left dual $DW$ if for some $d\ge1$
\[
 \dim\Hom((DW)^{\boxtimes d}\boxtimes W^{\boxtimes d},\one)<d!.
\]
Here an $r$-category is a Grothendieck--Verdier category with
dualizing object $\one$. In particular $\Hom(Z\boxtimes W,\one)\cong\Hom(Z,DW)$
before rigidity is known.

\begin{proof}
\emph{The dualizing unit.}
We first give natural identifications of spaces of even maps
\begin{equation}\label{eq:twopoints}
 \Hom(Z\boxtimes W,\one)
 \cong \langle Z,W,\one\rangle^*
 \cong \langle Z,W\rangle^*
 \cong \Hom(Z,DW).
\end{equation}
The first isomorphism follows from universality and the
self-contragredient vacuum of \cref{lem:vacuum-simple}. For the
second, restrict to the vacuum vector at infinity. Functions regular
there annihilate this vector, and negative modes there correspond
to positive powers of $t$. The same PBW argument as for the unit in
\cref{thm:rational-braided} removes the vacuum insertion.

For the last isomorphism, continue along a fixed path to put $Z,W$
at $0,1$. This identifies the spaces of forms naturally in both
entries. The coordinate $u=t/(1-t)$ sends the two points to
$0,\infty$. With $v=t-1$ the two local substitutions and their
implementing operators are
\[
    u=\frac{t}{1-t}\ \longleftrightarrow\ e^{-L_1},
    \qquad
    u^{-1}=\frac{-v}{1+v}\ \longleftrightarrow\
                              e^{L_1}e^{-\pi iL_0}.
\]
Here $L_1$ on a module is the transpose of $L_{-1}$ on its
contragredient. It lowers conformal weight by one and therefore
acts locally nilpotently. Transposing the commutator gives
$[L_1,a[j]]=-j\,a[j+1]$. In a local coordinate $w$ this yields
\[
     e^{bL_1}a[j]e^{-bL_1}
        =a\left(\frac{w}{1+bw}\right)^j ,
\]
where the right side acts by its Laurent expansion. Take $b=-1$
at $0$ and $b=1$ at $1$, in the latter case also using
$e^{-\pi i L_0}$ to supply the factor $(-1)^j$.

In the new coordinates the functions with possible poles only
at $0,\infty$ are Laurent polynomials in $u$. Their invariance
relations for the pairing $B$ read
\[
  B(a[j]z,w)=-(-1)^{|a||z|}B(z,a[-j]w).
\]
Thus $z\mapsto B(z,-)$ intertwines the action on $Z$ with the
contragredient action on $W^*$. Transposing the Sugawara formula
gives $B(L_0z,w)=B(z,L_0w)$, so distinct generalized eigenspaces
pair to zero and the map takes values in $DW$. Conversely every map to
the contragredient gives such a form. The natural identification
with the restricted bidual makes $D$ a contravariant autoequivalence,
and transposition of $L_0$ gives $D\theta_W=\theta_{DW}$.

Thus $\AC$ is a braided $r$-category, and its twist is the
identity on the vacuum. By \cite[Proposition~7.1 and Remark~7.2]{BD} this
twist supplies a pivotal structure. Explicitly the pivotal
isomorphism $j_W:W\to D^2 W$ is characterized by
\[
 \ev_{DW}(j_W\boxtimes\id_{DW})=
 \ev_W c_{W,DW}(\theta_W\boxtimes\id_{DW}),
\]
where $\ev_W$ corresponds to $\id_{DW}$ in \eqref{eq:twopoints}.
This fixes the convention for right evaluation used in
\cref{sec:compare}.

\spc\emph{Growth.}
Choose finite-dimensional generating $\g[t]$-modules $J,J'$ in
$W,DW$, respectively, killed by sufficiently high total positive
degree. They exist by finite generation and the lower bound on
conformal weights. By right exactness the corresponding products
of induced modules map onto the products in question. Pull back
forms along these epimorphisms. By \cref{prop:rational-universal}
and \cref{lem:coinv}(a), with one vacuum insertion, the resulting
forms are determined by their restrictions to the inducing spaces.
Thus
\begin{equation}\label{eq:growth}
 \dim\Hom((DW)^{\boxtimes d}\boxtimes W^{\boxtimes d},\one)
 \le (\dim J'\dim J)^d .
\end{equation}
For each fixed $W$ the bound is eventually strictly below $d!$.
The unit is simple by \cref{lem:vacuum-simple}, and the vacuum
line gives $\End(\one)=\C$. All hypotheses of
\cite[Theorem~3.5]{McRae26} now hold, so $DW$ is a left dual.
Braiding supplies a right dual and tensoring is exact.
\end{proof}

\subsection{The dual of the natural module}\label{sec:dual-natural}
To compare duality maps at different levels, we identify the
contragredient of the natural induction with the induction from
$V^*$ and fix the normalization of the evaluation on coinvariants.
The double braiding then determines the coevaluation even at
quantum dimension zero.
Write
\[
   V=\C^{m|1},\qquad \X=V_\kappa(V),\qquad \X^\vee=V_\kappa(V^*).
\]
Here $\X^\vee$ denotes the proposed dual.

\begin{theorem}[Natural duality and the vacuum quotient]\label{thm:rational-dual}
Let $\kappa<0$ be real, $h=1/\kappa$, $q=e^{\pi ih}$ and $q^2\ne1$.
The object $\X$ has dual $\X^\vee$ and categorical dimension $[N]$, where $N=m-1$.
There is an exact sequence
\[
  0\longrightarrow V_\kappa(\slL(m|1))\longrightarrow
      \X\boxtimes\X^\vee\xrightarrow{\ p\ }\one\longrightarrow0 .
\]
It splits if and only if $hN\notin\Z$.
When $hN\in\Z$, the double braiding on the middle term differs from the identity by a nonzero square-zero morphism with image isomorphic to $\one$.
\end{theorem}

\begin{proof}
Set $Y=\X^\vee$, $t=q^N$ and $\Delta=q-q^{-1}\ne0$.
Both twists $\theta_X,\theta_Y$ are $t$ times the identity, since $C_V=C_{V^*}=N$ and the induced degrees are integral.

\smallskip
\noindent\emph{Braiding on coinvariants.}
For the induced inputs used below, identify the coinvariants of a fusion product with the tensor product of the inducing spaces by \cref{prop:rational-fusion}(c), using the standard map at $(1,0)$.
On these spaces the braiding is
\[
                  P\,\exp(\pi ih\Omega),
\]
where $P$ is the super flip.
Indeed, every term of the Sugawara formula for $L_{-1}$ begins with a negative mode, so $L_{-1}$ acts by zero on coinvariants.
In particular, translation disappears on coinvariants. The projection onto the coinvariants extends to the completion, since the quotient has finite conformal support.
The half turn changes the logarithm of the separation by $\pi i$. The scaling formula for the standard map therefore contributes the exponential of $\pi i$ times the difference of the output and input $L_0$ operators.
On inducing spaces $U,U'$ this difference is
\[
    \frac h2\bigl(C_{U\otimes U'}-C_U\otimes1-1\otimes C_{U'}\bigr)
      =h\Omega_{U,U'},
\]
since $L_0=hC/2$ both there and on coinvariants.

\smallskip
\noindent\emph{The Hecke relation on the whole product.}
On $V\otimes V$ we have $\Omega=P$.
The two eigenspaces $S^2V,\Lambda^2 V$ of the super flip have Casimir values $2N+2,2N-2$.
Since $h<0$, their lowest conformal weights satisfy $h(N+1)<h(N-1)$.
By \cref{prop:weyl-filtration,lem:free}, taking the least eigenspace first, we have
\[
  0\longrightarrow V_\kappa(S^2V)\longrightarrow X\boxtimes X
       \longrightarrow V_\kappa(\Lambda^2 V)\longrightarrow0 .
\]
The least conformal space is identified with its image in
coinvariants, so $c=c_{X,X}$ acts there by $q$. It therefore acts
by $q$ on the submodule this space generates. On passing to the
quotient, right exactness of coinvariants identifies its generating
space with the remaining summand $\Lambda^2V$. Hence $c$ induces
$-q^{-1}$ on that quotient. Thus $c+q^{-1}$ has image in the first
term, where $c-q$ vanishes. We obtain
\[
              (c-q)(c+q^{-1})=0,\qquad c-c^{-1}=\Delta\,\id .
\]
This proof includes $q^2=-1$, when the two roots coincide.

\smallskip
\noindent\emph{The evaluation and the vacuum quotient.}
On $V\otimes V^*=\C\oplus\slL(m|1)$ the two Casimir values are $0,2N$, by \eqref{eq:adjoint}. The same holds in the reverse order.
Again \cref{prop:weyl-filtration,lem:free} put the adjoint module first since $hN<0$.
For $Y\boxtimes X$ choose the quotient $e\colon Y\boxtimes X\to\one$ so that its map on coinvariants is the ordinary evaluation $\ev$.
This is possible since that evaluation annihilates the adjoint part and identifies the one-dimensional quotient with $\C$.
Put $T=X\boxtimes Y$ and $p=t\,e\,c_{X,Y}$. This epimorphism
induces the flipped evaluation $\ev'=\ev P_{V,V^*}$ on coinvariants,
since $\ev'\Omega=-N\ev'$ and $tq^{-N}=1$. The braiding identifies
the submodules generated by the least conformal spaces in the two
orders, so $p$ gives the exact sequence of the statement.

\smallskip
\noindent\emph{The coevaluation.}
Let $M=c_{Y,X}c_{X,Y}=t^{-2}\theta_T$.
The twist on $V_\kappa(\slL(m|1))$ is $q^{2N}\id$. Thus $\id_T-M$
vanishes on $\ker p$ and factors through $p$. Normalize the resulting
map $u\colon\one\to T$ by
\begin{equation}\label{eq:monodromy-cup}
                 u p=\frac{q^N}{q-q^{-1}}(\id_T-M).
\end{equation}
The map $p\boxtimes\id_X$ is epic by right exactness, which was established before duality in \cref{prop:rational-fusion}(b).
Moreover $\End(Y)=\C$ since the least conformal space $V^*$ is simple and generates $Y$.
Hence \cref{lem:zigzag} proves both triangles with evaluation $e$
and coevaluation $u$. In particular no division by a quantum
dimension has been used. Since $pM=t^{-2}p$, composing
\eqref{eq:monodromy-cup} with $p$ and cancelling the epimorphism
gives the categorical dimension
\[
                      p u=[N]\,\id_\one .
\]
For the opposite orientation the evaluation is $p$ and the coevaluation is $t\,c_{X,Y}u$.
Indeed, $t\,p\,c_{Y,X}=e$ by balancing, and conjugating \eqref{eq:monodromy-cup} by $c_{X,Y}$ gives the same factorization with $X,Y$ exchanged. The Hecke argument applies to $Y$ as well since $\Omega$ on $V^*\otimes V^*$ is the super flip by duality of the underlying $\g$-modules.

\smallskip
\noindent\emph{Splitting and resonance.}
If $hN\notin\Z$, then $[N]\ne0$ and $u/[N]$ splits $p$.
If $hN\in\Z$, then $p u=0$ but $u\ne0$ by the triangle identity.
The vacuum is simple by \cref{lem:vacuum-simple}, so $u$ is monic.
Thus $up$ is nonzero, has square zero, and has image a copy of the vacuum inside the adjoint submodule.
A splitting would imply $M=\id_T$, since the twists of both summands would be the identity and $t^2=1$. This contradicts \eqref{eq:monodromy-cup}.
\end{proof}

We obtain a dimension formula for all words $Y,Y'$ in $V,V^*$,
with corresponding fusion products $Y_\kappa,Y'_\kappa$ in
$\X,\X^\vee$. For real $\kappa<0$ with $q^2\ne1$,
\begin{equation}\label{eq:constant-hom}
        \dim\Hom(Y_\kappa,Y'_\kappa)=\dim\Hom_\g(Y,Y').
\end{equation}
Indeed, move the target word to the source by duality, reversing the
order of its letters. On the affine side the resulting forms are
functionals on coinvariants with one extra vacuum insertion by
\cref{prop:rational-universal,lem:vacuum-simple}. All letters are
induced, so \cref{lem:coinv}(a) identifies these with the horizontal
forms. Moving the dual word back gives \eqref{eq:constant-hom}.

\subsection{Comparison with the vertex algebra tensor product}\label{sec:vertex}

Let $\mathcal B$ be $\KL_\kappa(\gl(m|n))$ in \cref{thm:fusion}
or $\AC$ or $\AC_0$ in \cref{thm:rational-braided}.
Write $\mathbb V=V_\kappa(\C)$ for the affine vertex superalgebra
with form $\beta$ in \eqref{eq:level-conventions}. We use untwisted
grading-restricted generalized modules, with even morphisms.
The universal properties in this subsection are relative to $\mathcal B$.
For all generalized modules see \cref{prop:ambient}.

\begin{proposition}[The current criterion for $P(z)$]\label{prop:vertex}
For $X,Y,M\in\mathcal B$ and $z\in\C^\times$, the intertwining maps
$X\otimes Y\to\overline M$ at $(z,0)$ are precisely the even
$P(z)$-intertwining maps for $\mathbb V$. In particular the fusion
bifunctor with its map $\Phi^{XY}_{1,0}$ is a $P(1)$-tensor product.
This holds also with the strong grading by Cartan weights.
\end{proposition}

We use the definitions of \cite[Part~III, Definitions~4.2 and~4.15]{HLZ}
with the super signs of \cite[Definitions~3.13 and~3.21]{CKM}.
We allow complex conformal weights, in particular those of
\cref{sec:sectors}.

\begin{proof}
\emph{Fields on the modules.}
Write $a[j]=at^j$ and $Y_W(u,t)=\sum_j u_{(j)}t^{-j-1}$ on a
module $W$. To recall the construction, take the current fields
$J^a(t)=\sum_j a[j]t^{-j-1}$ on $\mathbb V\oplus X\oplus Y\oplus M$.
They are truncated on vectors by smoothness and mutually local
with super signs by the affine commutator. Together with the identity
they generate a vertex superalgebra acting on these summands
\cite[Corollary~3.2.11]{LiLocal}. The nonnegative products
$J^a_{(j)}J^b$ are $J^{[a,b]}$ for $j=0$, $\beta(a,b)$ times the
identity for $j=1$, and zero otherwise. Hence their modes on this
algebra satisfy the affine relations. The vacuum generates it under
these modes by the iterate identity. Sending the inducing vector to the identity field thus gives a
surjection from $\mathbb V$. It is an isomorphism by
\cref{thm:abelian,lem:vacuum-simple}. Generation also shows that
the module fields are unique and the morphisms are the affine ones.

The conformal vector is
$\omega=(2\kappa)^{-1}\sum_a x_a[-1]x^a[-1]v_0$.
Normal ordering gives $\omega_{(0)}=L_{-1}$ and
$\omega_{(1)}=L_0$ of \cref{lem:sugawara}. On $\mathbb V$ these
are translation and the degree operator, by their commutators
with currents and their values on $v_0$. In particular $\omega$
has degree two. Thus $\omega_{(3)}\omega$ is a multiple of $v_0$
and higher products vanish. Skew symmetry gives
$2\omega_{(2)}\omega=L_{-1}\omega_{(3)}\omega=0$.
The mode commutator now gives the Virasoro relations.
The generalized conformal spaces are finite-dimensional and their
weights have real parts bounded below. The Cartan grading is strong
in the sense of \cite[Part~I, Definitions~2.23 and~2.25]{HLZ}.
Indeed, the algebra is graded by the root lattice, and modes of a
state of weight $\alpha$ shift module weights by $\alpha$, by the
Cartan zero-mode commutator.

\smallskip
\noindent\emph{Three expansions.}
Put $R=\C[t,t^{-1},(t-z)^{-1}]$ and denote expansion at $p$ by
$\iota_p$. For $f\in R$ let $u_z(f)$ and $u_0(f)$ be the coefficients
of $(t-p)^{-1}$ in $(\iota_p f)Y_W(u,t-p)$ for $(p,W)=(z,X),(0,Y)$.
Let $u_\infty(f)$ be the coefficient of $t^{-1}$ in
$(\iota_\infty f)Y_M(u,t)$. Its action on $\overline M$ is a finite
sum in each output component by the conformal bound.
For an even map $I:X\otimes Y\to\overline M$ the $P(z)$ Jacobi
identity is equivalent to
\begin{equation}\label{eq:vertex-ward}
 u_\infty(f)I(x,y)
  =I(u_z(f)x,y)+(-1)^{|u||x|}I(x,u_0(f)y)
 \qquad(f\in R).
\end{equation}
Indeed, the double residues against $x_1^i x_0^j$ in
\cite[(3.6)]{CKM} give precisely these equations for
$f=t^i(t-z)^j$, $i,j\in\Z$, which span $R$.
Lower truncation follows from the conformal bound, and the three
M\"obius relations follow by taking $u=\omega$, $f=1,t,t^2$.
For $u=a[-1]v_0$ the equation is our current invariance.
Constant Cartan currents force preservation of total weight, hence
also of parity by our convention. In particular odd intertwining
maps vanish.

For homogeneous $\mathbf w=\xi\otimes x\otimes y\in D(M)\otimes X\otimes Y$
write $B(\mathbf w)=\xi(I(x,y))$. Let $U_p(u,t)$ act on the slot
at $p=z,0$ by $Y_W(u,t-p)$, with the tensor signs. On the first
slot take $U_\infty(u,t)=Y_M(u,t)^{\mathrm{st}}$, where
$(A^{\mathrm{st}}\xi)(m)=(-1)^{|A||\xi|}\xi(Am)$.
Here we transpose the output field without changing the coordinate.
It is truncated
in $t^{-1}$ on $\xi$ since $u_{(j)}$ shifts conformal weight by
$\mathrm{wt}(u)-j-1$ for a conformally homogeneous $u$.

Equation~\eqref{eq:vertex-ward} for $u$ says that the three series
$B(U_p(u,t)\mathbf w)$ are expansions of one function in $R$.
Indeed, the signs have the common factor $(-1)^{|u||\xi|}$ and
the coefficient at infinity is the negative of the residue there.
For the converse to the residue theorem, subtract the rational
function with the prescribed finite principal parts and polynomial
part at infinity. Testing the remaining series against $t^k$,
$k\ge0$, kills the tail at infinity. Testing against
$(t-p)^{-k-1}$ then kills each finite Taylor coefficient.

\smallskip
\noindent\emph{Closure under vertex products.}
Suppose $u,v$ satisfy this condition for every $\mathbf w$.
Choose $d\ge0$ large enough for locality on all the modules and
for $u_{(j)}v=0$ when $j\ge d$. Consider the nine series
\[
 F_{pq}(s,t)=(s-t)^d B\bigl(U_p(u,s)U_q(v,t)\mathbf w\bigr),
 \qquad p,q\in\{\infty,z,0\}.
\]
The two operators can be interchanged with the super sign.
For equal slots this uses locality, also at infinity since
$(AB)^{\mathrm{st}}=(-1)^{|A||B|}B^{\mathrm{st}}A^{\mathrm{st}}$.
For fixed $q$ each local $t$-coefficient therefore gives three
expansions of a rational function in $s$, by the condition for $u$.
Its pole orders are bounded independently of the coefficient.
Indeed, one can apply $U_p(u,s)$ first to the fixed $\mathbf w$,
and the polynomial factor adds at most $d$ to the order at infinity.
The same argument applies with the variables interchanged.

It follows that all nine series expand a single $F\in R_s\otimes R_t$,
where the subscripts specify the variables. Indeed, the functions
of $s$ with the given pole bounds form a finite-dimensional
space. Finitely many Laurent coefficients at $s=0$ determine a
function in it. Each of these coefficients is rational in $t$
with the three prescribed expansions, so reconstruction in this
space gives $F$.

Now expand $F(t+h,t)$ in $h$. On a single module the Jacobi identity
gives the Taylor formula
\[
 \left.(s-t)^dY_W(u,s)Y_W(v,t)\right|_{s=t+h}
       =h^dY_W(Y_{\mathbb V}(u,h)v,t).
\]
Indeed, multiply Jacobi by $h^d$ and use locality to give both formal
delta terms on the left the same field product with factor $(s-t)^d$.
The delta difference is $t^{-1}\delta((s-h)/t)$, so taking the
residue in $s$ gives the formula. For $F_{pp}$ use this identity
in the translated coordinates at the inputs. At infinity reverse
the product under supertransposition and use locality to cancel the
sign, then transpose the formula coefficientwise. The substitutions
are valid because both local exponents are bounded below, in inverse
coordinates at infinity. Consequently the coefficient of $h^{d-j-1}$
has precisely the three expansions for $u_{(j)}v$, for every $j<d$.
The condition holds for the vacuum and the currents, so it holds
for every state. This proves the equivalence. Universality and
naturality now follow from the affine universal property.
\end{proof}

\begin{proposition}[Associativity and braiding for the vertex algebra product]
\label{prop:vertex-structure}
Let $X,Y,Z\in\mathcal B$. Realize the $P(z)$-products on
$X\boxtimes Y$ by dilation from
$\Phi^{XY}_{1,0}$. With real logarithms, transport along the positive
axis is the identity. For $r_1>r_2>r_1-r_2>0$ the unique isomorphism
taking the product to the iterate at $(r_1,r_2,0)$ is $a_{X,Y,Z}^{-1}$.
The positive braiding of \cite[(3.13)]{CKM} is $c_{X,Y}$.
The left and right unit isomorphisms for the $P(1)$-product are
$l_X$ and $r_X$, and both descriptions use the twist $e^{2\pi iL_0}$.
\end{proposition}

\begin{proof}
For an intertwining map $I$ at $(1,0)$ put
\[
       \mathcal Y_I(x,s)y=s^{L_0}I(s^{-L_0}x,s^{-L_0}y).
\]
This is a logarithmic intertwining operator. Indeed, the conformal
bounds and the uniform nilpotence bound in \cref{sec:intertwining}
give lower truncation and bounded logarithmic degree.
Specialization at $s=z$ on any branch gives a $P(z)$-intertwining
map by \cref{lem:standard,prop:vertex}. This proves formal Jacobi
as well. After the two residues above and pairing with $\xi$, each
side is a finite sum of $z^\lambda(\log z)^j$ by truncation on
$x,y,\xi$. These functions are linearly independent for distinct
pairs $(\lambda,j)$. The derivative identity follows from
\cref{lem:covariance}. Conversely, the $L_0$ commutator and the
derivative identity give
\[
 s\frac{d}{ds}\bigl(s^{-L_0}\mathcal Y(s^{L_0}x,s)s^{L_0}y\bigr)=0
\]
in each output component. Thus evaluation at $\log s=0$ and the
displayed construction are inverse.

For $I=\Phi^{XY}_{1,0}$ the specializations are universal by
\cref{lem:standard,prop:vertex}. Along a path in the positive
axis the continued logarithm at the starting point is its real
logarithm. The transported map is therefore the chosen universal
map there. By \cite[(3.8)]{CKM} the transport is the identity.
The product and iterate of \cite[(3.16)]{CKM} are precisely
$\Pi^{X(YZ)}$ and $\Pi^{(XY)Z}$ at $(r_1,r_2,0)$.
They converge by \cref{prop:rational-insertion} and are universal
by \cref{prop:insertion,cor:universal} or \cref{prop:rational-universal}.
The defining identity for $a_{X,Y,Z}$ therefore gives the stated
comparison, also after transport to $1$. Finally \cite[(3.13)]{CKM}
and the counterclockwise half turn both send $\Phi^{XY}_{1,0}(x,y)$ to
\[
 (-1)^{|x||y|}e^{L_{-1}}\mathcal Y_{\Phi^{YX}_{1,0}}(y,e^{\pi i})x
\]
with logarithm $\pi i$. Universality proves equality of the braidings.
The unit maps at $(z,0)$ restrict to $v_0\otimes y\mapsto y$
and $x\otimes v_0\mapsto e^{zL_{-1}}x$, by the vacuum and
creation identities. Both descriptions use $e^{2\pi iL_0}$
as twist.
\end{proof}

\subsection{Finite products of intertwining operators}\label{sec:finite-products}

Keep $\mathcal B$ as in \cref{sec:vertex}, including the cases
of complex conformal weights. We prove two facts separately.
The current equations control the singularities of \emph{every}
flat form. For a product, a scale at each intermediate module
gives a geometric bound on the individual terms of the multiple
series. We work with fixed modules at a fixed level throughout.

For a conformal vertex algebra and modules with real weights,
\cite[Part~VII, Theorem~11.8(2)]{HLZ} gives absolute convergence,
analytic continuation and expansions of regular singular type for
all finite products, under $C_1$-cofiniteness and
quasi-finite-dimensionality. For convergence and continuation with
complex weights see \cite[Proposition~4.1]{HuangC1}. The underlying
differential equations hold also for vertex operator superalgebras
with super signs \cite[between Propositions~2.23 and~2.24, and
Remark~2.26]{CMOY26}. Both finiteness properties hold here.
Indeed, finitely many lower bounded spectral cosets and finite
conformal spaces give finite total dimension below each real cutoff.
Also $W/C_1(W)$ is spanned by the image of a finite-dimensional
inducing space as in \cref{sec:intertwining}. For the current state
$v=a[-1]v_0$ and $n\ge1$,
\[
 a[-n]w=\frac{1}{(n-1)!}(L_{-1}^{n-1}v)_{(-1)}w\in C_1(W)
\]
by translation and \cite[Definition~2.20]{CMOY26}, so PBW proves
the assertion. Our proof uses the current action directly.

\subsubsection*{Regular singularities of flat forms}
For $r\ge1$ write
\[
 Z_r=\{(z_1,\ldots,z_r)\in(\C^\times)^r:\ z_i\ne z_j\text{ for }i\ne j\}.
\]
The finite marked points are $z_1,\ldots,z_r,z_{r+1}=0$, with
the contragredient at infinity. In $(\mathbb P^1)^r$ the boundary
consists of $z_i=0$, $z_i=\infty$ and $z_i=z_j$ for $i<j\le r$.
At multiple intersections we use local coordinates on a smooth
modification, unchanged over $Z_r$, on which the reduced inverse
image of the boundary has simple normal crossings. Such a model
is obtained by taking all nonempty intersections of the boundary
divisors, including the divisors themselves, as the building set
in \cite[Definitions~2.1--2.2 and Theorem~1.2]{LiWonderful}.
Indeed each intersection specifies equal coordinates, some fixed
at $0$ or $\infty$. In local coordinates common to each group of
equal points these are linear conditions. Thus the intersections
are smooth and clean, and the entire arrangement is a building set.

\begin{proposition}[Boundary expansions]\label{prop:boundary}
Every matrix coefficient of a flat family of current intertwining
maps at $(z_1,\ldots,z_r,0)$ has regular singular expansions.
More precisely, near any point above the boundary take a polydisk
with coordinates $(t_1,\ldots,t_b,y)$ and boundary $t_1\cdots t_b=0$.
On the logarithm cover of its complement, after shrinking, any
continued branch is a finite sum
\begin{equation}\label{eq:boundary-expansion}
       \sum_{\alpha,\nu} t^\alpha(\log t)^\nu f_{\alpha,\nu}(t,y),
   \qquad \alpha\in\C^b,\quad \nu\in\Z_{\ge0}^b ,
\end{equation}
where the factors are componentwise powers multiplied together
and the $f_{\alpha,\nu}$ are holomorphic on the entire smaller
polydisk. This holds on any such modification. At a point of $(\mathbb P^1)^r$ on exactly one boundary divisor,
no modification is needed. The transverse coordinate is $z_i-z_j$
for $z_i=z_j$, $z_i$ for $z_i=0$, and $1/z_i$ for $z_i=\infty$.
\end{proposition}

\begin{proof}
\emph{A finite system on current modules.}
Use the scalar form convention of \cref{sec:intertwining}.
In every slot $i$, including $0$ as a marked point and $\infty$,
choose a finite-dimensional $\g[t]$-submodule $U_i$ containing
the test vector. This is possible since positive modes lower
conformal weights, and the zero modes preserve each finite
conformal space. In particular $U_+^{\ge d}U_i=0$ for large $d$,
where $U_+=U(t\g[t])$ is graded by total mode index. Put
\[
 U=\bigotimes_i U_i,\qquad
 U_{\ge p}=\sum_{\sum_i p_i\ge p}\ \bigotimes_i U_+^{\ge p_i}U_i
 \quad(p_i\ge0).
\]
This finite decreasing filtration is preserved by zero modes.
A mode of index $j\ge0$ sends $U_{\ge p}$ into $U_{\ge p+j}$.

Write $F(z)$ for the row of values of the form on $U$.
With $dz_{r+1}=0$ it satisfies
\begin{equation}\label{eq:filtered-current-system}
 dF=F A,\qquad
 A=\frac1\kappa\sum_{1\le i<l\le r+1}\Omega_{il}\,
                  d\log(z_i-z_l)+B,\qquad
 B(U_{\ge p})\subset U_{\ge p+1}\otimes\Omega^1_{Z_r}.
\end{equation}
Here $B$ is rational and has poles only on the boundary.
To check this, differentiate in $z_i$ for $1\le i\le r$.
By flatness and \cref{lem:sugawara}, $\kappa\partial_{z_i}F$
inserts
$\sum_a\sum_{j\ge0}(x_a[-1-j])^{(i)}(x^a[j])^{(i)}$,
where $a$ runs over the basis.
Transfer the negative mode by the rational function
$(w-z_i)^{-1-j}$, with $w$ the global coordinate.
At another finite mark $z_l$ the term of local degree $k\ge0$
contributes the operator
\[
   -(-1)^k\binom{j+k}{k}(z_l-z_i)^{-1-j-k}
       \sum_a (x_a[k])^{(l)}(x^a[j])^{(i)} .
\]
The superscripts include the tensor signs. At $j=k=0$ this is
$\Omega_{il}/(z_i-z_l)$ by supersymmetry. All other terms raise
the filtration index. In the coordinate $1/w$ at infinity the
expansion starts in degree $1+j$, so every term there raises
the index as well. The sums on $U$ are finite. Combining the two
derivatives for each moving pair gives \eqref{eq:filtered-current-system}.

\emph{Removal of higher poles.}
In the boundary coordinates each $z_i-z_l$ is a Laurent monomial
in the $t_a$ times a holomorphic unit, since its divisor is supported
on the boundary. Thus its logarithmic differential has at most
logarithmic poles, also over infinity. Choose a monomial
$u=(t_1\cdots t_b)^e$ with $e\in\Z_{\ge0}$ large enough that $uB$ is
holomorphic in the chart. Split the filtration as vector spaces,
$U_{\ge p}=\bigoplus_{q\ge p}E_q$, and write $A_{qp}$ for the block
from $E_p$ to $E_q$. For $G_p=u^{-p}F|_{E_p}$ we get
\[
       dG_p=-pG_p\,d\log u+
                    \sum_{q\ge p}G_q\,u^{q-p}A_{qp}.
\]
The diagonal blocks have only the KZ term. Every block involving
$B$ has $q>p$, hence acquires at least one factor $u$.
Consequently the system for the row $G=(G_p)_p$ has holomorphic
matrix coefficients in the forms $dt_a/t_a$ and $dy_j$.

\emph{Convergence at the boundary.}
On a smaller polydisk and within bounded ranges of the arguments,
every continued solution just obtained satisfies
\[
                 \|G(t,y)\|\le C\prod_{a=1}^b |t_a|^{-M}
\]
for some $C,M$. Indeed, start on a product of fixed circles
with the given argument ranges and $y$ in a compact subpolydisk.
Along each successive radial segment the norm of the coefficient
matrix is bounded by $M/|t_a|$. Integration of the norm inequality
gives the estimate, with no restriction on the relative rates
at which the coordinates approach zero.

The branches of $G$ span a finite-dimensional space of solutions
on the cover, since evaluation at one point is injective by
uniqueness along paths. Stack a basis of these rows into a matrix
$H$. The positive deck transformations act by $H\mapsto T_a H$
with commuting invertible constant matrices $T_a$. Choose
commuting $R_a$ with $\exp(2\pi i R_a)=T_a$. Each can be taken
polynomial in $T_a$ by choosing a logarithm at each eigenvalue
and using its truncated Taylor series on the generalized eigenspace.
Then
\[
                 H_0=\exp\Bigl(-\sum_a R_a\log t_a\Bigr)H
\]
is single-valued. On joint generalized eigenspaces the exponential
is a product of powers times a polynomial in the logarithms,
since the nilpotent parts commute. Taking one full turn in each
variable, the bound above therefore gives polynomial growth of
$H_0$ in the inverse radii. For a sufficiently large integer $d$,
$(t_1\cdots t_b)^d H_0$ is bounded and extends holomorphically
across the boundary by the removable singularity theorem
(or by successive Laurent expansions). Undoing the exponential
and the factors $u^{-p}$ gives \eqref{eq:boundary-expansion},
absorbing integral powers into $\alpha$. The Taylor series of
its holomorphic coefficients converge normally on smaller
polydisks.
\end{proof}

\subsubsection*{Absolute convergence of the product}
Let $X_1,\ldots,X_{r+1},M_0,\ldots,M_{r-1}$ belong to $\mathcal B$
and set $M_r=X_{r+1}$. For $1\le j\le r$ take a logarithmic
intertwining operator $\mathcal Y_j$ of type $(M_{j-1};X_j,M_j)$.
Such operators are automatically even here. Indeed, for either
parity in \cite[Definition~3.7]{CKM}, the Cartan zero-mode
commutator forces each coefficient to have weight equal to the
sum of the input weights. The prescribed parity is additive on
these weights, also in \cref{sec:sectors} since the sector indices add.

Fix $x_i\in X_i$ and $\xi\in D(M_0)$. Write
$A_j=\mathcal Y_j(x_j,z_j)$ with logarithms chosen, and let
$P^{(j)}_\eta$ project onto the generalized $L_0$-space of
weight $\eta$ in $M_j$. For a tuple of intermediate weights put
\begin{equation}\label{eq:product-term}
 a_{\boldsymbol\eta}(z)=
 \big\langle\xi,A_1P^{(1)}_{\eta_1} A_2
       \cdots P^{(r-1)}_{\eta_{r-1}}A_r x_{r+1}\big\rangle .
\end{equation}
For $r=1$ there is just the single matrix coefficient.

\begin{theorem}[Finite products]\label{thm:finite-products}
For every $r\ge1$, the series $\sum_{\boldsymbol\eta}
a_{\boldsymbol\eta}(z)$ converges absolutely and locally uniformly
on the logarithm cover of $|z_1|>\cdots>|z_r|>0$. Its sum continues
to a multivalued analytic function on $Z_r$ with the regular
singular expansions \eqref{eq:boundary-expansion}, including at
simultaneous collisions and at zero and infinity.

More precisely, write $\eta_j=c_j+n_j$ with $c_j$ the initial
weight in its class modulo $\Z$ and $n_j\in\Z_{\ge0}$.
Fix a point of the logarithm cover over $z^*=(z_1^*,\ldots,z_r^*)$.
Choose $1<\rho_j<|z_j^*/z_{j+1}^*|$ for $1\le j<r$. There are a
neighborhood of the chosen point and a constant $C$, independent
of $\boldsymbol\eta$, such that for all $z$ in the neighborhood
\begin{equation}\label{eq:finite-product-bound}
          |a_{\boldsymbol\eta}(z)|
                 \le C\prod_{j=1}^{r-1}\rho_j^{-n_j}.
\end{equation}
In the expansion of $a_{\boldsymbol\eta}(z)$ in monomials in
$\log z_1,\ldots,\log z_r$, each summand satisfies the same
estimate, with a possibly larger $C$ on a smaller neighborhood.

\end{theorem}

\begin{proof}
By \cref{prop:vertex} and the proof of \cref{prop:vertex-structure},
the operators are obtained from flat current maps $\Phi_j$ at
$(z_j,0)$ by fixing the first input $x_j$. The case $r=1$ follows
from flat continuation and \cref{prop:boundary}. Suppose $r\ge2$.

\emph{Summation from the inside out.}
Insert $s_j^{L_0}$ on $M_j$ for $1\le j<r$, using the product
of the logarithm covers of
\[
                   0<|s_j|<|z_j/z_{j+1}|.
\]
Starting with $v_r=A_r x_{r+1}$, form successively
\begin{equation}\label{eq:inside-sums}
 v_j=\sum_\eta A_j\,s_j^{L_0}P^{(j)}_\eta v_{j+1}
   \quad(j=r-1,\ldots,1),\qquad
 H(s;z)=\langle\xi,v_1\rangle .
\end{equation}
Each $v_j$ takes values in $\overline{M}_{j-1}$ and depends
only on scales $s_j,\ldots,s_{r-1}$. We justify each sum in this
order before making any assertion about the multiple series.

Put $\sigma_{ji}=s_j\cdots s_{i-1}$ for $j\le i\le r$,
with $\sigma_{jj}=1$, and add logarithms in these products.
Inductively, $v_j$ is the value of an intertwining map with points
and inputs
\[
 \begin{array}{c|c}
   \sigma_{ji} z_i\quad (j\le i\le r)&\sigma_{ji}^{L_0}x_i\\
   0&\sigma_{jr}^{L_0}x_{r+1}.
 \end{array}
\]
Indeed, dilating the entire inner map by $s_j$ in
\cref{lem:standard}(a) gives $s_j^{L_0}v_{j+1}$ when all its
inputs are dilated as well. The inequalities $|s_i z_{i+1}|<|z_i|$
for $1\le i<r$ make the inner moduli strictly decreasing before
this dilation, with largest modulus $|z_{j+1}|$. The undilated
configuration thus gives radius $R=|z_j/z_{j+1}|$ in the proof of
\cref{prop:rational-insertion}, independent of the inner scales.
Since $|s_j|<R$, every dilated inner point has modulus less than
$|z_j|$, so the proposition applies at zero in $\Phi_j$.
The dilated vectors vary holomorphically in fixed finite sums of
generalized weight spaces. The compact estimates in Step~4 of
that proof apply with the remaining scales as holomorphic parameters,
since the initial coefficients are bounded on compact sets and
the disk inequalities are strict. Thus every sum in
\eqref{eq:inside-sums} converges locally uniformly componentwise,
and $H$ is jointly holomorphic on the indicated covers.

\emph{Extraction from the outside in.}
For each $j$ take the finite set of initial weights of $M_j$ and
the bound on logarithmic degree from \cref{sec:intertwining}.
With the inner scales fixed, the expansion in $s_j$ at the $j$th
insertion has the form of \cref{lem:coefficients}, by Steps~3--4
of \cref{prop:rational-insertion}. This applies after pairing with
any functional on finitely many output components.
Let $D_j$ extract $[s_j^{\eta_j}(\log s_j)^0]$. On the corresponding
generalized weight space the constant logarithmic coefficient of
$s_j^{L_0-\eta_j}$ is the identity. Consequently
\[
 D_1H=\big\langle\xi,A_1P^{(1)}_{\eta_1}v_2\big\rangle,\qquad
 D_{r-1}\cdots D_1H=a_{\boldsymbol\eta}(z).
\]
Indeed, each step leaves a functional on the next output supported
on the single projected space. No change of summation order
has been used.

For each $j$ take $K_j$ and $C_j$ from
\eqref{eq:log-coeff-bound} at radius $\rho_j$ for $M_j$.
They are independent of the previously extracted coefficients.
Applying the estimates in the same order gives
\[
 |a_{\boldsymbol\eta}(z)|\le
 \left(\prod_{j<r}C_j\rho_j^{-n_j}\right)
             \sup_{s\in\prod_{j<r}K_j}|H(s;z)|.
\]
The same compact sets work in a neighborhood of $z$, and the
supremum is locally bounded there. This proves
\eqref{eq:finite-product-bound}. There are finitely many tuples
of initial weights, so summation of the geometric bounds gives
absolute local uniform convergence. At $\log s_j=0$ for all $j$
the sum equals $H(1,\ldots,1;z)$.

The conclusion also holds with the logarithmic terms expanded
separately. By linearity take generalized weight vectors of weights
$h_i$ and a test vector of weight $\eta_0$, and put
$\eta_r=h_{r+1}$. Dilation shows that each term is
\[
    \prod_{i=1}^r z_i^{\eta_{i-1}-h_i-\eta_i}
         \,Q_{\boldsymbol\eta}(\log z_1,\ldots,\log z_r),
\]
with the degrees of the polynomial bounded independently of the
indices by the nilpotence bounds on the fixed modules. Evaluate
on finitely many translates $\log z_i+2\pi i k_i$, taking $k_i$
from zero to the degree bound in each variable. The multipliers
of the power prefactor range over a finite set of nonzero numbers
because the exponent classes are finite. Divide each translated
value by its multiplier, retaining the original power prefactor.
The inverse interpolation matrix and the logarithms are locally
bounded. Applying the estimate on the finitely many translated
branches gives the same geometric bound up to a constant for
each separate logarithmic term.

\emph{Continuation.}
With all logarithmic scales zero, each insertion in
\eqref{eq:inside-sums} is an insertion of flat families in the
original points. By \cref{prop:rational-insertion} their composite
is flat. Continue it along paths in $Z_r$ by \cref{sec:intertwining}
and apply \cref{prop:boundary} to its scalar form.
\end{proof}

\spc\phantomsection\label{par:fusion-scope}\emph{Scope of the comparison.}
For two intertwining maps, \cref{prop:rational-insertion,prop:vertex}
give the absolute convergence in \cite[Assumption~3.17]{CKM},
summing over the generalized conformal weights. For three
operators, \cref{thm:finite-products} gives absolute double
convergence, analytic continuation and the regular singular
expansions of \cite[Assumption~3.37]{CKM}, with the sum taken
over the actual generalized weights, which may be complex.
The reality requirement of \cite[Assumption~3.9]{CKM} fails, for
example, in $\AC$, where the conformal weight of the highest vector
of weight $x\delta$ is $(-mx-x^2)/(2\kappa)\notin\R$. This assumption can be modified
\cite[Remark~3.10]{CKM}. For the ordinary affine case with complex
weights see \cite[Remark~4.2]{Huang25}.
The inclusion of all finitely generated lower bounded modules
required in \cite[Assumption~3.35]{CKM} fails for each of the
categories $\mathcal B$, even within the class of
\cite[Notation~3.4]{CKM}. Indeed, let $\C_{\operatorname{str}/2}$ be the one-dimensional
$\g$-module on which $a$ acts by $\tfrac12\operatorname{str}(a)$.
Take the line to be even. Its weight $\lambda=\tfrac12(\sum_i
\varepsilon_i-\sum_j\delta_j)$ satisfies $(\lambda,\lambda)=N/4$
and $(\lambda,\rho)=0$. Thus the induction $V_\kappa(\C_{\operatorname{str}/2})$ is cyclic and
lower bounded, with finite-dimensional conformal spaces and conformal
weights in $N/(8\kappa)+\Z_{\ge0}$. Its first horizontal weight
coordinate always belongs to $\tfrac12+\Z$, excluding both this
module and its parity reversal from $\mathcal B$. The inclusion is
part of a sufficient criterion for the general construction
\cite[Remark~3.36]{CKM}.

The braided tensor structures in \cref{thm:fusion,thm:rational-braided}
are obtained from the current construction. The product estimates
above do not by themselves establish the full expansion condition of
\cite[Part~VI, Definition~9.28]{HLZ} or all the bounds for products
and iterates in \cite[Part~VII, Section~11.1]{HLZ}. A criterion of
Creutzig, McRae, Orosz Hunziker and Yang gives the comparison with
\cite{HLZ} in another way.

\begin{proposition}[Comparison with all generalized modules]\label{prop:ambient}
Let $X,Y\in\mathcal B$. The product $X\boxtimes Y$, with the
intertwining operator of $\Phi^{XY}_{1,0}$, is a tensor product of $X$
and $Y$ in the category of all untwisted generalized $\mathbb V$-modules
with even morphisms. The category $\mathcal B$ satisfies the conditions of
\cite[Remark~2.26]{CMOY26}. The braided tensor structure of \cite{HLZ}
obtained there has the unit maps and the braiding of
\cref{thm:fusion,thm:rational-braided}, and its associativity
isomorphisms are $a_{X,Y,Z}^{-1}$.
\end{proposition}

\begin{proof}
\emph{The product among all modules.}
We saw at the beginning of \cref{sec:finite-products} that $X$ and $Y$
are $C_1$-cofinite. By \cite[Proposition~2.23]{CMOY26} they have a
tensor product $T$ in the category of generalized $\mathbb V$-modules.
The coefficients of its intertwining operator $\mathcal Y$ span $T$
\cite[Section~2.4]{CMOY26}, and $T$ is grading restricted and
$C_1$-cofinite \cite[Proposition~2.22]{CMOY26}.
We show that $T\in\mathcal B$.

If $x$ and $y$ have weights $\lambda$ and $\mu$, the commutator with
the Cartan zero modes gives every coefficient of $\mathcal Y(x,s)y$ the
weight $\lambda+\mu$. Its parity is $|x|+|y|$, since $\mathcal Y$ is even.
Thus the Cartan subalgebra acts diagonalizably on $T$, the weights and
parities are those allowed in $\mathcal B$, and only finitely many
sectors occur.

Let $S$ be a finite set of homogeneous vectors spanning $T$ modulo
$C_1(T)$, and let $H$ be the quotient of $T$ by the submodule generated
by $S$. Then $C_1(H)=H$. If $H\ne0$, choose a conformal weight of $H$ with
least real part in its coset modulo $\Z$. The operators $v_{(-1)}$
defining $C_1(H)$ raise conformal weights by positive integers, so
this space does not meet $C_1(H)$, a contradiction. Hence $S$ generates
$T$. The currents generate $\mathbb V$, so $S$ also generates $T$ as an
affine module. Nonnegative modes do not raise conformal weights, so
the $\g[t]$-module $U$ generated by $S$ lies in finitely many conformal
spaces. It is finite-dimensional and is killed by $U_+^{\ge n}$ for
$n\gg0$. By PBW, $T$ is a quotient of $V_\kappa(U)$. This induction
belongs to $\mathcal B$ by \cref{sec:intertwining}, extended to sectors in
\cref{sec:sectors} and \cref{prop:finite}. Thus $T\in\mathcal B$.

Both $T$ and $X\boxtimes Y$ are now universal for targets in
$\mathcal B$, by \cref{prop:vertex} and the correspondence between
intertwining maps and operators in the proof of
\cref{prop:vertex-structure}. The resulting isomorphism proves the first
assertion.

\emph{The braided structure.}
By \cref{prop:vertex} the category $\mathcal B$ is a full subcategory of
the $C_1$-cofinite modules. It contains $\mathbb V$ and is closed under
finite direct sums, quotients and, as just shown, tensor products.
To check the contragredient, normal ordering of the conformal vector
in \cref{prop:vertex} gives
\[
       \kappa L_1=\kappa\omega_{(2)}
          =\sum_{j\ge0}\sum_i x_i[-j]x^i[j+1].
\]
Indeed, the two terms with mode indices $(0,1)$ and $(1,0)$ agree
after summation over $i$, by supersymmetry of $\Omega$ and
$\sum_i[x_i,x^i]=0$. The transpose of $\kappa L_{-1}$ on $D(W)$ is
\[
   \sum_{j\ge0}\sum_i(-1)^{|x_i|}x^i[-j]x_i[j+1].
\]
The two minus signs in the contragredient action cancel.
Reversing the current factors gives the Koszul sign
$(-1)^{|x_i||x^i|}=(-1)^{|x_i|}$. By supersymmetry of $\Omega$,
this sum equals the displayed expression for $\kappa L_1$ on $W$.
Thus $L_1$ agrees with the operator used in the proof of
\cref{prop:growth}.
For $v=a[-1]v_0$ only $j=0$ can contribute,
and the affine commutator gives
\[
       \kappa L_1v=\sum_i\beta(x^i,a)x_i[0]v_0=0.
\]
Since $L_0v=v$, the action of $a[r]$ in \cite[(2.9)]{CMOY26}
is the signed transpose of $-a[-r]$, as on $D(W)$.
So $\mathcal B$ is also closed under contragredients, and the criterion
applies. When the conformal weights are not real, the reality assumption
of \cite[Part~VI, Assumption~10.1]{HLZ} is replaced by
\cite[Section~2, Assumption~9]{HuangC1}. That condition asks for finitely
many cosets of weights modulo $\Z$ and a bounded nilpotent part of $L_0$,
and \cref{sec:intertwining} gives both. The unit maps, braiding and associativity isomorphisms are
characterized by \cite[(2.17)--(2.20)]{CMOY26}. These are the
identities compared in \cref{prop:vertex-structure}.
\end{proof}

\section{Free fields and the projective objects}\label{sec:projective}

Take $\g=\gl(m|1)$, $m\ge2$, $\kappa=-\ell/b$ in lowest terms.
Then $\kappa\Z\cap\Z=\ell\Z$. The free field realization of
\cite[(3.23)]{QuellaSchomerus07} reduces Steinberg
multiplicities to the even Kazhdan--Lusztig category. The
key estimate bounds fermion degree at fixed charge. Applied in
both charge directions it identifies the simple even module
producing a given affinely typical factor.

We allow all sectors and $\ell\ge1$ through
\cref{thm:steinberg}\textup{(a)}. Products of $X,X^\vee$ below
that assertion are in sector zero and require $\ell\ge2$.
\subsection{The free field functor}\label{sec:freefields}
Use $\delta$ as the last matrix index. Superscripts distinguish
the fermion fields $\theta^a$ from the twist $\theta$.
The odd modes $p_{a,r},\theta^a_r$, $1\le a\le m$, $r\in\Z$,
have only the following nonzero brackets
$[\theta^a_r,p_{b,s}]=\delta_{ab}\delta_{r+s,0}$.
Let $\mathsf F$ be their Fock space, generated by an even vector
$|0\rangle$ with
\[
 p_{a,r}|0\rangle=0\quad(r\ge0),\qquad
 \theta^a_r|0\rangle=0\quad(r\ge1).
\]
These modes are the annihilation operators. The remaining modes
are creation operators. As a vector space $\mathsf F$ is the
exterior algebra on the creation operators, with vacuum
$|0\rangle$ as unit. An annihilation operator contracts with
the creation operator paired to it by the bracket.
Write $p_a(z)=\sum_r p_{a,r}z^{-r-1}$ and
$\theta^a(z)=\sum_r\theta^a_rz^{-r}$. In a normal product
we move annihilation operators to the right,
inserting the super sign and omitting contractions.

The even currents must supply the difference between the desired
central term and the one contributed by the fermions. Use the form
\[
\beta'(x,x')=\beta(x,x')-\operatorname{tr}_{\g_{-1}}(\ad x\,\ad x').
\]
On $\g_{-1}$ the pair $(x,c)\in\gl_m\oplus\gl_1$ acts by
$c\,\id-x^{\mathsf t}$. Taking the trace of a product shows that the
two summands are orthogonal for $\beta'$ and that
\[
 \beta'(x,x')=(\kappa-m)\tr(xx')+\tr(x)\tr(x'),\qquad
 \beta'(E_{\delta\delta},E_{\delta\delta})=-\kappa .
\]
Thus, with the convention \eqref{eq:level-conventions} for each block, the
shifted levels are $\kappa$ on $\gl_m$ and $-\kappa$ on $\gl_1$.
Let $2\rho_1=\sum_i(\varepsilon_i-\delta)$ be the sum of the roots of $\g_1$.

Let $\KL_\kappa(\g_0)$ be the corresponding category for
$\widehat{\g_0}$ with weights in the sectors of \cref{sec:sectors}.
Write $V^0_\kappa(M_0)$ for the module induced from an
even-algebra module $M_0$. For simple $M_0$ we call it an
\emph{even Weyl module}. Let $L^0_\kappa(\nu)$ be its simple quotient
when $M_0=L^0(\nu)$. A weight with integral
part $\lambda$ has parity $\lambda_\delta\bmod2$. When twisting
the even module by a character, we shift parity by the change in
the integral part of the last coordinate, modulo two.

\begin{proposition}[Free field realization]\label{prop:freefield}
Let $M\in\KL_\kappa(\g_0)$, and denote its currents by $x'(z)$
for $x\in\g_0$. The formulas
\begin{gather*}
E_{\delta a}\mapsto p_a,\qquad
E_{ij}\mapsto E_{ij}'-{:}p_j\theta^i{:},\qquad
E_{\delta\delta}\mapsto E_{\delta\delta}'+\textstyle\sum_a{:}p_a\theta^a{:},\\
E_{i\delta}\mapsto\textstyle\sum_a\theta^aE'_{ia}+\theta^iE'_{\delta\delta}+\sum_{a\ne i}{:}p_a\theta^a\theta^i{:}-k\,\partial\theta^i
\end{gather*}
define an action of $\widehat\g$ on $\cK(M)=M\otimes\mathsf F$.
The functor $\cK\colon\KL_\kappa(\g_0)\to\AC$ is exact. For a
finite-dimensional $\g_0$-module $M_0$ with diagonal Cartan action,
weights and parities as in \cref{sec:sectors}, and any
$K\in\cFs$ with $\operatorname{ch}K=
\operatorname{ch}\Lambda(\g_1)\operatorname{ch}M_0$, one has
\begin{equation}\label{eq:K0}
 [\cK(V^0_\kappa(M_0))]=[V_\kappa(K)]
 \qquad\text{in the Grothendieck group of $\AC$.}
\end{equation}
\end{proposition}

\begin{proof}
\emph{The current relations.}
Write $\mathsf w(at^r)$ for the proposed operators. Smoothness
and the Fock conditions make every normally ordered sum finite
on each vector. Put
\[
 J_{ij}(r)=\sum_{u+v=r}{:}p_{j,u}\theta^i_v{:}.
\]
The defining brackets give
\[
 [J_{ij}(r),p_{b,s}]=\delta_{ib}p_{j,r+s},\qquad
 [J_{ij}(r),\theta^b_s]=-\delta_{jb}\theta^i_{r+s}.
\]
Consequently
\[
 \begin{aligned}
 [J_{ij}(r),J_{ab}(s)]={}&\delta_{ib}J_{aj}(r+s)
                        -\delta_{ja}J_{ib}(r+s)\\
                         &+r\delta_{r+s,0}\delta_{ib}\delta_{ja}.
 \end{aligned}
\]
Indeed, the difference from the first two terms commutes with
all modes, so is scalar. It has degree $-r-s$ when a mode of index
$u$ has degree $-u$. For $s=-r$ and $r>0$ compute on the vacuum.
The terms in $J_{ab}(-r)|0\rangle$ have $p$ index
$-r,\ldots,-1$, and each contributes $\delta_{ib}\delta_{ja}$
to the vacuum coefficient. At $r=0$ both zero modes kill the
vacuum, and skew symmetry gives the other cases.

The fermion terms of the even currents are $-J_{ij}$ and
$\sum_iJ_{ii}$. Their central term is therefore
$\tr_{\g_{-1}}(\ad x\,\ad x')$, as required. In the bracket with
$p_{b,s}$ the cubic term of $\mathsf w(E_{i\delta}t^r)$ contributes
$\delta_{ib}\sum_a J_{aa}(r+s)-J_{ib}(r+s)$, and
$-k\partial\theta^i$ contributes $rk\delta_{ib}\delta_{r+s,0}$.
Thus
\[
 [\mathsf w(E_{i\delta}t^r),p_{b,s}]
   =\mathsf w([E_{i\delta},E_{\delta b}]t^{r+s})
             +rk\,\delta_{ib}\delta_{r+s,0}.
\]

It remains to check two kinds of brackets involving $\g_1$.
For $x\in\g_0$, $e\in\g_1$, put
\[
 X=[\mathsf w(xt^r),\mathsf w(et^s)]-\mathsf w([x,e]t^{r+s}).
\]
Jacobi and the relations just proved imply that $X$ supercommutes
with all $p_{a,j}$. Give $p$ fermion charge $1$, $\theta$ charge
$-1$ and the vacuum charge zero. Every term of $X$ lowers fermion
charge by one. We show that an operator with these two properties
vanishes.

For $\sigma\in\Z$ let $|\sigma\rangle\in\mathsf F$ be the vector, unique up to a factor, with
\begin{equation}\label{eq:fockvector}
p_{a,r}|\sigma\rangle=0\ (r\ge-\sigma),\qquad\theta^a_r|\sigma\rangle=0\ (r\ge \sigma+1).
\end{equation}
For positive $\sigma$ we obtain it by filling the $p$ modes of
indices $-1,\ldots,-\sigma$ for all $a$. For negative $\sigma$ we
fill the $\theta$ modes of indices $0,-1,\ldots,\sigma+1$.

Relative to $|\sigma\rangle$ the modes in \eqref{eq:fockvector}
act by contraction, and ordered products of the complementary
modes form a basis. The common kernel of the $p_{a,r}$ for
$r\ge-\sigma$ is thus spanned by the monomials in the remaining
$p$ modes alone. None has charge below that of $|\sigma\rangle$.
Since $X(u\otimes|\sigma\rangle)$ lies in $M$ tensored with this
kernel and has strictly lower charge, it vanishes.
The vectors $|\sigma\rangle$ for $\sigma\to-\infty$ generate $\mathsf F$
under the $p$ modes alone, since these modes can remove any prescribed
subset of the filled $\theta$ modes. Thus $X=0$. Now the same Jacobi
argument applies to $[\mathsf w(et^r),\mathsf w(e't^s)]$ for
$e,e'\in\g_1$, with fermion charge $-2$. This proves all the relations.

\emph{Degree and conformal weight.}
The underlying functor is tensoring with $\mathsf F$, hence exact.
By additivity it suffices to compare characters for $M_0=L^0(\nu)$.
Take $K=K(\nu+2\rho_1)$, using
$\Lambda(\g_1)\cong\det(\g_1)\otimes\Lambda(\g_{-1})$ over $\g_0$,
where the determinant line has parity $m\bmod2$. The proof of the current relations uses only that the even input is
smooth with central form $\beta'$. Hence the same formulas define an
action on $R=V^0_\kappa(M_0)\otimes\mathsf F$, before we know
that the even induction has finite length. Give $M_0\otimes|0\rangle$ degree zero
and each mode of index $r$ degree $-r$. The negative modes
$x't^{-r},p_{a,-r},\theta^a_{-r}$ for $r\ge1$ have the weights and
parities of the negative currents in the PBW basis of $V_\kappa(K)$.
The zero modes $\theta^a_0$ give $\Lambda(\g_1)$.

To compare conformal weights, let $\mathsf H$ be $L_0$ minus the degree
operator. It commutes with $\widehat\g$ by the Sugawara commutator
and preserves degree. The zero mode of $E_{\delta\delta}$ is the
sum of the scalar $E'_{\delta\delta}$ on $V^0_\kappa(M_0)$ and
the fermion charge operator on $\mathsf F$. Thus $\mathsf H$ preserves
fermion charge as well. In the common kernel used above, only the
empty $p$ monomial preserves the charge of $|\sigma\rangle$. Thus
\[
 \mathsf H(u\otimes|\sigma\rangle)=\psi_\sigma(u)\otimes|\sigma\rangle .
\]
The product $\prod_a p_{a,-\sigma-1}$ takes $|\sigma\rangle$ to a
nonzero multiple of $|\sigma+1\rangle$ and commutes with $\mathsf H$.
All $\psi_\sigma$ therefore coincide. Generation by the $p$ modes
gives $\mathsf H=\psi\otimes1$. Subtracting the fermion terms from the
even currents shows that $\psi$ commutes with $\widehat{\g_0}$.
It preserves degree and is scalar on the simple generating space
$M_0$, hence scalar everywhere.

Tensor a highest vector of $M_0$ with $\prod_a\theta^a_0|0\rangle$.
This gives a highest vector of weight $\nu+2\rho_1$, killed by
$t\g[t]$. Thus $\mathsf H=C(\nu+2\rho_1)/(2\kappa)$, as on $V_\kappa(K)$.
This proves equality of the characters with respect to $\h$ and
$L_0$. The conformal spaces of $R$ are finite-dimensional objects
of $\cFs$, and the real parts of the conformal weights are bounded
below.

\emph{Finite length.}
For a real cutoff $h_1$, the total dimension of the conformal spaces
of $R$ with real part at most $h_1$ is finite. There is a finite
filtration whose factors are simple or supported entirely above
this cutoff.
Indeed, induct on the total dimension up to that cutoff. If it is
positive, choose a simple horizontal submodule at a least real part of
a conformal weight. Its cyclic module has a simple quotient retaining
this lowest space, since the sum of all proper submodules misses it.
Apply induction to the kernel and to the quotient by the cyclic module.

At the least conformal weight the horizontal character determines
the multiplicities of the simple lowest spaces. Subtract the full
affine characters of the corresponding simples with these
multiplicities and repeat up to the cutoff. Raising the cutoff
preserves every multiplicity already determined. Thus $R$ and
$V_\kappa(K)$ have the same multiplicities, with finite sum by
\cref{prop:finite}. This sum is additive on subquotients by the
same character argument. Each nonzero subquotient contributes at
least one, so the sum bounds the length of every strict submodule
chain. This proves finite length of $R$. Every submodule $S$ of
$V^0_\kappa(M_0)$ gives a submodule $S\otimes\mathsf F$ of $R$ by
the current formulas. A strict inclusion remains strict since
$\mathsf F\ne0$. Thus $V^0_\kappa(M_0)$ has finite length as well.
Its PBW degrees are finite-dimensional. The Sugawara operator of
$\widehat{\g_0}$ for the form $\beta'$ acts on it by the
initial conformal weight plus the degree, by the same commutator.
Hence $V^0_\kappa(M_0)\in\KL_\kappa(\g_0)$ and
$R=\cK(V^0_\kappa(M_0))$. This gives \eqref{eq:K0} for the chosen $K$.
For general $M_0$ decompose it into even simples. The prescribed
character fixes the class of $K$ in $\cFs$, and $V_\kappa$ is exact.
Finally, each simple $M$ is a quotient of an even Weyl module.
Exactness of $\cK$ and a composition series of $M$ give
$\cK(M)\in\AC$ for every $M$.
\end{proof}

\subsubsection*{Degree at fixed charge}
Here we keep the sector shift in the eigenvalue of
$E_{\delta\delta}$, unlike the integral charge in \cref{prop:finite}.
We call this eigenvalue the \emph{full charge}. Only differences
of full charges enter
the calculation. The $p$ modes increase charge by one and the
$\theta$ modes decrease it by one.
For simple $M\in\KL_\kappa(\g_0)$ denote the scalar
$E_{\delta\delta}'$ by $c(M)$. The \emph{relative charge} in
$\cK(M)$ is the charge minus $c(M)$, hence is integral. Grade
$M=\bigoplus_{d\ge0}M[d]$ from its lowest component $M[0]$ and
give $M[0]\otimes|0\rangle$ degree zero. Summing the degrees of
the occupied modes gives $|\sigma\rangle$ degree
$m\sigma(\sigma+1)/2$, relative charge $m\sigma$ and parity
$m\sigma\bmod2$. Relative to this vector the creation operators are
\[
 p_{a,-\sigma-1-i},\qquad \theta^a_{\sigma-i},\qquad i\ge0.
\]
Either operator increases $\text{degree}-(\sigma+\tfrac12)\text{charge}$
by $i+\tfrac12$. Call the sum of these increments the
\emph{$\sigma$-excess} of a basis monomial $f$ on $|\sigma\rangle$.
If $u\in M[d]$ and $u\otimes f$ has degree $n$ and charge
$c(M)+c$, we obtain
\begin{equation}\label{eq:excess}
d+(\text{$\sigma$-excess of $f$})=n-\tfrac12m\sigma(\sigma+1)-(\sigma+\tfrac12)(c-m\sigma).
\end{equation}
In particular the right side is nonnegative for every integer
$\sigma$ at which we expand the vector. It is zero exactly when the vector lies in
$M[0]\otimes|\sigma\rangle$.

For simple $M$ the operator $L_0$ on $\cK(M)$ is the degree plus a constant.
Indeed, this holds for $\cK(V^0_\kappa(M[0]))$ by the proof of \cref{prop:freefield}, and $\cK(M)$ is a graded quotient of this module.
So all submodules and subquotients of $\cK(M)$ are graded by the degree and the charge.

To test whether a submodule $S\subset\cK(M)$ contains a vector
on the line $|j\rangle$, put
\[
 M_j(S)=\{u\in M:u\otimes|j\rangle\in S\},\qquad
 P_j=\prod_{a=1}^mp_{a,-j-1}.
\]
Normalize the vectors so that $P_j|j\rangle=|j+1\rangle$.
Since each $p$ mode is an odd current, $P_j$ acts on every
subquotient of $\cK(M)$.

\begin{lemma}[Extremal Fock vectors]\label{lem:extremal}
Let $M\in\KL_\kappa(\g_0)$ be simple, $R=\cK(M)$, and let $M'\subset M$ be a finite-dimensional subspace.
\begin{enumerate}
\item If $S\subset R$ is a nonzero submodule, then $M'\subset M_j(S)$ for all sufficiently large $j$.
\item If $S\subset R$ is a proper submodule, then $M'\cap M_j(S)=0$ for all sufficiently small $j$ (that is, for $j\to-\infty$).
\item Let $B\subset A\subset R$ be submodules, and let $v\in A/B$ have the charge $c(M)+m\sigma$ and the degree $\frac12m\sigma(\sigma+1)+n_0$.
Let $d_0>n_0$ be an integer with $P_{\sigma+d_0-1}\cdots P_{\sigma+1}P_\sigma v\ne0$.
Then there is $u\in M[n_0]$ with $u\otimes|\sigma+d_0\rangle\in A\setminus B$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first show that for all $x\in\g_0$
\begin{equation}\label{eq:Mj}
\begin{split}
&M_j(S)\subset M_{j+1}(S),\\
&x't^rM_j(S)\subset M_j(S)\ (r\ge0),\qquad x't^{-r}M_j(S)\subset M_{j+r}(S)\ (r\ge1).
\end{split}
\end{equation}
Applying $P_j$ gives the first inclusion. On $u\otimes|j\rangle$
the positive modes $xt^r$ act by $x't^r$ on $u$, and the zero
mode has only an additional scalar term. For $r\ge1$ the fermion
terms of $xt^{-r}$ that survive must have two creation operators.
Such a term has factors $p_{a,-i}$ and $\theta^b_{i-r}$, hence
$j<i\le j+r$. The product $P_{j+r-1}\cdots P_j$ kills every
such term and leaves the contribution from $x't^{-r}u$ on
$|j+r\rangle$, up to the super sign.

(a) By \eqref{eq:Mj} the increasing union $\bigcup_j M_j(S)$ is
a submodule of $M$. We exhibit one nonzero element.
Take a nonzero homogeneous vector
\[
 s=\sum_{A',B'}u_{A'B'}\otimes\theta_{A'}p_{B'}|0\rangle\in S
\]
with ordered products indexed by finite sets of creation
operators. Choose $j\ge0$ such that every $B'$ occurring lies in
$E_j=\{p_{a,-r}:1\le a\le m,\ 1\le r\le j\}$. Among the nonzero
coefficients choose one with $|A'|$ maximal, then $|B'|$ minimal.
Apply the $p$ modes dual to $A'$ and then the elements of
$E_j\setminus B'$. A term indexed by $(A'',B'')$ survives only if
$A'\subseteq A''$ and $B''\subseteq B'$. By the two choices this
leaves just $\pm u_{A'B'}\otimes|j\rangle$. Thus $M_j(S)\ne0$.
Simplicity now gives $\bigcup_j M_j(S)=M$. A finite basis of
$M'$ lies in a single $M_j(S)$.

(b) By \eqref{eq:Mj} $\bigcap_jM_j(S)$ is a submodule of $M$ as well.
If it were $M$, then $S$ would contain $M\otimes|j\rangle$ for all $j$, and since $\mathsf F$ is generated from the vectors $|j\rangle$, $j\to-\infty$, by the operators $p_{a,r}$, it would be $R$.
This proves that the intersection is zero. Finite dimensionality of $M'$
forces the decreasing sequence $M'\cap M_j(S)$ to reach zero
as $j\to-\infty$.

(c) Lift $v$ to a vector of $A$ of the same degree and charge,
and expand it as above using creation operators relative to
$|\sigma\rangle$. The relative charge gives $|A'|=|B'|$ in every
term. By \eqref{eq:excess} each pair consisting of
$p_{a,-\sigma-1-i}$ and a $\theta$ mode contributes at least
$i+1$ to the excess, which is at most $n_0$. Thus every $p$ mode
present has $i<n_0<d_0$, so occurs in $P_{\sigma+d_0-1}\cdots P_\sigma$.
All these operators are creation operators relative to
$|\sigma\rangle$. Their product kills every term with
$B'\ne\emptyset$. It therefore leaves only the image of the term
$u\otimes|\sigma\rangle$ with $u\in M[n_0]$. Absorbing the parity
sign in $u$ if necessary gives $u\otimes|\sigma+d_0\rangle$ in
$A\setminus B$ by hypothesis.
\end{proof}

\subsection{Typical weights}\label{sec:typical}
A weight $\lambda$ is \emph{affinely typical} if
$(\lambda+\rho,\beta)\notin\kappa\Z$ for every root $\beta$
of $\g_1$. For integral $\lambda$ the excluded values are
the multiples of $\ell$. In a nonzero sector all these pairings
have nonzero imaginary part, so affine typicality is automatic.
Let $L_\kappa(\lambda)$ be the simple quotient of
$V_\kappa(L(\lambda))$.

\begin{theorem}[Affinely typical composition factors]\label{thm:typical}
Let $\lambda$ be a weight in the sectors of \cref{sec:sectors},
dominant on the even roots and affinely typical.
Then $\cK(L^0_\kappa(\lambda-2\rho_1))\cong L_\kappa(\lambda)$.
If $M\in\KL_\kappa(\g_0)$ is simple and $L_\kappa(\lambda)$ is a composition factor of $\cK(M)$, then $M\cong L^0_\kappa(\lambda-2\rho_1)$.
In particular, for every weight $\mu$ in these sectors that is
dominant on the even roots,
\[
 [V_\kappa(K(\mu)):L_\kappa(\lambda)]
   =[V^0_\kappa(L^0(\mu)):L^0_\kappa(\lambda)].
\]
\end{theorem}

\begin{proof}
We first build a sequence of nonzero spaces in $L=L_\kappa(\lambda)$
indexed by all integers. If $L$ occurs in a Fock space, this sequence
will determine its position there.

\spc\emph{The two directions.}
Let $\Lambda_{-1}=L^0(\lambda)$ in the lowest space of $L$,
annihilated by $\g_1$. Define
\[
 \begin{aligned}
  \Lambda_\sigma
    &=\Lambda^m(\g_{-1}t^{-\sigma})\Lambda_{\sigma-1}
        &&(\sigma\ge0),\\
  \Lambda_{\sigma-1}
    &=\Lambda^m(\g_1t^\sigma)\Lambda_\sigma
        &&(\sigma\le-1).
 \end{aligned}
\]
Inductively $\Lambda_\sigma$ is annihilated by
\[
 \g_{-1}t^r\quad(r\ge-\sigma),\qquad
 \g_1t^r\quad(r\ge\sigma+1),\qquad t\g_0[t].
\]
For example, at a step $\sigma\ge0$ the factors of the exterior
product have index $-\sigma$. They anticommute with the previous
annihilators in $\g_{-1}$, and a further factor of that index kills
the top product. An opposite odd mode of index at least $\sigma+1$
commutes past the product up to even modes of index at least one.
Commuting any positive even mode past the factors produces only
$\g_{-1}$ modes of index at least $1-\sigma$, which kill
$\Lambda_{\sigma-1}$. For a step $\sigma\le-1$ exchange the odd
parts and use indices $\sigma$ and at least $1-\sigma$ instead.
When nonzero, $\Lambda_\sigma$ is a simple $\g_0$-module of
highest weight $\lambda-2(\sigma+1)\rho_1$, since the exterior
product twists by a character.

\spc\emph{Nonvanishing at each step.}
Let $\gamma$ be the character of $\g_0$ with
$\gamma=k\operatorname{tr}$ on $\gl_m$ and
$\gamma(E_{\delta\delta})=0$. For $e\in\g_1$, $y\in\g_{-1}$
we have $\gamma([e,y])=k(e,y)$. Thus the central term in
$[et^\sigma,yt^{-\sigma}]$ is $\sigma\gamma([e,y])$ on a
module with $K=1$. The following operators therefore represent
the horizontal algebra on this module.
\[
 \varphi_\sigma(e)=et^\sigma,\qquad
 \varphi_\sigma(y)=yt^{-\sigma},\qquad
 \varphi_\sigma(x)=x+\sigma\gamma(x)\,\id\quad(x\in\g_0).
\]
Put $\lambda_\sigma=\lambda-2\sigma\rho_1+\sigma\gamma$.
For an odd positive root $\beta$ we have
\[
(\lambda_\sigma+\rho,\beta)=(\lambda+\rho,\beta)-\sigma(2\rho_1,\beta)+\sigma k=(\lambda+\rho,\beta)+\sigma\kappa\ne0,
\]
because $(2\rho_1,\beta)=1-m$, $(\gamma,\beta)=k$ for the weight
$\gamma=k(\varepsilon_1+\cdots+\varepsilon_m)$, and $\kappa=k+m-1$.
The shift of the first $m$ coordinates need not be integral.
It leaves the even simple-root differences unchanged, so the
finite-dimensional Kac simplicity criterion applies and
$K(\lambda_\sigma)$ is simple.

In its PBW decomposition the inducing space has exterior degree zero.
The product of all lowering operators maps it isomorphically onto the
degree-$m$ space. By simplicity the degree-$m$ space generates the
module. In PBW order with lowering operators on the right, only the
product of all raising operators can carry this space back to degree
zero. Its map is therefore nonzero. Both spaces are simple over $\g_0$,
and the top exterior power of the raising space is a character line, so
this map is also an isomorphism.

For $\sigma\ge0$, a nonzero $\Lambda_{\sigma-1}$ is killed by the
positive odd part of $\varphi_\sigma(\g)$ and has highest weight
$\lambda_\sigma$. It generates a nonzero quotient of
$K(\lambda_\sigma)$, hence that simple module itself. This gives
$\Lambda_\sigma\ne0$. For $\sigma\le-1$ start with
$\Lambda_\sigma\ne0$, killed by the negative odd part and of highest
weight $\lambda_\sigma-2\rho_1$. Induction from this bottom component
along the opposite parabolic gives the same simple module, since
it maps onto $K(\lambda_\sigma)$ and has the same dimension by
PBW. Hence $\Lambda_{\sigma-1}\ne0$ as well.

\spc\emph{Position in the Fock space.}
Suppose $L=A/B$ for submodules $B\subset A\subset R=\cK(M)$ with
$M$ simple. Relative to $\Lambda_{-1}$, the change of charge on
$\Lambda_\sigma$ is $m(\sigma+1)$ and the change of degree is
$m\sigma(\sigma+1)/2$. Thus in $R$ the charge and degree have the
form
\[
   c(M)+m\sigma+c_0,\qquad
   \tfrac12m\sigma(\sigma+1)+n_0 .
\]
Apply \eqref{eq:excess} to a homogeneous lift of a nonzero vector
of $\Lambda_\sigma$. The quadratic terms cancel, leaving
\[
       n_0-(\sigma+\tfrac12)c_0\ge0
          \quad\text{for every }\sigma\in\Z .
\]
Here $c_0$ is an integer, since it is a difference of charges in
the same sector. Letting $\sigma$ tend to $+\infty$ gives $c_0\le0$
and letting it tend to $-\infty$ gives $c_0\ge0$. Thus $c_0=0$.

We have seen that $P_{\sigma-1}$ maps $\Lambda_{\sigma-1}$
isomorphically onto $\Lambda_\sigma$ in both directions of the
construction. Fix an integer $d_0>n_0$. For each $\sigma$, the product
$P_{\sigma+d_0-1}\cdots P_\sigma$ is nonzero on every nonzero vector
of $\Lambda_\sigma$. By \cref{lem:extremal}\textup{(c)} there exists
\[
 0\ne u_\sigma\in M[n_0],\qquad
 u_\sigma\otimes|\sigma+d_0\rangle\in A\setminus B .
\]
The ambient space $M[n_0]$ is fixed and finite-dimensional. If
$B\ne0$, part~(a) of the lemma puts all of it in $M_{\sigma+d_0}(B)$
for large positive $\sigma$. If $A\ne R$, part~(b) gives zero
intersection with $M_{\sigma+d_0}(A)$ for large negative $\sigma$.
Both alternatives contradict the display. Thus $B=0$ and $A=R$.
In particular the lowest degree of $L$ is zero. The subspace of
least relative charge in that degree is
$M[0]\otimes\prod_a\theta^a_0|0\rangle$. Its highest weight is
that of $M[0]$ plus $2\rho_1$, and in $L$ it is the top
$\g_0$-module $L^0(\lambda)$ of the simple Kac module. Thus
$M\cong L^0_\kappa(\lambda-2\rho_1)$.

\spc\emph{Existence and multiplicities.}
Conversely, for this $M$ the lowest component of $\cK(M)$ has
the character of the simple $K(\lambda)=L(\lambda)$. Hence it is
$L(\lambda)$ and generates a submodule with simple quotient
$L_\kappa(\lambda)$. The preceding argument gives
$\cK(M)=L_\kappa(\lambda)$.

Apply \eqref{eq:K0} to $L^0(\mu-2\rho_1)$. By exactness and the
uniqueness just proved, only $L^0_\kappa(\lambda-2\rho_1)$ contributes
to the desired multiplicity, and each copy contributes once. The
simultaneous character shift by $-2\rho_1$ preserves even
multiplicities. It amounts to replacing $xt^r$ by
$xt^r-2\delta_{r,0}\rho_1(x)\,\id$ and changing parity by $m$ modulo
two.
\end{proof}

For Lie superalgebras of type~I, Quella and Schomerus
\cite[Section~5.1]{QuellaSchomerus07} gave a heuristic argument for
generic irreducibility of free field modules built from simple even inputs.
They proposed that fermionic singular vectors occur only among ground states and their spectral-flow images. On the affine
$\slL(m|1)$ summand the isotropic odd factors of the ordinary Verma
determinant vanish on $\pm(\lambda+\rho,\beta)+j\kappa=0$ for each
root $\beta$ of $\g_1$, with $j\ge0$ for $+$ and $j\ge1$ for $-$
\cite[Theorem~1.2.8 with $I=\varnothing$, Remark~1.2.9 and Example~1.2.12]{GorelikKac07}.
These are exactly the hyperplanes excluded by affine typicality.

\subsection{Steinberg objects}\label{sec:steinberg}
We call $\lambda$ a \emph{Steinberg weight} if it is affinely typical and $(\lambda+\rho,\alpha)=\ell$ for all simple roots $\alpha$ of $\gl_m$.
Consecutive pairings with $\varepsilon_i-\delta$ differ by
$\ell$, since the difference of consecutive roots is a simple
even root. For integral $\lambda$, affine typicality therefore
reduces to $y(\lambda)=\lambda_m+\lambda_\delta\notin\ell\Z$.
One weight will occur on both sides of the equivalence. For
$\ell\ge2$ it is
\begin{equation}\label{eq:strand-weight}
 \lambda=\sum_{i=1}^m\bigl((m-i)(\ell-1)+1\bigr)\varepsilon_i,
 \qquad y(\lambda)=1 .
\end{equation}

\spc\emph{The even calculation.}
The center of $\gl_m$ has Heisenberg level
$\beta'(\id,\id)=\kappa m\ne0$ and commutes with
$\widehat{\slL}_m$. At fixed central weight $a\in\Z$ the module
is $W_+\otimes\mathsf F_a$, where $W_+$ is the common kernel
of the positive Heisenberg modes and $\mathsf F_a$ the Fock
module. Indeed, normalize each mode pair by $[\partial,z]=1$.
For $\partial^{r+1}v=0$, subtraction of $z^r\partial^rv/r!$
reduces the nilpotence bound by one. This gives a unique
polynomial expansion over $\ker\partial$. Distinct pairs
commute, and smoothness leaves finitely many pairs per vector.
Integral $\gl_m$-weights of total $a$
restrict to the $\slL_m$ weight class of $a$ modulo $m$, since
two integral lifts differ by a multiple of $(1,\ldots,1)$.
The $\gl_1$ factor similarly contributes a Fock module at level
$-\kappa$ with charge $d\in\Z+\Z x$. At fixed $a,d$ the two Fock
modules contribute
\[
       \frac{a^2}{2m\kappa}-\frac{d^2}{2\kappa}+j,\qquad
                                             j\in\Z_{\ge0},
\]
to the conformal weight, with finite multiplicity at each $j$.
Taking the joint kernel of their positive modes and tensoring
with the two Fock modules are inverse equivalences. They preserve finite length since the
polynomial decomposition applies to each submodule. The remaining
factor is a module for $\widehat{\slL}_m$ at level $\kappa-m$,
of weight class $a$ modulo $m$. Its conformal weights retain
the lower bound on real parts up to the constant shift above.

We check that projectivity in the category of Kazhdan and Lusztig
applies to this factor. A finite-length module is finitely generated,
as follows by lifting generators along a composition series. Choose
the generators in generalized conformal spaces. Their span under
$\slL_m[t]$ is finite-dimensional. Indeed, the constant modes
preserve the conformal weight and a positive mode lowers it by
a positive integer. Only finitely many spaces are therefore reached,
and sufficiently long products of positive modes kill this span.
Inducing from it gives a surjection onto the module. This places
the factor in the ordinary negative-level category by
\cite[Part~I, Theorem~2.22(b)$\Rightarrow$(a)]{KL93}.

The induced $\widehat{\slL}_m$-modules used here have finite length
as well. For a dominant integral weight $\nu$, let $C_0(\nu)$ be
its $\slL_m$ Casimir value with roots of squared length two.
In the induction from the simple of highest weight $\nu$, take
a nonzero subquotient whose least degree is $j$. A simple
$\slL_m$-constituent of highest weight $\mu$ in that degree
is killed by positive modes. The conformal weight formula gives
\[
    2\kappa j=C_0(\mu)-C_0(\nu),\qquad
          0\le j\le \frac{C_0(\nu)}{-2\kappa}
\]
since $C_0(\mu)\ge0$. The finitely many degrees in this range
detect every nonzero subquotient and have finite total dimension,
which bounds the length of a strict chain of submodules. The same conclusion holds for
induction from a finite-dimensional space on which sufficiently
long products of positive modes vanish. Filter by the images of
such products of increasing length. The quotients have trivial
positive action, and induction is exact by PBW.

The weight class is preserved by the currents, and the parity is
fixed by $d$. All intertwiners at these fixed charges are retained.
Thus a lift through a surjection in the special-linear category
gives a lift in the charge component. Taking the direct sum over
charges preserves this conclusion.
\par
The induced module for $\widehat{\slL}_m$ with highest weight
\[
        \nu=\ell\eta+(\ell-1)\rho_{\slL_m},
        \qquad \eta\ \text{dominant integral},
\]
is irreducible by \cite[Part~IV, pp.~393--394, Proposition~27.4]{KL93}
and projective by the corollary immediately following that proposition.
These $\nu$ form their set $N_0$, with $\ell$ the numerator of
$-\kappa=\ell/b$. The paragraph immediately
after Lemma~32.2 of the same paper also recalls the formula for
$N_0$ and the projectivity assertion. Here $\rho_{\slL_m}$ is the
half-sum of the positive roots.

Take $\mathrm{St}=V^0_\kappa(L^0(\lambda))$ with
$(\lambda+\rho,\alpha)=\ell$ for each even simple root $\alpha$
of $\gl_m$. The restriction of its highest weight to $\slL_m$ has
every simple coroot coordinate $\ell-1$, so $\eta=0$.
The preceding Heisenberg decomposition gives simplicity and
projectivity of $\mathrm{St}$, including for $\ell<m$.
At $\ell=1$ every dominant integral $\nu$ occurs by taking
$\eta=\nu$, so all even Weyl modules in question are simple
and projective.

The dual $D(\mathrm{St})$ has the same form, so $\mathrm{St}$ is
also injective. If it occurs as a subquotient, projectivity
lifts it to a submodule and injectivity splits the inclusion.
An even Weyl module is generated by its simple lowest space, so it
is indecomposable. Thus $\mathrm{St}$ occurs in no other such even
Weyl module.

\begin{theorem}[Affine Steinberg objects]\label{thm:steinberg}
Let $\lambda$ be a Steinberg weight in the sectors of
\cref{sec:sectors}, dominant on the even roots.
\begin{enumerate}
\item $P_\lambda=V_\kappa(L(\lambda))$ is simple, projective, and injective in $\AC$.
\item If $\ell\ge2$ and $\lambda$ is integral, then $P_\lambda$ is a direct summand of an iterated product of the objects $\X=V_\kappa(V)$ and $\X^\vee=V_\kappa(V^*)$.
In particular it has a dual.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Multiplicity and simplicity.}
Let $\mu$ be a weight in these sectors, dominant on the even roots.
Since $K(\mu)$ surjects onto $L(\mu)$, exact induction and
\cref{thm:typical} give
\begin{equation}\label{eq:steinberg}
\begin{aligned}
 [V_\kappa(L(\mu)):L_\kappa(\lambda)]
 &\le [V_\kappa(K(\mu)):L_\kappa(\lambda)]\\
 &= [V^0_\kappa(L^0(\mu)):L^0_\kappa(\lambda)]
    =\delta_{\lambda\mu}.
\end{aligned}
\end{equation}
To rule out other factors in $P_\lambda$, use $L(\lambda)=K(\lambda)$
and \eqref{eq:K0}. The even module
$V^0_\kappa(L^0(\lambda-2\rho_1))$ is simple since the shift preserves
the pairings with the even simple roots. Its image under $\cK$ is $L_\kappa(\lambda)$ by
\cref{thm:typical}. Hence $[P_\lambda]=[L_\kappa(\lambda)]$.

\spc\emph{Splitting extensions.}
Suppose a sequence
\[
 0\longrightarrow L_\kappa(\nu)\longrightarrow E
   \longrightarrow P_\lambda\longrightarrow0
\]
does not split. Write $h_\eta=C(\eta)/(2\kappa)$. The generalized
$h_\lambda$-space in $E$ maps onto the lowest space $L(\lambda)$.
Typicality makes $L(\lambda)$ projective over $\g$ in $\cFs$, so
this map has a horizontal section with image $U$.
If $t\g[t]U=0$, induction gives a section
$V_\kappa(L(\lambda))\to E$. Otherwise a mode of some positive
index $r$ sends a vector of $U$ to a nonzero vector in the kernel
$L_\kappa(\nu)$, of generalized weight $h_\lambda-r$. Thus
$h_\lambda-h_\nu$ is a positive integer. In the dual extension the quotient $D(L_\kappa(\nu))$ begins
at conformal weight $h_\nu$. That weight is initial in $D(E)$
and does not occur in $D(P_\lambda)$. Write
$L(\eta^*)=L(\eta)^*$. The $h_\nu$-space of $D(E)$ is a copy of
$L(\nu^*)$ killed by $t\g[t]$. It induces a map
\[
       V_\kappa(L(\nu^*))\longrightarrow D(E)
              \longrightarrow L_\kappa(\nu^*)
\]
whose composite is surjective. If the image of the first map
had zero intersection with $D(P_\lambda)$, projection would
identify it with the quotient, splitting the dual extension.
Hence it contains the simple $D(P_\lambda)=L_\kappa(\lambda^*)$.

Since the lowest weight of $K(\lambda)$ is $w_0\lambda-2\rho_1$,
we have $\lambda^*+\rho=-w_0(\lambda+\rho)$, where $w_0$ reverses
the first $m$ coordinates. Thus $\lambda^*$ is again Steinberg.
Applying \eqref{eq:steinberg} to $\lambda^*$ forces
$\nu^*=\lambda^*$, contrary to $h_\nu\ne h_\lambda$.
All extensions by simples split, hence also those by finite-length
objects, by induction. This proves projectivity. Projectivity of
$D(P_\lambda)=P_{\lambda^*}$ proves injectivity.

(b) \emph{From horizontal factors to fusion factors.}
Let $\mu$ first be any integral dominant weight. Choose a word
$Y'$ in $V,V^*$ whose restriction to $\g_0$ contains a simple
summand of $\Res L(\mu)$. Such a word exists by Step~5 of the
proof of \cref{thm:dk}. Projecting onto this
summand and including it in $\Res L(\mu)$ gives a nonzero map.
Its adjoint $\Ind_{\g_0}^\g\Res Y'\to L(\mu)$ is surjective by
simplicity. Since $\Lambda^m V=K(\varepsilon_1+\cdots+\varepsilon_m)$,
the ordinary tensor identity and \eqref{eq:P} give
\[
 \Ind_{\g_0}^\g\Res Y'\cong
 \Lambda^m V\otimes(\Lambda^m V)^*\otimes Y'.
\]
The alternating projector for the super flips is defined over
$\C$, so this is a summand of a word $Y$.

Apply \cref{prop:weyl-filtration} successively to the corresponding
fusion product $Y_\kappa$. Tensoring by each letter is exact, so
the filtrations of the successive quotients refine to a filtration
of $Y_\kappa$. Its layers are $V_\kappa(M_i)$ with
$\sum_i\operatorname{ch}M_i=\operatorname{ch}Y$. Thus
$L(\mu)$ occurs in some $M_i$. Exact induction gives
$V_\kappa(L(\mu))$ as a subquotient of $Y_\kappa$.
For $\mu=\lambda$ projectivity and injectivity from part~(a)
split off this subquotient.
Finally $Y_\kappa$ has a dual by \cref{thm:rational-dual}, and so
does each direct summand.
\end{proof}

\begin{example}\label{ex:steinberg-adjoint}
Let $\g=\gl(2|1)$.
For $\lambda=\varepsilon_1-\delta$, the highest weight of
$\slL(2|1)$, the pairings of $\lambda+\rho$ with $\varepsilon_1-\varepsilon_2$,
$\varepsilon_1-\delta$ and $\varepsilon_2-\delta$ are $2$, $1$ and $-1$. At $\kappa=-2$ the weight is Steinberg.
In the splitting from \cref{thm:rational-dual}
\[
\X\boxtimes \X^\vee\cong V_\kappa(\C)\oplus V_\kappa(\slL(2|1))
\]
the second summand is projective.
For $\ell\ge2$ the first integral Steinberg weight occurring in
the pure tensor powers, ordered by degree, is
$\ell\varepsilon_1+\varepsilon_2$.
Indeed, the first two row lengths must differ by $\ell-1$.
If the second is zero there are no further rows, so
$\lambda_\delta=0$ and the odd pairing $y(\lambda)$ vanishes. The first possible partition is therefore
$(\ell,1)$, which does occur by classical super Schur--Weyl duality.
Its induction splits off $\X^{\boxtimes(\ell+1)}$ by the same
filtration argument.
\end{example}

\subsection{Enough projective objects}
For a horizontal word $Y$ as in \cref{sec:models} write
$Y_\kappa$ for the corresponding \emph{fusion word} in $\X$
and $\X^\vee$. Throughout the comparison $Y$ with a level or
quantum parameter denotes a variable word. We write
$V_\kappa(V^*)$ explicitly for the induction of the dual.
Words have duals.
If $P$ is projective and $Y_\kappa$ is a word, then $P\boxtimes Y_\kappa$ is projective, because $\Hom(P\boxtimes Y_\kappa,Z)=\Hom(P,Z\boxtimes Y_\kappa^\vee)$ is exact in $Z$.

\begin{theorem}[Generation of affine projectives]\label{thm:enough}
Let $\kappa=-\ell/b$ in lowest terms with $b>0$ and $\ell\ge2$.
Then $\KL_\kappa(\gl(m|1))$ has enough projective objects.
Every projective object is a direct summand of a finite sum of products
$P_\lambda\boxtimes Y_\kappa$, where $P_\lambda$ is any fixed
\emph{integral} Steinberg object and the $Y_\kappa$ are words.
Every projective object has a dual and is injective.
In particular every indecomposable projective object is a direct summand of a word.
\end{theorem}

\begin{proof}
By \cref{prop:growth,lem:vacuum-simple} this is a rigid
finite-length category with simple unit. The words are closed
under tensor products and duals by \cref{thm:rational-dual}.
The proof of \cref{thm:steinberg}\textup{(b)} exhibited
$V_\kappa(L(\mu))$ as a subquotient of a word for every integral
dominant $\mu$. Thus its simple quotient $L_\kappa(\mu)$ is a
composition factor of a word. We may apply \cref{lem:oneproj}
with the simple projective summand $P_\lambda$. Finally,
Krull--Schmidt in the finite-length category puts an indecomposable
summand of a finite sum of words in one of the words.
\end{proof}

\section{An additional strand and the equivalence}\label{sec:strand}

We keep $\g=\gl(m|1)$, $m\ge2$, and fix $\kappa_0=-\ell/b$ in lowest terms with $b>0$ and $\ell\ge2$.
We write $h=1/\kappa$, $h_0=1/\kappa_0$, $q=e^{\pi ih}$, and $q_0=e^{\pi ih_0}$, so that $q_0^2$ has order $\ell$.
We specialize the even divided powers of \cref{sec:models} in
the integral form of \cref{sec:integral}.
We use the distinguished simple roots.
Finkelberg, Travkin, Wan, and Yang \cite[Theorem~B]{FTWY26}
construct isomorphisms between their integral forms for different
choices of simple roots. For an isotropic odd reflection the coproducts
correspond up to an explicit twist
\cite[Proposition~3.12 and Corollary~3.13]{FTWY26}. Compatibility
with our Cartan part, grading, braiding and twist would require
further verification. See also \cite[Introduction]{Popkovich26}.

An object of the category $\cF_{q_0}$ is a finite-dimensional $U_{q_0}(\g)$-module $M=\bigoplus_{\mu\in\Z^{m+1}}M_\mu$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An element of $U_{q_0}(\g)$ of degree $\alpha$ for the grading by the root lattice maps $M_\mu$ to $M_{\mu+\alpha}$, and the parity of $M_\mu$ is $\mu_\delta$ modulo $2$.
\item For $j\in\{1,\dots,m,\delta\}$ the element $q^{E_{jj}}$ acts on $M_\mu$ by $q_0^{\mu_j}$.
\item For $1\le i<m$ and $n\ge0$ Lusztig's element $\genfrac[]{0pt}{1}{K_i;0}{n}$ with $K_i=q^{E_{ii}-E_{i+1,i+1}}$ acts on $M_\mu$ by the Gaussian binomial coefficient $\genfrac[]{0pt}{1}{\mu_i-\mu_{i+1}}{n}$ at $q_0$.
\end{enumerate}
Here and below the binomials are specialized from
\[
 \genfrac[]{0pt}{1}{K_i;c}{n}
     =\prod_{s=1}^n
       \frac{K_iq^{c+1-s}-K_i^{-1}q^{s-1-c}}{q^s-q^{-s}},
 \qquad
 \genfrac[]{0pt}{1}{d}{n}
     =\prod_{s=1}^n\frac{[d+1-s]}{[s]}\qquad(c,d\in\Z).
\]
Substituting $K_i=q^d$ gives the scalar binomial with upper
entry $d+c$. The scalar is a Laurent polynomial by the quantum
binomial identity for a nonnegative upper entry and by
$\genfrac[]{0pt}{1}{d}{n}=(-1)^n
\genfrac[]{0pt}{1}{n-1-d}{n}$ for $d<0$. The integral lift of
the operator is given below.

The grading is part of the data. At a root of unity, (ii) and
(iii) alone do not determine it. For example, shifting the last
coordinate by $2\ell$ preserves both conditions and the parity.
Morphisms preserve the grading.

With the braiding and twist of \cref{prop:ribbon}, our goal is
the case $\ell\ge2$ of \cref{thm:A} at the chosen point.

\begin{theorem}[Correspondence at orders at least two]\label{thm:rational-kl}
There is an equivalence of braided tensor categories with twist
\[
\KL_{\kappa_0}(\gl(m|1))\ \simeq\ \cF_{q_0}
\]
that maps $\X=V_{\kappa_0}(V)$ to $V_{q_0}$.
In particular every object of $\KL_{\kappa_0}(\gl(m|1))$ has a dual, and $\boxtimes$ is exact.
\end{theorem}

Let $\cO$ be the discrete valuation ring of holomorphic germs at
$\kappa_0$, $\varpi=\kappa-\kappa_0$ and $\cM=\operatorname{Frac}\cO$.
A lattice is a finite free $\cO$-module of full rank in a
finite-dimensional $\cM$-space. In \cref{tab:lattices}, $Y,Y'$
stand for mixed words. The second row adds the Kac module $K_x$ of highest weight
$x\delta$, $x\in i\R_{>0}$, on the left (\cref{sec:quantum-strand}).
On the affine side the products are fusion products of the inductions.
The two affine lattices consist of germs at $\kappa_0$ of holomorphic
families of KZ solutions, with $h=1/\kappa$ as local coordinate.
At nearby real irrational levels, bending the output letters
identifies the solution spaces with the two morphism spaces in the
table. For ordinary words, reduction of $\mathcal L^{\mathrm{aff}}$
modulo $\varpi$ gives all fusion morphisms at $\kappa_0$
(\cref{sec:affine-strand}).
\begin{table}[htbp]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & quantum side (\cref{sec:lattices}) & affine side (\cref{sec:affine-strand})\\
\midrule
morphisms $Y\to Y'$ & $\mathcal L^q(Y,Y')$ & $\mathcal L^{\mathrm{aff}}(Y,Y')$\\
morphisms $K_x\otimes Y\to K_x\otimes Y'$ & $\mathcal B^q(Y,Y')$ & $\mathcal B^{\mathrm{aff}}(Y,Y')$\\
\bottomrule
\end{tabular}
\caption{Morphism lattices with and without the additional strand.}
\label{tab:lattices}
\end{table}

Each row is identified over $\cM$ by \cref{lem:generic}.
Over $\cO$, annular tangles, in which the letters may wind around the
strand $K_x$ (\cref{sec:lattices}), span the lower left lattice. The
same diagrams give elements of the lower right lattice. Removing the
strand gives
$\mathcal L^q\subseteq\mathcal L^{\rm aff}$ (\cref{lem:inclusion}).
The difficulty is to prove that this inclusion stays injective after
reduction modulo $\varpi$.
\Cref{lem:lifting} supplies all maps from a simple projective
tensored with a word. This suffices for \cref{lem:detect},
and equality of ranks then gives equality of lattices.
\subsection{The integral form and the braiding}\label{sec:integral}
The constructions of this subsection use only that $m\ge1$ and that $\kappa_0$ is a nonzero real number with $q_0^2\ne1$.

\subsubsection*{An integral PBW basis}
The auxiliary strand has a nonintegral last coordinate. We specify
the Cartan generators of the form before specializing, since
binomial coefficients for that coordinate can have poles.
Let $E_i,F_i$, $1\le i<m$, and $e_m,f_m$ be the Chevalley generators of the quantum supergroup over $\cM$, and for $i=m-1,\dots,1$ let
\[
e_i=E_ie_{i+1}-q^{-1}e_{i+1}E_i,\qquad f_i=f_{i+1}F_i-q\,F_if_{i+1}.
\]
In the even part take the $\cO$-algebra $U_\cO(\g_0)$ generated
by $E_i^{(n)},F_i^{(n)}$ for $i<m$ and by $q^{\pm E_{jj}}$ for
$j=1,\ldots,m,\delta$. It contains Lusztig's form for $\slL_m$.
In particular one can lift the toral binomials using these
generators alone. For clarity, the rank-one commutation formula
is
\[
 E_i^{(n)}F_i^{(n)}
   =\sum_{t=0}^n F_i^{(n-t)}
        \genfrac[]{0pt}{1}{K_i;2t-2n}{t}\,E_i^{(n-t)} .
\]
It follows at generic $q$ by commuting one $E_i$ at a time past
the $F_i$'s. The term $t=n$ is $\genfrac[]{0pt}{1}{K_i;0}{n}$.
Every other term involves a binomial of smaller order, and
\[
 \genfrac[]{0pt}{1}{K_i;c}{t}
 =\sum_{j=0}^t q^{c(t-j)}K_i^{-j}
       \genfrac[]{0pt}{1}{c}{j}\genfrac[]{0pt}{1}{K_i;0}{t-j}.
\]
Indeed, substituting $K_i=q^d$ gives the quantum Vandermonde
identity, and infinitely many such substitutions determine the
Laurent polynomial in $K_i$. Induction on $n$ now gives the
asserted lift without division by a vanishing scalar.

The diagonal lattice is the direct sum of the span of the
$E_{ii}-E_{i+1,i+1}$ for $i<m$ and
$\Z E_{mm}+\Z E_{\delta\delta}$. The monomials
$q^{aE_{mm}+bE_{\delta\delta}}$ for $a,b\in\Z$ normalize
Lusztig's form. By this decomposition and the generic PBW basis
they give a free basis over that form. In particular
$U_\cO(\g_0)$ is free over $\cO$. We omit the binomial coefficients
of $q^{E_{\delta\delta}}$. For example, at weight $x\delta$
the denominator of the coefficient of order $\ell$ vanishes and
none of the numerator factors do.

Adjoin $e_m,f_m$ to obtain $U_\cO(\g)$. To put an arbitrary
product in order we need to move the even divided powers through
the odd root vectors. For $1\le i<m$ and $n\ge1$, the Chevalley
relations and induction on $n$ give
\begin{gather*}
E_i^{(n)}e_{i+1}=q^{-n}e_{i+1}E_i^{(n)}+e_iE_i^{(n-1)},\qquad E_i^{(n)}e_i=q^ne_iE_i^{(n)},\\
F_i^{(n)}e_i=e_iF_i^{(n)}+q^{1-n}e_{i+1}K_i^{-1}F_i^{(n-1)},\\
f_{i+1}F_i^{(n)}=q^nF_i^{(n)}f_{i+1}+F_i^{(n-1)}f_i,\qquad f_iF_i^{(n)}=q^{-n}F_i^{(n)}f_i,\\
E_i^{(n)}f_i=f_iE_i^{(n)}-q^{2-n}f_{i+1}K_iE_i^{(n-1)},
\end{gather*}
and in all other cases $E_i^{(n)}$ and $F_i^{(n)}$ commute with $e_j$ and $f_j$.
Moreover $e_j^2=f_j^2=0$, and $e_ie_j=-q^{-1}e_je_i$, $f_if_j=-q^{-1}f_jf_i$ for $i<j$.
Finally $[e_m,f_j]_+=e_mf_j+f_je_m$ is in $U_\cO(\g_0)$ for all $j$.
For $j=m$ it is $(K-K^{-1})/(q-q^{-1})$ with $K=q^{E_{mm}+E_{\delta\delta}}$, and $q-q^{-1}$ is invertible in $\cO$, since $q_0^2\ne1$.
For $j<m$ it is $[e_m,f_{j+1}]_+F_j-q\,F_j[e_m,f_{j+1}]_+$, because $e_m$ commutes with $F_j$.
Consequently the $\cO$-span of ordered products
\[
      f_{i_1}\cdots f_{i_a}\,u\,e_{j_1}\cdots e_{j_c},
      \qquad i_1<\cdots<i_a,\quad j_1<\cdots<j_c,
\]
with $u$ in a basis of $U_\cO(\g_0)$, contains $1$ and is stable
under left multiplication by every generator. Move the even
generators through the negative odd factors using
the displayed relations. For $f_m$ use odd reordering. For
$e_m$ first use the anticommutators to move it past all $f_j$.
The resulting even terms are covered by the first case, and
the remaining positive odd vector moves through $u$ by the
same relations read in the other direction. The leading coefficients in the commutations with
divided powers are powers of $q$, hence units. This proves spanning. Independence follows from PBW over
$\cM$. In particular, after reduction the algebra is free as a
right module over the parabolic generated by the even algebra
and the $e_i$, with basis the negative odd monomials. This gives
exactness of Kac induction.

For forms containing all Cartan binomials compare
\cite[Section~3.10]{ElTurkeyKujawa13} and
\cite[preprint (2.4.3)]{DuLinZhou20}. For the tensor product decomposition
at odd order $\operatorname{ord}(q)\ge3$ see
\cite[version~7, Theorem~12.2]{ZhangC12}.
Angiono and Vay \cite{AngionoVay26} treat divided powers for more general quantum
supergroups. Finkelberg, Travkin, Wan, and Yang \cite{FTWY26}
allow all choices of simple roots. For $\gl(m|n)$ compare their
odd root normalization \cite[Section~1.5]{FTWY26} with
\cref{rem:target}.

For a simple root $\alpha$ put $K=q^{(\alpha,\cdot)}$ and use
\[
 \Delta(E)=E\otimes K+1\otimes E,\qquad
 \Delta(F)=F\otimes1+K^{-1}\otimes F .
\]
For an even simple root the quantum binomial identity gives
\[
 \begin{aligned}
 \Delta(E^{(n)})&=\sum_{a+b=n}q^{-ab}
          E^{(a)}\otimes K^a E^{(b)},\\
 \Delta(F^{(n)})&=\sum_{a+b=n}q^{ab}
          F^{(a)}K^{-b}\otimes F^{(b)} .
 \end{aligned}
\]
The antipode sends $E$ to $-EK^{-1}$ and $F$ to $-KF$,
so on divided powers it introduces only toral factors, signs
and powers of $q$. Thus $U_\cO(\g)$ is a Hopf superalgebra and
we can form $U_{q_0}(\g)=U_\cO(\g)/\varpi U_\cO(\g)$.
Since $q_0^2\ne1$, the element $q-q^{-1}$ is a unit. If $q_0^2$
has infinite order, then $[a]$ and $[a]!$ are units for every $a>0$.
Otherwise let $\ell$ be its order. By
$[a]=\sin(\pi ah)/\sin(\pi h)$ and $dh/d\kappa=-\kappa^{-2}\ne0$,
the zeros of $[a]$ at $h_0$ occur precisely for $\ell\mid a$
and are simple. Thus $[a]!$ vanishes to order $\lfloor a/\ell\rfloor$ at $h_0$.

\subsubsection*{The braiding and the Cartan convention}
For the element $x$ of \cref{sec:sectors} we need only
$x\notin\R$. We allow all weights $\lambda=ax\delta+\mu$, with $a\in\Z$
and $\mu\in\Z^{m+1}$. Conditions (i)--(iii) above refer to the full weight
$\lambda$, with $q^x=e^{\pi ihx}$, and the parity is now $\mu_\delta\bmod2$.
We call these finite-dimensional graded modules \emph{weight
modules}, for both the generic and the specialized algebra.

We write the universal $R$-matrix explicitly. Let the index $m+1$ stand for $\delta$. Put $E_{i,i+1}=E_i$, $F_{i,i+1}=F_i$ for $i<m$, $E_{m,m+1}=e_m$, $F_{m,m+1}=f_m$, and for $j>i+1$
\[
E_{ij}=E_iE_{i+1,j}-q^{-1}E_{i+1,j}E_i,\qquad F_{ij}=F_{i+1,j}F_i-q\,F_iF_{i+1,j}.
\]
In particular $E_{i,m+1}=e_i$ and $F_{i,m+1}=f_i$. For the
root $\beta$ of $E_{ij}$ let $K_{ij}=q^{(\beta,\cdot)}$.
Our normalization gives
$[E_{ij},F_{ij}]=(K_{ij}-K_{ij}^{-1})/(q-q^{-1})$,
an anticommutator for $j=m+1$. We check the odd case explicitly
in \cref{sec:quantum-strand}.

For $i+1<j\le m$, the pairs $E_i,E_{i+1,j}$ and
$F_i,F_{i+1,j}$ satisfy the rank-two relations of the positive
and negative parts of $\slL_3$, respectively. In these conventions the divided powers have
the following form (compare \cite[Chapter~37]{Lusztig93}).
\begin{align*}
 E_{ij}^{(n)}
   &=\sum_{k=0}^n(-1)^kq^{-k}E_i^{(n-k)}E_{i+1,j}^{(n)}E_i^{(k)},\\
 F_{ij}^{(n)}
   &=\sum_{k=0}^n(-1)^kq^{k}F_i^{(k)}F_{i+1,j}^{(n)}F_i^{(n-k)} .
\end{align*}
To check the coefficients at generic $q$, put $A=E_i$,
$B=E_{i+1,j}$ and $C=AB-q^{-1}BA$. The Serre relations say
$AC=qCA$ and $CB=qBC$. Moving $A$ across $B^s$ gives
$AB^s=q^{-s}B^s A+[s]B^{s-1}C$ by induction.
Thus for $D_t(X)=AX-q^tXA$,
\[
   D_{2r-n}(B^{n-r}C^r)=[n-r]B^{n-r-1}C^{r+1}
   \qquad(0\le r<n).
\]
Applying these operators in order to $B^n$ yields $[n]!\,C^n$.
On the other hand, left and right multiplication by $A$ commute.
In the expansion the coefficient of $A^{n-k}B^nA^k$ is the
coefficient of $z^k$ in $\prod_{r=0}^{n-1}(1-q^{2r-n}z)$,
namely $(-q^{-1})^k[n]!/([k]![n-k]!)$ by the quantum binomial
identity. Divide by $[n]!^2$ to obtain the first formula.
Replacing $E$ by $F$, reversing products and inverting $q$ gives
the second. Induction on $j-i$ puts all these elements in
$U_\cO(\g_0)$.
In our coproduct convention the universal $R$-matrix is
\begin{equation}\label{eq:R}
\begin{gathered}
R=q^{(\cdot,\cdot)}\prod_{1\le i<j\le m+1}R_{ij},\qquad R_{i,m+1}=1-(q-q^{-1})\,e_i\otimes f_i,\\
R_{ij}=\sum_{n\ge0}q^{n(n-1)/2}(q-q^{-1})^n[n]!\;E_{ij}^{(n)}\otimes F_{ij}^{(n)}\quad(j\le m),
\end{gathered}
\end{equation}
where the pairs $(i,j)$ increase in lexicographic order from left
to right. Write $\mathsf D=q^{(\cdot,\cdot)}$ for the diagonal operator
with value $q^{(\mu,\nu)}$ on a pair of weights. Products use
$(a\otimes b)(u\otimes v)=(-1)^{|b||u|}au\otimes bv$.

For $m\ge2$, to compare \eqref{eq:R} with \cite{KhoroshkinTolstoy91}, use
\cite[(2.12)--(2.13), (3.1) and Theorem~4.1]{KhoroshkinTolstoy94}.
There $q$ is the parameter of the algebra, while a second parameter $q'$,
equal to $q$ or $q^{-1}$, selects the coproduct and the antipode. Their
Theorem~4.1 uses $q'=q^{-1}$, which is our choice too, and the algebra
does not change. Their coproduct and $R$-matrix, with the Cartan pairing extended to the full weight
lattice of $\gl(m|1)$, are
\[
 \Delta_0(E)=E\otimes1+K^{-1}\otimes E,\qquad
 \Delta_0(F)=F\otimes K+1\otimes F,\qquad R_0=\Theta \mathsf D .
\]
Bilinearity makes $\mathsf D$ a symmetric Cartan cocycle. Explicitly,
$q^{(\mu,\nu)}q^{(\mu+\nu,\eta)}
=q^{(\nu,\eta)}q^{(\mu,\nu+\eta)}$, which ensures that
conjugating $\Delta_0$ by $\mathsf D$ preserves coassociativity.
Conjugation takes $E\otimes1$ to $E\otimes K$ and
$K^{-1}\otimes E$ to $1\otimes E$. Likewise it gives our
coproduct on $F$. The corresponding change of the braiding
replaces $R_0$ by $\mathsf D_{21}R_0\mathsf D^{-1}=\mathsf D\Theta$.
The lexicographic order places a sum of two roots between its
summands. Their root-vector recursion for this order gives the
one above. Put $(n)_p=(p^n-1)/(p-1)$. For an even root the factorial in their
$q$-exponential is $(n)_{q^{-2}}!=q^{-n(n-1)/2}[n]!$. Converting both powers to
divided powers leaves $[n]!$ in the numerator. For an odd root
the exponential stops at degree one and the coefficient has
the minus sign in \eqref{eq:R}.
\par
For $m=1$ we verify the formula directly.
Write $e=e_1$, $f=f_1$, $K=q^{E_{11}+E_{\delta\delta}}$ and
$\mathsf U=-(q-q^{-1})e\otimes f$. Then $K$ is central, $\mathsf U^2=0$ and
$R=\mathsf D(1+\mathsf U)$. The odd relation gives
\[
 [\mathsf U,\Delta(e)]=-e\otimes(K-K^{-1}),\qquad
 [\mathsf U,\Delta(f)]=(K-K^{-1})\otimes f .
\]
The next commutators vanish. Conjugation by $1+\mathsf U$ and then
by $\mathsf D$ therefore gives the opposite coproduct. For the two
hexagons, conjugating $\mathsf U_{13}$ by $\mathsf D_{23}^{-1}$ inserts $K$
in the middle position, and conjugating it by $\mathsf D_{12}^{-1}$
inserts $K^{-1}$. Adding $\mathsf U_{23}$ and $\mathsf U_{12}$, respectively,
gives $(\Delta\otimes1)\mathsf U$ and $(1\otimes\Delta)\mathsf U$.
The cross products vanish by $f^2=e^2=0$, and $\mathsf D$ is
multiplicative in each weight.
\par
For example, only $R_{ij}$ contributes to the coefficient of
$v_i\otimes v_j$ in $R(v_j\otimes v_i)$ for $i<j$. When $j=m+1$
the super tensor sign cancels the odd minus sign. Thus the
braiding $P R$, with $P$ the super flip, has the Hecke
normalization of \cref{sec:braid-results}.
\par
Here and below a highest weight vector at the specialized parameter
is a nonzero weight vector killed by every positive simple generator
and every positive-order divided power of an even raising generator.
In particular, annihilation by $E_i$ alone need not imply
annihilation by $E_i^{(\ell)}$ at finite order $\ell$.
\begin{proposition}[Specialization of the braiding and twist]\label{prop:ribbon}
\begin{enumerate}
\item Over $\cM$ write
\[
                   R=q^{(\cdot,\cdot)}\sum_\nu\Theta_\nu .
\]
The index $\nu$ runs through sums of positive roots, including zero.
The degree of $\Theta_\nu$ in the root lattice grading is $(\nu,-\nu)$.
Every $\Theta_\nu$ is a finite sum in $U_\cO(\g)\otimes U_\cO(\g)$.
\item With the reductions of the $\Theta_\nu$ modulo $\varpi$, $R$ defines a braiding on the category of the weight modules of $U_{q_0}(\g)$.
\item This category has a natural automorphism $\theta$ of the identity functor with $\theta_{M\otimes M'}=c_{M',M}c_{M,M'}(\theta_M\otimes\theta_{M'})$, which is $q_0^{(\mu,\mu+2\rho)}$ on a module generated by a highest weight vector of weight $\mu$.
\item If $Y$ is a tensor product of copies of $V_{q_0}$ and $V_{q_0}^*$, then $\theta_{Y^*}=\theta_Y^*$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In \eqref{eq:R} each fixed root degree receives only finitely
many contributions. Their coefficients in the integral PBW basis
are regular. In particular the vanishing of $[n]!$ at $q_0$
for $n\ge\ell$ causes no division.

(b) A specialized module need not lift to a family. We therefore
verify the identities in the integral form before evaluating on
modules. The three equations are
\[
 R\Delta(u)=\Delta^{\mathrm{op}}(u)R,\qquad
 (\Delta\otimes1)R=R_{13}R_{23},\qquad
 (1\otimes\Delta)R=R_{13}R_{12}
\]
for the generators $u$. Move all Cartan factors to the left.
If $a\otimes b$ has the degree $(\alpha,\beta)$, then on the product of the spaces of weights $\mu$ and $\mu'$
\[
q^{(\mu+\alpha,\,\mu'+\beta)}=q^{(\mu,\mu')}\,q^{(\alpha,\mu')}\,q^{(\mu,\beta)}\,q^{(\alpha,\beta)},
\]
so this only introduces factors $q^{(\alpha,\cdot)}$ and $q^{(\cdot,\beta)}$, which are products of the elements $q^{\pm E_{jj}}$ and $q^{\pm E_{\delta\delta}}$ of $U_\cO(\g_0)$, and powers of $q$.
After cancellation of the common diagonal factors, each fixed
multidegree in the two or three tensor factors gives an identity
of finite sums of products of the $\Theta_\nu$ and their
coproducts. Compare \cite[Chapter~4]{Lusztig93}.
The generic identities hold over $\cM$ by substituting the
nonconstant germ $e^{\pi ih}$ for an indeterminate. Freeness
embeds the tensor powers over $\cO$ into those over $\cM$,
so the identities already hold over $\cO$ and survive reduction.
On a finite weight support only finitely many terms act.
Moreover $\sum_{\nu\ne0}\Theta_\nu$ is nilpotent there, since it
strictly raises the first weight. Thus $\sum_\nu\Theta_\nu$ is
invertible and the reduced $R$ gives the braiding.

(c) Dual modules use the antipode and the opposite weights.
Let $\iota_M\colon M\to M^{**}$ be the canonical map of
super vector spaces, given on homogeneous elements by
$\iota_M(v)(f)=(-1)^{|v||f|}f(v)$. Define $u_M$ by the composite
with coevaluation on the right and evaluation on the left,
\[
M\to M\otimes M^*\otimes M^{**}\xrightarrow{\ c_{M,M^*}\otimes\id\ }M^*\otimes M\otimes M^{**}\to M^{**}.
\]
This is the Drinfeld isomorphism. As in every braided category with
duals, it satisfies
$u_{M\otimes M'}=(u_M\otimes u_{M'})(c_{M',M}c_{M,M'})^{-1}$.
The weight $2\rho=\sum_i(m-2i)\varepsilon_i+m\delta$ is
integral, and $(2\rho,\alpha)=(\alpha,\alpha)$ for every simple
root $\alpha$. By the antipode formulas, $S^2$ therefore acts
by conjugation by $K_{2\rho}=q^{(2\rho,\cdot)}$, first on simple
generators, then on divided powers by specialization. Under
$\iota_M$ the double dual action is the action through $S^2$.
It follows that $\iota_M K_{2\rho}$ is a module isomorphism,
compatible with tensor products since $K_{2\rho}$ is group-like.
Thus $\theta_M=u_M^{-1}\iota_M K_{2\rho}$ has the required
tensor identity. On a highest vector $v_\mu$ the positive-degree
terms of \eqref{eq:R} vanish. The diagonal factor pairs $\mu$
with $-\mu$, giving
\[
 u_M(v_\mu)=q_0^{-(\mu,\mu)}\iota_M(v_\mu),\qquad
 \theta_M(v_\mu)=q_0^{(\mu,\mu+2\rho)}v_\mu .
\]

(d) The highest weights of $V$ and $V^*$ are $\varepsilon_1$ and $-\delta$, and both twists are the scalar $q_0^{m-1}$.
Taking duals reverses the order of factors and takes a crossing
to the corresponding crossing of duals. Thus the balancing
identity in (c) propagates the equality to every word.
\end{proof}

On weights in $x\delta+\Z^{m+1}$ the twist contains the factor
$q^{-x^2}=e^{-\pi ihx^2}$. This factor cancels in the double braiding
of the auxiliary strand with an integral word.
In the argument with an auxiliary strand, compatibility of the
twist with duality is needed only for the integral words in part~(d). The argument after
\cref{lem:qsimples} extends $\theta_{M^*}=\theta_M^*$ to every
$M\in\cF_{q_0}$, so the balancing twist is compatible with duality on $\cF_{q_0}$.

\subsection{The additional strand on the quantum side}\label{sec:quantum-strand}
Let $\cF^x$ be the category of finite-dimensional horizontal
modules with diagonal Cartan and weights in $x\delta+\Z^{m+1}$,
with the parity convention of \cref{sec:sectors}. Denote the
corresponding quantum sector by $\cF^x_q$, also at $q=q_0$.
For $\chi=x\delta$ put $K_x=K(\chi)$. Its quantum analogue
$K_{x,q}$ is induced from the one-dimensional even-algebra module
$\C_\chi$ with all positive odd root vectors acting by zero.
Both have dimension $2^m$ by PBW. The choice of $x$ has two
uses. First, for every weight $\mu$ of this sector
and odd positive root $\beta$ we have
\[
 (\mu+\rho,\beta)\in x+\Z,\qquad
 q^{2(\mu+\rho,\beta)}\ne1\quad(\kappa\in\R\setminus\{0\}).
\]
Thus all these weights are typical on the classical side and the
corresponding quantum integers are nonzero when $q^2\ne1$.
Second, $|q^{2x}|\ne1$ will separate the two parts of $V_q$.

\subsubsection*{Kac induction in one sector}
Write $U_q(\g_{\pm1})$ for the two $2^m$-dimensional algebras
generated by the odd root vectors of the indicated sign. Put
\[
 e_{\mathrm{top}}=e_m\cdots e_1,\qquad
 f_{\mathrm{top}}=f_1\cdots f_m,\qquad
 \Xi=e_{\mathrm{top}}f_{\mathrm{top}}.
\]
Each $e_i$ kills $e_{\mathrm{top}}$ on the left. The even simple
root vectors commute with both top products. Indeed, the
straightening terms that change an index have a repeated odd
factor and the remaining powers of $q$ cancel. The same holds for
their divided powers, first generically, then by specialization.
The top products have opposite weights $\pm 2\rho_1$, so $\Xi$
commutes with all of $U_q(\g_0)$.

We compute its scalar in this ordering to keep track of the
specialization. Compare \cite[Theorem~6.2]{ZhangC14} and \cite{Zhang93}.
For the quantum superalgebra without divided powers see also
\cite[journal Theorem~6.4 and Corollary~6.5]{HolmesZhang20}.
Here the even divided powers are included.
Write $D_i=q^{E_{ii}+E_{\delta\delta}}$ and
$\langle D\rangle=(D-D^{-1})/(q-q^{-1})$.
We claim that $\{e_i,f_i\}=\langle D_i\rangle$, where braces
denote the anticommutator. This is the defining relation for
$i=m$. At the induction step put $D=D_{i+1}$ and $U=K_i$, so
$D_i=DU$. Use $DE_i=q^{-1}E_iD$, $DF_i=qF_iD$ and
$F_i e_i-e_i F_i=e_{i+1}U^{-1}$. Expanding first $e_i$ and then
$f_i$ gives
\[
 \begin{aligned}
 \{e_i,f_{i+1}\}
   &=E_i\langle D\rangle-q^{-1}\langle D\rangle E_i=D E_i,\\
 \{e_i,f_i\}
   &=D E_i F_i-qF_i D E_i
       + f_{i+1}e_{i+1}U^{-1}+q e_{i+1}U^{-1}f_{i+1}\\
   &=D\langle U\rangle+\langle D\rangle U^{-1}=\langle D_i\rangle .
 \end{aligned}
\]
For a highest vector $v$ of weight $\mu$ we have
$e_i f_{i+1}\cdots f_m v=0$. Indeed, the weight of this vector would have
sum of the first $i$ coordinates greater by one than that of
$\mu$, whereas subtracting positive roots can only decrease or
preserve this sum.
The vector $f_{i+1}\cdots f_m v$ has its last coordinate increased
by $m-i$ and its $i$th coordinate unchanged. Moving $e_i$ past
$f_i$ in succession now gives
\[
 \Xi v=\prod_{i=1}^m[\mu_i+\mu_\delta+m-i]\,v
      =\prod_{i=1}^m[(\mu+\rho,\varepsilon_i-\delta)]\,v .
\]
The scalar is the same on the even highest component generated by $v$.
The calculation holds over $\cO$ and after reduction, including $\ell=2$.

\begin{lemma}[Kac induction and morphisms]\label{lem:quantum-typical}
Let $q=e^{\pi i/\kappa}$ with real $\kappa\ne0$ and $q^2\ne1$.
For a finite-dimensional even-algebra weight module $M_0$ write
$K_q(M_0)=U_q(\g)\otimes_{U_q(\p_+)}M_0$, where
$U_q(\p_+)$ is generated by $U_q(\g_0)$ and the $e_i$, and all
$e_i$ kill $M_0$. Projectivity is taken in the respective categories
of weight modules. All homomorphisms preserve the full weight grading.
\begin{enumerate}
\item Suppose $\Xi$ acts invertibly on the copy of $M_0$ in $K_q(M_0)$.
If $M_0$ is projective for $U_q(\g_0)$, then $K_q(M_0)$ is projective for $U_q(\g)$.
If $M_0$ is simple, then $K_q(M_0)$ is simple.
\item If $K_q(M_0)$ and $K_q(M'_0)$ both belong to $\cF^x_q$, then
the map $\Hom_{U_q(\g_0)}(M_0,M_0')\to
\Hom_{\cF^x_q}(K_q(M_0),K_q(M_0'))$ is bijective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Z\to Z'$ be surjective and $g\colon K_q(M_0)\to Z'$.
Since $M_0$ is projective, $g|_{M_0}$ lifts to a $U_q(\g_0)$-map $\tilde g\colon M_0\to Z$.
The composite
\[
       M_0\xrightarrow{\ (\Xi|_{M_0})^{-1}\ }M_0
           \xrightarrow{\ \tilde g\ } Z \xrightarrow{\ \Xi\ } Z
\]
is still even-equivariant, has image killed by all $e_i$, and
lifts $g|_{M_0}$. It therefore induces a lift of $g$.

If $M_0$ is simple, every nonzero submodule of $K_q(M_0)$ meets
$f_{\mathrm{top}}M_0$ nontrivially. Indeed, PBW makes $K_q(M_0)$
free over $U_q(\g_{-1})$, and multiplying a nonzero vector by
a longest possible nonvanishing monomial in the $f_i$ leaves
a vector killed by all $f_i$. The common kernel is
$f_{\mathrm{top}}M_0$ by the ordered monomial basis.
Applying $e_{\mathrm{top}}$ now gives a nonzero vector of
$M_0$, which generates $K_q(M_0)$.

(b) In the $x$-sector a simple even module $L$ has a highest
vector by finite weight support, and the scalar computed above
is nonzero. Thus $K_q(L)$ is simple. Its common kernel of the
$e_i$ is precisely $L$. Indeed, the last coordinate on $L$ is
constant and increases by one for each $f_i$. A weight vector in
the kernel outside $L$ would therefore have positive $f$-degree.
In PBW order its cyclic module is spanned by the action of even
and negative odd factors alone, so cannot meet $L$.
Conversely, the smallest last coordinate after subtracting $x$
in any simple supermodule of this sector gives an even-algebra
submodule killed by all $e_i$. Choose a simple even submodule
there. Its Kac induction maps onto the supermodule.

The common-kernel functor is left exact and Kac induction is
exact. Applying both to a composition series of $M_0'$ bounds
the dimension of the kernel in $K_q(M_0')$ by $\dim M_0'$.
Since $M_0'$ lies in the kernel there is equality. The desired
map is now bijective by induction adjunction.
\end{proof}

\subsubsection*{Two colors}
On $K_{x,q}\otimes V_q^{\otimes s}$ let $T_i$ braid the $i$th
and $(i+1)$st copies of $V_q$. Let $J_i$ be the double braiding
of the $i$th copy with all the factors to its left, including
$K_{x,q}$. The braid relations give
\[
 J_{i+1}=T_iJ_iT_i,\qquad [J_i,J_j]=0,\qquad
 [T_i,J_j]=0\quad(j\ne i,i+1).
\]
The $J_i$ need not be diagonalizable. We use the simultaneous
generalized eigenspaces, on which every $J_i$ differs from its
eigenvalue by a nilpotent operator.

\begin{proposition}[Centralizer with an auxiliary strand]\label{prop:quantum-strand}
Let $q=e^{\pi i/\kappa}$ with real $\kappa\neq0$, $q^2\ne1$.
For $s\ge1$, the algebra $\End(K_{x,q}\otimes V_q^{\otimes s})$
is generated by $J_1^{\pm1},T_1,\dots,T_{s-1}$. Its dimension
\begin{equation}\label{eq:strand-dim}
\sum_{d=0}^s\binom sd^2\dim\End_{\gl_m}\bigl((\C^m)^{\otimes(s-d)}\bigr)
\end{equation}
is independent of $q$. For $s=0$ the algebra consists of scalars
and the same dimension formula holds.
\end{proposition}

\begin{proof}
\emph{The filtration.}
As a $U_q(\p_+)$-module, $V_q$ has submodule $\C^m_q$ spanned
by the even letters and quotient $\C_\delta$ spanned by the
class of the odd letter. On both factors the $e_i$ act by zero.
Denote the factors by the colors $\varepsilon$ and $\delta$.
For a sequence $c$ of colors let $E_c$ be the corresponding
tensor product of even-algebra modules. Write
$Z_c=K_q(\C_\chi\otimes E_c)$, so $Z_\varnothing=K_{x,q}$.
The tensor identity identifies $Z_c\otimes V_q$ with induction
from $(\C_\chi\otimes E_c)\otimes\Res_{\p_+}V_q$.
Applying exact induction to the two-step filtration gives
\[
 0\longrightarrow Z_{c\varepsilon}
    \longrightarrow Z_c\otimes V_q
    \longrightarrow Z_{c\delta}\longrightarrow0 .
\]
The two end terms have no morphisms in either direction by
\cref{lem:quantum-typical}\textup{(b)}, since their inducing modules
have distinct last coordinates. Thus the composite of the
inclusion, any endomorphism of the middle term and the quotient
map is zero. Every such endomorphism preserves the submodule.

\spc\emph{Splitting one letter at a time.}
Suppose that we have split the first $j-1$ letters into the
$Z_c$ by polynomials in the preceding $J_i$. This is vacuous
when $j=1$. Commutation makes $J_j$ an endomorphism of each
$Z_c\otimes V_q$. To distinguish the submodule from the quotient,
consider $J_1\cdots J_j$. If the extended sequence has $d$ copies
of $\delta$, the simple factors of the corresponding induced
module have highest weights
$\mu=\chi+\nu+d\delta$ with $\sum_i\nu_i=j-d$.
Indeed, apply exact Kac induction to an even composition series
and use \cref{lem:quantum-typical}. The Casimir formula gives
\[
 C(\mu)-C(\chi)-j(m-1)+2dx
    =\sum_i\nu_i(\nu_i+1-2i)-d(d+2m-1)\in2\Z .
\]
Repeated balancing identifies $J_1\cdots J_j$ with the twist
of the first $j$ letters together with $K_{x,q}$ divided by the
individual twists. It acts on each simple factor above by the
scalar $q^{C(\mu)-C(\chi)-j(m-1)}$. Thus all its eigenvalues lie
in $q^{-2dx+2\Z}$. On a simultaneous generalized eigenspace the
eigenvalue of a product is the product of the eigenvalues. Dividing
by that of the preceding product gives
\[
 \begin{array}{c|c|c}
   \text{last color} &\text{possible eigenvalues of }J_j
      &\text{absolute value}\\ \hline
   \varepsilon & q^{2\Z} & 1\\
   \delta      & q^{-2x+2\Z} & |q^{-2x}|
 \end{array}
\]
with the empty preceding product equal to $1$. The absolute
values differ. Factor the minimal polynomial of $J_j$ into
the coprime factors for the two groups of eigenvalues, retaining
their multiplicities. By the Chinese remainder theorem a
polynomial congruent to $1$ modulo the first factor and $0$
modulo the second projects onto the first group. It acts as
the identity on the submodule and as zero on the quotient,
so has image exactly the submodule. The complementary projection
maps onto a copy of the quotient. Multiplying by the preceding
projections gives mutually orthogonal projections $p_c$ summing
to $1$, with images isomorphic to $Z_c$. No separation of
individual eigenvalues of the same color is needed.

For instance, at $j=1$ the two eigenvalues are $1$ and
$q^{-2x-2m}$. The projector onto the first summand is
$(J_1-q^{-2x-2m})/(1-q^{-2x-2m})$. The denominator stays
nonzero even when the two roots of the Hecke polynomial for
$T_i$ coincide.

\spc\emph{Exchanging adjacent colors.}
Suppose $c_i\ne c_{i+1}$, and let $c'$ exchange these two colors.
On the image of $p_c$ the commuting operators $J_i,J_{i+1}$
have spectra of different absolute values. Thus $J_{i+1}-J_i$
is invertible there. Its inverse is polynomial in the restriction
by the minimal polynomial, whose constant term is nonzero. The map
\[
\Bigl(T_i-\frac{(q-q^{-1})J_{i+1}}{J_{i+1}-J_i}\Bigr)p_c
\]
interchanges $J_i$ and $J_{i+1}$ and commutes with the remaining
$J_j$. Indeed, put $X=J_i$, $Y=J_{i+1}$, $T=T_i$ and
$\Delta=q-q^{-1}$. Then $Y=TXT$ and $T^{-1}=T-\Delta$ give
$TX=YT-\Delta Y$ and $TY=XT+\Delta Y$. Subtracting
$\Delta Y/(Y-X)$ from $T$ cancels the two error terms.
The map therefore lands in the image of $p_{c'}$. Composing with the
map for $c'$ gives
\[
\frac{(qJ_{i+1}-q^{-1}J_i)(qJ_i-q^{-1}J_{i+1})}{-(J_{i+1}-J_i)^2},
\]
which is invertible, since the eigenvalues of
$J_iJ_{i+1}^{-1}$ have absolute value different from $1$.
Its inverse is again a polynomial on the summand. Applying the
same calculation in reverse shows that the exchange is an
isomorphism whose inverse lies in the generated algebra.

\spc\emph{The endomorphisms for one ordering.}
There are no morphisms between sequences with different numbers
of $\delta$ by \cref{lem:quantum-typical}\textup{(b)}. This uses
the actual weight labels even when the toral eigenvalues coincide.
For a fixed number $d$ of $\delta$ entries we have just identified
all $\binom sd$ summands. Take $a=s-d$ and the ordering
$c=\varepsilon^a\delta^d$. Then
\[
 \End(Z_c)\cong\End_{U_q(\gl_m)}((\C_q^m)^{\otimes a})
\]
by the same lemma. Under this isomorphism the restrictions
$p_cT_i p_c$ for $1\le i<a$ give the ordinary even Hecke action.
Indeed, the all-even initial segment is induced from the submodule
$(\C_q^m)^{\otimes a}$, on which the braidings restrict to the
even ones. Each subsequent quotient adding a $\delta$ is natural
in that prefix. Its identification with the corresponding spectral
summand is through the quotient map, so these braidings descend
unchanged.

Divided-power Schur--Weyl duality in type $A$ gives generation
and constancy of dimension for this even algebra in every degree,
including at roots of unity
\cite[Theorem~3.4(b) and Proposition~2.3]{AST17}. The proof of
Theorem~3.4(b) there credits \cite[Theorem~6.3]{DPS98}.
Including Cartan binomials in the even algebra gives the same
centralizer here. They act by scalars on each weight space, and
the intertwiners under consideration preserve weights. Conversely,
each Hecke operator preserves those weights.
Transporting these endomorphisms by the adjacent exchanges gives
all entries of a $\binom sd$ by $\binom sd$ matrix algebra over
$\End(Z_c)$. Summing over $d$ proves \eqref{eq:strand-dim}.
\end{proof}

\spc\emph{Comparison with other centralizers.}
For $s\ge1$, put $Q=q^{-2x-2m}$. The case $j=1$ of the preceding
proof gives $(J_1-1)(J_1-Q)=0$. For $s\ge2$ the relation $[J_1,J_2]=0$
with $J_2=T_1J_1T_1$ gives $J_1T_1J_1T_1=T_1J_1T_1J_1$. Thus \cref{prop:quantum-strand} gives a surjection
from the Ariki--Koike algebra with Hecke parameter $q^2$ and
cyclotomic parameters $(1,Q)$, sending its generators to $J_1$
and $qT_i$ for $1\le i<s$, respectively. The source has dimension $2^s s!$
by \cite[2.2]{DipperMathas02}. For $s\ge2$ the quotient is proper.
Indeed the summand of \eqref{eq:strand-dim} indexed by $d$ is
at most $\binom sd^2(s-d)!$ by classical Schur--Weyl duality.
Each term of $2^s s!=\sum_d\binom sd^2 d!(s-d)!$ is at least the
corresponding bound, and the term with $d=2$ is strictly larger. The two parameters have distinct
absolute values. Compare the separation results for Ariki--Koike algebras
\cite[Theorem~(4.14)]{DuRui00}, \cite[Theorem~1.1]{DipperMathas02}.
For $\gl(m|n)$, Brundan and Stroppel
\cite[(1.8) and Theorem~3.21]{BrundanStroppel12a} take
$\lambda=(a,\dots,a\mid-b-m,\dots,-b-m)$ with integers $a\le b$.
Their level-two degenerate cyclotomic Hecke algebra surjects onto
$\operatorname{End}_{\gl(m|n)}(K(\lambda)\otimes V^{\otimes d})^{\rm op}$
for every $d\ge0$. Rui and Su \cite[preprint (5.6)--(5.7)]{RuiSu15}
write $\lambda=(a,\dots,a\mid-c,\dots,-c)$, so the preceding weight
has $c=b+m$. Weights of this form are typical exactly when
$a-c\notin\{1-m,\ldots,n-1\}$. For typical $\lambda$ and
$r+t\le\min(m,n)$, the level-two walled Brauer action on
$V^{\otimes r}\otimes K(\lambda)\otimes(V^*)^{\otimes t}$ is faithful
and gives the full centralizer
\cite[journal Theorem~5.12, preprint Theorem~5.16]{RuiSu15}.
For $x\delta$ we have $n=1$, $a=0$ and $c=-x$, and the bound becomes
$r+t\le1$. For braid actions with a
distinguished module see \cite[Proposition~3.5]{OrellanaRam04},
\cite[Proposition~3.6 and Section~4]{LacabanneVaz21} and
\cite[preprint Lemma~2.8, (2.18) and Theorem~4.5]{ILZ21}. For infinitesimal braid actions
and polar Brauer diagrams see \cite[Sections~2.3, 3 and~5.2]{LehrerZhang24}.
\subsection{Lattices of morphisms}\label{sec:lattices}
For words $Y,Y'$ in $V,V^*$ we distinguish the ordinary spaces
$\mathcal L$ from the spaces $\mathcal B$ with the additional
strand. On the quantum side let $Y_\cO$ be the span of the
natural and dual tensor bases, and $K_{x,\cO}$ the span of the
ordered odd PBW basis. The first lattice is stable under the
integral form by the coproduct and antipode formulas. The second
is induced from the free rank-one lattice of weight $\chi$.
Define the weight-preserving Hom spaces
\begin{align*}
 \mathcal L^q(Y,Y')&=\Hom_{U_\cO(\g)}(Y_\cO,Y'_\cO),\\
 \mathcal B^q(Y,Y')&=\Hom_{U_\cO(\g)}
     (K_{x,\cO}\otimes Y_\cO,K_{x,\cO}\otimes Y'_\cO).
\end{align*}
These modules are finite free, being submodules of finite free
modules over the discrete valuation ring $\cO$. They span the
generic Hom spaces, since a single common denominator clears the
entries of any intertwiner over $\cM$.

Take $\cO$-linear combinations of oriented framed tangles.
An \emph{annular tangle} has one extra vertical strand on the
left, colored by $K_x$. The other strands may wind around it.
With the vertical strand left uncolored, these diagrams represent
morphisms of the affine oriented skein category after imposing the
skein relations. For the affine presentation see
\cite[Section~4]{Brundan17} and \cite[Introduction]{BSW20}.
For the identification with the skein category over the annulus
see \cite[journal Proposition~7.6, Corollary~7.7 and the following paragraph]{MousaaidSavage21}.

Let $\mathcal G(Y,Y')\subset\mathcal B^q(Y,Y')$ be the $\cO$-module spanned by the annular tangles.
By bending dual letters and permuting the remaining ones we
reduce to $\mathcal B^q(V^{\otimes a},V^{\otimes b})$.
Unequal lengths give zero by total weight. For $a=b$ we obtain
an endomorphism space, and the operations in both directions
preserve the spans of annular tangles.

Reduction modulo $\varpi$ maps $\mathcal B^q/\varpi\mathcal B^q$
injectively to the specialized Hom space. Indeed, a homomorphism
with image in $\varpi$ times the target lattice remains a
homomorphism after division by $\varpi$, by torsion-freeness.
By \cref{prop:quantum-strand} the image of $\mathcal G$ already
fills this Hom space. Indeed, the $T_i$ are ordinary crossings and
$J_1^{\pm1}$ winds one letter around the extra strand. Hence
$\mathcal B^q=\mathcal G+\varpi\mathcal B^q$. Nakayama's lemma
says that a finitely generated $\cO$-module with zero reduction is
zero. Applying it to $\mathcal B^q/\mathcal G$ gives
\begin{equation}\label{eq:TB}
 \begin{aligned}
 \mathcal G(Y,Y')&=\mathcal B^q(Y,Y'),\\
 \mathcal B^q(Y,Y')/\varpi\mathcal B^q(Y,Y')
    &\cong\Hom_{\cF^x_{q_0}}(K_{x,q_0}\otimes Y_{q_0},
                              K_{x,q_0}\otimes Y'_{q_0}).
 \end{aligned}
\end{equation}

\subsection{The additional strand on the affine side}\label{sec:affine-strand}
We use values of solutions to the Knizhnik--Zamolodchikov
equation at separated points as coordinates on morphism spaces. Normalization
at a collision may be singular in the level. To control the
operations we need, it suffices to prescribe individual leading
terms at collisions.

For a word $Y$ of length $n$ let $\mathcal B_\kappa(Y)$ consist
of functions on $\cX_{n+1}$ with values in
$\Hom_\g(K_x\otimes Y,K_x)$ satisfying
\begin{equation}\label{eq:kz-strand}
\partial_{z_i}\varphi=h\,\varphi\circ\sum_{j\ne i}\frac{\Omega_{ij}}{z_i-z_j},\qquad 0\le i\le n,
\end{equation}
where $K_x$ is at the point $z_0$.
For a related Drinfeld--Kohno theorem over formal power series
with an extra module at $z_0=0$, see \cite[Theorem~3.2 and Proposition~4.1]{EtingofGeer07}.
Call the set of real configurations $z_0>\cdots>z_n$ in $\cX_{n+1}$
the ordered chamber, and fix one point in it for each $n$.
Evaluation at this point identifies
$\mathcal B_\kappa(Y)$ with $\Hom_\g(K_x\otimes Y,K_x)$ by
flatness and simple connectivity of $\cX_{n+1}$. We call the
resulting coordinates the fixed-point coordinates. Define
$\mathcal L_\kappa(Y)$ in the same way with $\cX_n$ and
$\Hom_\g(Y,\C)$. For each word these identifications give fixed
vector spaces independent of $h$. For an empty word we use
the corresponding constant maps. For real $\kappa<0$,
\cref{lem:coinv}\textup{(a)}, \cref{lem:vacuum-simple} and
\cref{prop:rational-universal} identify
\begin{equation}\label{eq:L-kl}
\mathcal L_\kappa(Y)=\Hom_{\KL_\kappa(\g)}(Y_\kappa,V_\kappa(\C)) .
\end{equation}

Call a factor in $\cF^x$ \emph{marked}. Its weights are in
$x\delta+\Z^{m+1}$, with $x\notin\R$. An ordinary factor lies
in $\cF$. We use only products with at most one marked factor.

\begin{lemma}[Coherence with one marked factor]\label{lem:marked}
Let $h=1/\kappa$ be real and irrational.
The category $\cD'(\g,\kappa)$ acts on $\cF^x$ on the left and
on the right by the ordinary horizontal tensor products.
The associators, crossings and twists
\[
 \Phi_{\mathrm{KZ}}(-h\Omega_{12},-h\Omega_{23}),\qquad
 P e^{\pi i h\Omega},\qquad e^{\pi i h C}
\]
satisfy the pentagon, both hexagons and the unit and balancing
identities whenever at most one factor is marked.

For each bracketing $\beta$ of $K_x$ and the letters of $Y$ there is a normalized
invertible solution $F_\beta$ of the right KZ equation
\eqref{eq:kz-strand} on the tensor product. The map
\[
 \Hom_\g(K_x\otimes Y,K_x)\longrightarrow\mathcal B_\kappa(Y),
 \qquad f\longmapsto f F_\beta
\]
identifies rebracketing and crossings with changes of
normalization and continuation, respectively. The same holds if
$K_x$ stands at another position of the product, with the points
in the corresponding order. For each fixed list of factors the same constructions give $F_\beta$, the associators, the crossings
and the twists on a sufficiently small complex disk about $h=0$. For fixed factors and
separated points their matrices are holomorphic there, with
$F_\beta=\id$ at $h=0$.
\end{lemma}

\begin{proof}
\emph{Nonresonance and coherence.}
For $\nu$ integral the Casimir formula gives
\[
 C(\nu+x\delta)=C(\nu)-x(2\nu_\delta+m)-x^2 .
\]
For a set $I$ of factors write $C_I$ for their total Casimir.
The unscaled residue for a collision of this set is
\[
 R_I=\sum_{i<j,\ i,j\in I}\Omega_{ij}
     =\tfrac12\Bigl(C_I-\sum_{i\in I}C_i\Bigr).
\]
The Casimirs on the right commute, so are simultaneously
triangularizable. Each has the eigenvalues of the corresponding
simple constituents. In a marked cluster the terms $-mx-x^2$
cancel between $C_I$ and the
individual marked Casimir. Thus the spectrum of $R_I$ lies in
$\tfrac12\Z+x\Z$. The same holds if the factors are themselves
tensor products. No difference of two eigenvalues of $hR_I$
is a nonzero integer, since it is zero, irrational real or
nonreal. This argument applies also to a sum of commuting
cluster residues.

Tensoring on either side by an ordinary module preserves the
marked sector and the parity rule. All the displayed operators are
natural since the Casimir and the tensors $\Omega$ are invariant.
For a fixed pentagon or hexagon, remove from the complex
$h$-plane the points $h=k/d$, where $k\in\Z\setminus\{0\}$
and $d$ runs over the nonzero eigenvalue differences of the
finitely many unscaled residues in the identity. The complement
is connected and contains zero and every real irrational $h$.
The endpoint recursions of \cref{sec:kz-categories} give holomorphic
matrices there. At zero their Taylor series satisfy the formal
identities of that section, which use only the infinitesimal
braid relations and the super flips. The identity theorem proves
the pentagon and hexagons. The unit has zero residue, and the
Casimir identity gives balancing.

\spc\emph{Normalization at a bracketing.}
We give the construction for any of these products.
For each nonsingleton interval $I$ in the binary bracketing let
$r_I$ be the difference of its first and last coordinates.
For the whole interval put $t_I=r_I$, and otherwise set
$t_I=r_I/r_J$ for its parent $J$. Together with the last point,
these are coordinates for separated points near the prescribed
collisions. Indeed, the two children of an interval share its
first and last endpoints, respectively, and their lengths are
prescribed. We start with small positive ratios and real
logarithms.

For $i<j$ the difference $z_i-z_j$ is the product of the $t_I$
for $I$ containing both indices times a holomorphic unit with
value $1$ at the origin. The product is the length of the
smallest such interval, and the two points approach its opposite
endpoints in units of that length. Hence the equation and
normalization take the form
\[
 dF=F\Bigl(\sum_I A_I\,d\log t_I+\omega\Bigr),\qquad
 F_\beta=\Bigl(\prod_I t_I^{A_I}\Bigr)H(t),\qquad H(0)=\id ,
\]
where $A_I=hR_I$ and $\omega$ is holomorphic. The $A_I$ commute
because the intervals are disjoint or nested.

First solve in the radial direction
$\mathcal E=\sum_I t_I\partial_{t_I}$. Put $A=\sum_I A_I$. Then
\[
          (\mathcal E+\ad A)H=H\,\omega(\mathcal E).
\]
Since $\omega(\mathcal E)$ has zero constant term, degree $n>0$ requires
inverting $n+\ad A$, possible by nonresonance. The inverses
are uniformly bounded locally in $h$ and are $O(1/n)$ for
large $n$. For convergence take the sum of coefficient norms
in each homogeneous degree. If $B(u)$ is the resulting scalar
series for $\omega(\mathcal E)$ and $c$ bounds the inverse norms, then
$\|\id\|/(1-cB(u))$ majorizes the series for $H$ near zero.
Flatness gives the other equations. Indeed, the operators
\[
 H\longmapsto t_I\partial_{t_I}H+[A_I,H]-H\omega(t_I\partial_{t_I})
\]
commute. Applying one to the radial solution gives another
solution of the radial equation with zero constant term, hence
zero. This proves existence, uniqueness and holomorphic
dependence near $h=0$. The solution is invertible near the
collisions and extends by parallel transport on the ordered
chamber. It is $\g$-equivariant by uniqueness. For a single
factor take $F_\beta=\id$.

\spc\emph{Collapsing an interval.}
Place the points of an interval $I$ of $\beta$ at
$w+\tau\zeta_i$, initially with first and last internal points
$1$ and $0$. Regard their tensor product as a single factor at
$w$ in the outer bracketing. Then
\begin{equation}\label{eq:marked-face}
 F_\beta=\tau^{A_I}
    \bigl(F_{\rm out}F_{\rm in}+O(\tau)\bigr)
\end{equation}
with holomorphic factor in parentheses. The two solutions
are evaluated at the collapsed and internal configurations,
respectively, and the inner one acts as the identity elsewhere.
Indeed, $\tau=r_I$ is the product of $t_I$ and its ancestor
coordinates. Removing $\tau^{A_I}$ on the left therefore
subtracts $A_I$ from each ancestor residue, exactly the change
in replacing the individual Casimirs in $I$ by $C_I$.
At $\tau=0$ the remaining equations are the internal KZ equations
and the outer ones with the sum of the actions in $I$ at $w$.
They commute by equivariance. Their product solution has the
required normalization, so uniqueness in the remaining variables
gives \eqref{eq:marked-face}. Translation and scaling give the
formula for arbitrary ordered internal points. Away from further
collisions the equations in the remaining variables are regular
at $\tau=0$, so transport preserves this expansion.

For three factors at $1,1-u,0$ the two solutions satisfy
\eqref{eq:kz-maps}, with leading powers $u^{h\Omega_{12}}$
and $(1-u)^{h\Omega_{23}}$ at the respective endpoints.
Taking inverses as in \cref{thm:fusion} shows that the second
times the inverse of the first is precisely the stated
associator. For two factors the solution is
$(z_1-z_2)^{h\Omega_{12}}$. A positive half turn followed by
relabeling gives the stated crossing. To apply either
calculation inside a larger bracketing, use
\eqref{eq:marked-face} to collapse the common subexpressions
first. The local maps intertwine the common residues, since
they preserve the action on each surrounding block and carry
each block Casimir to its counterpart after reordering.
At each collision the
one-variable recursion determines the regular factor from its
constant term. Successively undoing the collapses proves the
identities on the full product.
Finally $fF_\beta$ runs through all solutions since $F_\beta$
is invertible and $\g$-equivariant.
\end{proof}

We now extend specific operations through $\kappa_0$.
Holomorphic dependence refers to their matrices in the
fixed-point coordinates above. At $h=0$ the connection is
trivial.

\begin{lemma}[Regularity with the auxiliary strand]\label{lem:regular}
Fix the words involved in each of the following operations, initially defined for real irrational $\kappa$.
Parts (a), (c) and (d) extend holomorphically in $h$ to a neighborhood of $[h_0,0]$.
Part (b) extends to a neighborhood of this segment with the nonzero integers removed.
In particular all four operations are holomorphic on a connected open set containing both $0$ and $h_0$, including when $h_0N\in\Z$.
\begin{enumerate}
\item The action of braids, in which the strands of $Y$ may wind around $K_x$.
\item Composition with $\ev$ and $\coev$ for two neighboring factors $V$, $V^*$ of $Y$.
\item The composition $\mathcal B_\kappa(Y_1)\times\mathcal B_\kappa(Y_2)\to\mathcal B_\kappa(Y_1\otimes Y_2)$, $(f_1,f_2)\mapsto f_2\circ(f_1\otimes\id)$.
\item The map $j\colon\mathcal L_\kappa(Y)\to\mathcal B_\kappa(Y)$, $f\mapsto\id\otimes f$.
\end{enumerate}
The extension of $j$ in (d) is injective for every $h\in[h_0,0]$, including $h_0$.
\end{lemma}

\begin{proof}
(a) A braid acts by continuation of solutions of a linear
differential equation with coefficients holomorphic in $h$,
along a path fixed independently of $h$.

\spc\emph{A single collision exponent.}
For the other operations we prescribe a leading term of a
specific exponent. The recursion for that exponent can be
regular even if some other exponents differ by integers.
Place a cluster of points at $w+\tau\zeta_i$ with distinct
$\zeta_i$, keeping the other points away from $w$. Along this
family \eqref{eq:kz-strand} becomes
$\tau\,d\varphi/d\tau=\varphi\circ A(\tau)$ with $A$ holomorphic
near zero. Each internal pair contributes
$h\Omega_{ij}$ to the constant term, since the difference of its
coordinates is proportional to $\tau$. The other contributions
vanish at $\tau=0$. Hence
\[
A(0)=h\sum_{i<j}\Omega_{ij}=\frac h2\Bigl(C-\sum_iC_i\Bigr),
\]
where $C$ is the Casimir of the cluster and the sums run over
its factors. Writing $A(\tau)=\sum_{j\ge0}A_j\tau^j$ and
$\varphi=\tau^\eta\sum_{n\ge0}\varphi_n\tau^n$, we obtain
$\varphi_0A(0)=\eta\varphi_0$ and, for $n\ge1$,
\begin{equation}\label{eq:recursion}
\varphi_n\,(n+\eta-A(0))=\sum_{j=1}^n\varphi_{n-j}A_j .
\end{equation}

All operators act by composition on the finite-dimensional
space of horizontal maps. In each application $A(0)=hR$ and
$\eta=h\eta_0$, with $R,\eta_0$ independent of $h$. The only
possible exceptional values for \eqref{eq:recursion} are
\[
              h=n/d,\qquad n\ge1,\qquad
         0\ne d\in\operatorname{Spec}(R)-\eta_0 .
\]
This set is locally finite since there are only finitely many
choices of $d$. Away from it the prescribed $\varphi_0$
determines the series uniquely. The inverses for large $n$ have
norm $O(1/n)$ uniformly on every compact parameter set, since
$n+\eta-A(0)$ differs from $n\,\id$ by a bounded operator.
Fix a compact set avoiding the exceptional parameters and
a holomorphic initial coefficient. Choose $r>0$ strictly inside
the convergence radius of $A$ in $\tau$, uniformly on this set.
Write $a_j=\sup\|A_j\|r^j$ and $b_j=\sup\|\varphi_j\|r^j$ there.
Then $\sum_{j\ge1}a_j<\infty$ and
\[
       b_n\le\frac{M_1}{n}\sum_{j=1}^n a_j b_{n-j}
\]
for a constant $M_1$ and all large $n$. Once
$M_1\sum_j a_j/n\le1$, the maximum of the
preceding $b_i$ bounds $b_n$. Thus the series after removal of
$\tau^\eta$ converges locally uniformly for $|\tau|<r$. The
same bound applies if only the tail is obtained by the recursion.

Choose a branch of $\log\tau$ and continuation paths to the fixed
configuration independently of $h$. The factor $\tau^\eta$ and
the continuation are then single-valued in $h$. For the initial
data below, apply the remaining KZ covariant derivatives to
the resulting series. They commute with the $\tau$ equation by
flatness. In the internal variables their constant terms are the
KZ operators for the cluster, and in the external variables they
are those for the collapsed configuration, with the sum of the
cluster actions at $w$. Thus the differentiated series have zero
leading coefficient by the inner and outer equations and vanish
by uniqueness.

At real irrational $h$, bracket the cluster first and use
\eqref{eq:marked-face}. An inner intertwiner $f$ to a module with
scalar Casimir $c$ satisfies $fC_I=cf$ and commutes with the
outer transports in the sense of naturality. Since $K_x$ and each
input letter have scalar Casimir, this selects the exponent
$\eta=h(c-\sum_{i\in I}C_i)/2$, with $C_i$ the scalar of the $i$th
factor. Thus the leading coefficient is
the inner map at the $\zeta_i$ followed by the outer map at the
collapsed configuration. By uniqueness the resulting solutions
give exactly the operations of \cref{lem:marked}.

\spc\emph{(b) Evaluation and coevaluation.}
Precomposition with evaluation increases the word length by two.
Denote the operation by $E_h$.
Place $V,V^*$ at $w+\tau,w$ and write $p_0=\ev P_{V,V^*}$.
For an input section $f$ on the remaining letters, the leading
coefficient is $f$ composed with $p_0$ in the indicated positions.
Indeed, Step~1 of the proof of \cref{thm:dk} gives
$p_0=q^N\,\ev\,c_{V,V^*}$, so $p_0$ is the evaluation on
$V\otimes V^*$ obtained from $\ev$ by braiding and twist. The pair has scalar and traceless
summands, on which $\Omega$ has eigenvalues $-N$ and $0$,
respectively, by \eqref{eq:adjoint}. The cap selects the former.
For its exponent $\alpha=-hN$ the operators $n+\alpha-A(0)$
in \eqref{eq:recursion} have eigenvalues among
\[
                            n,\qquad n+\alpha\qquad(n\ge1).
\]
Thus $E_h$ is holomorphic near the entire segment, even when $\alpha$ is a positive integer. Its leading coefficient recovers $f$ since $p_0$ is surjective.
Uniqueness of continuation therefore makes $E_h$ injective at every point of a sufficiently thin neighborhood.
This argument avoids constructing the other local solutions, which may contain logarithms.

Write $U_h$ for precomposition with coevaluation, which reduces
the length by two, and $\mathsf M_h$ for precomposition with the
positive double braiding of the pair on the longer word.
At irrational real levels the factorization
\eqref{eq:monodromy-cup}, equivalently the calculation in
\cref{thm:dk}, gives
\[
       E_h U_h=R_h,\qquad
       R_h=\frac{q^N}{q-q^{-1}}(\id-\mathsf M_h).
\]
Precomposition accounts for the order of the factors. The
identity still holds beside the additional strand because only
the ordinary pair is involved. At $h=0$ the connection is
trivial and the braid is pure, so $\id-\mathsf M_h$ vanishes
there. This cancels the simple zero of $q-q^{-1}$. Thus $R_h$
is holomorphic near the segment with the nonzero integers removed.

On a connected such neighborhood, $E_h$ has constant rank.
Locally a nonzero maximal minor gives a holomorphic left inverse
$L_h$ and hence a holomorphic projection $E_hL_h$ onto its image.
The inclusion $\im R_h\subseteq\im E_h$ holds throughout by the
identity theorem applied to the image of $R_h$ in the holomorphic
quotient by $\im E_h$. Hence $U_h=L_hR_h$ is the unique solution
of $E_hU_h=R_h$. These local solutions agree on overlaps.
This construction works also when $[N]=0$.
Braiding and the scalar twist give the other orientation as
in \cref{thm:rational-dual}.

\spc\emph{(c) Composition along the strand.}
We can assume that $Y_1$ contains equally many copies of $V$
and $V^*$, since otherwise $\mathcal B_\kappa(Y_1)=0$ by total
weight. Collapse $K_x$ together with $Y_1$. The leading coefficient
is $f_2\circ(f_1\otimes\id)$, where $f_1$ is evaluated at the
internal points. The output $K_x$ selects $C=C(\chi)$.
Every simple factor of $K_x\otimes Y_1$ is a typical Kac module
$K(\mu)$ since its weight is in the $x$-sector. In a difference
of exponents the individual $C_i$ cancel. Thus it suffices for
\eqref{eq:recursion} that
\[
n\neq\tfrac h2\bigl(C(\mu)-C(\chi)\bigr)\qquad\text{for all }n\ge1 .
\]
Write $\mu=\chi+\nu+d\delta$ with $\nu\in\Z^m$ dominant.
If $d\neq0$, the imaginary part of $C(\mu)-C(\chi)$ is
$-2d\operatorname{Im}x\ne0$. If $d=0$, the total weight
condition gives $\sum_i\nu_i=0$. Write
$a_i=(\chi+\rho,\varepsilon_i)$. Since both sequences are
decreasing, we have
\[
 \sum_i a_i\nu_i=\frac1m\sum_{i<j}(a_i-a_j)(\nu_i-\nu_j)\ge0,
 \qquad C(\mu)-C(\chi)=2\sum_i a_i\nu_i+\sum_i\nu_i^2\ge0 .
\]
For $h\le0$ neither case gives a positive integer. Local
finiteness of the exceptional set gives regularity on a
neighborhood of the segment.

\spc\emph{(d) Adding the strand.}
Collapse all factors of $Y$ to the unit. The leading coefficient is
$\id_{K_x}\otimes f$ with $f$ evaluated at the internal configuration.
It selects Casimir value zero on $Y$. To apply \eqref{eq:recursion},
let $Y_c$ be a generalized Casimir space contributing to the space of maps.
Ordinary tensor adjunction gives
\[
 0\ne\Hom_\g(K_x\otimes Y_c,K_x)
       \cong\Hom_\g(Y_c,K_x^*\otimes K_x).
\]
Such a map takes $Y_c$ into the generalized $c$-eigenspace of
the Casimir on $K_x^*\otimes K_x$. By \cref{lem:paircalc} with
$t=0$ we must have $c=2i(m-i)\ge0$ for some $i$. Thus on
horizontal maps only these eigenvalues need be tested. Since
$n-hc/2\ge n$ for $h\le0$ and $n\ge1$, the recursion is regular.
The leading coefficient is nonzero for $f\ne0$, so continuation
to the fixed configuration gives an injective map.
For a finite list of operations take a common sufficiently thin
bounded open tube about the segment. Removing the finitely many
nonzero integers in the tube leaves a connected domain containing
both endpoints, since $h_0\notin\Z$.
\end{proof}

For ordinary words there is an additional requirement. The
limits must agree with the operations of the fusion category at
$\kappa_0$, including when other collision exponents resonate.

\begin{lemma}[Regularity of the fusion operations]\label{lem:words-kl}
Identify $\mathcal L_\kappa(Y)$ with morphisms by \eqref{eq:L-kl}
for negative real $\kappa$ near $\kappa_0$. Braid actions,
precomposition with evaluations and coevaluations on neighboring
letters, and the products
\[
 \mathcal L_\kappa(Y_1)\times\mathcal L_\kappa(Y_2)
   \longrightarrow\mathcal L_\kappa(Y_1\otimes Y_2),\qquad
 (f_1,f_2)\longmapsto f_1\boxtimes f_2
\]
are restrictions of holomorphic maps in $\kappa$ near $\kappa_0$.
\end{lemma}

\begin{proof}
\emph{Braids and duality.}
A braid generator acts by a half turn and the endpoint super
permutation (\cref{thm:rational-braided}). Bracket the neighboring
pair first and choose its separation smaller than the distance from
its second point to every point outside the pair. During the half
turn about the midpoint, both points stay within that separation of
the fixed insertion center at the original second point, so
\cref{prop:rational-insertion} applies throughout. Transport in the
ordered chamber gives the action at the fixed configuration, with
holomorphic dependence on $\kappa$. Choose a disk about $h_0$ missing the integers. The
construction of $E_h,U_h$ in \cref{lem:regular}\textup{(b)}
applies to the spaces $\mathcal L_\kappa$ with the additional
strand omitted. We check agreement with fusion at every real
$h$ in the disk.

For the cap, bracket the pair first. The map of \cref{thm:rational-dual} to the vacuum has inducing-space functional $p_0$ at separation one.
Its expansion on $V\otimes V^*$ at separation $\tau$ lies in $\tau^{-hN}$ times an ordinary power series by the scaling formula, since the vacuum has diagonal $L_0$ and degrees in $\Z_{\ge0}$.
By \cref{prop:rational-insertion} and the unit isomorphism the resulting section has exactly the initial coefficient prescribed for $E_h$.
Uniqueness for this single exponent proves agreement even at resonance.

For the cup, the operation defined by fusion satisfies $E_h U_h=R_h$ by \eqref{eq:monodromy-cup}, because the positive double braiding acts by continuation.
Injectivity of $E_h$ proves agreement for the cup as well.

\spc\emph{Products.}
For a product the recursion \eqref{eq:recursion} concerns
a cluster of arbitrary length, and the Casimir on that cluster
can give singular equations for small $n$. We first recover
finitely many coefficients by pairing with positive modes on
the vacuum. A uniform bound then allows us to use the recursion
at every higher degree.

Collapse $Y_1$ to a point $w$. On $Y_1$ at the points $\zeta_i$
let $f_{1,n}$ denote the degree $n$ component of the intertwining
map for $f_1$ with values in the completed vacuum. Let $\Phi_2$
be the intertwining map for the vacuum at $w$ and $Y_2$ obtained
from $f_2$ by the unit isomorphism. By \cref{prop:rational-insertion}
the section for $f_1\boxtimes f_2$ has expansion
\[
\sum_{n\ge0}\tau^{\eta+n}\varphi_n,\qquad \varphi_n(y_1\otimes y_2)=\pi_0\Phi_2\bigl(f_{1,n}(y_1)\otimes y_2\bigr),
\]
where $\pi_0$ projects to the vacuum line $\C v_0$ and $\eta$
corresponds to Casimir value zero on $Y_1$.
We have $\pi_0\Phi_2(v_0\otimes y_2)=f_2(y_2)$. Invariance for
$(t-w)^{-r}$, $r\ge1$, which vanishes at infinity, gives for
homogeneous $a,v$
\[
 \pi_0\Phi_2(at^{-r}v\otimes y_2)
   =-(-1)^{|a||v|}\pi_0\Phi_2
       \Bigl(v\otimes\sum_j(z_j-w)^{-r}a^{(j)}y_2\Bigr).
\]
After the PBW identification,
$V_\kappa(\C)=U(t^{-1}\g[t^{-1}])v_0$, the rule for obtaining
$\varphi_n$ from $f_{1,n}$ and $f_2$ is independent of $\kappa$.

To recover $f_{1,n}$, take $u\in U(t\g[t])$ of total positive
mode index $n$, so that it lowers conformal degree by $n$.
Apply $u$ to the inner map and project to degree zero. Only
$f_{1,n}$ can contribute, and the current relations give
\[
        u f_{1,n}(y_1)=f_1(u\cdot y_1)v_0,\qquad
        at^r\cdot y_1=\sum_i\zeta_i^r a^{(i)}y_1\quad(r>0).
\]
The pairing $(u,v)\mapsto uv\in\C v_0$ of these degree $n$
spaces of $U(t\g[t])$ and $V_\kappa(\C)$ is square by PBW.
Its matrix is polynomial in $\kappa$ by the current commutators.
At $\kappa_0$ it is nondegenerate by \cref{lem:vacuum-simple}.
Indeed, every nonzero homogeneous $v$ of degree $n$ generates
the vacuum. Express $v_0$ in terms of $v$ and order the
monomials with the negative modes on the left, followed by zero
modes and positive modes. In degree zero all terms containing
negative modes vanish, since acting last they would have to
start at a negative degree. The zero modes kill the vacuum
line. Thus some $u$ of total positive index $n$ pairs
nontrivially with $v$.

Take a closed disk about $h_0$ avoiding the integers.
On this disk choose $n_1$ so that the operators of \eqref{eq:recursion} on $\Hom_\g(Y_1\otimes Y_2,\C)$ are invertible with inverse norm $O(1/n)$ for $n>n_1$.
For $n\le n_1$ the finitely many vacuum determinants are nonzero
on one smaller disk. Solving the corresponding linear systems
there makes the initial coefficients holomorphic for holomorphic
input data. For $n>n_1$ use the recursion with these initial
coefficients. The uniform estimate in \cref{lem:regular} gives a locally
normally convergent series on a fixed branch, holomorphic jointly
in $h$ and the separated configuration variables. For real $h$
in the smaller disk the coefficient comparison below identifies the
sum with the fusion solution. The two sides of each KZ equation are
holomorphic in $h$ and agree at these real parameters, hence throughout
the disk. We can now continue to the fixed configuration.
At these real parameters the actual fusion product has these initial
coefficients by the vacuum calculation, and its higher terms are
uniquely determined. This identifies the extension at every real
point of the smaller disk, in particular at $h_0$.
\end{proof}

\spc\emph{The two affine lattices.}
For a word $Y'$ let $Y'^*$ denote its dual word. Define
$\mathcal L^{\mathrm{aff}}(Y,Y')$ and
$\mathcal B^{\mathrm{aff}}(Y,Y')$ to be the free $\cO$-modules
of germs at $h_0$ of holomorphic families in
$\mathcal L_\kappa(Y\otimes Y'^*)$ and
$\mathcal B_\kappa(Y\otimes Y'^*)$, respectively. This uses
$h$ as a local coordinate at $\kappa_0$.

For real irrational levels, bending the output letters identifies
these spaces of solutions with the spaces of morphisms $Y\to Y'$ and
$K_x\otimes Y\to K_x\otimes Y'$ in \cref{tab:lattices}. For
ordinary words the identifications in $\KL_\kappa(\g)$ and in
$\cD'(\g,\kappa)$ agree under \cref{thm:fusion}, because the
lowest components of iterated standard maps are the normalized
solutions by \cref{prop:insertion}. For example, the forms for
$Y\to Y'$ and $Y'\to Y''$ take inputs $Y\otimes Y'^*$ and
$Y'\otimes Y''^*$. To obtain the form for the composite, take
their product and insert the dual pair $Y'^*\otimes Y'$
between $Y$ and $Y''^*$. With $K_x$ present take composition
along the strand in place of the ordinary product. Thus
\cref{lem:regular,lem:words-kl} give regular compositions in both
lattices. If $f_i$ is the bent form of a morphism $Y_i\to Y_i'$ for
$i=1,2$, then the bent form of the tensor product is
$f_1\boxtimes f_2$ composed with a braid that moves $Y_1'^*$ past
$Y_2\otimes Y_2'^*$. Hence tensor products in
$\mathcal L^{\mathrm{aff}}$ are regular as well.

All identities extend from real irrational parameters by
holomorphicity. We obtain two $\cO$-linear categories on words,
with the annular tangles in $\mathcal B^{\mathrm{aff}}$ and the
functor $j\colon\mathcal L^{\mathrm{aff}}\to
\mathcal B^{\mathrm{aff}}$ adding the strand.
By \cref{lem:words-kl} the reduction of
$\mathcal L^{\mathrm{aff}}$ modulo $\varpi$ is the full subcategory
of words in $\KL_{\kappa_0}(\g)$ with its tensor product, braiding
and twist.

\subsection{Meromorphic families}\label{sec:meromorphic}

We compare the two rows of \cref{tab:lattices} over the fraction field.
Ordinary tangles can be compared directly at irrational levels.
For the additional strand, the highest weight $x\delta$ lies
outside the integral category of \cref{thm:dk}. We first compare
the scalars obtained by closing all the ordinary strands.

\begin{lemma}[Comparison over the meromorphic field]\label{lem:generic}
For all words $Y,Y'$ there are isomorphisms
\[
 \begin{aligned}
 \mathcal B^{\mathrm{aff}}(Y,Y')\otimes\cM
    &\cong\mathcal B^q(Y,Y')\otimes\cM,\\
 \mathcal L^{\mathrm{aff}}(Y,Y')\otimes\cM
    &\cong\mathcal L^q(Y,Y')\otimes\cM .
 \end{aligned}
\]
They preserve composition and identify each annular or ordinary
tangle with the same diagram. The second isomorphism respects
tensor products, braidings and twists. Adding a strand by $j$ on
the affine side corresponds to $j_q(f)=\id_{K_{x,q}}\otimes f$.
\end{lemma}

\begin{proof}
\emph{Closed diagrams.}
Fix one annular tangle with coefficient one and with no endpoints
other than those of $K_x$. Its values on the two sides are
scalars $s^{\mathrm{aff}}(h)$ and $s^q(h)$.
Choose the connected domain about $[h_0,0]$ with the nonzero
integers removed as in \cref{lem:regular}, for the finite list
of operations in this diagram. The affine scalar is holomorphic
there by that lemma.

For the quantum scalar, matrices on the odd PBW basis involve
powers of $q$, $q^x$ and quantum numbers such as $[x+j]$ for
integers $j$. The sine quotient has a removable singularity at
$h=0$. The even divided powers are regular on the ordinary
letters. On $K_{x,q}$ each even root string has length at most
one, since the first $m$ coordinates are $0$ or $-1$. Thus the
finite products for the braidings and their inverses are regular.
Use ordinary Hopf evaluation and coevaluation in dual bases and
obtain the reverse orientation by braiding and twist. This makes
$s^q$ holomorphic on the same domain.

\spc\emph{The germ at zero.}
Keep $x$ fixed and nonreal. Evaluate the same diagram on
bracketed horizontal tensor products using \cref{lem:marked}.
For the ordinary duality maps use evaluation and
$s_N(h)^{-1}$ times ordinary coevaluation, as in the proof of
\cref{thm:dk}. The scalar $s_N$ in \eqref{eq:scalar} has value
$1$ at zero. The diagram uses finitely many matrices, each
holomorphic on some disk about zero. Denote the resulting
endomorphism of $K_x$ by $M(h,x)$. Its strand stays vertical,
so only the ordinary factors require duality maps.

For real irrational $h$ in that disk, passing from a bracketed
map $f$ to its solution $fF_\beta$ carries every elementary
operation to the one used in \cref{lem:regular}. For braids
this is continuation. For caps and composition it follows from
\eqref{eq:marked-face} and uniqueness of \eqref{eq:recursion}.
For cups it follows from $E_hU_h=R_h$ and injectivity of $E_h$.
The changes of coordinates cancel at the intermediate steps.
At the two ends only $K_x$ remains, with $F_\beta=\id$. Hence
\[
               M(h,x)=s^{\mathrm{aff}}(h)\,\id_{K_x}
\]
at these parameters, and by holomorphicity as germs at zero.

\spc\emph{Interpolation in the highest weight.}
Vary $x$ in the bracketed matrix formulas, using the same odd
PBW basis and an even highest vector. It suffices to extract the
coefficient of this vector in its own image. This avoids any
choice of bases of spaces of intertwiners as $x$ varies.

The horizontal action on $K_x$ is polynomial in $x$ by commuting
generators past the negative odd monomials to the inducing line.
By the endpoint construction in \cref{sec:kz-categories}, the Taylor
series of each associator at zero is the formal KZ associator
evaluated at the two negative residues. Its degree-$j$
coefficient is a finite linear combination of words of length
$j$ in the unscaled residues. The inverse has the same property
since the constant term is the identity. The exponentials for
braiding and twist also have polynomial coefficients in $x$,
and the ordinary duality maps are independent of $x$.
Consequently each Taylor coefficient extracted from $M(h,x)$
is polynomial in $x$.

On the quantum side expand the exponentials and the sine
quotients for $[x+j]$ at zero, cancelling the common factor
$h$ before division. This gives the same polynomial dependence
for the coefficients of $s^q$. These assertions concern
individual Taylor coefficients. The disk of convergence may
depend on the weight.

\spc\emph{Testing at integral weights.}
Substitute positive even integers $a$ for $x$, keeping the highest
line even. We need only a germ at $h=0$ for each test. Classically
\[
          K_a\cong\Lambda^{m+a-1} V\otimes\Ber^{-1}.
\]
Here $\Ber$ is the one-dimensional module of weight
$\sum_i\varepsilon_i-\delta$.
An exterior monomial contains a subset of the $m$ even letters
and fills the other places with the odd letter. Thus there are
$2^m$ basis vectors. The highest weight of $\Lambda^{m+a-1}V$ is
$\sum_i\varepsilon_i+(a-1)\delta$. After tensoring with
$\Ber^{-1}$ it is $a\delta$. The latter weight is typical and its highest line
is even since $a$ is even. The induced map from $K_a$ is
therefore an isomorphism by simplicity and equality of dimensions.

On both sides the normalized Hecke antisymmetrizer near $h=0$
is a holomorphic idempotent specializing to the ordinary super
exterior projector. The factorials for this fixed $a$ are units
there. Its rank on each weight space is the trace of an
idempotent, hence locally constant. The image of this idempotent, tensored with $\Ber^{-1}$, therefore
has the character of $K_a$ near $h=0$. Its highest line gives the corresponding
Kac module by the same argument, using
\cref{lem:quantum-typical} on the quantum side at nearby real
irrational $h$.

The equivalence of \cref{thm:dk} for $\cD'$ preserves the
Hecke projector and $\Ber^{-1}$. Indeed, an invertible quantum
module there has dimension one. The even commutator and odd
anticommutator relations then force its weight to be
$t(\sum_i\varepsilon_i-\delta)$ for some $t\in\Z$. Its double
braiding with $V_q$ is $q^{2t}$, which determines $t$ at these
parameters. For $\Ber^{-1}$ the classical double braiding has
scalar $q^{-2}$, fixing $t=-1$. For the test $a$ the bracketed
matrix calculation is now entirely in $\cD'(\g,\kappa)$.
Thus its highest-vector coefficient equals the quantum scalar
at nearby real irrational $h$ and hence as a germ at zero.
Since the set of tests is infinite, the polynomials for each
Taylor coefficient agree identically.

Return to the fixed nonreal $x$. Continue the scalar of the
original diagram on the connected domain to $h_0$. None of the
exterior projectors used for the tests needs to exist at $h_0$.
Only at this point do we take linear combinations over $\cO$.

\spc\emph{A pairing of full rank.}
For maps in opposite directions between $K_x\otimes Y$ and
$K_x\otimes Y'$, compose the two maps, close the ordinary strands
on the right and retain the scalar on $K_x$. Call this pairing
$\langle f,g\rangle$. The preceding calculation gives identical
pairing matrices on any two lists of annular tangles. Cutting a
link at a typical color is also the construction underlying the
renormalized invariants in \cite[Theorem~1]{GeerPatureau10}
and \cite[Theorem~3]{GPT09}.

Let $d$ be the dimension over $\cM$ of the quantum space in
the first line of the lemma. By bending and \eqref{eq:TB} it
equals \eqref{eq:strand-dim} when the two resulting pure tensor
powers have the same length $s$ and is zero otherwise. The
affine rank is also $d$. Indeed, by the fixed-point coordinates
it is a classical Hom dimension. Restrict $V$ to $\p_+$ and
use the color filtration of \cref{prop:quantum-strand}. Each Kac
layer is a sum of typical simple projectives, so the filtration
splits. Grouping by the number of $\delta$ entries gives the
same matrix algebras over ordinary $\gl_m$-centralizers.

Choose a disk about $h_0$ avoiding the integers and a real
irrational $h$ in this disk. On the quantum side $K_{x,q}$ is
then simple and projective by \cref{lem:quantum-typical} and
semisimplicity of the even category. It is injective as well by
duality and the retract argument of \cref{lem:oneproj} in the
full weight category. In the pairing, bending $Y_q$ across the
source of the first map and the target of the second identifies
the two Hom spaces with the two arrows in
\[
 K_{x,q}\longrightarrow K_{x,q}\otimes W
         \longrightarrow K_{x,q},\qquad
 W=Y'_q\otimes Y_q^* .
\]
Under this identification the pairing is composition. A
nonzero first map is monic and splits by injectivity, so it
pairs to $1$ with a suitable second map. A nonzero second map
is epic and splits by projectivity. Thus the pairing at this
parameter is perfect.

By \cref{prop:quantum-strand} choose two lists of $d$ annular
tangles giving an invertible pairing matrix there. Its determinant
is holomorphic throughout the chosen disk by the quantum
formulas. Since it is nonzero at the test point, the identity
theorem makes it a nonzero germ at $h_0$. It may vanish at
$h_0$, but it is invertible over $\cM$. Equality of the diagram
scalars gives the same determinant on the affine side. Both
spaces have dimension $d$, so the two lists give bases on both
sides. Pairing against the opposite basis determines the
coordinates of every diagram by the same invertible linear
system. This proves the first isomorphism, including compatibility
with composition, since composing tangles gives a tangle.

\spc\emph{Ordinary morphisms.}
For every nearby real irrational $\kappa$, ordinary tangles span on both
sides with the same relations by \cref{thm:dk,thm:fusion}. The affine
rank is $d=\dim\Hom_\g(Y,Y')$, now without the auxiliary
strand. To compute the quantum rank, write the intertwining
equations in weight-preserving coordinates. They form a finite
matrix over $\cO$, since only finitely many divided powers can
act on these weights. If the number of unknowns is $u$, its
rank at all nearby real irrational parameters is $u-d$. Hence
all larger minors vanish identically, and some minor of order
$u-d$ is a nonzero germ. This gives nullity $d$ over $\cM$.

By bending to a pure tensor power we have a fixed finite spanning list
of tangles at the irrational parameters, coming from a Hecke basis.
Use a common disk of regularity about $\kappa_0$ for this list.
Choose $d$ of them forming a basis at one real irrational parameter
in the disk. Their nonzero minors remain nonzero as germs, so they
are bases over $\cM$. A meromorphic relation between tangles can
be checked on the real irrational parameters after clearing denominators.
Matching the bases therefore identifies every tangle and respects
composition, tensor products, braidings and twists. On each such
diagram $j$ and $j_q$ place the same additional strand on the left.
This proves compatibility on all morphisms.
\end{proof}

Henceforth we identify the meromorphic spaces as in
\cref{lem:generic}. The issue that remains is integral. Two full
lattices of the same rank can differ even when one contains the
other. We will test the inclusion after reduction using the
projective object constructed next.

\subsection{A projective object on the quantum side}\label{sec:comparison}
Recall the weight in \eqref{eq:strand-weight},
\[
          \lambda_i=1+(m-i)(\ell-1)\quad(1\le i\le m),
          \qquad \lambda_\delta=0 .
\]
Its successive
differences give the Steinberg labels for the even subalgebra.
They also imply that no hook length is a multiple of $\ell$.
The required projector therefore exists at $\kappa_0$ even though
$[r]!$ vanishes there. We write $H_r(\cO)$ for the Hecke
algebra in the normalization $(T_i-q)(T_i+q^{-1})=0$.
Generically primitive of type $\lambda$ means that, over $\cM$,
the idempotent has rank one on the simple Specht module of
shape $\lambda$ and is zero on the other simples.

\begin{lemma}[The Steinberg idempotent]\label{lem:idempotent}
Let $\lambda$ be the partition in \eqref{eq:strand-weight}
and $r=|\lambda|$. There exists an idempotent $e\in H_r(\cO)$,
generically primitive of type $\lambda$, with the following
properties at $q_0$.
\begin{enumerate}
\item The $U_{q_0}(\g_0)$-module $\mathrm{St}_\lambda=e(\C^m_{q_0})^{\otimes r}$ is simple with highest weight $\lambda$, projective, and injective.
\item $e(V_{q_0}^{\otimes r})\cong K_{q_0}(\mathrm{St}_\lambda)$, and this module is simple and projective.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The hook at a box $(i,j)$ consists of that box, those to
its right in row $i$ and those below it in column $j$. Write
$d=\lambda'_j$ for the column height. Since consecutive rows
differ by $\ell-1$, the hook length is
\[
 H_{ij}=\lambda_i-j+d-i+1
       =(d-i)\ell+\lambda_d-j+1,\qquad
       1\le\lambda_d-j+1\le\ell-1.
\]
For $d<m$ the bound follows from $\lambda_{d+1}<j\le\lambda_d$, and for $d=m$ we have $j=\lambda_m=1$.
Thus $\lambda$ is an $\ell$-core, a partition with no hook
length divisible by $\ell$, even when $\ell=2$. By
\cite[Proposition~4.7 and the preceding paragraph]{ChlouverakiJacon12}, with one component,
parameter $q_0^2$ and generators $q_0T_i$, the block of
$\lambda$ has defect zero. Here this means that the corresponding
direct factor of the specialized Hecke algebra is a full matrix
algebra with simple projective module $S^\lambda$.

Choose a rank-one idempotent $\bar e$ in this factor and lift
it first to an arbitrary element $a\in H_r(\cO)$. In the left
regular representation $\bar e$ has spectrum in $\{0,1\}$.
For $\kappa$ close to $\kappa_0$ the resolvent on
$|u-1|=1/2$ therefore exists and depends holomorphically on
$\kappa$. The spectral projection
\[
             e=\frac{1}{2\pi i}\int_{|u-1|=1/2}
                       (u-a)^{-1}\,du
\]
belongs to $H_r(\cO)$, since the inverse of an invertible left
multiplication is again left multiplication. It is idempotent
and reduces to $\bar e$.

The rank of $e$ on the free Specht lattice of shape $\lambda$
is one by reduction. The left ideal $H_r(\cO)e$ is the image
of right multiplication by $e$, hence a free direct summand of
rank $\dim S^\lambda$ by reduction. In the split generic algebra
the $\lambda$-matrix factor alone contributes this rank, so $e$
is zero on the other factors.

\spc\emph{The even image.}
The even Dynkin labels of $\lambda$ are all $\ell-1$.
On the weight lattice of $\mathrm{SL}_m$ the pairing
$\exp(\pi i(\mu,\nu)/\kappa_0)$ takes values in roots of unity
since the inner products are rational. The root orders in \cite[Theorem~10.12(1),(5)]{Negron23} are $\ell_\gamma=\operatorname{ord}(q_0^2)=\ell$ for every positive root.
Thus the simple module of highest weight $(\ell-1)\rho_{\slL_m}$ is projective and injective at all these orders, including even orders.
As Negron recalls in \cite[Section~11.3]{Negron23}, Andersen, Polo
and Wen \cite[Lemma~6.6, Theorem~9.8 and Section~9.10]{APW91} proved this for $q_0$
of odd prime power order, and Parshall and Wang treated
$\mathrm{SL}_m$ for $q_0$ of arbitrary odd order.

To pass to the even algebra, fix the total of the first $m$
coordinates and the last coordinate separately. The differences
$\mu_i-\mu_{i+1}$ and the total determine the first $m$ integer
coordinates uniquely. Conversely every weight in the corresponding
$\slL_m$ class modulo the root lattice has such a lift, since
a root has total zero.

We check condition~(iii) of \cref{sec:strand} on this lift.
Fix $i<m$ and write $B_n(c)=\genfrac[]{0pt}{1}{K_i;c}{n}$.
For $d=\mu_i-\mu_{i+1}$, the conventions of
\cite[Sections~3.2--3.3 and~3.5]{Negron23} prescribe the actions
of $K_i$ and $B_\ell(0)$ by $q_0^d$ and
$\genfrac[]{0pt}{1}{d}{\ell}$ at $q_0$, respectively.
For $n<\ell$ the denominators in $B_n(0)$ are units, so the action
of $K_i$ determines that of $B_n(0)$. Together with the action of
$B_\ell(0)$ this determines $B_\ell(c)$ for every $c\in\Z$ by the
Vandermonde identity in \cref{sec:integral}. For $n>\ell$, splitting the
numerator after the first $n-\ell$ factors gives
\[
  B_{n-\ell}(0)B_\ell(\ell-n)
       =\genfrac[]{0pt}{0}{n}{\ell} B_n(0)
\]
first at generic $q$ and hence in the integral form. The scalar
on the right is nonzero at $q_0$. Indeed, each of the products
$[n-\ell+1]\cdots[n]$ and $[1]\cdots[\ell]$ has exactly one
simple zero there, since $\ell=\operatorname{ord}(q_0^2)>1$.
The scalar binomials obtained by setting $K_i=q^d$ satisfy the
same identity for every integer $d$. Induction on $n$ proves
condition~(iii).

On weight $\mu$ let the two extra toral generators $q^{E_{mm}}$ and
$q^{E_{\delta\delta}}$ of \cref{sec:integral} act by $q_0^{\mu_m}$ and
$q_0^{\mu_\delta}$. The divided-power weight shifts give the required
conjugation relations, and the prescribed $K_i$ actions give the
remaining toral actions in condition~(ii). Grading-preserving morphisms
commute with the extra generators, so this construction inverts
restriction on this component. These components are
direct summands of the category. Hence the even simple module
$L$ of highest weight $\lambda$ is projective and injective
with no coprimality assumption on $\ell$ and $m$.

The quantum Weyl module of highest weight $\lambda$ is
indecomposable, since it is generated by its one-dimensional
highest weight space. Its surjection to $L$ splits, so it equals
$L$. At generic parameters the projector $e$ selects one copy
of the even module of highest weight $\lambda$ by Schur--Weyl
duality. Its rank on each weight space is constant under
specialization. The Weyl character is likewise unchanged, since
the Weyl module is obtained by specializing the divided-power
lattice generated by its highest vector. Thus $\mathrm{St}_\lambda$
has character $\operatorname{ch}L$ and is isomorphic to $L$.

(b) For every $i$ we have
\[
   (\lambda+\rho,\varepsilon_i-\delta)=1+(m-i)\ell,\qquad
   [1+(m-i)\ell]_{q_0}=(-1)^{b(m-i)} .
\]
Thus $K_{q_0}(\mathrm{St}_\lambda)$ is simple and projective by \cref{lem:quantum-typical}(a).
Every $e_i$ kills $\mathrm{St}_\lambda\subset e(V_{q_0}^{\otimes r})$,
since no weight of the tensor power has negative last coordinate.
Induction gives an injection
\[
 K_{q_0}(\mathrm{St}_\lambda)\longrightarrow e(V_{q_0}^{\otimes r}).
\]
The rank of $e$ on $V_q^{\otimes r}$ is constant. For a nearby
real irrational parameter the weight-wise rank calculation of
\cref{thm:dk} gives the character of the classical summand of
shape $\lambda$. By the hook rule and typicality, this is the
simple $K(\lambda)$, of dimension $2^m\dim\mathrm{St}_\lambda$.
This is also the dimension of the source, proving surjectivity.
\end{proof}

We write $P^q=e(V_{q_0}^{\otimes r})$.

\begin{lemma}[Generation of quantum projectives]\label{lem:qsimples}
Every simple object of $\cF_{q_0}$ is a composition factor of a
word. The category has enough projectives, and each projective
is a summand of a finite sum of $P^q\otimes Y_{q_0}$ with $Y$
a word.
\end{lemma}

\begin{proof}
With the highest weight convention of \cref{sec:integral},
triangular decomposition gives a one-dimensional highest weight
space in the cyclic module of a highest vector. Every proper
submodule misses that line, so the sum of all proper submodules
is proper and the simple quotient is unique.

Let $\Gamma$ be the set of highest weights of simple factors
of words. It is closed under addition. Indeed, the tensor product
of two highest vectors is highest by the coproduct formulas.
The simple quotient of its cyclic module is again a composition
factor of a word by exactness of tensoring.

We have $-\delta\in\Gamma$ from $V^*$. To obtain
$\omega_i=\varepsilon_1+\dots+\varepsilon_i$ for $1\le i\le m$,
use the even letters of $V_{q_0}^{\otimes i}$ to form
\[
 \sum_{\sigma\in S_i}(-q_0^{-1})^{\operatorname{inv}(\sigma)}
        v_{\sigma(1)}\otimes\cdots\otimes v_{\sigma(i)} .
\]
The identity term has coefficient one. For $j<i$ pair permutations
interchanging the values $j,j+1$. The member with $j+1$ before
$j$ has one more inversion and coefficient multiplied by
$-q_0^{-1}$. Applying $E_j$ to this member contributes an extra
factor $q_0$ from $K_j$ acting on the later $v_j$, so the two
terms cancel. The other $E_j$ act by zero. Higher divided powers
vanish since no letter repeats, and the odd raising generator
kills the even letters. The vector thus remains highest and
nonzero when $i\ge\ell$, since no factorial was divided out.
It follows that $\omega_m-\delta\in\Gamma$. This is the
highest weight of the one-dimensional $\Ber$. Taking the dual
of this composition factor gives $\delta-\omega_m\in\Gamma$.
Adding $-\delta$ to the latter gives $-\omega_m$, and adding
$\omega_m$ to it gives $\delta$. Together with the $\omega_i$
these generate every dominant integral weight under addition.

Conversely, a simple object has a highest vector by finiteness of
weight support. Triangular decomposition determines the simple
module by its highest weight, since it is the unique simple
quotient of the module induced from the corresponding highest
line. To check dominance, suppose an even
simple-coroot pairing is $-d<0$. Applying the rank-one
commutation formula of \cref{sec:integral} to a highest vector
$v$ leaves only the toral term and gives
\[
   E_i^{(s)}F_i^{(s)}v=(-1)^s\genfrac[]{0pt}{0}{d+s-1}{s}_{q_0}v
\]
for every $s>0$. If $\ell$ divides $s$, the intervals
$[d,d+s-1]$ and $[1,s]$ each contain $s/\ell$ multiples of
$\ell$. All zeros of the quantum integers there are simple,
so the quotient of the two products has a nonzero limit. Hence
$F_i^{(s)}v\ne0$ for arbitrarily large $s$, contradicting finite
weight support.
This accounts for all simple objects. The category is rigid with simple
unit by the Hopf structure and braided by \cref{prop:ribbon}.
Now apply \cref{lem:oneproj} using \cref{lem:idempotent}\textup{(b)}.
\end{proof}

In particular every $M\in\cF_{q_0}$ admits an epimorphism from
a finite sum of words. The dual of this epimorphism is monic, so naturality and
\cref{prop:ribbon}\textup{(d)} imply $\theta_{M^*}=\theta_M^*$.
Thus the twist on $\cF_{q_0}$ is compatible with duality.

\subsection{Inclusion of lattices and lifting of morphisms}\label{sec:lifting}

\begin{lemma}[Removing the auxiliary strand]\label{lem:inclusion}
For all words $Y,Y'$ we have
$\mathcal L^q(Y,Y')\subseteq\mathcal L^{\mathrm{aff}}(Y,Y')$.
\end{lemma}

\begin{proof}
Let $f$ be regular on the quantum side. Adding the strand
gives $j_q(f)=\id\otimes f\in\mathcal B^q(Y,Y')$. By
\eqref{eq:TB} this is a sum of annular tangles with coefficients
in $\cO$. By \cref{lem:regular,lem:generic} the same expression
is $j(f)$ and belongs to $\mathcal B^{\mathrm{aff}}(Y,Y')$.

By \cref{lem:generic} we can clear denominators on the affine
side. Choose $d\ge0$ minimal with
$\varpi^df\in\mathcal L^{\mathrm{aff}}(Y,Y')$. If $d>0$ then
minimality makes $\varpi^df$ nonzero after reduction, whereas
$j(\varpi^df)=\varpi^dj(f)$ reduces to zero. This contradicts
injectivity of the specialized $j$ in
\cref{lem:regular}\textup{(d)}. Thus $d=0$.
\end{proof}

To use the inclusion after reduction, we first lift maps with
one prescribed projective source. The failure of a graded linear
lift to intertwine the actions is a derivation. Reduction of a
derivation gives an extension of the source by the target.
Splitting this extension at $q_0$ and applying Nakayama's lemma
will give a holomorphic lift.

\begin{lemma}[Lifting from the Steinberg summand]\label{lem:lifting}
Let $e,r$ be as in \cref{lem:idempotent} and let $Y,W$ be words.
Every morphism $P^q\otimes Y_{q_0}\to W_{q_0}$ is the reduction
of an element of
$\mathcal L^q(V^{\otimes r}\otimes Y,W)(e\otimes\id)$.
\end{lemma}

\begin{proof}
Write $U=U_\cO(\g)$ and fix the lift
\[
 M=e(V_\cO^{\otimes r})\otimes Y_\cO,\qquad
 M_0=M/\varpi M=P^q\otimes Y_{q_0}.
\]
The space in the statement is $\Hom_U(M,W_\cO)$. Its specialized
source $M_0$ is projective by \cref{lem:idempotent}\textup{(b)}
and exactness of tensoring with $Y_{q_0}^*$.

Let $H$ be the $\cO$-module of weight-preserving linear maps
$M\to W_\cO$. Write $\partial f(u)=uf-fu$. The kernel of
$\partial$ is the desired Hom space. Its image lies in the
module $\mathcal D$ of $\cO$-linear maps
$\eta\colon U\to\Hom_\cO(M,W_\cO)$ respecting root degrees and
satisfying
\[
 \eta(uu')=u\eta(u')+\eta(u)u',\qquad
 \eta|_{U^{\mathrm{tor}}}=0 .
\]
Here $U^{\mathrm{tor}}$ is generated by the toral elements
$q^{\pm E_{jj}}$ including $j=\delta$ and the even
$\genfrac[]{0pt}{1}{K_i;0}{n}$. These act by the same prescribed
scalar on any two spaces of the same weight. A derivation is
determined by its values on the generators, and finite weight
support leaves only finitely many divided powers with a possible
nonzero value. Thus $\mathcal D$ embeds in a finite free module
and is finitely generated.

For $\eta\in\mathcal D$ the reduction $\bar\eta$ factors through
$U/\varpi U$. Give $W_{q_0}\oplus M_0$ the action
\[
        u(w,p)=(uw+\bar\eta(u)p,up).
\]
The derivation rule is exactly associativity of this action.
The root degree condition preserves the weight grading in the
required sense, and $\bar\eta$ vanishes on the toral generators
and binomials. Thus this is an object of $\cF_{q_0}$, with
submodule $W_{q_0}$ and quotient $M_0$. Projectivity supplies a
section $p\mapsto(tp,p)$. Equivariance of the section gives
$\bar\eta(u)=tu-ut$.
Lift $-t$ weight by weight to $f\in H$. Then $\eta-\partial f$
is divisible by $\varpi$, and the quotient still satisfies all
the defining conditions of $\mathcal D$ by torsion-freeness.
Hence $\mathcal D=\partial H+\varpi\mathcal D$, and Nakayama
gives $\mathcal D=\partial H$.

Finally lift the given morphism to any $f\in H$ as a graded
linear map. Its defect $\partial f$ is divisible by $\varpi$.
By the preceding argument $\partial f/\varpi=\partial f'$ for
some $f'\in H$. The map $f-\varpi f'$ is the required lift.
\end{proof}

\subsection{Reconstruction from liftable morphisms}\label{sec:reconstruction}
\emph{The category of liftable morphisms.}
Between quantum words take first only the morphisms obtained
by reduction from the integral form. As in \eqref{eq:TB},
reduction embeds
\[
     \mathcal L^q(Y,Y')/\varpi\mathcal L^q(Y,Y')
       \lhook\joinrel\longrightarrow
     \Hom_{\cF_{q_0}}(Y_{q_0},Y'_{q_0}).
\]
Take finite direct sums and split the idempotents in these
spaces of maps. Call the resulting category $\mathcal W$.
An object is presented by a sum $Y$ and an idempotent $p$ on it.
A map to $(Y',p')$ is a matrix $f$ of liftable maps satisfying
$f=p'fp$. Realizing $(Y,p)$ as the image of $p$ in $\cF_{q_0}$
is faithful. The integral braidings, duality maps and twists
descend to $\mathcal W$, with the dual of a summand given by
the dual idempotent. Thus $\mathcal W$ is rigid.

The object $P^q$ of \cref{lem:idempotent} belongs to $\mathcal W$.
We have every map from $P^q$ to a word by \cref{lem:lifting} with
$Y=\one$. For a map to a summand, compose first with its inclusion
into a finite sum of words, then with the specified projection back
to the summand. This gives every map from $P^q$ to any object of
$\mathcal W$. We need this assertion only for that one source.

Reduce the inclusion of \cref{lem:inclusion} modulo $\varpi$.
The affine reduction gives all morphisms between affine words by
\cref{sec:affine-strand}. A reduced idempotent on a sum of words
splits in the abelian affine category. The compatibilities of
\cref{lem:generic} therefore give an additive braided tensor
functor preserving twists,
\[
       \Psi\colon\mathcal W\longrightarrow\KL_{\kappa_0}(\g),
                         \qquad V_{q_0}\longmapsto\X .
\]

\spc\emph{Nonvanishing of the specialized idempotent.}
Write $Y=V^{\otimes r}$ and $R=\mathcal L^{\mathrm{aff}}(Y,Y)$.
The idempotent $e$ defining $P^q$ is nonzero in $\mathcal L^q(Y,Y)$,
since its quantum reduction is nonzero. Hence it is a nonzero
idempotent in $R$. If its affine reduction vanished, we would have
\[
 e\in\varpi R\quad\Longrightarrow\quad
 e=e^n\in\varpi^nR\quad(n\ge1).
\]
But $\bigcap_{n\ge1}\varpi^nR=0$ since $R$ is finite free over
the discrete valuation ring $\cO$. Thus $\Psi(P^q)\ne0$.

\spc\emph{Equality of the lattices.}
The realization of $\mathcal W$ in $\cF_{q_0}$ is faithful and
contains all maps with source $P^q$, which is projective there.
Since $\Psi(P^q)\ne0$, \cref{lem:detect} makes $\Psi$ faithful.
In particular the map
\[
 \mathcal L^q(Y,Y')/\varpi\mathcal L^q(Y,Y')
   \longrightarrow
 \mathcal L^{\mathrm{aff}}(Y,Y')/\varpi\mathcal L^{\mathrm{aff}}(Y,Y')
\]
is injective for every pair of words. Its two sides have equal
dimension by freeness and \cref{lem:generic}. It is therefore
bijective. Nakayama's lemma applied to the cokernel gives
\[
           \mathcal L^q(Y,Y')=\mathcal L^{\mathrm{aff}}(Y,Y').
\]
Consequently $\Psi$ is fully faithful. Indeed, the map is
bijective on words, hence on matrices and on the subspaces
cut out by pairs of idempotents. Every affine idempotent on a
finite sum of words now has a unique preimage in $\mathcal W$,
which is idempotent by faithfulness. Thus the essential image
consists of all summands of finite sums of affine words.

\spc\emph{Fullness in the quantum category.}
We have proved fullness of $\Psi$ with its given domain. It
remains to show that every ambient quantum morphism
$f:Y\to Y'$ between words belongs to $\mathcal W$. Set
\[
  T=(P^q)^\vee\otimes P^q,\qquad a=\ev_{P^q}:T\to\one,\qquad
  a_Y=a\otimes\id_Y .
\]
Both $a$ and $\Psi(a)$ are evaluations of nonzero objects.
The triangle identities make them nonzero, and simplicity of the
units makes them epic in their respective ambient categories.

The composite $g=f a_Y$ belongs to $\mathcal W$, even though
we have yet to prove this for $f$. Indeed, both in $\mathcal W$
and in $\cF_{q_0}$ the same duality maps give
\[
\begin{aligned}
 \Hom(T\otimes Y,Y')&\cong\Hom(P^q\otimes Y,P^q\otimes Y')\\
   &\cong\Hom(P^q,P^q\otimes Y'\otimes Y^\vee).
\end{aligned}
\]
We already have every map in the last space. Put
\[
 d=(a\otimes\id_T-\id_T\otimes a)\otimes\id_Y
       \colon T\otimes T\otimes Y\to T\otimes Y .
\]
Since $a_Yd=0$, we have $gd=0$ in the quantum category and hence
in $\mathcal W$ by faithful realization.

Apply $\Psi$ to $gd=0$. By the cokernel calculation in
\eqref{eq:projpres} for the epimorphism $\Psi(a)$, the map
$\Psi(a_Y)$ is a cokernel of $\Psi(d)$. This calculation needs
only right exactness of the tensor product. Thus $\Psi(g)$
factors uniquely through $\Psi(a_Y)$. Fullness of $\Psi$ gives
a map $f_0:Y\to Y'$ in $\mathcal W$ inducing the factor, and
faithfulness gives $f_0 a_Y=g$. In the quantum category
$f_0 a_Y=f a_Y$, and $a_Y$ is epic. Hence $f_0=f$.

Passing to matrices and splitting idempotents now identifies
$\mathcal W$ with the full subcategory of all summands of finite
sums of quantum words.

\spc\emph{Recognizing projectives.}
Both full subcategories contain all ambient projectives up to
isomorphism by \cref{lem:qsimples,thm:enough}. In either one $Q$
is ambient projective precisely when
\begin{equation}\label{eq:eval-test}
 Z^\vee\otimes Z\otimes Q
       \xrightarrow{\ \ev_Z\otimes\id_Q\ }Q
 \quad\text{splits for every nonzero object $Z$ of the subcategory.}
\end{equation}
Here $\otimes$ denotes either product. Evaluation of a nonzero
object is epic by the triangle identities and simplicity of the
unit. Tensoring is exact, so each displayed map is epic.
Projectivity gives a section in the ambient category, and
fullness puts it in the subcategory. Conversely, take a nonzero
ambient projective for $Z$, available in the subcategory since
there are enough projectives. Tensoring a projective with any
object preserves projectivity by rigidity, so the source is
projective. A section exhibits $Q$ as a direct summand.

The equivalence on these full subcategories preserves and
reflects nonzero objects and splittings. It takes the evaluations
to evaluations, hence preserves and reflects \eqref{eq:eval-test}
and restricts to an equivalence on projectives. Both ambient
categories have enough projectives. In the quantum category $T$
is projective by rigidity, and $a$ and $\Psi(a)$ are epic.
Thus \cref{lem:recon} extends $\Psi$ to the required braided
equivalence with twist. Its inverse has the direction of
\cref{thm:rational-kl}. Rigidity and exactness on the affine
side were established in \cref{prop:growth}. \qed

\begin{corollary}[Comparison of the lattices of morphisms]\label{prop:lattices}
We have $\mathcal L^{\mathrm{aff}}(Y,Y')=\mathcal L^q(Y,Y')$ for all words $Y,Y'$.
That is, a family of morphisms between words that is given for irrational $\kappa$ near $\kappa_0$ and depends meromorphically on $\kappa$ is regular at $\kappa_0$ on the affine side if and only if it is regular on the quantum side.
\end{corollary}

\begin{proof}
This is the lattice equality proved in \cref{sec:reconstruction}.
\end{proof}

\begin{corollary}[Dimensions of centralizers]\label{cor:centralizers}
Let $\kappa_0=-\ell/b$ be in lowest terms with $b>0$ and $\ell\ge2$, and let $Y$ and $Y'$ be words.
\begin{enumerate}
\item The space $\Hom(Y_{q_0},Y'_{q_0})$ in $\cF_{q_0}$ has the dimension of $\Hom_\g(Y,Y')$, so this dimension does not depend on $\kappa_0$.
\item Every morphism $Y_{q_0}\to Y'_{q_0}$ is the value at $\kappa_0$ of a combination of tangles whose coefficients are meromorphic at $\kappa_0$ and whose matrix is regular there.
\end{enumerate}
\end{corollary}

\begin{proof}
Part (a) follows from \cref{thm:rational-kl} and \eqref{eq:constant-hom}.
For (b), fullness of the realization of $\mathcal W$ in
\cref{sec:reconstruction} gives a lift of the quantum map to
$\mathcal L^q(Y,Y')$. Expand this regular lift in the tangle
basis over $\cM$ of \cref{lem:generic}.
\end{proof}

For pure tensor powers the analogue of (a) in characteristic
$p>2$ is the first step proposed in
\cite[Introduction, following Theorem~D(iii)]{CEKO23}.
For $\GL(2|1)$ in characteristic $3$, the commutant on the fifth
tensor power of the natural module has dimension $120$, and the
symmetric group algebra has image of dimension $119$. An extra
endomorphism is obtained by dividing the integral matrix of the
skew symmetrizer by $3$ before reducing modulo $3$
\cite[Theorem~E]{CEKO23}. The next calculation is the analogue at a
root of unity.

\spc\emph{The fourth power revisited.}
Return to $m=2$ and $q_0=-\mathrm i$ in \cref{sec:braid-results}.
Abbreviate $v_i\otimes v_j\otimes v_k\otimes v_l$ to $ijkl$.
The substitutions $1\mapsto1$, $2\mapsto3$ identify the crossing
matrices on words in $\{1,2\}$ with those on words in $\{1,3\}$
at $q_0$, since $-q_0^{-1}=q_0$. Every linear combination of
specialized braids therefore has equal diagonal entries at
$1222$ and $1333$.

For a variable parameter $z$, let $T_j(z)$ act by $T(z)$ in
positions $j,j+1$. For $w\in S_4$ let $T_w(z)$ be the product
of these crossings in a shortest expression of $w$ by adjacent
transpositions, of length $|w|$. Consider
\[
       A(z)=\sum_{w\in S_4}(-z^{-1})^{|w|}T_w(z),
       \qquad F(z)=\frac{A(z)}{1+z^{-2}} .
\]
Pairing $w$ with $ws_j$ for the adjacent transposition $s_j$
gives the common right factor $1-z^{-1}T_j(z)$. The quadratic
relation gives $A(z)T_j(z)=-z^{-1}A(z)$. Thus it suffices to
check regularity on sorted words, since crossings of increasing
neighbors give all their permutations. A repeated even letter
in a sorted word gives zero. Otherwise there are adjacent copies of
$3$, on which the right factor acts by $1+z^{-2}$.

On $1333$ only permutations of the last three places contribute
to the diagonal entry. Indeed, two strands cross at most once in a shortest expression.
The letter $1$ therefore stands to the left of each $3$ that it meets.
There the crossing is a pure exchange, so $1$ never returns to the first place. Hence the diagonal
entry of $A(z)$ there is
\[
   \sum_{w\in S_3} z^{-2|w|}
        =(1+z^{-2})(1+z^{-2}+z^{-4}).
\]
The diagonal entries of $F(q_0)$ at $1222$ and $1333$ are
therefore $0$ and $1$. This gives the missing direction.
By \cref{prop:lattices} the same meromorphic combination of
affine braids is regular at $\kappa=-2$. Since the equivalence matches the
specialized crossings and the value of this regular family,
the latter completes the braid span on the fusion side as well.

\section{Order one and the two auxiliary modules}\label{sec:one}

For the case $\ell=1$ of \cref{thm:A} fix
\[
 m\ge2,\qquad b\in\Z_{>0},\qquad \kappa=\kappa_*=-1/b,\qquad
 h_*=-b,\qquad s=(-1)^b.
\]
For an integral weight every odd pairing belongs to $\kappa\Z$.
Adding $x\delta$ with $x\in i\R_{>0}$ as in \cref{sec:sectors}
makes all these pairings nonreal, hence the weight affinely typical.
Fix such an $x$, for instance $x=i$. In the continuation argument
we vary $x$ in the matrix formulas before evaluating at this
fixed value (\cref{tab:continuation}).
Write $K_a=K(a\delta)$ and put
\[
             A=V_\kappa(K_x),\qquad B=V_\kappa(K_{x+1}).
\]
The \emph{total central weight} of a weight vector is the eigenvalue of the central
element $\sum_jE_{jj}$ on that vector. It is the sum of all coordinates, including
the shift by a multiple of $x$.
Duality reverses the shift of the last coordinate. Thus $DA\ox A$
and $DA\ox B$ lie in sector zero, with total central weights zero
and one, respectively. The first product, in the opposite order,
will determine a coevaluation. The second will identify the socle in
\eqref{eq:natural-exact}. In the comparison of invariant forms
we shall vary $h=1/\kappa$ and also consider positive even integers
in place of $x$.

In this section and the next, let $U=(\C^m)^*\otimes\C_\delta$
denote the underlying ordinary $\g_0$-module of the lower odd
block. The two odd blocks have spaces $\Pi U$ and $\Pi U^*$.
The exterior powers in $\Lambda U$ carry exterior-degree parity.

\subsection{The affine sectors}\label{sec:aff}
The category $\AC$ of \cref{sec:sectors} with its fusion product was constructed in \cref{sec:rational}. It is rigid with dual $D$ and exact fusion by \cref{prop:growth}. The objects $A$ and $B$ belong to $\AC_1$.

\begin{lemma}[Nonzero affine sectors]\label{lm:shift}
For $n\ne0$ the simple objects of $\AC_n$ are indexed by dominant
$\lambda\in\Z^{m+1}$. They are
\[
 V_\kappa(K(\nu)),\qquad \nu=\lambda+nx\delta,\quad
                         \lambda_1\ge\cdots\ge\lambda_m,
\]
and $\AC_n$ is semisimple.
\end{lemma}
\begin{proof}
Every dominant weight $\nu$ in this sector is affinely typical.
In particular $K(\nu)=L(\nu)$ is projective in $\cFs$.
At $\ell=1$ all even Weyl modules are simple by \cref{sec:steinberg}.
Applying \cref{thm:typical} to each possible constituent gives
\[
 [V_\kappa(K(\nu)):L_\kappa(\nu')]
    =[V_\kappa^0(L^0(\nu)):L_\kappa^0(\nu')]=\delta_{\nu,\nu'}.
\]
The simple quotient of each induction is therefore the induction itself.

Consider an extension $0\to S\to M\to S'\to0$ of simples, with
lowest conformal weights $h_S,h_{S'}$. If $h_{S'}-h_S$ is not a
positive integer, projectivity over $\g$ lifts the lowest space of
$S'$ to a $\g$-submodule of the generalized $h_{S'}$-eigenspace of
$L_0$ on $M$. The lift is killed
by $t\g[t]$, since no $h_{S'}-j$ for $j\ge1$ is a weight of $S$.
Induction now gives a section $S'\to M$. In the other case apply
this argument to $D(M)$, which reverses the extension while keeping
the lowest conformal weights. Finite length gives semisimplicity.
\end{proof}

\subsubsection*{Computing the multiplicities}
A word now has positive letters $A,B$ and negative letters $DA,DB$.
By \cref{lm:shift} the latter are induced from $K_x^*,K_{x+1}^*$.
A word with $r$ positive and $t$ negative letters lies in sector
$r-t$. Suppose $r\ne t$.

Let $Y_i$ be the horizontal inducing space of the $i$th letter.
Iterating \cref{prop:weyl-filtration} gives a Weyl filtration with
quotients $V_\kappa(M_j)$ satisfying
\[
             \sum_j\operatorname{ch} M_j
                 =\prod_{i=1}^{r+t}\operatorname{ch}Y_i ,
\]
even if some intermediate products have sector zero. All the $M_j$
in the final sector split into simple Kac modules, whose inductions
are simple. By PBW the restriction of $K(\nu)$ to $\g_0$ is
$\Lambda U\otimes L^0(\nu)$. Thus the sum of the characters $\operatorname{ch}L^0(\nu)$ over the
simple constituents $V_\kappa(K(\nu))$, with multiplicity, is the product
above divided by $\operatorname{ch}\Lambda U$. This cancellation is
valid in the group ring of the weight lattice, a Laurent polynomial
ring. Each positive letter contributes $\Lambda U$ up to its highest
line. A negative letter contributes $\Lambda U^*$ up to the dual line,
and exterior duality gives
$\Lambda U^*\cong\det(U^*)\otimes\Lambda U$.
Omitting the common total central weight, we obtain the character
of the $\gl_m$-module
\begin{equation}\label{eq:chars}
       \det{}^t\otimes\Lambda\big((\C^m)^*\otimes\C^{r+t-1}\big).
\end{equation}
Here $\det$ is the determinant of $\C^m$. Given the first $m$
coordinates, subtract their sum from the total central weight to obtain
the last coordinate. Its integral part determines parity.
The multiplicity of a simple with first $m$ coordinates $a$ in its
highest weight is the multiplicity of the simple $\gl_m$-module of
highest weight $a$ in \eqref{eq:chars}. For fusion with a further integral
induction $V_\kappa(M)$ multiply \eqref{eq:chars} by the $\gl_m$-character of
each summand of $M$ of fixed total central weight, and add this weight to that
of the word.

\subsection{Specializing the quantum action and braiding}\label{sec:q}

Sector zero and the nonzero sectors have different odd actions. On integral weights
the odd generators will anticommute. On the auxiliary modules they
will act by exterior multiplication and contraction with a nonzero
coefficient. We compute both actions in the same presentation.

Use the coproduct and ordered odd root vectors of \cref{sec:integral},
initially at variable $q=e^{\pi ih}$. In this subsection and the next write
$\lambda_d=\lambda_\delta$ on a weight $\lambda+nx\delta$ and set
\[
 d=m+1,\qquad z=e^{-\pi i b x}>1,\qquad
 w=e^{\pi i b x^2},\qquad Z|_{\text{sector } n}=z^n .
\]
For complex exponents we write $q_*(a)=\exp(-\pi i b a)$, so that $q_*(1)=s$.
In this subsection the even simple generators are $e_i^0,f_i^0$ for $i<m$. We reserve $\mathsf{E}_i,\mathsf{F}_i$ for the new odd operators.

\subsubsection*{The odd normalization}
Let $K_{a,q}$ be the quantum Kac module of highest weight $a\delta$
and write $e_i,f_i$ for the positive and negative odd root vectors.
For specialization at $h_*$ we use
\[
             e'_i=(q-q^{-1})e_i,\qquad f_i,\qquad 1\le i\le m .
\]
Work over the ring of holomorphic germs at $h_*$ and retain the
weight labels. The identity $[j]_s=j s^{j-1}$ for $j\in\Z$ shows that
the even quantum factorials are units and gives the value of the even
diagonal commutator on each weight space. For the odd simple root
\[
 \{e'_m,f_m\}=K_m-K_m^{-1},\qquad
 K_m=q^{E_{mm}+E_{\delta\delta}}.
\]
The even--odd straightening rules of \cref{sec:integral} are homogeneous
in positive odd degree. For $j<m$ the recursion for commuting $e'_m$
past $f_j$ now starts at $K_m-K_m^{-1}$, so no denominator occurs.
Consequently ordered products of the $f_i$ on the highest line span
a stable lattice in $K_{a,q}$ for $a=x,x+1$, free by generic PBW.
The antipode preserves the rescaled form, giving stable dual lattices
as well. No Cartan binomial of the nonintegral last coordinate is needed.

\subsubsection*{Removing signs}
On a vector with integral part $\lambda$ use the following
generators at $h=h_*$. The exponents refer to the input weight.
\begin{align*}
 \bar e_i^0=s^{\lambda_{i+1}} e_i^0,\qquad
 &\bar f_i^0=s^{\lambda_i} f_i^0\qquad(i<m),\\
 \mathsf{E}_m=s^{\lambda_d}e'_m,\qquad
 &\mathsf{F}_m=s^{1+\lambda_m} f_m .
\end{align*}
On tensor products identify the new action with the old one by the diagonal map from new to old
\begin{equation}\label{eq:sign}
             \sigma(\lambda,\mu)=s^{\sum_{i>j}\lambda_i\mu_j}.
\end{equation}
Bilinearity of the exponent gives
$\sigma(\lambda,\mu)\sigma(\lambda+\mu,\nu)
=\sigma(\mu,\nu)\sigma(\lambda,\mu+\nu)$, as required for three
tensor factors. After this change the even operators give $\g_0$
with primitive coproduct. The odd generators, including those obtained
below by successive even brackets, transform as $U^*,U$. With
$\{a,b\}=ab+ba$ their relations and coproducts are
\begin{align}
 \{\mathsf{E}_i,\mathsf{E}_j\}=\{\mathsf{F}_i,\mathsf{F}_j\}&=0,\qquad
 \{\mathsf{E}_i,\mathsf{F}_j\}=\delta_{ij}(Z-Z^{-1}),\label{eq:cliff}\\
 \Delta \mathsf{E}_i=\mathsf{E}_i\otimes Z+1\otimes \mathsf{E}_i,\qquad
 &\Delta \mathsf{F}_i=\mathsf{F}_i\otimes1+Z^{-1}\otimes \mathsf{F}_i .\label{eq:delta}
\end{align}

\emph{Brackets.}
The diagonal even bracket acquires a factor $s^{1+\lambda_i+\lambda_{i+1}}$,
cancelling the sign in $[\lambda_i-\lambda_{i+1}]_s$.
In an even Serre relation the outside terms acquire the same sign.
Moving the intervening operator past one copy of its neighbor gives
the middle term an extra $s$, changing $s+s^{-1}$ to $2$.
Opposite generators with distinct indices acquire equal signs in
either order. The odd simple anticommutator acquires
$s^{\lambda_m+\lambda_d}$, cancelling the same sign in
$K_m-K_m^{-1}$.

For $i=m-1,\ldots,1$ define the odd vectors by $\mathsf{E}_i=[\bar e_i^0,\mathsf{E}_{i+1}]$ and $\mathsf{F}_i=[\mathsf{F}_{i+1},\bar f_i^0]$. The recursions for $e_i,f_i$ give
\begin{equation}\label{eq:odd-signs}
 \mathsf{E}_i=s^{m-i+\sum_{i<k\le d}\lambda_k} e'_i,\qquad
 \mathsf{F}_i=s^{1+m-i+\sum_{i\le k\le m}\lambda_k} f_i .
\end{equation}
Indeed, in the first commutator $e_{i+1}$ raises coordinate $i+1$ by one, and in the second $f_i^0$ does so. The two terms in each commutator therefore have relative sign $s$. Substitution in the degree-one straightening rules gives
\[
 [\bar e_i^0,\mathsf{E}_j]=\delta_{j,i+1}\mathsf{E}_i,\quad
 [\bar f_i^0,\mathsf{E}_j]=\delta_{j,i}\mathsf{E}_{i+1},\quad
 [\bar e_i^0,\mathsf{F}_j]=-\delta_{j,i}\mathsf{F}_{i+1},\quad
 [\bar f_i^0,\mathsf{F}_j]=-\delta_{j,i+1}\mathsf{F}_i .
\]
For $i<j$ the shift of the input weight in \eqref{eq:odd-signs}
introduces a relative factor $s$ in the two orders of $\mathsf{E}_i,\mathsf{E}_j$,
and likewise for $\mathsf{F}_i,\mathsf{F}_j$. The coefficient $-q^{-1}$ therefore
becomes $-1$, and the squares remain zero. For the mixed brackets,
identify $U^*\otimes U$ with the matrix algebra under the commutator
action. The last diagonal matrix unit generates the last row and
column by commutators, and these generate every off-diagonal unit
and every diagonal difference. Thus $\mathsf{E}_m\otimes \mathsf{F}_m$ generates
$U^*\otimes U$. The bracket and contraction times $Z-Z^{-1}$ are
equivariant and agree on this generator.
This proves \eqref{eq:cliff}.

\spc\emph{Coproducts.}
Shifting by a simple root $\alpha_i$ in the first or second slot of
\eqref{eq:sign} multiplies it by $s^{\mu_i}$ or
$s^{\lambda_{i+1}}$, respectively. For example, on weights
$\lambda+nx\delta,\mu+rx\delta$ the first term of $\Delta \mathsf{E}_m$ has
coefficient
\[
 s^{\lambda_d+\mu_d}\,s^{\mu_m+\mu_d}z^r
       \,s^{\mu_m}=s^{\lambda_d}z^r
\]
relative to $e'_m\otimes1$. The second has coefficient
$s^{\lambda_d+\mu_d}s^{\lambda_d}=s^{\mu_d}$ relative to
$1\otimes e'_m$. For $\mathsf{F}_m$ the two coefficients relative to
$f_m\otimes1$ and $1\otimes f_m$ are $s^{1+\lambda_m}$ and
$z^{-n}s^{1+\mu_m}$. These are exactly \eqref{eq:delta} for
$i=m$. For the even roots both Cartan signs cancel, giving the
primitive coproduct. The commutators defining $\mathsf{E}_i,\mathsf{F}_i$ then give
\eqref{eq:delta} for every $i$.

\subsubsection*{The full quantum category and its braiding}
Let $\QQ$ consist of finite-dimensional $\g_0$-modules with
diagonalizable Cartan action, the odd action in \eqref{eq:cliff},
the indicated $\g_0$-equivariance and the sector and parity
rules of \cref{sec:sectors}. Morphisms are even maps intertwining
both the even and the odd actions. In particular they preserve
weights. Tensor products use \eqref{eq:delta} and the primitive
coproduct on $\g_0$. For example the mixed anticommutator on a
tensor product is
\[
 \delta_{ij}\big((Z-Z^{-1})\otimes Z+Z^{-1}\otimes (Z-Z^{-1})\big)
       =\delta_{ij}\big(Z\otimes Z-Z^{-1}\otimes Z^{-1}\big),
\]
as required for the sum of sectors. We write $\QQ^{(n)}$ for sector
$n$. In particular $\QQ^{(0)}$ has the underlying tensor category of
$\QQ_s$. The sector operator $Z$ is group-like. The antipode negates
primitive even generators and sends $\mathsf{E}_i$ to $-\mathsf{E}_i Z^{-1}$ and $\mathsf{F}_i$
to $-Z\mathsf F_i$. Its square is the identity. We use $D$ for
the left dual given by this antipode.
Kernels and cokernels of the even intertwiners inherit the weight
and sector decompositions, so $\QQ$ is abelian. Its unit is a
one-dimensional simple object. Write $S$ for the antipode. On the dual the weights are negated.
Since $Z$ is central,
$\{S(\mathsf E_i),S(\mathsf F_j)\}=\delta_{ij}(Z-Z^{-1})$.
Supertransposition negates the anticommutator of two odd maps,
while $Z$ acts on the dual by the transpose of $Z^{-1}$.
This proves \eqref{eq:cliff} on the dual, including the vanishing
relations between generators of the same kind.

\spc\emph{Braiding.}
We claim that the braiding on $\QQ$ is $P R$, where
\begin{align}
  R&=D_0\exp\left(-\sum_i \mathsf{E}_i\otimes \mathsf{F}_i\right),\label{eq:Rend}\\
 D_0\big|_{(\lambda+nx\delta,\mu+r x\delta)}
   &=s^{|\lambda||\mu|}z^{-n\mu_d-r\lambda_d}w^{nr} .\nonumber
\end{align}
To see the specialization on the letters, conjugate the root factors
of \eqref{eq:R} by \eqref{eq:sign}. At $h_*$ the even factors are
the identity since $q-q^{-1}=0$ and the even factorials are units.
Each odd factor is already regular in the form $1-e'_i\otimes f_i$.
With $\beta_i=\varepsilon_i-\delta$, its second term gains the sign
\[
 \frac{\sigma(\lambda,\mu)}
      {\sigma(\lambda+\beta_i,\mu-\beta_i)}
     =s^{1+\sum_{k>i}\lambda_k+\sum_{j=i}^m\mu_j}.
\]
This is the product of the two signs in \eqref{eq:odd-signs} on
the respective input weights. Thus the odd factors become
$1-\mathsf{E}_i\otimes \mathsf{F}_i$. Their nonconstant terms commute and square to
zero, giving the exponential.

The super flip interchanges the two slots of the remaining tensor
sign. The ratio $\sigma(\lambda,\mu)/\sigma(\mu,\lambda)$ changes
the integral Cartan sign to $s^{|\lambda||\mu|}$. The mixed and
quadratic terms in the full weight pairing give the powers of $z$
and $w$ in $D_0$. This calculation applies also on the dual lattices.
The limiting matrix is invertible, so the inverse crossings are regular
as well.

We check the braiding on arbitrary modules of $\QQ$. For this calculation and the hexagon check below, write
$X=-\sum_i \mathsf{E}_i\otimes \mathsf{F}_i$. From \eqref{eq:cliff} we get
\[
 e^X\Delta \mathsf{E}_i e^{-X}=\mathsf{E}_i\otimes Z^{-1}+1\otimes \mathsf{E}_i,\qquad
 e^X\Delta \mathsf{F}_i e^{-X}=\mathsf{F}_i\otimes1+Z\otimes \mathsf{F}_i .
\]
Indeed, $[X,1\otimes \mathsf{E}_i]=-\mathsf{E}_i\otimes(Z-Z^{-1})$ and
$[X,\mathsf{F}_i\otimes1]=(Z-Z^{-1})\otimes \mathsf{F}_i$. The other first
commutators and all iterated ones vanish. Conjugation by $D_0$ sends
$\mathsf{E}_i\otimes1$ to $\mathsf{E}_i\otimes Z$ and $1\otimes \mathsf{E}_i$ to $Z\otimes \mathsf{E}_i$,
with inverse factors for $\mathsf{F}_i$. This gives the opposite coproducts.
The even invariance follows from contraction.

For the two hexagons write $D_{ab}$ for $D_0$ on positions $a,b$.
Its entries are multiplicative in each weight. In $R_{13}R_{23}$
and $R_{13}R_{12}$ the respective conjugations are
\[
 D_{23}^{-1}X_{13}D_{23}=-\sum_i \mathsf{E}_i\otimes Z\otimes \mathsf{F}_i,\qquad
 D_{12}^{-1}X_{13}D_{12}=-\sum_i \mathsf{E}_i\otimes Z^{-1}\otimes \mathsf{F}_i .
\]
The first sum commutes with $X_{23}$ and the second with $X_{12}$.
Adding these exponents gives $(\Delta\otimes1)X$ and
$(1\otimes\Delta)X$, respectively, by \eqref{eq:delta}. This proves
$(\Delta\otimes1)R=R_{13}R_{23}$ and $(1\otimes\Delta)R=R_{13}R_{12}$.

\spc\emph{Twist.}
Let $u$ be the Drinfeld isomorphism as in the proof of \cref{prop:ribbon}.
Define
\[
      \theta=u^{-1}\iota\,s^{m|\lambda|}Z^{-m},
\]
where $\iota$ denotes the signed vector-space bidual map. On the letters and their duals this formula specializes the generic twist used in the proof of \cref{prop:ribbon}. Indeed, the generic pivot there acts by $q^{(2\rho,\cdot)}$ relative to $\iota$, where
$2\rho=\sum_i(m-2i)\varepsilon_i+m\delta$, and $q^{(2\rho,\cdot)}$ becomes $s^{m|\lambda|}Z^{-m}$ at $h_*$.
The sign changes to the bidual cancel because
$\sigma(\lambda,-\lambda)=\sigma(-\lambda,\lambda)$.
The resulting pivot relative to $\iota$ is central and group-like,
giving balancing. On a highest vector of full weight $\nu$ only
the Cartan term contributes to the Drinfeld map, so the twist acts
by $q_*(C(\nu))$. In sector zero,
\[
          u=\iota\,s^{|\lambda|}\exp\left(-\sum_i \mathsf{F}_i \mathsf{E}_i\right).
\]
Indeed, the super flip and the antipode turn the term
$-\mathsf{E}_i\otimes \mathsf{F}_i$ into $-\mathsf{F}_i \mathsf{E}_i$ in $u$. The distinct pairs commute
as even exterior products. This proves
\eqref{eq:target-c}--\eqref{eq:target-t}, including the exponent
$m-1$ in the twist. In sector zero the antipode sends $\mathsf{F}_i\mathsf{E}_i$ to $-\mathsf{E}_i\mathsf{F}_i=\mathsf{F}_i\mathsf{E}_i$.
Since also $s^{N|\lambda|}=s^{-N|\lambda|}$, the twist respects duals
in this sector.

On the quantum side we also write $A,B$ for the specialized modules
of highest weights $x\delta,(x+1)\delta$. Their highest lines are
even and odd, respectively.

\begin{lemma}[Nonzero quantum sectors]\label{lm:semicliff}
For $n\ne0$ the category $\QQ^{(n)}$ is semisimple. Its simple
objects have the form $\Lambda U\otimes S$, where $S$ is a simple
$\g_0$-module in the sector and is killed by all $\mathsf{E}_i$.
The character rule \eqref{eq:chars} holds for the corresponding
words. The twist respects duals in these sectors.
\end{lemma}
\begin{proof}
Since $c_n=z^n-z^{-n}\ne0$, the relations \eqref{eq:cliff} give the
full matrix algebra on $\Lambda U$. Indeed, $\mathsf{F}_i$ acts by exterior
multiplication and $\mathsf{E}_i$ by $c_n$ times contraction. The product of
the projections $\mathsf{E}_i\mathsf{F}_i/c_n$ projects onto the exterior vacuum.
Multiplication and contraction then produce all matrix units, and
the ordered monomials bound the dimension by $2^{2m}$.

For a module $M$, the common kernel $S$ of the $\mathsf{E}_i$ is stable under
$\g_0$. Applying ordered $\mathsf{F}_i$ gives the factorization
$M\cong\Lambda U\otimes S$ equivariantly. This proves semisimplicity
and the character rule by cancellation of $\operatorname{ch}\Lambda U$.
In particular the two specialized modules above are simple.

The dual of a simple of highest weight $\nu$ has highest weight
$2\rho_1-w_0\nu$, from the lowest line in exterior degree $m$.
Here $w_0$ reverses the first $m$ coordinates. The identity
$2\rho_1-w_0\nu+\rho=-w_0(\nu+\rho)$ gives the same Casimir value,
hence the same twist.
\end{proof}

\subsubsection*{Two projective covers}
When the two sectors cancel, the odd operators generate an exterior
algebra. On its regular module the top exterior degree gives a map
from the head to the socle.

\begin{lemma}[Recovery of a coevaluation]\label{lm:regular}
On the quantum side, $DA\otimes A$ and $DA\otimes B$ are the
projective covers of $\one$ and $\C_\delta$, respectively.
For $L=A$ or $B$ put $T=L\otimes DL$. Let $\ev_L:DL\otimes L\to\one$ be the left evaluation, $v:\one\to T$
its coevaluation and
$a=\ev_L c_{L,DL}(\theta_L\otimes\id_{DL}):T\to\one$ the right
evaluation. There is a nonzero scalar $\gamma_L$ such that
\begin{equation}\label{eq:recover}
                  v a=\gamma_L(\theta_T-\id_T)^m .
\end{equation}
\end{lemma}
\begin{proof}
In sector zero put $H=\Lambda(U^*\oplus U)$. Take two positive
letters $L_1,L_2$ of highest weights $a_1\delta,a_2\delta$.
Let $\psi$ be the covector dual to the first highest vector and
let $v_2$ be the second highest vector. We claim that
\[
 DL_1\otimes L_2
     \cong H\otimes\C_{(a_2-a_1)\delta}
     \cong\Ind_{\g_0}^{\mathfrak d}\C_{(a_2-a_1)\delta},
\]
with generator $\psi\otimes v_2$. First apply the diagonal $\mathsf{F}_i$.
They kill $\psi$ on the first factor, so generate the entire second
factor. Next apply ordered $\mathsf{E}_i$. Grade the first factor by the
degrees of the exterior monomials to which its basis is dual.
The terms of highest degree put every $\mathsf{E}_i$ on $\psi$. They give
a basis there by \eqref{eq:cliff} in sector $-1$. This triangular calculation
proves freeness, and the generator spans the stated $\g_0$-line.

By adjunction, induction from the semisimple category of allowed
$\g_0$-modules gives a projective. The ideal $H_{>0}$ of positive
exterior degree is nilpotent and stable under $\g_0$. On any simple
module $S$ the submodule $H_{>0}S$ must therefore be zero. For the
induced module the quotient by the action of this ideal is precisely
the generating line. Thus the projective has simple head, which proves
the assertions about covers.

By braiding, $T$ is free over $H$ on a trivial line. Its socle is the
top exterior line, the common kernel of all the odd generators.
Both the head and the socle are trivial. The total weight of $T$
is zero, so \eqref{eq:target-t} gives
\[
 (\theta_T-\id)^m=\left(\sum_i \mathsf{F}_i \mathsf{E}_i\right)^m
                =m!\, \mathsf{F}_1 \mathsf{E}_1\cdots \mathsf{F}_m \mathsf{E}_m\ne0 .
\]
This endomorphism factors through the head and into the socle.
So does $va$, since $a$ is epic and $v$ is nonzero. The space of
such maps has dimension one, proving \eqref{eq:recover}.

For the signs, let $p=0,1$ for $L=A,B$, respectively. On the tensor
of the highest vector with its dual covector, the right evaluation
is $(-1)^p s^{mp}z^{-m}$ by the pivot. In the displayed power the
coefficient of this same tensor is $m!z^{-m}(z^{-1}-z)^m$.
Indeed, a term with $\mathsf{E}_i$ on the first factor vanishes, since it
precedes $\mathsf{F}_i$ in the order of application, anticommutes there with
$\mathsf{F}_j$ for $j\ne i$, and kills the highest vector. Any remaining term
with an $\mathsf{F}_i$ on the first factor changes its weight. Acting only on
the second factor gives $z^{-1}$ from each coproduct of $\mathsf{F}_i$ and
two cancelling parity signs per pair. On the covector, killed by
$\mathsf{F}_i$, the operator $\mathsf{F}_i \mathsf{E}_i$ acts by $z^{-1}-z$. The coefficient
of the original tensor in the ordinary left coevaluation is one. Thus
\[
 \gamma_L=\frac{(-1)^p s^{mp}}{m!(z^{-1}-z)^m}.
\]
Rescaling the evaluation and inversely rescaling the coevaluation
leaves this scalar unchanged.
\end{proof}

\begin{remark}[One target for all orders]\label{rem:target}
Over $\C[v,v^{-1}]$ use the even form of \cref{sec:integral}, with all
$v^{\pm E_{jj}}$ for $j=1,\dots,m,\delta$ and the even simple-root
Cartan binomials. Adjoin $e'_m=(v-v^{-1})e_m$ and $f_m$.
This is the odd normalization of \cite[Sections~1.2 and~1.5]{FTWY26},
with additive parity lift one on the odd simple root and zero on
the even simple roots. We keep the Cartan convention of
\cref{sec:integral}.

Indeed, the PBW straightening of \cref{sec:integral} works with all $e_i$
replaced by $e'_i$. The mixed recursion starts with
$\{e'_m,f_m\}=K_m-K_m^{-1}$, and independence follows over $\C(v)$.
The coproduct and antipode preserve this form.

We retain all integral weight labels and the prescribed Cartan actions.
At $v=q$ with $q^2\ne1$ the rescaling is invertible. At $q=s=\pm1$ the
even factorials are units, the torus acts by the prescribed signs, and
the changes of generators above are invertible on each labeled space.
In these generators the straightening relations are the even enveloping
algebra relations, even equivariance and the exterior relations, with
the same ordered PBW monomials. Thus the labeled modules are exactly the
objects of $\QQ_s$, with the limiting braiding computed above.
\end{remark}

\subsection{Positive words on the quantum side}\label{sec:pos}

All letters of a positive word belong to sector one.
The diagonal odd operators act by multiplication and contraction
along one direction in the space indexing the letters. The other
directions determine the endomorphism algebra.

For a positive word $P_+$ of length $r\ge1$ the underlying
superspace, up to the highest lines, is
\[
           \Lambda(U\otimes\C^r).
\]
Use the tensor order for the exterior factors. For every $j$ multiply
the $j$th copy of $U$ by $-1$ once for each odd highest line
among the first $j-1$ letters. This accounts for passing
an odd generator through the preceding highest lines, leaving the
usual exterior signs.

Equip $\C^r$ with the standard symmetric bilinear form and write
$b_j$ for its coordinate vectors. By \eqref{eq:delta} the diagonal
$\mathsf{F}_i$ acts by exterior multiplication by $\mathsf{F}_i\otimes p$, where
\[
       p=\sum_{j=1}^r z^{1-j}b_j .
\]
The diagonal $\mathsf{E}_i$ contracts the $U$-coordinate against its
dual basis vector and the $\C^r$-coordinate against the functional
with entries $(z-z^{-1})z^{r-j}$, proportional to $p^t$.
Put $H_r=p^\perp$. Since $z>1$, we have the orthogonal decomposition
$\C^r=\C p\oplus H_r$ with both summands nondegenerate.
The common kernel of the $\mathsf{E}_i$ is the exterior algebra on
$U\otimes H_r$, up to the highest lines. Hence \cref{lm:semicliff}
gives
\begin{equation}\label{eq:central}
 \End_{\QQ}(P_+)\cong
 \End_{\GL_m}\Lambda(U\otimes H_r).
\end{equation}
Indeed, the center of $\GL_m$ distinguishes the exterior degrees,
which determine the remaining coordinate and parity. The tensor
product of the fixed highest lines contributes the same character
on both sides of an endomorphism.

\begin{proposition}[Double crossings]\label{pr:full}
The positive double crossings of consecutive letters generate
\eqref{eq:central} as a unital algebra, including for different letters.
\end{proposition}
\begin{proof}
\emph{Recovering a degree operator.}
For a pair of letters with parameters $a,a'\in\{x,x+1\}$, the
relative exterior space has just one direction in $\C^2$. Its degree
$k$, $0\le k\le m$, contributes one simple summand of highest weight
\[
    -\sum_{j=m-k+1}^m\varepsilon_j+(a+a'+k)\delta.
\]
Its Casimir differs from the value at $k=0$ by $2k(1-k-a-a')$.
Since $a+a'\in2x+\Z$, balancing gives the double crossing eigenvalue
\[
                   q_*(-2aa')z^{-4k}.
\]
These eigenvalues are distinct. Interpolation therefore recovers the
operator acting by $k$ on relative degree $k$. At positions $i,i+1$
the relative direction is $u_i=b_i-zb_{i+1}$, perpendicular to $p$.
On an exterior monomial in a basis adapted to this line and its
orthogonal complement the eigenvalue is the number of factors from
$U\otimes\C u_i$. Since $u_i\perp p$, the restriction of this degree
operator to the common kernel in \eqref{eq:central} is
the infinitesimal exterior action of the rank-one projection
\[
               P_i=u_i u_i^t/(1+z^2)\quad\text{on } H_r .
\]

\spc\emph{Generating the endomorphisms.}
The $P_i$ generate $\gl(H_r)$ as a Lie algebra.
In fact $u_i^tu_{i+1}=-z$ and $u_i^tu_j=0$ for $|i-j|>1$.
Write $M_{ij}=u_i u_j^t$ and recall $u_i^tu_i=1+z^2$. For neighbors $i,j$,
the bracket of $M_{ii}$ and $M_{jj}$ gives $-z(M_{ij}-M_{ji})$, and
\[
 [M_{ii},M_{ij}-M_{ji}]=(1+z^2)(M_{ij}+M_{ji})+2zM_{ii}.
\]
Thus both $M_{ij}$ and $M_{ji}$ occur. For a longer chain use
$[M_{ij},M_{jk}]=(1+z^2)M_{ik}-(u_k^tu_i)M_{jj}$. The $u_i$ form a
basis of $H_r$, and the form there is nondegenerate. Hence these
operators span. For $r=1,2$ the claim follows from $\dim H_r=0,1$,
respectively.

For a partition $\lambda$ of $k$ let $\mathbf S_\lambda R$ be
the multiplicity space of the Specht module $S^\lambda$ in
$R^{\otimes k}$ with ordinary permutations. This defines the Schur
functor. Write $\lambda'$ for the transpose, obtained by exchanging
rows and columns. The exterior Cauchy decomposition,
indexed by partitions with at most $m$ rows of length at most $r-1$, is
\[
 \Lambda(U\otimes H_r)
   \cong\bigoplus_{\lambda\subseteq (r-1)^m}
            \mathbf S_\lambda U\otimes \mathbf S_{\lambda'} H_r .
\]
Indeed, in degree $k$ decompose $U^{\otimes k}$ and
$H_r^{\otimes k}$ by Schur--Weyl duality and take the sign component
for the diagonal action of the symmetric group. The sign
representation occurs once in the product of the two Specht modules
precisely when their partitions are transposes, and is absent
otherwise. The multiplicity spaces $\mathbf S_{\lambda'} H_r$
are pairwise inequivalent simples for $\gl(H_r)$. By the
finite-dimensional double centralizer theorem its enveloping algebra
acts by the full product of matrix algebras on them. This is the
commutant in \eqref{eq:central}.
\end{proof}

For example, if $m=2$ and $r=3$, the six partitions in a two-by-two square give multiplicity dimensions $1,2,1,3,2,1$ in the order $\varnothing,(1),(2),(1,1),(2,1),(2,2)$. The endomorphism algebra has dimension $20$, including for the word $ABA$.

Write $d_r$ for the dimension of the endomorphism algebra in
\eqref{eq:central}. By the exterior Cauchy decomposition,
\begin{equation}\label{eq:posdim}
 d_r=\sum_{\lambda\subseteq(r-1)^m}
           \big(\dim \mathbf S_{\lambda'}\C^{r-1}\big)^2 .
\end{equation}
We set $d_0=1$. The same dimension holds on the affine side by
\cref{lm:shift} and \eqref{eq:chars}. The next section compares the relations between diagrams
on the two sides and proves that products of the affine double
crossings span the affine endomorphism algebra.

\section{Comparison of invariant forms at order one}\label{sec:compare}

First we compare invariant forms built from evaluations,
braids and twists. The rank bound of \cref{lm:stack}
transfers their quantum relations to the affine side.
Next \eqref{eq:recover} recovers coevaluations and hence a
functor. The projective $A$ detects faithfulness, and equality
of dimensions gives fullness on words.
In this section, before \cref{sec:nat}, we use $\otimes$ also for affine fusion. For a word
$W$, let $p_A,p_B$ count occurrences of $A,B$ minus occurrences
of their respective duals. The total central weight
$(p_A+p_B)x+p_B$ vanishes exactly for \emph{balanced} words,
those with $p_A=p_B=0$. Thus
\[
 \HH_{\rm a}(W)=\Hom_\AC(W,\one),\qquad
 \HH_{\rm q}(W)=\Hom_\QQ(W,\one)
\]
vanish otherwise. A balanced word with $r$ positive letters can
be reordered as $DP_+\otimes P_+$. Bending an endomorphism $f$
gives the form $\ev_{P_+}(\id\otimes f)$, evaluating from the
innermost pair out. This identifies both dimensions with $d_r$
by \eqref{eq:posdim} and its affine counterpart.

A \emph{cap diagram} is obtained from $\id_\one$ by precomposition
with braids, letter twists and evaluations $DL\otimes L\to\one$
for $L=A,B$, tensored with identities. The reverse evaluation
uses a crossing and twist. By \cref{pr:full}, bending products of
double crossings and reordering proves that cap diagrams span
$\HH_{\rm q}(W)$.
\subsection{Evaluation at a collision}
On each side record a functional by the column of its values on a
fixed basis of the ambient tensor product. We compare the linear
relations among columns. The two sets of coordinates need not coincide.
The integral tests in the first row of \cref{tab:continuation}
determine identities of germs at $h=0$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Weight parameter & Level parameter & Data used\\
\midrule
$x\in2\Z_{>0}$ & irrational $h<0$ near $0$ & equivalence of \cref{thm:B}\\
variable $x$ & germs at $h=0$ & polynomial Taylor coefficients\\
fixed $x\in i\R_{>0}$ & $h$ from $0$ to $-b$ & continuation of matrices\\
fixed $x\in i\R_{>0}$ & $h=-b$ & actual forms in $\AC$ and $\QQ$\\
\bottomrule
\end{tabular}
\caption{From integral weights at irrational levels to the order-one specialization.}
\label{tab:continuation}
\end{table}

\begin{lemma}[Continuation of cap diagrams]\label{lm:analytic}
Fix the highest parities of $A,B$ to be even and odd, respectively.
Each cap diagram gives an affine and a quantum column, holomorphic
as germs in $h$ at zero with Taylor coefficients polynomial in $x$.
For fixed $x\in i\R_{>0}$ the columns continue meromorphically along
$[h_*,0]$, are regular at $h_*$ and there represent the actual
affine and quantum forms in the coordinates below.
\end{lemma}
\begin{proof}
\emph{Affine coordinates.}
At $h=h_*$ each letter is induced by \cref{lm:shift}. Write
$W_{\rm hor}$ for the tensor product of the horizontal modules,
using ordinary vector-space dual bases for negative letters.
Fix an ordered configuration of real points. Restrict the universal
flat map of the chosen bracketing to $W_{\rm hor}$, apply the form
and project onto the vacuum line. By \cref{prop:rational-universal,lem:coinv}, with
the vacuum at infinity as in \eqref{eq:twopoints}, this identifies
the affine forms with
\[
                 H(x)=\Hom_\g(W_{\rm hor},\C).
\]
As the points vary, \eqref{eq:Lminus} gives the right KZ equations
for the functional $f$
\[
         \partial_i f=h f\sum_{j\ne i}\frac{\Omega_{ij}}{z_i-z_j}.
\]
Here $f$ acts on vectors from the left, so $f\Omega_{ij}$ denotes
precomposition by $\Omega_{ij}$. Reassociation identifies the same
solutions. A braid acts by continuation and the endpoint super
permutation (\cref{thm:rational-braided}).
First take the real points in the common region preceding
\cref{prop:rational-universal}. Bracket the neighbors $z_j,z_{j+1}$
first and center the insertion at $z_{j+1}$. During the half-turn
about their midpoint both points remain within distance
$d=z_j-z_{j+1}$ of this center. Every other point is farther
than $d$ by the gap inequalities. Thus \cref{prop:rational-insertion}
applies throughout the turn, with the logarithm continued along
the path. Transport in the ordered real chamber gives the braid
at the chosen configuration.
The twist of a letter of highest weight $\nu$ is $e^{\pi ih C(\nu)}$.

At separation one normalize each left evaluation to restrict to
$\varphi\otimes u\mapsto\varphi(u)$ on $K_a^*\otimes K_a$.
This is possible since the space of forms on each pair is
one-dimensional and restriction is an isomorphism. The corresponding
coevaluation is now fixed by the triangle identities.

\spc\emph{Inserting an evaluation.}
We insert a dual pair into a solution on the shorter word.
Place the pair at $w_0+\tau,w_0$ and hold the other points fixed.
The equation in $\tau$ is
\[
    \tau f'=f\,B(\tau),\qquad
    B(\tau)=\sum_{j\ge0}B_j\tau^j,\qquad B_0=h\Omega_{\rm pair}.
\]
By \cref{lem:paircalc} with $t=0$, the possible Casimir values on
$K_a^*\otimes K_a$ for $a=x,x+1$ are
\begin{equation}\label{eq:capvalues}
                     c_i(0)=2i(m-i),\qquad 0\le i\le m .
\end{equation}
The value zero occurs at both ends of the list. The calculation
\eqref{eq:pairpoly} uses a filtration, so no diagonalizability is
assumed. Since $2\Omega_{\rm pair}=C_{\rm pair}-2C(a\delta)\id$,
this also determines the possible eigenvalues of $B_0$.

Let $f_0$ be the shorter form with ordinary evaluation on the two
inserted positions. Since evaluation is invariant and the Casimir
has the same value on a letter and its dual, we have
\[
 f_0 B_0=\alpha f_0,\qquad \alpha=-h C(a\delta).
\]
This is the exponent for the vacuum. Substituting
$f=\tau^\alpha\sum_{n\ge0} f_n\tau^n$ gives
\begin{equation}\label{eq:caprec}
    f_n\big((n+\alpha)\id-B_0\big)=
                \sum_{j=1}^n f_{n-j} B_j \qquad(n\ge1).
\end{equation}
The possible eigenvalues of the operator on the left are
\[
                    n-hi(m-i),\qquad 0\le i\le m.
\]
For real $h\le0$ they are at least $n$. Thus the vacuum exponent has
no obstruction at any positive step, even at $h=-b$. Repeated
eigenvalues and nilpotent parts of $B_0$ do not affect invertibility.

\spc\emph{Convergence and the value at the endpoint.}
This is the recurrence \eqref{eq:recursion} with exponent $\alpha$.
The uniform $O(1/n)$ inverse estimate and the convergent majorant in
the proof of \cref{lem:regular} apply on compact subsets near the segment.
They also apply locally in $x$, by \eqref{eq:pairpoly}. By flatness of the KZ connection the covariant derivatives in
the other variables, including $w_0$, satisfy the same equation in
$\tau$. Their leading terms vanish. Indeed, the terms involving the
pair at $\tau=0$ use its total $\g$-action, which the evaluation
annihilates, and the shorter form is flat. Uniqueness in
\eqref{eq:caprec} makes these derivatives zero. Fix a logarithm of $\tau$ and continue along fixed
paths to the chosen configuration.

At $h=h_*$ bracket the pair first and apply the normalized evaluation.
Allow all the ordered real points to vary, writing the pair as
$w_0+\tau,w_0$. Impose $0<\tau$ and $\tau<|z_k-w_0|$ for each
exterior point $z_k$. This is a convex domain, since the order
fixes the sign of each $z_k-w_0$. It contains the common region.
There the map of the chosen bracketing equals the one obtained by inserting
the evaluated pair last, by the change of insertion order in the proof of
\cref{thm:rational-braided}. The continued bracketed map
and the inserted map are flat on this domain and therefore agree
throughout it. We may now fix the exterior points and let
$\tau$ decrease to zero.
On the horizontal spaces, the intervening map to the completed vacuum
has powers $\tau^{\alpha+n}$, $n\ge0$, by scaling. There are no
logarithms because $L_0$ is diagonal on the vacuum and on the
two inducing spaces. The unit constraint gives $f_0$, and
\cref{prop:rational-insertion} gives a flat solution. Uniqueness in
\eqref{eq:caprec} identifies it with the solution just constructed.
The same argument applies at negative irrational $h$ for integral
test letters. At intermediate parameters we only interpolate solutions.

\spc\emph{Polynomial dependence at zero.}
In the exterior PBW bases of the horizontal Kac modules and their
duals the action matrices are polynomial in $x$. Both $B_j$ and
$\alpha$ are linear in $h$, with polynomial degrees in $x$ bounded
independently of $j$. At $h=0$ the operators inverted in
\eqref{eq:caprec} are $n\id$. Expanding their inverses at zero, we see
that a term of Taylor order $k$ uses at most $k$ factors of the
coefficients of $h$ beyond the input data. Thus the degrees in $x$
at fixed $k$ are bounded independently of $n$.

The factor $\tau^\alpha$ has the same property for a fixed logarithm.
The locally uniform sums retain this degree bound, by interpolation
at finitely many values of $x$. Along the remaining fixed paths,
iterated integrals of the KZ equation give the same conclusion.
Induction over the insertions proves polynomial dependence in the
ambient bases.

\spc\emph{The quantum columns.}
Use the negative odd PBW bases and the Hopf dual bases. At zero the
unscaled odd action matrices are regular. Their entries use powers of
$q,q^a$ and quantum integers $[a+j]$ for integral $j$. The sine
quotient gives Taylor coefficients polynomial in $a$. The even
factorials are units at zero and each Cartan exponent has degree at
most two in $x$. Thus the finite root factors, the antipode and the
letter twists all have the required Taylor property.

The matrices are meromorphic in $h$. At $h_*$ an unscaled odd
action may have a pole, but the root factors in \cref{sec:q} give
regular crossings and inverse crossings in the original PBW
coordinates. Evaluation is the ordinary dual pairing and the twist
on a letter is given by its highest weight. Hence all the diagram
columns are regular at $h_*$. For a finite list of diagrams, deleting
their poles from a sufficiently small bounded neighborhood of
$[h_*,0]$ leaves a connected domain containing both endpoints.

Finally \eqref{eq:sign} identifies the specialized tensor products.
On a dual pair of integral parts $-\lambda,\lambda$ the tensor map
introduces $\sigma(-\lambda,\lambda)$ in evaluation. Identifying the
dual spaces by the inverse sign restores the ordinary pairing.
Consequently the transport applies the same invertible change of
coordinates to every column of a fixed word.
\end{proof}

\subsection{Relations between diagrams}\label{sec:rankone}

Fix $W=DP_+\otimes P_+$ with $r\ge1$ positive letters and write
$d=d_r$. Denote the affine and quantum columns of a diagram $g$
by $c_{\rm a}(g)$ and $c_{\rm q}(g)$. We specialize at a fixed
$x_0\in i\R_{>0}$.

\begin{lemma}[Integral tests]\label{lm:onetest}
For every positive even integer $x$ and all negative irrational real $h$ sufficiently close to zero, the affine and quantum spaces of forms both have dimension $d$. There is an isomorphism taking each cap diagram to itself and intertwining braid precomposition.
\end{lemma}
\begin{proof}
At the test integers both prescribed highest parities agree with the integral convention. By \cref{thm:dk,thm:fusion} the categories are equivalent and the two letters are identified. Indeed, for a positive integer $a$ we have
\[
 K_a\simeq\Lambda^{m+a-1}V\otimes\Ber^{-1}
\]
by highest weight, dimension and typicality. As in the proof of
\cref{lem:generic}, the Hecke antisymmetrizer identifies the exterior
powers near $h=0$ and the double braiding with $V_q$ distinguishes
the integral powers of the Berezinian. This works for both $a=x$
and $a=x+1$. Choose the induced identifications on duals to match
the evaluations. If the evaluations for $A$ and $B$ are rescaled independently, all cap
diagrams of a fixed source are multiplied by the same nonzero scalar,
since the source fixes the number of evaluations of each kind.

Bending reduces the dimension calculation to endomorphisms of
the positive horizontal tensor product. The tensor identity gives
a Kac filtration with inducing character \eqref{eq:chars} for
$t=0$, by the same cancellation. In the $r-1$ exterior factors
each first coordinate decreases by at most $r-1$ in total, and the
last coordinate is at least $rx$. Thus every odd pairing is at least
$rx-(r-1)>0$. All Kac
factors are simple projectives, so the filtration splits.
The exterior Cauchy decomposition in \cref{pr:full} gives dimension
$d$.
\end{proof}

\begin{lemma}[Specialization of relations]\label{lm:stack}
At $(h_*,x_0)$ every linear relation among quantum cap diagrams holds among their affine counterparts.
\end{lemma}
\begin{proof}
For a finite list $g_1,\ldots,g_t$ form the matrix
\[
 \begin{pmatrix}
 c_{\rm a}(g_1)&\cdots&c_{\rm a}(g_t)\\
 c_{\rm q}(g_1)&\cdots&c_{\rm q}(g_t)
 \end{pmatrix}.
\]
At each integral test the upper and lower matrices have the same
kernel by \cref{lm:onetest}, so the whole matrix has rank at most
$d$. Every $(d+1)$-minor vanishes as a germ in $h$ at zero for
every positive even integer $x$. Its Taylor coefficients are
polynomials in $x$ by \cref{lm:analytic}. They vanish identically.
Fixing $x=x_0$ and continuing in $h$ now gives the same rank
bound at $h_*$.

Enlarge the list by $d$ diagrams forming a quantum basis at
$(h_*,x_0)$, available by \cref{pr:full}. The quantum rows already
span a space of dimension $d$, so they span the row space of the
whole matrix. Every relation among the original quantum columns
therefore holds on the affine side.
\end{proof}

This argument gives a map from quantum to affine forms.
Its injectivity will follow from faithfulness of the resulting functor.

\subsection{The functor on words}
For $L=A,B$ set $T=L\otimes DL$. Write $\ev_L$ for the left
evaluation and $v:\one\to T$ for its coevaluation. The right
evaluation $a:T\to\one$ is the cap diagram
\[
        a=\ev_L c_{L,DL}(\theta_L\otimes\id_{DL}).
\]
Let $u_L:L\to D^2L$ be the Drinfeld isomorphism, characterized by
$\ev_{DL}(u_L\otimes\id_{DL})=\ev_Lc_{L,DL}$. The pivotal map
$j_L=u_L\theta_L$ satisfies
$\ev_{DL}(j_L\otimes\id_{DL})=a$. Thus we may use $L$ as the
left dual of the negative letter $DL$, with evaluation $a$.
For a word we take the dual letters in reverse order and evaluate
successively from the innermost pair. In particular this identifies
$DT=D^2L\otimes DL$ with $T$, and
\begin{equation}\label{eq:evT}
 \ev_T=a(\id_L\otimes\ev_L\otimes\id_{DL}),\qquad
 \ev_T(\id_{DT}\otimes v)=a,
\end{equation}
where the second equation follows from $(\ev_L\otimes\id_{DL})(\id_{DL}\otimes v)=\id_{DL}$.

\begin{proposition}[Comparison on words]\label{co:words}
There is a braided monoidal equivalence from the words in $\QQ$
to the words in $\AC$, compatible with the twists. It matches
corresponding letters and cap diagrams and extends to finite sums
and direct summands.
\end{proposition}

\begin{proof}
\emph{The map on forms.}
For every balanced word $W$ the quantum cap diagrams span
$\HH_{\rm q}(W)$. Reorder the letters by an invertible braid
and apply \cref{lm:stack}. We obtain a well-defined linear map
\[
 \Psi_W:\HH_{\rm q}(W)\longrightarrow\HH_{\rm a}(W)
\]
sending each cap diagram to its affine counterpart. For the empty
word this is the identity of $\C$, and for an unbalanced word both
spaces vanish. We suppress $W$ in the notation. By construction $\Psi$ commutes
with insertion of evaluations and with precomposition by braids and
twists. It respects tensor products of forms, since juxtaposing two
cap diagrams gives a cap diagram.

\spc\emph{Coevaluations.}
We next show that $\Psi$ commutes with insertion of a coevaluation.
Bend the quantum endomorphism identity \eqref{eq:recover} to a form
on $DT\otimes T$. By \eqref{eq:evT} the resulting identity is
\begin{equation}\label{eq:test}
 a\otimes a
    =\gamma_L\,\ev_T\big(\id_{DT}\otimes(\theta_T-\id_T)^m\big).
\end{equation}
Both sides are now linear combinations of cap diagrams. Indeed,
balancing writes $\theta_T$ as the double crossing times the
letter twists. Hence \eqref{eq:test} holds on the affine side with
the same scalar. Unbending it gives
$va=\gamma_L(\theta_T-\id_T)^m$ there as well.

For a form $f$ on a word containing $T$, write $f\circ v$ for
insertion of $v$ at those positions. Use similar notation for
other insertions, omitting identities on the remaining letters.
Then
\[
 \Psi(f\circ v)\circ a=\Psi(f\circ v\circ a)=\gamma_L\,\Psi(f)\circ(\theta_T-\id_T)^m=\Psi(f)\circ v\circ a .
\]
The right evaluation $a$ is nonzero and the unit is simple, so
$a$ is epic. Tensor products preserve this epimorphism. Cancelling
it gives $\Psi(f\circ v)=\Psi(f)\circ v$. The coevaluation in the reverse order is
$(\id_{DL}\otimes\theta_L)c_{L,DL}v$, so $\Psi$ also respects that
insertion. Iterating gives the coevaluations of arbitrary words.

\spc\emph{The functor.}
For a map $f:W\to W'$ put
$\widehat f=\ev_{W'}(\id_{DW'}\otimes f)$.
Define the image of $f$ to be the map corresponding to
$\Psi(\widehat f)$ under affine duality. Identities correspond to
evaluations. If $g:W'\to W''$ and $v_{W'}:\one\to W'\otimes DW'$
is the coevaluation, the triangle identity gives
\[
 \widehat{gf}=(\widehat g\otimes\widehat f)
   (\id_{DW''}\otimes v_{W'}\otimes\id_W).
\]
For $k:Y\to Y'$ identify $D(W'\otimes Y')$ with $DY'\otimes DW'$.
Naturality of the braiding with respect to $\widehat f$ gives
\[
 \widehat{f\otimes k}=(\widehat k\otimes\widehat f)
       (\id_{DY'}\otimes c_{DW'\otimes W,Y}).
\]
Indeed, moving $Y$ past the two inputs of $\widehat f$ before
applying it gives the same form as applying $\widehat f$ in place.
Both constructions commute with $\Psi$. The resulting monoidal
functor preserves braidings and twists since their forms are cap
diagrams. Extend it additively and split idempotents.

\spc\emph{Bijectivity.}
We use the full subcategory on the quantum words and their finite
sums and summands. In particular it contains every map from $A$ to
any of its objects. The object $A$ is projective in
$\QQ$ by semisimplicity of its sector, and $\Psi(A)=A\ne0$.
Thus \cref{lem:detect} gives faithfulness. On a balanced word
with $r$ positive letters both form spaces have dimension $d_r$.
Injectivity therefore gives bijectivity on forms and hence on all
maps between words. This passes to their finite sums and summands.
\end{proof}

\subsection{The equivalence of the enlarged categories}
\begin{lemma}[Generation by the two letters]\label{lm:words-order-one}
In $\AC$ and in $\QQ$ every simple object is a composition factor of a word in $A,B,DA,DB$.
So in both categories every projective object is a direct summand of a finite sum of objects $A\otimes W$ with words $W$, and there are enough projective objects.
\end{lemma}
\begin{proof}
\emph{Sector zero of $\AC$.}
By \cref{lem:paircalc} with $a=x$, $t=1$ the module
$K_x^*\otimes K_{x+1}$ has a Kac filtration with one quotient
$K(\varepsilon_1)$. The natural module $V$ is a quotient of
this Kac module. By duality $V^*$ is a composition factor of
$K_{x+1}^*\otimes K_x$.

Every simple $L(\mu)$ of $\cF$ occurs in a tensor product of
copies of $V,V^*$ by Steps 3 and 5 in the proof of \cref{thm:dk},
applied to the ordinary tensor product of $\g$-modules. Hence
$L(\mu)$ occurs in a product of $K_x,K_{x+1}$ and their duals.
By \cref{prop:weyl-filtration} the horizontal inducing spaces of
the corresponding affine word have, together, the same composition
factors as this product. Exactness of $V_\kappa$ makes
$V_\kappa(L(\mu))$ a subquotient of the word, and then so is
$L_\kappa(\mu)$.

\spc\emph{Sector zero of $\QQ$.}
The simples are the simple $\g_0$-modules with zero odd action.
By \cref{lm:regular}, $DA\otimes B$ restricts to
$\Lambda(U^*\oplus U)\otimes\C_\delta$. It therefore has
composition factors $\C_\delta$ and
$U^*\otimes\C_\delta\cong\C^m$. The natural $\gl_m$-module and its dual give all integral
$\gl_m$-simples by Schur functors and determinant shifts. The line
$\C_\delta$ and its dual give any integral last coordinate.
Exactness of tensor products therefore gives every simple in
sector zero as a composition factor of a word.

\spc\emph{Other sectors.}
A simple object $S$ in sector $n>0$ is a quotient of
$A\otimes(DA\otimes S)$ by the right evaluation. Exactness of
tensoring makes it a composition factor of $A\otimes L$ for
some simple constituent $L$ of $DA\otimes S$ in sector $n-1$.
Use induction on $n$. For $n<0$ exchange $A$ and $DA$.

In both categories $A$ is simple and projective by semisimplicity
of its sector. The second assertion follows from \cref{lem:oneproj}.
\end{proof}

\begin{proposition}[Equivalence preserving the sectors]\label{pr:equiv}
The comparison in \cref{co:words} extends to a braided equivalence
with twist $\AC\simeq\QQ$ preserving sectors and total central weights.
\end{proposition}
\begin{proof}
On both sides the projectives are precisely the summands of finite
sums of $A\otimes W$ for words $W$. One direction is
\cref{lm:words-order-one}, the other follows from projectivity of
$A$ and rigidity. Thus \cref{co:words} restricts to an equivalence
between the projective objects.

In \cref{lem:recon} take $T=A\otimes DA$ and its right evaluation.
This map is epic on both sides, being nonzero with simple target.
We obtain the desired extension. Each word has the same sector and
total central weight on the two sides, and we can take summands
and projective presentations within each component.
\end{proof}

\subsection{The natural induction at order one}\label{sec:nat}
Let $\Phi:\AC\to\QQ$ denote the equivalence in \cref{pr:equiv},
oriented from affine to quantum modules. To finish
\cref{thm:A}\textup{(b)}, we must identify the image of
$X=V_\kappa(V)$. We first compute its length. We then use a
projective cover to determine its head. The direction of the
extension will determine the remaining highest weight.

\spc\emph{Two constituents.}
Let $C_1$ be the affine simple in sector one of highest weight
$x\delta+\varepsilon_1$. Since $V$ restricts to
$\C^m\oplus\C_\delta$, \eqref{eq:chars} and \cref{lm:shift} give
\[
                         A\ox X\cong C_1\oplus B .
\]
On the quantum side, every simple in sector zero is a simple
$\g_0$-module with zero odd action. Tensoring it on the left
with $A$ gives the sector-one simple of highest weight shifted by
$x\delta$, by \cref{lm:semicliff}. Distinct simples stay distinct.
Since tensoring is exact and $\Phi$ matches $A,B$, the object
$\Phi(X)$ has two distinct composition factors. One is $\C_\delta$,
corresponding to $B$. Write $L$ for the other, so that
$A\otimes L\cong\Phi(C_1)$.

The twist determines the last coordinate of $L$.
In sector $n\ne0$, on either side, a simple of highest weight
$(a_1,\ldots,a_m\mid nx+d)$ has twist of absolute value
\begin{equation}\label{eq:order-one-twist-modulus}
             \exp\bigl(-\pi b n\,\operatorname{Im}(x)(2d+m)\bigr).
\end{equation}
Indeed, the only nonreal contribution to its Casimir comes from
$-(nx+d)(nx+d+m)$. Comparing $A\otimes L$ with $C_1$ forces
$d=0$. Thus $E_{\delta\delta}$ acts on $L$ by zero.

\spc\emph{Identifying the head.}
By \cref{lm:regular}, $DA\otimes B$ is the projective cover of
$\C_\delta$ on the quantum side. Its affine counterpart $DA\ox B$
therefore has a simple head. To identify it, consider the
coinvariants $K_x^*\otimes K_{x+1}$ given by
\cref{prop:rational-fusion}.
Use \cref{lem:paircalc} with $a=x$, $t=1$. Among the Kac quotients the
unique smallest Casimir value occurs at $i=0$, since
\[
          c_i(1)-c_0(1)=2i(m+1-i)>0\qquad(1\le i\le m).
\]
Taking the generalized eigenspace is exact on the filtration,
so the space for $c_0(1)$ is the unique surviving quotient $K(\delta)$.
On the coinvariants $L_0=C/(2\kappa_*)$. Since $\kappa_*<0$,
$c_0(1)$ gives the largest $L_0$-eigenvalue. In \cref{lem:free} choose the
least remaining eigenvalue at each step. By \cref{prop:weyl-filtration}
the last Weyl quotient is $V_\kappa(K(\delta))$.
Thus $DA\ox B$ surjects onto $L_\kappa(\delta)$.
Its head must be this quotient, giving
$\Phi(L_\kappa(\delta))=\C_\delta$.

The natural induction $X$ has simple head
$L_\kappa(\varepsilon_1)$. Indeed, its lowest space is simple
and generates $X$. Every proper submodule misses that space and
the sum of all proper submodules still misses it by the grading.
As $L_\kappa(\varepsilon_1)\not\cong L_\kappa(\delta)$, the head of
$\Phi(X)$ must be $L$, and $\C_\delta$ is its socle. The extension
cannot split.

\spc\emph{The odd maps.}
Split the extension over $\g_0$. The odd action kills the socle
and is zero on the quotient. Since the two last coordinates are
zero and one, only the $\mathsf{F}_i$ can act from the quotient to the
socle. They must give a nonzero equivariant map, for otherwise the
splitting would be a module splitting. Hence
\[
 0\ne\Hom_{\g_0}(\Pi U\otimes L,\C_\delta)
        \cong\Hom_{\g_0}(L,\C^m).
\]
Here $U=(\C^m)^*\otimes\C_\delta$ denotes the underlying ordinary
$\g_0$-module, and $\Pi U$ places it in odd degree.
Simplicity gives $L\cong\C^m$. The odd map is a scalar multiple
of evaluation, and a change of basis of the line identifies
$\Phi(X)$ with $V_{\rm deg}$.

The simple submodule of $X$ starts in degree
\[
       \frac{C(\delta)-C(\varepsilon_1)}{2\kappa_*}
             =\frac{-(m+1)-(m-1)}{-2/b}=bm .
\]
This proves \eqref{eq:natural-exact}. Restricting \cref{pr:equiv}
to sector zero completes the proof of
\cref{thm:A}\textup{(b)}.\hfill$\square$

\begin{remark}[The dual of the natural induction]\label{rem:natural-dual}
Dualizing \eqref{eq:natural-exact} gives the proper socle
$D(L_\kappa(\varepsilon_1))$ of $DX$. It contains the lowest space
$V^*$ and is generated by it. The lowest space of $V_\kappa(V^*)$
generates the whole induction. Thus $DX\not\cong V_\kappa(V^*)$.
This explains the hypothesis $q^2\ne1$ in \cref{thm:rational-dual}.

There is also a change of highest weight. The equivalence takes
$L_\kappa(-\delta)=D(L_\kappa(\varepsilon_1))$ to $(\C^m)^*$,
whose highest weight is $-\varepsilon_m$.
\end{remark}

\section{Characters of induced objects}\label{sec:preservation}

We prove \cref{thm:char} by cancellation in the ring of ordinary
weight characters. At infinite order we first compare summands of
tensor words. At finite orders $\ell\ge2$ we specialize this
comparison using coinvariants. At order one we work instead in a
semisimple sector. None of these arguments presupposes the images
of the simple objects in the integral sector. We then use
\cref{thm:char} to detect Weyl filtrations and to recover characters
from fusion powers in \cref{sec:weyl-test}.

\subsection{Characters at irrational levels}\label{sec:char-infinite}
Let $\g=\gl(m|n)$ with $m,n\ge1$. For $h=1/\kappa\notin\Q$ and
$q=e^{\pi ih}$ write $\mathcal E_h\colon\cD'(\g,\kappa)\to\cF_q$
for the equivalence of \cref{thm:dk} that matches the two
realizations of tangles. By \cref{thm:fusion}(a) we take
$\Phi_\kappa(W)=\mathcal E_h(W[0])$ in \cref{thm:B}.

\begin{proof}[Proof of \cref{thm:char} for $\kappa\notin\Q$]
\emph{Weight ranks of idempotents.}
Fix a finite sum $Y$ of bracketed words in $V,V^*$. Identify the
underlying vector spaces of its horizontal and quantum realizations
by the tensor bases, keeping the total integral weight of every
basis vector. Use this same decomposition at $h=0$, where we
compare matrices only.

Put $S=\{0\}\cup(\C\setminus\Q)$. For $h\in S$ there is an
algebra map
\[
 \Theta_h\colon\End_\g(Y)\longrightarrow\End_\C(Y)
\]
sending each horizontal tangle matrix to its quantum matrix, with
horizontal realization in $\cD'(\g,1/h)$ for $h\ne0$ and in the
ordinary symmetric category $\cF$ at $h=0$. For $h\ne0$ this follows from fullness on the horizontal
side and equality of the two kernels in Step~2 of the proof of
\cref{thm:dk}, applied to each matrix block. It is the map on
endomorphisms induced by $\mathcal E_h$ under the word
identifications, since \cref{lem:recon} extends the functor on
the word category. At zero the associators are trivial, crossings
are super flips and the duality maps are the ordinary ones on
both sides. Thus $\Theta_0$ is the inclusion.

For each $h_*\in S$ choose tangles placed in individual matrix
blocks whose horizontal realizations form a basis of $\End_\g(Y)$ there. At zero use bending and
classical super Schur--Weyl duality as in Step~2. These finitely
many horizontal matrices are holomorphic near $h_*$ by
\cref{sec:kz-categories} and \eqref{eq:scalar}. The reassociations
are nonresonant there after shrinking, and the duality scalars
are regular, also for $m=n$. The quantum matrices have Laurent
polynomial entries in $e^{\pi ih}$. The basis determinant stays
nonzero in a neighborhood of $h_*$, so expanding any fixed
$a\in\End_\g(Y)$ in this local basis proves continuity of
$\Theta_h(a)$ on $S$. On overlaps the matrices agree by the
defining property of $\Theta_h$.

If $a^2=a$, the trace of $\Theta_h(a)$ on each weight space is
a continuous integer, since tangles preserve weights. It is
constant on $S$, which is path connected. Indeed, a nonreal
point can be joined to zero by a segment, and a real irrational
point can be joined to zero via $i$. Comparing with $h=0$ gives
\[
    \operatorname{ch}\mathcal E_h(\im a)=\operatorname{ch}(\im a)
                \qquad(h\notin\Q).
\]
The local choice of bases avoids any exception from the zeros of
a single determinant away from zero.

\emph{Cancellation and simple labels.}
Let $X_{\rm rect}$ be the summand for the rectangle $(n^m)$ of
Step~3 in the proof of \cref{thm:dk} and put
$P=X_{\rm rect}\otimes X_{\rm rect}^{\vee}$. This is a nonzero
projective by \eqref{eq:P}. For every $M\in\cF$ the object
$P\otimes M$ is projective by rigidity and exactness of tensoring.
By Step~5 both projectives are summands of finite sums of words.
Applying the preceding equality to them and using tensor
compatibility gives
\[
 \operatorname{ch}P\cdot\operatorname{ch}\mathcal E_h(M)
    =\operatorname{ch}\mathcal E_h(P\otimes M)
    =\operatorname{ch}P\cdot\operatorname{ch}M .
\]
The ordinary character of $P$ is nonzero in the Laurent polynomial
domain $\Z[\Z^{m+n}]$, so we can cancel it. Since
$V_\kappa(M)[0]=M$, this proves the first assertion.

For $M=L(\lambda)$ the induction is simple by \cref{thm:abelian}.
Its image is simple and the character just computed has a unique
maximal weight $\lambda$ of multiplicity one. The corresponding
line has the prescribed parity, is killed by all raising generators
and generates the image. For uniqueness, the quantum PBW basis
used in Step~3 gives the universal highest weight module a
one-dimensional highest space and only lower weights elsewhere.
The full toral generators $q^{E_{jj}}$ distinguish integral weights
at infinite order. Thus every submodule is a sum of weight spaces
by simultaneous interpolation on each finite weight support.
The sum of all proper submodules misses the highest line, giving
a unique simple quotient $L_q(\lambda)$.
\end{proof}

\subsection{Coinvariants and specialization at higher orders}\label{sec:char-high}
We return to $\g=\gl(m|1)$ with $m\ge2$ for the rest of the section.
Let $\ell\ge2$ and $\kappa_0=-\ell/b$ in lowest terms. Write $\Psi$ for the
equivalence of \cref{sec:reconstruction} from quantum to affine
modules and $\Phi_{\kappa_0}$ for its quasi-inverse. For finite
sums $Y,Y'$ of mixed words use $Y_\kappa,Y'_\kappa$ for their
realizations by fusion of the induced letters.
For a finite sum $Y$ of words fix an ordered configuration for
each word. For $U\in\cF$ and real negative $\kappa$ near $\kappa_0$
we use the coordinates
\begin{equation}\label{eq:test-infinity}
\begin{aligned}
 \Hom_\g(\operatorname{Cov}(Y_\kappa),U)
   &\cong\Hom_{\KL_\kappa(\g)}(Y_\kappa,DV_\kappa(U^*))\\
   &\cong\Hom_\g(Y,U).
\end{aligned}
\end{equation}
The first isomorphism holds for any affine input $W$ in place of
$Y_\kappa$. Indeed, transpose and apply induction adjunction. The
vectors killed by $t\g[t]$ in $DW$ are dual to the negative-mode
coinvariants of $W$.
For the second isomorphism place $V_\kappa(U^*)$ at infinity and
apply \cref{prop:rational-universal,lem:coinv} at the chosen points.
Naturality in $U$ identifies $\operatorname{Cov}(Y_\kappa)$ with $Y$.

\begin{lemma}[Holomorphic action on coinvariants]\label{lem:cov-holomorphic}
For finite sums of words $Y,Y'$ let
$A\in\mathcal L^{\mathrm{aff}}(Y,Y')$, using matrices for sums.
In the coordinates \eqref{eq:test-infinity}, precomposition by $A$
gives a holomorphic germ at $h_0=1/\kappa_0$ of maps
\[
             \Hom_\g(Y',U)\longrightarrow\Hom_\g(Y,U)
             \qquad(U\in\cF).
\]
In particular the matrix of $\operatorname{Cov}(A)$ is holomorphic.
\end{lemma}

\begin{proof}
Only a cluster with vacuum target will be scaled. The module $U^*$
at infinity stays fixed, so we need no semisimplicity of $C$ on $U$.
We work one matrix entry at a time. As in \cref{sec:affine-strand},
bend $A$ to a vacuum-valued form on $Y_1=Y\otimes Y'^*$.
Take its product with the form on $Y_2=Y'$, with $U^*$ at infinity,
that represents a given map $Y'\to U$. Then insert coevaluations for
the pairs in $Y'^*\otimes Y'$.
This computes precomposition without expanding $A$ in tangles.

\spc\emph{Product.}
Project the outer map to $U$ by restriction to the inducing
space $U^*$ at infinity. The calculation of \eqref{eq:Lminus}
applies to this projection, since functions vanishing at infinity
act there by positive modes and kill $U^*$. Hence the KZ equation
on the finite inputs acts by precomposition on
$\Hom_\g(Y_1\otimes Y_2,U)$.

Collapse $Y_1$ at $w$. The inner coefficients $f_{1,n}$ are
obtained from the same vacuum pairing as in \cref{lem:words-kl}.
For the outer map the recursion transferring $at^{-r}$ from the
vacuum to $Y_2$ is unchanged, since $(t-w)^{-r}$ vanishes at
infinity for $r\ge1$. Thus any fixed finite set of initial
coefficients is holomorphic on a sufficiently small disk about $h_0$.
In \eqref{eq:recursion} the residue involves only the internal
pairs of $Y_1$. On a fixed closed disk the inverses for large $n$
have norm $O(1/n)$. Choose the cutoff first, then shrink the disk for
the finitely many initial coefficients. The majorant of
\cref{lem:regular} and continuation to the fixed configuration give
a holomorphic product. It agrees with fusion for real parameters by
the insertion argument of \cref{lem:words-kl}.

\spc\emph{Duality maps.}
For a pair $V,V^*$ the cap operation $E_h$ still selects exponent
$-hN$. The eigenvalues on the left of \eqref{eq:recursion} lie in
$\{n,n-hN\}$ for $n\ge1$, so none vanish at $h_0$.
The leading coefficient recovers the original form,
as in \cref{lem:regular}\textup{(b)}. Thus $E_h$ is holomorphic and
injective near $h_0$. A maximal minor gives a local holomorphic left
inverse. For the cup operation $U_h$, \eqref{eq:monodromy-cup} gives
\[
       E_h U_h=\frac{q^N}{q-q^{-1}}(\id-\mathsf M_h)
\]
at real parameters, with $\mathsf M_h$ precomposition by double
braiding. The right side is holomorphic by KZ continuation and
$h_0\notin\Z$. Applying the left inverse extends $U_h$ holomorphically.
Braiding and twist give the other orientation. This proves the claim
on precomposition. Take $U=Y'$ and apply it to $\id_{Y'}$ to obtain
the matrix on coinvariants.
\end{proof}
\spc\emph{A limit of the coinvariant test.}
Let $c=c_{X,X}$ and $\kappa_0=-2$. Consider the meromorphic family
\[
                A=\frac{c-q\,\id}{q+q^{-1}} .
\]
On coinvariants $c$ acts by $P e^{\pi i hP}$, so
$\operatorname{Cov}(A)=-(\id-P)/2$ extends across $\kappa_0$.
On the quantum word the corresponding quotient has an entry
$1/(q+q^{-1})$ on two distinct even letters. This has a pole.
By \cref{prop:lattices}, $A$ does not belong to the affine lattice.
Thus the converse of \cref{lem:cov-holomorphic} fails.
\begin{lemma}[Characters of summands]\label{lem:summand-character}
Let $Q$ be a summand of a finite sum of quantum words. Then
\[
       \operatorname{ch}\operatorname{Cov}(\Psi Q)
                  =\operatorname{ch}Q .
\]
\end{lemma}

\begin{proof}
Lift the idempotent cutting out $Q$ to a matrix of morphisms by
\cref{cor:centralizers}\textup{(b)} and take its spectral projection
about $1$ as in \cref{lem:idempotent}. The resulting holomorphic
idempotent preserves weights and intertwines the action since the
resolvent of the lifted matrix does. By \cref{prop:lattices} the
corresponding affine idempotent is regular and cuts out $\Psi Q$
at $\kappa_0$. Its action on coinvariants is holomorphic by
\cref{lem:cov-holomorphic}. On both sides the rank of the projector
on each weight space is locally constant.

To compare the ranks, expand the projectors in the common
meromorphic tangle bases of \cref{lem:generic}. At nearby negative
real irrational $\kappa$, away from poles of the coefficients and
zeros of the basis minors, they correspond under the equivalence
of \cref{sec:char-infinite}, since it matches each tangle.
Such parameters approach $\kappa_0$. The affine summand there is
$V_\kappa(M_\kappa)$ for its degree-zero module $M_\kappa$ by
\cref{thm:abelian}. Its negative-mode coinvariants are $M_\kappa$
by PBW. The irrational case of \cref{thm:char} therefore identifies
the character of these coinvariants with that of the quantum
summand. The coordinates \eqref{eq:test-infinity} preserve weights,
and coinvariants preserve split summands. Local constancy of the
ranks gives the identity at $\kappa_0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:char} for $\ell\ge2$]
\spc\emph{Cancellation of a projective character.}
Take the nonzero projective $P^q$ of \cref{lem:idempotent} and
put $P=\Psi(P^q)$. The object $P$ has a Weyl filtration by
\cref{prop:weyl-filtration,lem:free}, since it is a summand of
a word. Rigidity makes $P\boxtimes V_{\kappa_0}(M)$ projective,
so its quantum image is again a summand of a finite sum of words
by \cref{lem:qsimples}. Applying \cref{lem:summand-character}
twice gives
\begin{align*}
 \operatorname{ch}P^q\cdot
       \operatorname{ch}\Phi_{\kappa_0}(V_{\kappa_0}(M))
    &=\operatorname{ch}\operatorname{Cov}
              (P\boxtimes V_{\kappa_0}(M))\\
    &=\operatorname{ch}\operatorname{Cov}(P)\cdot
                                      \operatorname{ch}M\\
    &=\operatorname{ch}P^q\cdot\operatorname{ch}M .
\end{align*}
The middle equality follows from \cref{prop:weyl-filtration}
using the filtration in \cref{lem:free}. Ordinary characters lie
in a Laurent polynomial ring, so we can cancel $\operatorname{ch}P^q$.
\end{proof}

\subsection{The nonzero sectors at order one}\label{sec:char-one}
Fix $\kappa=-1/b$ and use the enlarged equivalence $\Phi$ of
\cref{pr:equiv} in the direction of \cref{sec:nat}.
The odd generator space spanned by the $\mathsf F_i$ has underlying
even-algebra module $U=(\C^m)^*\otimes\C_\delta$.

\begin{lemma}\label{lem:sector-labels}
In every sector $n\ne0$ the equivalence $\Phi$ preserves the
highest weight of each simple object.
\end{lemma}
\begin{proof}
Fix $n\ne0$ and write the labels as $(a\mid nx+d)$, with
$a=(a_1,\ldots,a_m)$ dominant integral and $d\in\Z$.
By \eqref{eq:order-one-twist-modulus}, $\Phi$ preserves $d$.
The total central weight then gives $\sum_i a_i$.

Tensoring with $X$ or its image gives one simple for each
dominant increment of a
single entry of $a$ by one, and one with $d$ increased by one.
On the affine side this follows by \cref{prop:weyl-filtration,lm:shift}
and cancellation of $\operatorname{ch}\Lambda U$ as in \eqref{eq:chars}.
On the quantum side use $\Phi(X)=V_{\rm deg}$ and \cref{lm:semicliff}.
In both cases the remaining calculation tensors the inducing
$\g_0$-module with $\C^m\oplus\C_\delta$. The one-box Pieri rule
for $\C^m$ adds one box in any row preserving dominance. A common
determinant shift reduces this rule to partitions if some $a_i<0$.

Draw an arrow from each label to the labels of the simple objects
obtained by this tensor product. Fix $n,d$ and retain just the arrows
preserving $d$, that is, the single-entry increments of $a$. The permutation induced by $\Phi$
is an automorphism of this directed graph. A tuple has just one
outgoing arrow precisely when it is constant, and the sums
distinguish all constant tuples. Thus each $(k,\ldots,k)$ is fixed.

The tuples reachable from $(k,\ldots,k)$ form, after subtracting
$k$ from each entry, the lattice of partitions with at most $m$
rows, ordered by inclusion. Its join is union of diagrams.
The nonempty diagrams which cannot be written as unions of two
proper subdiagrams are precisely the rectangles. They form the
product of chains $\{1,\ldots,m\}\times\Z_{>0}$. The rectangles
whose lower interval in this product is totally ordered form the
two axes. One axis is finite and the other infinite, so each is
fixed pointwise. Every rectangle is determined by its two axis
coordinates. Every diagram is the union of the rectangles it
contains and is therefore fixed. Every tuple lies
above some constant tuple, proving the nonzero-sector assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:char} for $\ell=1$]
Put $A=V_\kappa(K_x)$ as in \cref{sec:one}.
Compare $A\ox V_\kappa(M)$ with $A\otimes\Phi(V_\kappa(M))$.
These sector-one objects have the same simple labels with the same
multiplicities. For each affine simple the character of its lowest
horizontal space
equals the ordinary character of the corresponding quantum simple.
By \cref{prop:weyl-filtration} the sum of these characters, counted
with multiplicity, on the affine side is
$e^{x\delta}\operatorname{ch}\Lambda U\cdot\operatorname{ch}_{\g_0}M$.
On the quantum side it is the same product with
$\Phi(V_\kappa(M))$ in place of $M$. Cancel the common first factor
in the character ring to get
\begin{equation}\label{eq:order-one-induction-character}
 \operatorname{ch}_{\g_0}\Phi(V_\kappa(M))
       =\operatorname{ch}_{\g_0}M.
\end{equation}
The common weight shift $x\delta$ cancels before division by
the nonzero exterior character. Since we count ordinary weights,
the equality is exactly \cref{thm:char}.
\end{proof}

\subsection{Retaining extension data at higher orders}
For $\ell\ge2$ put $A=\Phi_{\kappa_0}(DV_{\kappa_0}(M))$.
Since $\Phi_{\kappa_0}$ preserves duals, \cref{thm:char} gives
$\operatorname{ch}A=\operatorname{ch}M^*$. This character determines the
composition factors of $A$ by successive subtraction at maximal
weights. Let $R_0$ be the sum of one projective cover for each
distinct factor, assuming $M\ne0$.
Adjoin to $R_0$ the covers of the simple constituents of $R_0$
itself to obtain $R$, and put $E=\End(R)$. Then
\[
 \Phi_{\kappa_0}(V_{\kappa_0}(M))\cong
 \left(\Hom_\g\bigl(\operatorname{Cov}(\Psi R),M^*\bigr)
                                      \otimes_E R\right)^* .
\]
Here $E$ acts by precomposition through
$\operatorname{Cov}\circ\Psi$ on the Hom space and by evaluation
on $R$. Indeed, the first adjunction in \eqref{eq:test-infinity}
identifies the right $E$-module in the formula with $\Hom(R,A)$.
A sum of copies of $R_0$ surjects onto $A$ by lifting a surjection
onto its head. All simple factors of the kernel are composition factors of $R_0$, so
their projective covers are summands of $R$. Thus $A$ has a
presentation by summands of finite sums of $R$.
Evaluation $\Hom(R,-)\otimes_E R\to\id$ is an isomorphism on
those summands and hence on $A$ by right exactness. Duality gives
the formula. Its input includes the action on coinvariants
computed above, beyond the character of $M$.

\subsection{Detecting Weyl filtrations by characters}\label{sec:weyl-test}

Return to the full range of \cref{thm:A}, including $\ell=1$,
and work in the integral category $\AC_0=\KL_\kappa(\g)$.
For $W\in\AC_0$ put
\[
 b_W=\operatorname{ch}\operatorname{Cov}(W),\qquad
 f_W=\operatorname{ch}\Phi_\kappa(W),\qquad
 d(W)=\dim\operatorname{Cov}(W).
\]
We order ordinary characters coefficientwise in $\Z[\Z^{m+1}]$.
Evaluation at $1$ sets all weight variables equal to one, so
$b_W(1)=d(W)$ and $f_W(1)=\dim\Phi_\kappa(W)$.
For $W=V_\kappa(M)$ with $M\in\cF$, we have $b_W=f_W$ by PBW
and \cref{thm:char}.
Here $\dim\Phi_\kappa(W)$ is the ordinary vector-space dimension.
The categorical dimension in \cref{thm:rational-dual} uses the twist
and duality. We now characterize equality for all $W\in\AC_0$.

\begin{proposition}[Coinvariants and Weyl filtrations]\label{prop:weyl-test}
For every $W\in\AC_0$ we have $f_W\le b_W$. The following conditions
are equivalent.
\begin{enumerate}
\item $W$ admits a Weyl filtration.
\item $b_W=f_W$.
\item $d(W)=\dim\Phi_\kappa(W)$.
\end{enumerate}
For any nonzero projective $P\in\AC_0$ we have
\[
 b_{P\boxtimes W}=b_P f_W,\qquad
 d(P\boxtimes W)=d(P)\dim\Phi_\kappa(W)\le d(P)d(W).
\]
For each such $P$, equality in the last inequality is equivalent
to \textup{(a)}--\textup{(c)}.
\end{proposition}

\begin{proof}
We refine the length estimate in the proof of \cref{prop:vacuum}.
In the Grothendieck group of the abelian category $\AC_0$ put
\[
     \Delta(W)=[V_\kappa(\operatorname{Cov}(W))]-[W].
\]
For $W\ne0$ choose an initial conformal weight $\eta$, let $M=W_\eta$
be its generalized eigenspace and let $J$ be the submodule generated
by $M$. Positive modes kill $M$, so induction gives an epimorphism
$V_\kappa(M)\twoheadrightarrow J$. Write $K$ for its kernel and
$Q=W/J$.

By PBW the map $M\to\operatorname{Cov}(J)$ is surjective. Its
composite with $\operatorname{Cov}(J)\to\operatorname{Cov}(W)$
is injective, since negative modes raise conformal weights by
positive integers and no $\eta-j$ with $j\in\Z_{>0}$ occurs in $W$.
Thus $\operatorname{Cov}(J)\cong M$, and right exactness gives
an exact sequence in $\cF$
\[
   0\longrightarrow M\longrightarrow\operatorname{Cov}(W)
     \longrightarrow\operatorname{Cov}(Q)\longrightarrow0 .
\]
Exactness of induction and $[J]=[V_\kappa(M)]-[K]$ now give
\[
                 \Delta(W)=[K]+\Delta(Q).
\]
Since $Q$ has smaller length and $\Delta(0)=0$, induction shows that
$\Delta(W)$ is the class of an object of $\AC_0$. Applying the exact
equivalence and taking ordinary characters gives $b_W-f_W$ by
\cref{thm:char}. This proves the coefficientwise inequality.

If \textup{(c)} holds, this character has value zero at $1$.
Every nonzero object has an image of positive dimension, so
$K=0$ and $\Delta(Q)=0$. Hence \textup{(c)} holds for $Q$,
which has a Weyl filtration by induction on length. Pulling it back to $W$ and adjoining
$J\cong V_\kappa(M)$ proves \textup{(a)}.
Conversely, each step of a Weyl filtration splits over
$R_-=U(t^{-1}\g[t^{-1}])$, since the successive quotients are
$R_-$-free. Coinvariants are therefore exact along the filtration.
Applying \cref{thm:char} to its quotients yields \textup{(b)},
which implies \textup{(c)} by evaluation at $1$.

By \cref{sec:intertwining} a projective $P$ admits an epimorphism
$V_\kappa(U)\twoheadrightarrow P$ for some $U\in\cF_t$.
It splits in $\AC_0$, so $P$ is projective over $R_-$ by PBW
and has a Weyl filtration by \cref{lem:free}.
The functor $-\boxtimes W$ has an exact right adjoint by
\cref{thm:A}, so $P\boxtimes W$ is projective as well. Hence
\[
     b_{P\boxtimes W}=f_{P\boxtimes W}=f_P f_W=b_P f_W .
\]
Evaluation at $1$ and $d(P)=\dim\Phi_\kappa(P)>0$ give the
remaining assertions.
\end{proof}

\begin{corollary}[Characters from fusion powers]\label{cor:coinvariant-growth}
For $W\in\AC_0$ and $\boldsymbol z\in\R_{>0}^{m+1}$ we have
\[
 f_W(\boldsymbol z)
    =\lim_{r\to\infty} b_{W^{\boxtimes r}}(\boldsymbol z)^{1/r}.
\]
In particular,
\[
 \dim\Phi_\kappa(W)=\lim_{r\to\infty}d(W^{\boxtimes r})^{1/r}.
\]
\end{corollary}

\begin{proof}
Fix a projective $P$ in $\AC_0$ with an epimorphism $P\to\one$.
For $\ell\ge2$ use \cref{thm:enough}. For $\ell=1$ the equivalence
of \cref{pr:equiv} transports the projective cover in
\cref{lm:regular} to $P=DA\boxtimes A$ in sector zero.
Exactness of fusion and right exactness of coinvariants give a
surjection
\[
 \operatorname{Cov}(P\boxtimes W^{\boxtimes r})
       \twoheadrightarrow\operatorname{Cov}(W^{\boxtimes r}).
\]
By \cref{prop:weyl-test} and multiplicativity of ordinary characters,
\begin{equation}\label{eq:power-squeeze}
        f_W^r\le b_{W^{\boxtimes r}}\le b_P f_W^r
        \qquad(r\ge1).
\end{equation}
Evaluation at $\boldsymbol z$ preserves these inequalities.
Since $b_P(\boldsymbol z)>0$ is independent of $r$, taking $r$th
roots proves the limit, also for $W=0$. These values determine
$f_W$, since a Laurent polynomial vanishing on the positive orthant
is zero. Setting $\boldsymbol z=1$ gives the dimension formula.
The bounds in \eqref{eq:power-squeeze} hold for every projective
$P$ in $\AC_0$ surjecting onto $\one$.
\end{proof}

\begin{remark}\label{rem:weyl-c1}
In the vertex algebra description,
$C_1(W)=t^{-1}\g[t^{-1}]W$. Translation gives the inclusion
$t^{-1}\g[t^{-1}]W\subset C_1(W)$ as in \cref{sec:finite-products}.
For the reverse inclusion, positive-degree PBW monomials span the
positive-degree subspace of $\mathbb V$. We prove by induction on
PBW length that $u_{(-p)}W\subset t^{-1}\g[t^{-1}]W$ for every
such monomial $u$ and every integer $p\ge1$.
Write $u=a[-n]v$ with $n\ge1$. Then
\[
    Y_W(u,z)=\frac{1}{(n-1)!}
       \mathopen{:}\bigl(\partial_z^{n-1}J^a(z)\bigr)Y_W(v,z)\mathclose{:}.
\]
The term from $a[j]$ in the divided derivative is
$\binom{-j-1}{n-1}a[j]z^{-j-n}$, which vanishes for $-n<j<0$.
Thus the coefficient of $z^{p-1}$ is a sum of scalar multiples of
\[
   a[j]v_{(-n-j-p)}\quad(j\le -n),\qquad
   v_{(-n-j-p)}a[j]\quad(j\ge0),
\]
with the normal ordering sign in the second group. The sum is
finite on each vector by truncation. The first group has a negative
current on the left. In the second group the index of $v$ is at most
$-2$, so the terms vanish for the vacuum and induction applies
when $v$ has positive degree. Taking $p=1$ proves the inclusion.

Thus $d(W)=\dim(W/C_1(W))$ is the cofinite dimension of $W$
in the terminology of \cite[Section~3.2]{McRaeSopin24}.
Nahm proves submultiplicativity under fusion for the dimensions
of special subspaces \cite[pp.~4--5]{Nahm94}. In the affine setting
these are graded complements of $C_1(W)$. Nahm also discusses their
relation to quantum dimension in his setting \cite[p.~6]{Nahm94}.
In our setting the ordinary and categorical dimensions can differ
even for an induction. For $m=3$ and $\kappa=-2$ we have $q=-i$.
By \cref{thm:char,thm:rational-dual}, the natural induction satisfies
\[
 d(X)=\dim\Phi_\kappa(X)=4,\qquad \dim_{\mathrm{cat}}(X)=[2]_{-i}=0 .
\]

In \cref{prop:ambient} the inputs are grading-restricted and
$C_1$-cofinite, and the coefficients of the tensor product
intertwining operator span its target. Grading the target by the
offsets from the initial weight in each coset modulo $\Z$ gives
a nonnegative integer grading. This satisfies the
$\tfrac12\Z_{\ge0}$-gradability hypothesis of
\cite[Theorem~2.21]{CMOY26}. For inputs $P,W$ with $P$ nonzero
and projective, the resulting bound and its equality criterion are
\[
 d(P\boxtimes W)\le d(P)d(W),\qquad
 d(P\boxtimes W)=d(P)d(W)
  \ \Longleftrightarrow\ W\text{ admits a Weyl filtration}.
\]
The criterion follows from \cref{prop:weyl-test}, since
$d(P\boxtimes W)=d(P)\dim\Phi_\kappa(W)$ and $d(P)>0$.
\end{remark}

\begin{example}[A nonsplit induction and its composition factors]\label{ex:weyl-order-one}
At order one put $U_\delta=L_\kappa(\delta)$ and
$S=L_\kappa(\varepsilon_1)$. We compare $X$ with $U_\delta\oplus S$
using the nonsplit sequence \eqref{eq:natural-exact},
\[
     0\longrightarrow U_\delta\longrightarrow X
        \longrightarrow S\longrightarrow0 .
\]
Since $U_\delta$ starts in degree $bm>0$ in $X$, its image in
$\operatorname{Cov}(X)=V$ is zero. Right exactness and \cref{sec:nat}
give
\[
 b_S=b_X=\sum_{i=1}^m e^{\varepsilon_i}+e^\delta,\qquad
 f_S=\sum_{i=1}^m e^{\varepsilon_i},\qquad f_{U_\delta}=e^\delta .
\]
On the other hand, $\operatorname{Cov}(U_\delta)=L(\delta)$.
Indeed, the simple quotient of $V_\kappa(L(\delta))$ retains the
generating lowest space, and PBW puts every higher degree in the
span of the negative modes. The horizontal odd pairings
$(\delta+\rho,\varepsilon_i-\delta)=m-i+1$ are all nonzero, so
$L(\delta)=K(\delta)$ has dimension $2^m$.
By \cref{prop:weyl-test,cor:coinvariant-growth} we obtain
\[
\begin{array}{@{}lccc@{}}
\toprule
 W & d(W) & \displaystyle\lim_{r\to\infty}d(W^{\boxtimes r})^{1/r}
    & \text{Weyl filtration}\\
\midrule
 X                 &m+1     &m+1&\text{yes}\\
 S                 &m+1     &m  &\text{no}\\
 U_\delta          &2^m     &1  &\text{no}\\
 U_\delta\oplus S  &2^m+m+1 &m+1&\text{no}\\
\bottomrule
\end{array}
\]
Thus $X$ and $S$ have the same coinvariant character but different
growth rates. Exactness of $\Phi_\kappa$ gives $f_X=f_{U_\delta\oplus S}$,
so $X$ and $U_\delta\oplus S$ have the same growth rate.

For $P=DA\boxtimes A$ with $A$ as in \cref{sec:one}, we have $d(P)=4^m$ by
\cref{pr:equiv,prop:weyl-test}, since the auxiliary quantum module
$A$ has dimension $2^m$. The strict inequality for $S$ is
\[
       d(P\boxtimes S)=m\,4^m<(m+1)4^m=d(P)d(S).
\]
\end{example}

To recover an integer dimension from \eqref{eq:power-squeeze}
it suffices to separate the $r$th powers of consecutive integers.
We first make the constant in that estimate explicit.

\begin{corollary}[Finite recovery from one fusion power]\label{cor:finite-recovery}
Let $0\ne W\in\AC_0$, put $d=d(W)$ and set
$C_{m,\ell}=4^m\ell^{m(m-1)}$. For every positive integer $r$ with
\begin{equation}\label{eq:finite-cutoff}
                  C_{m,\ell}(d-1)^r<d^r
\end{equation}
we have
\[
 \dim\Phi_\kappa(W)=
       \left\lfloor d(W^{\boxtimes r})^{1/r}\right\rfloor .
\]
For each such $r$,
\[
 W\text{ admits a Weyl filtration}
       \quad\Longleftrightarrow\quad d(W^{\boxtimes r})=d^r .
\]
In particular, $r\ge\lceil d\log C_{m,\ell}\rceil$ suffices.
\end{corollary}

\begin{proof}
Choose $x\in i\R_{>0}$ as in \cref{sec:sectors} and put
\[
 \lambda=\sum_{i=1}^m(m-i)(\ell-1)\varepsilon_i+x\delta .
\]
The pairings of $\lambda+\rho$ with the simple even roots are
$\ell$, and those with $\varepsilon_i-\delta$ are
$x+(m-i)\ell$. The latter are not real, so $\lambda$ is affinely
typical. Thus \cref{thm:steinberg}(a) gives a simple projective
$J=P_\lambda$ in sector one, including when $\ell=1$.
Its proof gives $DJ=P_{\lambda^*}=V_\kappa(L(\lambda)^*)$ in
sector $-1$. Since $\AC$ is rigid by \cref{prop:growth}, $T=DJ\boxtimes J$ is
projective. It lies in sector zero. Evaluation $T\to\one$ is nonzero by
the triangle identities and hence epic by \cref{lem:vacuum-simple}.

By \cref{prop:rational-fusion}(c),
$\operatorname{Cov}(T)\cong L(\lambda)^*\otimes L(\lambda)$.
The Kac module $L(\lambda)=K(\lambda)$ has an exterior factor
of dimension $2^m$. The Weyl dimension formula for the even
factor gives
\[
 \dim L^0(\lambda)=
 \prod_{1\le i<j\le m}
        \frac{\lambda_i-\lambda_j+j-i}{j-i}
       =\ell^{\binom m2}.
\]
Consequently $d(T)=(\dim L(\lambda))^2=C_{m,\ell}$.

Write $n=\dim\Phi_\kappa(W)$. We have $1\le n\le d$ by
\cref{prop:weyl-test}. Taking $P=T$ in \eqref{eq:power-squeeze}
and evaluating at $1$ yields
\[
               n^r\le d(W^{\boxtimes r})\le C_{m,\ell}n^r .
\]
If $n=d$, then $W$ admits a Weyl filtration. Repeated application
of \cref{prop:weyl-filtration} gives $d(W^{\boxtimes r})=d^r$
for all $r\ge1$. This includes $d=1$.
If $n<d$, then $n/(n+1)\le(d-1)/d$, so \eqref{eq:finite-cutoff}
gives
\[
   n^r\le d(W^{\boxtimes r})\le C_{m,\ell}n^r<(n+1)^r\le d^r .
\]
This proves both assertions. The sufficient bound follows from
$1-1/d<\exp(-1/d)$.
\end{proof}

For $m=2$ and $W=S$ in \cref{ex:weyl-order-one}, $d=3$ and
$C_{2,1}=16$. Condition \eqref{eq:finite-cutoff} allows $r=7$.
Indeed,
\[
  2^7\le d(S^{\boxtimes 7})\le 16\cdot 2^7=2048<2187=3^7 .
\]

\begin{corollary}[Finite recovery of weight multiplicities]\label{cor:finite-character}
Fix a coinvariant character $b_*$ occurring in $\AC_0$. One can
choose $\boldsymbol z\in\Z_{>0}^{m+1}$ and a positive integer $r$
using only $m$, $\ell$ and $b_*$. With these choices the single
value $b_{W^{\boxtimes r}}(\boldsymbol z)$ determines $f_W$ for every
$W\in\AC_0$ with $b_W=b_*$.
\end{corollary}

\begin{proof}
If $b_W=0$, then $f_W=0$ by \cref{prop:weyl-test}, and every choice
of $\boldsymbol z$ and $r$ works. Otherwise $f_W$ belongs to the finite set of nonzero Laurent polynomials
$g$ with integer coefficients and $0\le g\le b_W$.
Choose a positive integer tuple $\boldsymbol z$ at which their
values are distinct. Such a tuple exists because the product of
their pairwise differences is a nonzero Laurent polynomial and
the positive integer grid is Zariski dense.

For the projective $T$ in the proof of \cref{cor:finite-recovery},
\[
 b_T=\operatorname{ch}(L(\lambda)^*)\operatorname{ch}L(\lambda)
\]
depends only on $m$ and $\ell$. Indeed, in the Kac character
formula the auxiliary shift $x\delta$ contributes a factor
$e^{x\delta}$, which cancels against $e^{-x\delta}$ from the dual.
Also $b_T\ge1$ since $T$ surjects onto $\one$.

Order the candidate values $g(\boldsymbol z)$ increasingly.
They are positive, so one can choose a single positive integer $r$
such that
\[
      b_T(\boldsymbol z)\,u^r<v^r
      \qquad\text{for every consecutive pair } u<v .
\]
For a single candidate any $r\ge1$ suffices. The intervals
$[u^r,b_T(\boldsymbol z)u^r]$ are now pairwise disjoint. By
\eqref{eq:power-squeeze} the interval containing
$b_{W^{\boxtimes r}}(\boldsymbol z)$ identifies $u=f_W(\boldsymbol z)$
and hence the unique candidate $f_W$.
\end{proof}

The number of candidates and the power required to separate them
can both be large. For $m=2$ and $W=S$ in \cref{ex:weyl-order-one},
take $\boldsymbol z=(1,2,4)$ in the order
$\varepsilon_1,\varepsilon_2,\delta$. The nonempty subset sums of
$1,2,4$ give the candidate values $1,\ldots,7$. Here $\ell=1$,
so the exterior factors for $L(x\delta)$ and its dual give
\[
 b_T(\boldsymbol z)=(1+4)(1+2)(1+1/4)(1+1/2)=225/8 .
\]
The smallest ratio of consecutive values is $7/6$. Since
$(7/6)^{21}<225/8<(7/6)^{22}$, the interval test at this point
first separates all seven candidates at $r=22$. For the dimension
alone, $r=7$ already suffices by \cref{cor:finite-recovery}.

\section{Other ranks and open problems}\label{sec:further}
\subsection{Interchanging the two blocks}\label{sec:swap}
\Cref{thm:A} also gives a comparison for $\gl(1|m)$ at positive
rational shifted level. Interchange the even and odd coordinates
by an odd linear isomorphism of the underlying spaces.
Conjugation is an even isomorphism of the matrix superalgebras.
It negates the supertrace. With $k'=-k$ and $N'=-N$, the
central form $\beta$ is unchanged and $\kappa'=-\kappa$.
The inverse supertrace tensor and $\kappa$ both change sign,
so the conformal operator and the current comparison are preserved.
With transported parity the target is the one of \cref{thm:A} for $\kappa$, that is, at
$q=e^{\pi i/\kappa}=e^{-\pi i/\kappa'}$.

There is a sign to record if each side uses the parity convention
of \cref{sec:main-results}. On a summand of total weight $d$ the new
parity differs from the transported one by $d$ modulo two.
Write $p_d$ for a basis of a line of parity $d\bmod 2$.
On this summand replace $x$ by $p_d\otimes x$, letting
each homogeneous current act on the second factor with the
tensor sign. The comparison on inputs of total weights $d,e$ is
\[
 (p_d\otimes x)\otimes(p_e\otimes y)
      \longmapsto (-1)^{e|x|}p_{d+e}\otimes(x\otimes y).
\]
It intertwines each local current action, so induces the same
identification on fusion products by universality.
The signs for either bracketing of three inputs agree. On degrees $d,e$ the
interchange of the two lines contributes $(-1)^{de}$, so the corresponding model
has braiding $(-1)^{de}c$ and unchanged twist. With transported
parity no correction is needed.
The parity correction at order one gives the braiding of $\QQ_{-s}$ and the twist of $\QQ_s$. The ratio of the twists of $\QQ_{-s}$ and $\QQ_s$ on weight $\lambda$ is $(-1)^{N|\lambda|}$. They differ on odd total weights when $N$ is odd.

\subsection{Open problems}\label{sec:open}
\spc\emph{Two nonabelian even blocks.}
For $m,n\ge2$ and rational $\kappa\ne0$, one of the two even
shifted levels $\kappa,-\kappa$ is positive. Moreover, for $m\ne n$
the vacuum $V_\kappa(\C)$ is reducible by
\cite[Theorem~0.1]{HoytReif09}, as conjectured in
\cite[Conjecture~0.2.3]{GorelikKac07}. The theorem for $\slL(m|n)$ applies by the
reduction in \cref{rem:vacuum}, since here the scalar line has
Heisenberg level $(m-n)\kappa\ne0$. Since the trivial quantum module is
simple, an abelian equivalence cannot send this vacuum to it.
A comparison preserving the tensor unit would therefore require
a different choice of affine category or vacuum.

A separate problem on the quantum side is to determine whether
\cref{lem:quantum-typical,prop:quantum-strand} extend to the
auxiliary weight $x(\delta_1+\cdots+\delta_n)$. The expected
dimension in \eqref{eq:strand-dim} would include the further factor
$\dim\End_{\gl_n}((\C^n)^{\otimes d})$ in the summand with $d$
letters from the second block.

\spc\emph{Orthosymplectic algebras.}
Write $\pm\xi_1,\ldots,\pm\xi_n$ for the nonzero weights of the natural
$\osp(1|2n)$-module. At irrational level the quantum comparison for
finitely generated grading-restricted generalized modules with parity
$\sum_i a_i\bmod2$ on the weight space of $\sum_i a_i\xi_i$
($a_i\in\Z$) is given in
\cite[Theorem~1.1 and Sections~2--3]{CMY26}.
Let $\osp(2|2)\cong\slL(2|1)$ carry the form, the Borel subalgebra,
the parity rule and the quantum braiding inherited from $\gl(2|1)$, and
take modules with weights in the root lattice. The comparison at
irrational level then follows from \cref{thm:B}. Indeed,
$\gl(2|1)=\slL(2|1)\oplus\C\id$ is an orthogonal sum and
$\operatorname{str}(\id)=1$. Hence the split Casimir tensors of the two
algebras differ by $\id\otimes\id$ and the Casimir elements by $\id^2$,
and both terms vanish where $\id$ acts by zero. An integral weight
$(a,b\mid c)$ with $a+b+c=0$ is determined by the integers $u=a-b$ and
$v=b+c$, since $(a,b\mid c)=(-v,-u-v\mid u+2v)$. Thus
$\cD'(\slL(2|1),\kappa)$ is the full subcategory of
$\cD'(\gl(2|1),\kappa)$ on which $\id$ acts by zero, and the quantum
weight categories are related in the same way. The equivalence of
\cref{thm:dk} preserves the action of $\id$, which is the charge on mixed
words. \Cref{rem:basic}, restricted to the inherited parity, identifies
$\cD'(\slL(2|1),\kappa)$ with the affine category. The argument uses horizontal modules because the
currents of $\id$ generate a Heisenberg algebra of level $\kappa\ne0$,
so restriction of the affine modules would give infinite multiplicities.
Beyond these cases,
the fusion construction for $\osp(m|2n)$
in \cref{rem:basic} leaves the quantum comparison open.
At the classical level Brauer diagrams span the morphisms between
tensor powers of the natural module of the supergroup
$\mathrm{OSp}(m|2n)$ \cite[Theorem~5.6 in the preprint]{LehrerZhang17}.
For odd $m$ and a formal parameter unoriented tangles span the
corresponding morphism spaces of the quantum algebra extended by the
component group \cite[Theorem~4.2]{LZZ20}. The Lie superalgebra may
require more generators. For instance, the natural
$\osp(1|2)$-module occurs in its tensor square by the
Rittenberg--Scheunert rule as stated in
\cite[Theorem~2.1]{CMY26}.
The corresponding map is not a combination of unoriented tangles,
since a tangle has an even number of ends.
\spc\emph{A relative center.}
For the type~I programme of \cite[Section~1.2.4]{CLR23}, a
remaining problem is to identify the Nichols algebra \cite[Definition~5.1]{CLR23} associated
with the free field functor $\cK$ and to recover \cref{thm:A}
as a relative-center equivalence. Here the relative center is
taken for the monoidal category of modules over the Nichols algebra.
It is the centralizer, inside the Drinfeld center of this category, of
the image of the base under a faithful braided monoidal functor into
that center
\cite[Definition~3.2]{CLR23}. The proposed base combines
the even Kazhdan--Lusztig category and the super vector spaces
supplied by the fermions.
\section*{Notation}\label{sec:index}
\begin{tabular}{@{}p{.26\linewidth}p{.685\linewidth}@{}}
\toprule
$k,\kappa,h,q$ & Coefficient of the supertrace form, shifted
level $k+m-n$, its reciprocal and $e^{\pi i h}$.
At finite order $\ell=\operatorname{ord}(q^2)$.\\
$\g_0,\g_{\pm1}$ & Even algebra and upper, lower odd blocks.
$\g_{\bar1}=\g_1\oplus\g_{-1}$.\\
$L^0(\lambda),K(\lambda),L(\lambda)$ & Even simple, Kac module
and its simple head for the distinguished Borel.\\
$V_\kappa(M),L_\kappa(\lambda),L_q(\lambda)$ & Affine induction and
simple head of $V_\kappa(L(\lambda))$. At infinite order $L_q(\lambda)$
is the quantum simple of highest weight $\lambda$.\\
$\cF,\cF_q,\QQ_s$ & Horizontal, quantum and order-one categories
(\cref{sec:main-results,sec:order-model,sec:models,sec:strand}).\\
$\AC_p,\QQ^{(p)}$ & Affine and order-one auxiliary sectors
of shift $px\delta$ (\cref{sec:sectors,sec:q}).\\
$K_a$ & Kac module $K(a\delta)$ (\cref{sec:one}).\\
$A,B$ & Auxiliary modules of highest weights $x\delta,(x+1)\delta$,
on the affine and on the quantum side (\cref{sec:one,sec:q}).\\
$U$ & Lower odd block, regarded as an even $\g_0$-module
(\cref{sec:one}).\\
$\operatorname{Cov}(W)$ & Coinvariants
$W/t^{-1}\g[t^{-1}]W$ of an affine module $W$.\\
$b_W,f_W,d(W)$ & Ordinary characters of $\operatorname{Cov}(W)$ and
$\Phi_\kappa(W)$, and dimension of $\operatorname{Cov}(W)$
(\cref{sec:weyl-test}).\\
$C_{m,\ell}$ & $4^m\ell^{m(m-1)}$, the coinvariant dimension of the
projective used in \cref{cor:finite-recovery}.\\
$X,Y,D$ & Inductions of $V,V^*$ and contragredient duality.
At order one $Y\not\cong DX$. In \cref{sec:dual-natural,sec:projective} the
object $Y$ is also written $X^\vee$. In general statements on fusion
$X,Y,Z$ are arbitrary objects.\\
$\Phi_\kappa,\Psi$ & Equivalences from and to the affine category,
respectively. At order one $\Phi$ is the extension of $\Phi_\kappa$
to all sectors (\cref{sec:nat}). The letter $\Phi$ also denotes
an intertwining map (\cref{sec:intertwining}).\\
$\cO,\cM,\varpi$ & Germs at $\kappa_0$, their fraction field and
the uniformizer $\kappa-\kappa_0$ (\cref{sec:strand}).\\
$\mathcal L,\mathcal B$ & Morphism lattices without and with the
additional strand (\cref{tab:lattices}). The symbols $\mathcal L_\kappa,\mathcal B_\kappa$
denote spaces of KZ solutions, and $Y_\kappa$ denotes a fusion word
(\cref{sec:affine-strand}). In \cref{sec:vertex}
the letter $\mathcal B$ denotes an affine module category.\\
\bottomrule
\end{tabular}

\medskip
\noindent\emph{Citation conventions.}
When a published work is also listed with an arXiv identifier,
section, theorem and equation numbers refer to the linked preprint
unless the journal version is specified.
\section*{AI use declaration}
ChatGPT and Codex (OpenAI) and Claude Opus~5.6 (Anthropic) assisted
with developing, revising and checking proofs, including the arguments on projective presentations,
the comparison with vertex algebra tensor products, convergence
and boundary expansions of finite products, the marked factor,
specialization at order one, the character calculation, the Weyl
filtration criterion and the recovery of dimensions and characters
from fusion powers. They also assisted with collecting the references,
with the examples and with the \LaTeX\ preparation.


\begin{thebibliography}{999}
\small\rightskip=0pt plus 1.6em
\setlength{\itemsep}{2pt}
\interlinepenalty=10000
\bibitem{APW91} H.~H.~Andersen, P.~Polo, and K.~Wen, Representations of quantum algebras, Invent. Math. 104 (1991), 1--59. Addendum, 120 (1995), 409--410. \href{https://doi.org/10.1007/BF01245066}{[DOI]} \href{https://doi.org/10.1007/BF01241135}{[Addendum]}
\bibitem{AST17} H.~H.~Andersen, C.~Stroppel, and D.~Tubbenhauer, Semisimplicity of Hecke and (walled) Brauer algebras, J. Aust. Math. Soc. 103 (2017), 1--44. \href{https://doi.org/10.1017/s1446788716000392}{[DOI]} \href{https://arxiv.org/abs/1507.07676}{arXiv:1507.07676}.
\bibitem{AngionoVay26} I.~Angiono and C.~Vay, Super quantum groups of divided powers \`a la Lusztig, \href{https://arxiv.org/abs/2611.26505}{arXiv:2611.26505}.
\bibitem{Babichenko20} A.~Babichenko, The Drinfeld--Kohno theorem for the superalgebra $\gl(1|1)$, Lett. Math. Phys. 111 (2021), Paper No.~74. \href{https://doi.org/10.1007/s11005-021-01412-2}{[DOI]} \href{https://arxiv.org/abs/2003.04588}{arXiv:2003.04588}.
\bibitem{BKK00} G.~Benkart, S.-J.~Kang, and M.~Kashiwara, Crystal bases for the quantum superalgebra $U_q(\gl(m,n))$, J. Amer. Math. Soc. 13 (2000), 295--331. \href{https://doi.org/10.1090/S0894-0347-00-00321-0}{[DOI]} \href{https://arxiv.org/abs/math/9810092}{arXiv:math/9810092}.
\bibitem{BereleRegev87} A.~Berele and A.~Regev, Hook Young diagrams with applications to combinatorics and to representations of Lie superalgebras, Adv. Math. 64 (1987), 118--175. \href{https://doi.org/10.1016/0001-8708(87)90007-7}{[DOI]}
\bibitem{BD} M.~Boyarchenko and V.~Drinfeld, A duality formalism in the spirit of Grothendieck and Verdier, Quantum Topol. 4 (2013), 447--489. \href{https://doi.org/10.4171/qt/45}{[DOI]} \href{https://arxiv.org/abs/1108.6020}{arXiv:1108.6020}.
\bibitem{BFGT21} A.~Braverman, M.~Finkelberg, V.~Ginzburg, and R.~Travkin, Mirabolic Satake equivalence and supergroups, Compos. Math. 157 (2021), 1724--1765. \href{https://doi.org/10.1112/s0010437x21007387}{[DOI]} \href{https://arxiv.org/abs/1909.11492}{arXiv:1909.11492}.
\bibitem{BFT21} A.~Braverman, M.~Finkelberg, and R.~Travkin, Gaiotto conjecture for $\Rep_q(\mathrm{GL}(N-1|N))$, Pure Appl. Math. Q. 21 (2025), 663--695. \href{https://doi.org/10.4310/pamq.241205003652}{[DOI]} \href{https://arxiv.org/abs/2107.02653}{arXiv:2107.02653}.
\bibitem{Brundan17} J.~Brundan, Representations of the oriented skein category, preprint, 2017. \href{https://pages.uoregon.edu/brundan/papers/skein.pdf}{[Author PDF]} \href{https://arxiv.org/abs/1712.08953}{arXiv:1712.08953}.
\bibitem{BSW20} J.~Brundan, A.~Savage, and B.~Webster, On the definition of quantum Heisenberg category, Algebra Number Theory 14 (2020), 275--321. \href{https://doi.org/10.2140/ant.2020.14.275}{[DOI]} \href{https://arxiv.org/abs/1812.04779v3}{arXiv:1812.04779v3}.
\bibitem{BrundanStroppel12a} J.~Brundan and C.~Stroppel, Highest weight categories arising from Khovanov's diagram algebra IV: the general linear supergroup, J. Eur. Math. Soc. (JEMS) 14 (2012), 373--419. \href{https://doi.org/10.4171/jems/306}{[DOI]} \href{https://arxiv.org/abs/0907.2543}{arXiv:0907.2543}.
\bibitem{ChlouverakiJacon12} M.~Chlouveraki and N.~Jacon, Schur elements for the Ariki--Koike algebra and applications, J. Algebraic Combin. 35 (2012), 291--311. \href{https://doi.org/10.1007/s10801-011-0314-4}{[DOI]} \href{https://arxiv.org/abs/1105.5910}{arXiv:1105.5910}.
\bibitem{CEKO23} K.~Coulembier, P.~Etingof, A.~Kleshchev, and V.~Ostrik, Super invariant theory in positive characteristic, Eur. J. Math. 9 (2023), Paper No.~94. \href{https://doi.org/10.1007/s40879-023-00688-z}{[DOI]} \href{https://arxiv.org/abs/2211.11933}{arXiv:2211.11933}.
\bibitem{CEOP23} K.~Coulembier, P.~Etingof, V.~Ostrik, and B.~Pauwels, Monoidal abelian envelopes with a quotient property, J. Reine Angew. Math. 794 (2023), 179--214. \href{https://doi.org/10.1515/crelle-2022-0076}{[DOI]} \href{https://arxiv.org/abs/2103.00094}{arXiv:2103.00094}.
\bibitem{CKM} T.~Creutzig, S.~Kanade, and R.~McRae, Tensor categories for vertex operator superalgebra extensions, Mem. Amer. Math. Soc. 295 (2024), no.~1472. \href{https://doi.org/10.1090/memo/1472}{[DOI]} \href{https://arxiv.org/abs/1705.05017v2}{arXiv:1705.05017v2} (numbering cited here).
\bibitem{CreutzigLentner26} T.~Creutzig and S.~Lentner, Affine $\slt$ at admissible levels and quantum $\slL_{2|1}$, \href{https://arxiv.org/abs/2609.12895}{arXiv:2609.12895}.
\bibitem{CLR23} T.~Creutzig, S.~Lentner, and M.~Rupert, An algebraic theory for logarithmic Kazhdan--Lusztig correspondences, \href{https://arxiv.org/abs/2306.11492}{arXiv:2306.11492}.
\bibitem{CMY22} T.~Creutzig, R.~McRae, and J.~Yang, Tensor structure on the Kazhdan--Lusztig category for affine $\gl(1|1)$, Int. Math. Res. Not. IMRN 2022, no.~16, 12462--12515. \href{https://doi.org/10.1093/imrn/rnab080}{[DOI]} \href{https://arxiv.org/abs/2009.00818}{arXiv:2009.00818}.
\bibitem{CMY26} T.~Creutzig, R.~McRae, and J.~Yang, The Kazhdan--Lusztig category of $\osp_{1|2n}$ at irrational levels, \href{https://arxiv.org/abs/2609.28094}{arXiv:2609.28094}.
\bibitem{CreutzigYang21} T.~Creutzig and J.~Yang, Tensor categories of affine Lie algebras beyond admissible levels, Math. Ann. 380 (2021), 1991--2040. \href{https://doi.org/10.1007/s00208-021-02159-w}{[DOI]} \href{https://arxiv.org/abs/2002.05686}{arXiv:2002.05686}.
\bibitem{Deligne07} P.~Deligne, La cat\'egorie des repr\'esentations du groupe sym\'etrique $S_t$, lorsque $t$ n'est pas un entier naturel, in Algebraic groups and homogeneous spaces, Tata Inst. Fund. Res., Mumbai, 2007, 209--273. \href{https://publications.ias.edu/sites/default/files/Symetrique.pdf}{[IAS]}
\bibitem{DipperMathas02} R.~Dipper and A.~Mathas, Morita equivalences of Ariki--Koike algebras, Math. Z. 240 (2002), 579--610. \href{https://doi.org/10.1007/s002090100371}{[DOI]} \href{https://arxiv.org/abs/math/0004014}{arXiv:math/0004014}.
\bibitem{Drinfeld91} V.~G.~Drinfeld, On quasitriangular quasi-Hopf algebras and on a group that is closely connected with $\operatorname{Gal}(\overline{\Q}/\Q)$, Leningrad Math. J. 2 (1991), 829--860. \href{https://www.mathnet.ru/eng/aa199}{[Math-Net]}
\bibitem{DuLinZhou20} J.~Du, Y.~Lin, and Z.~Zhou, Polynomial super representations of $U_q^{\mathrm{res}}(\gl_{m|n})$ at roots of unity, J. Algebraic Combin. 51 (2020), 195--235. \href{https://doi.org/10.1007/s10801-019-00872-z}{[DOI]} \href{https://arxiv.org/abs/1804.02126}{arXiv:1804.02126}.
\bibitem{DPS98} J.~Du, B.~Parshall, and L.~Scott, Quantum Weyl reciprocity and tilting modules, Comm. Math. Phys. 195 (1998), 321--352. \href{https://doi.org/10.1007/s002200050392}{[DOI]}
\bibitem{DuRui00} J.~Du and H.~Rui, Ariki--Koike algebras with semisimple bottoms, Math. Z. 234 (2000), 807--830. \href{https://doi.org/10.1007/s002090050009}{[DOI]} \href{https://arxiv.org/abs/math/9902087}{arXiv:math/9902087}.
\bibitem{ElTurkeyKujawa13} H.~El Turkey and J.~Kujawa, Presenting Schur superalgebras, Pacific J. Math. 262 (2013), 285--316. \href{https://doi.org/10.2140/pjm.2013.262.285}{[DOI]} \href{https://arxiv.org/abs/1209.6327}{arXiv:1209.6327}.
\bibitem{EHS20} I.~Entova-Aizenbud, V.~Hinich, and V.~Serganova, Deligne categories and the limit of categories $\Rep(\mathrm{GL}(m|n))$, Int. Math. Res. Not. IMRN 2020, no.~15, 4602--4666. \href{https://doi.org/10.1093/imrn/rny144}{[DOI]} \href{https://arxiv.org/abs/1511.07699}{arXiv:1511.07699}.
\bibitem{EtingofGeer07} P.~Etingof and N.~Geer, Monodromy of trigonometric KZ equations, Int. Math. Res. Not. IMRN 2007, Art. ID rnm123. \href{https://doi.org/10.1093/imrn/rnm123}{[DOI]} \href{https://arxiv.org/abs/math/0611003}{arXiv:math/0611003}.
\bibitem{EtingofKazhdan96} P.~Etingof and D.~Kazhdan, Quantization of Lie bialgebras. I, Selecta Math. (N.S.) 2 (1996), 1--41. II, III, Selecta Math. (N.S.) 4 (1998), 213--231, 233--269. \href{https://doi.org/10.1007/BF01587938}{[Part I]} \href{https://doi.org/10.1007/s000290050030}{[Part II]} \href{https://doi.org/10.1007/s000290050031}{[Part III]}
\bibitem{EMVZ26} P.~Etingof, I.~Motorin, A.~Varchenko, and I.~Zhu, Knizhnik--Zamolodchikov equations in Deligne categories, Comm. Math. Phys. 407 (2026), Art.~116. \href{https://doi.org/10.1007/s00220-026-05612-6}{[DOI]} \href{https://arxiv.org/abs/2504.02266}{arXiv:2504.02266}.
\bibitem{EtingofPenneys26} P.~Etingof and D.~Penneys, Rigidity of non-negligible objects of moderate growth in braided categories, Forum Math. Pi 14 (2026), e7. \href{https://doi.org/10.1017/fmp.2025.10020}{[DOI]} \href{https://arxiv.org/abs/2412.17681}{arXiv:2412.17681}.
\bibitem{FTWY26} M.~Finkelberg, R.~Travkin, J.~Wan, and R.~Yang, Degenerate Lusztig integral forms for basic classical Lie superalgebras, \href{https://arxiv.org/abs/2612.11459}{arXiv:2612.11459}.
\bibitem{Geer06} N.~Geer, Etingof--Kazhdan quantization of Lie superbialgebras, Adv. Math. 207 (2006), 1--38. \href{https://doi.org/10.1016/j.aim.2005.11.005}{[DOI]} \href{https://arxiv.org/abs/math/0409563}{arXiv:math/0409563}.
\bibitem{Geer07} N.~Geer, Some remarks on quantized Lie superalgebras of classical type, J. Algebra 314 (2007), 565--580. \href{https://doi.org/10.1016/j.jalgebra.2006.10.045}{[DOI]} \href{https://arxiv.org/abs/math/0508440}{arXiv:math/0508440}.
\bibitem{GeerPatureau10} N.~Geer and B.~Patureau-Mirand, Multivariable link invariants arising from Lie superalgebras of type I, J. Knot Theory Ramifications 19 (2010), 93--115. \href{https://doi.org/10.1142/s0218216510007784}{[DOI]} \href{https://arxiv.org/abs/math/0609034}{arXiv:math/0609034}.
\bibitem{GPT09} N.~Geer, B.~Patureau-Mirand, and V.~Turaev, Modified quantum dimensions and re-normalized link invariants, Compos. Math. 145 (2009), 196--212. \href{https://doi.org/10.1112/s0010437x08003795}{[DOI]} \href{https://arxiv.org/abs/0711.4229}{arXiv:0711.4229}.
\bibitem{GorelikKac07} M.~Gorelik and V.~Kac, On simplicity of vacuum modules, Adv. Math. 211 (2007), 621--677. \href{https://doi.org/10.1016/j.aim.2006.09.004}{[DOI]} \href{https://arxiv.org/abs/math-ph/0606002}{arXiv:math-ph/0606002}.
\bibitem{Heidersdorf17} T.~Heidersdorf, Mixed tensors of the general linear supergroup, J. Algebra 491 (2017), 402--446. \href{https://doi.org/10.1016/j.jalgebra.2017.08.012}{[DOI]} \href{https://arxiv.org/abs/1406.0444}{arXiv:1406.0444}.
\bibitem{HoytReif09} C.~Hoyt and S.~Reif, Simplicity of vacuum modules over affine Lie superalgebras, J. Algebra 321 (2009), 2861--2874. \href{https://doi.org/10.1016/j.jalgebra.2009.02.003}{[DOI]} \href{https://arxiv.org/abs/0806.2605}{arXiv:0806.2605}.
\bibitem{HLZ} Y.-Z.~Huang, J.~Lepowsky, and L.~Zhang, Logarithmic tensor category theory for generalized modules for a conformal vertex algebra, I--VIII. Part~I in Conformal field theories and tensor categories, Math. Lect. Peking Univ., Springer, Heidelberg, 2014, 169--248 \href{https://doi.org/10.1007/978-3-642-39383-9_5}{[DOI]}. Preprints of Parts~I--VIII (2010--2011), \href{https://arxiv.org/abs/1012.4193}{arXiv:1012.4193}, \href{https://arxiv.org/abs/1012.4196}{1012.4196}, \href{https://arxiv.org/abs/1012.4197}{1012.4197}, \href{https://arxiv.org/abs/1012.4198}{1012.4198}, \href{https://arxiv.org/abs/1012.4199}{1012.4199}, \href{https://arxiv.org/abs/1012.4202}{1012.4202}, \href{https://arxiv.org/abs/1110.1929}{1110.1929}, \href{https://arxiv.org/abs/1110.1931}{1110.1931}.
\bibitem{ILZ21} K.~Iohara, G.~I.~Lehrer, and R.~B.~Zhang, Equivalence of a tangle category and a category of infinite dimensional $\mathrm U_q(\slt)$-modules, Represent. Theory 25 (2021), 265--299. \href{https://doi.org/10.1090/ert/568}{[DOI]} \href{https://arxiv.org/abs/1811.01325}{arXiv:1811.01325} (under the title Schur--Weyl duality for certain infinite dimensional $\mathrm U_q(\slt)$-modules).
\bibitem{Kac78} V.~G.~Kac, Representations of classical Lie superalgebras, in Differential geometrical methods in mathematical physics, II (Bonn, 1977), Lecture Notes in Math. 676, Springer, Berlin, 1978, 597--626. \href{https://doi.org/10.1007/BFb0063691}{[DOI]}
\bibitem{KL93} D.~Kazhdan and G.~Lusztig, Tensor structures arising from affine Lie algebras. I, II, J. Amer. Math. Soc. 6 (1993), 905--947, 949--1011. III, IV, J. Amer. Math. Soc. 7 (1994), 335--381, 383--453. \href{https://doi.org/10.1090/S0894-0347-1993-99999-x}{[Part I]} \href{https://doi.org/10.1090/S0894-0347-1993-1186962-0}{[Part II]} \href{https://doi.org/10.1090/S0894-0347-1994-1239506-x}{[Part III]} \href{https://doi.org/10.1090/S0894-0347-1994-1239507-1}{[Part IV]}
\bibitem{KazhdanWenzl93} D.~Kazhdan and H.~Wenzl, Reconstructing monoidal categories, in I.~M.~Gel'fand Seminar, Adv. Soviet Math. 16, Part 2, Amer. Math. Soc., Providence, RI, 1993, 111--136. \href{https://doi.org/10.1090/advsov/016.2/03}{[DOI]}
\bibitem{KhoroshkinTolstoy91} S.~M.~Khoroshkin and V.~N.~Tolstoy, Universal $R$-matrix for quantized (super)algebras, Comm. Math. Phys. 141 (1991), 599--617. \href{https://doi.org/10.1007/BF02102819}{[DOI]}
\bibitem{KhoroshkinTolstoy94} S.~M.~Khoroshkin and V.~N.~Tolstoy, Twisting of quantum (super)algebras. Connection of Drinfeld's and Cartan--Weyl realizations for quantum affine algebras, \href{https://arxiv.org/abs/hep-th/9404036}{arXiv:hep-th/9404036}.
\bibitem{KZ84} V.~G.~Knizhnik and A.~B.~Zamolodchikov, Current algebra and Wess--Zumino model in two dimensions, Nuclear Phys. B 247 (1984), 83--103. \href{https://doi.org/10.1016/0550-3213(84)90374-2}{[DOI]}
\bibitem{LacabanneVaz21} A.~Lacabanne and P.~Vaz, Schur--Weyl duality, Verma modules, and row quotients of Ariki--Koike algebras, Pacific J. Math. 311 (2021), 113--133. \href{https://doi.org/10.2140/pjm.2021.311.113}{[DOI]} \href{https://arxiv.org/abs/2004.01065}{arXiv:2004.01065}.
\bibitem{LZZ20} G.~I.~Lehrer, H.~Zhang, and R.~B.~Zhang, First fundamental theorems of invariant theory for quantum supergroups, Eur. J. Math. 6 (2020), 928--976. \href{https://doi.org/10.1007/s40879-019-00360-5}{[DOI]} \href{https://arxiv.org/abs/1602.04885}{arXiv:1602.04885}.
\bibitem{LehrerZhang17} G.~I.~Lehrer and R.~B.~Zhang, The first fundamental theorem of invariant theory for the orthosymplectic supergroup, Comm. Math. Phys. 349 (2017), 661--702. \href{https://doi.org/10.1007/s00220-016-2731-7}{[DOI]} \href{https://arxiv.org/abs/1401.7395}{arXiv:1401.7395}.
\bibitem{LehrerZhang24} G.~I.~Lehrer and R.~B.~Zhang, Polar Brauer categories, infinitesimal braids and Lie superalgebra representations, \href{https://arxiv.org/abs/2404.00515}{arXiv:2404.00515}.
\bibitem{LSS86} D.~A.~Leites, M.~V.~Saveliev, and V.~V.~Serganova, Embeddings of $\osp(N|2)$ and the associated nonlinear supersymmetric equations, in Group theoretical methods in physics, Vol.~I (Yurmala, 1985), VNU Science Press, Utrecht, 1986, 255--297. \href{https://staff.math.su.se/mleites/papers.html}{[Author list, no.~34*]}
\bibitem{LiLocal} H.-S.~Li, Local systems of vertex operators, vertex superalgebras and modules, J. Pure Appl. Algebra 109 (1996), 143--195. \href{https://doi.org/10.1016/0022-4049(95)00079-8}{[DOI]} \href{https://arxiv.org/abs/hep-th/9406185}{arXiv:hep-th/9406185} (numbering cited here).
\bibitem{LiuWang26} J.~Liu and X.~Wang, Knizhnik--Zamolodchikov connection and a Kazhdan--Lusztig correspondence at admissible levels, \href{https://arxiv.org/abs/2612.08440}{arXiv:2612.08440}.
\bibitem{Lusztig93} G.~Lusztig, Introduction to quantum groups, Progr. Math. 110, Birkh\"auser, Boston, 1993. \href{https://books.google.com/books/about/Introduction_to_Quantum_Groups.html?id=ZvlAAQAAIAAJ}{[1993 record]} \href{https://doi.org/10.1007/978-0-8176-4717-9}{[2010 edition]}
\bibitem{McRae26} R.~McRae, Rigidity for pivotal braided $r$-categories of moderate growth and applications to vertex operator algebras, \href{https://arxiv.org/abs/2611.17732}{arXiv:2611.17732}.
\bibitem{Mitsuhashi06} H.~Mitsuhashi, Schur--Weyl reciprocity between the quantum superalgebra and the Iwahori--Hecke algebra, Algebr. Represent. Theory 9 (2006), 309--322. \href{https://doi.org/10.1007/s10468-006-9014-5}{[DOI]} \href{https://arxiv.org/abs/math/0506156}{arXiv:math/0506156}.
\bibitem{Moon03} D.~Moon, Highest weight vectors of irreducible representations of the quantum superalgebra $U_q(\gl(m,n))$, J. Korean Math. Soc. 40 (2003), 1--28. \href{https://doi.org/10.4134/jkms.2003.40.1.001}{[DOI]} \href{https://arxiv.org/abs/math/0105204}{arXiv:math/0105204}.
\bibitem{Negron23} C.~Negron, Revisiting the Steinberg representation at arbitrary roots of 1, Represent. Theory 29 (2025), 394--442. \href{https://doi.org/10.1090/ert/697}{[DOI]} \href{https://arxiv.org/abs/2306.14453}{arXiv:2306.14453}.
\bibitem{NeshveyevTuset11} S.~Neshveyev and L.~Tuset, Notes on the Kazhdan--Lusztig theorem on equivalence of the Drinfeld category and the category of $U_q\g$-modules, Algebr. Represent. Theory 14 (2011), 897--948. \href{https://doi.org/10.1007/s10468-010-9223-9}{[DOI]} \href{https://arxiv.org/abs/0711.4302}{arXiv:0711.4302}.
\bibitem{OrellanaRam04} R.~Orellana and A.~Ram, Affine braids, Markov traces and the category $\cO$, in Algebraic groups and homogeneous spaces, Tata Inst. Fund. Res., Mumbai, 2007, 423--473. \href{https://math.soimeme.org/~arunram/Publications/2007ProcTIFRorellana3.10.05.pdf}{[Author PDF]} \href{https://arxiv.org/abs/math/0401317}{arXiv:math/0401317}.
\bibitem{Popkovich26} A.~Popkovich, Irreducible objects in the Gaiotto category at roots of unity, \href{https://arxiv.org/abs/2602.08264}{arXiv:2602.08264}.
\bibitem{QuellaSchomerus07} T.~Quella and V.~Schomerus, Free fermion resolution of supergroup WZNW models, J. High Energy Phys. 2007, no.~9, 085. \href{https://doi.org/10.1088/1126-6708/2007/09/085}{[DOI]} \href{https://arxiv.org/abs/0706.0744}{arXiv:0706.0744}.
\bibitem{RuiSu15} H.~Rui and Y.~Su, Affine walled Brauer algebras and super Schur--Weyl duality, Adv. Math. 285 (2015), 28--71. \href{https://doi.org/10.1016/j.aim.2015.07.018}{[DOI]} \href{https://arxiv.org/abs/1305.0450}{arXiv:1305.0450}.
\bibitem{Serganova11} V.~Serganova, Kac--Moody superalgebras and integrability, in Developments and trends in infinite-dimensional Lie theory, Progr. Math. 288, Birkh\"auser, Boston, 2011, 169--218. \href{https://doi.org/10.1007/978-0-8176-4741-4_6}{[DOI]} \href{https://math.berkeley.edu/~serganov/papers/superk.pdf}{[Author PDF, cited version]}
\bibitem{Sergeev84} A.~N.~Sergeev, The tensor algebra of the identity representation as a module over the Lie superalgebras $\mathfrak{Gl}(n,m)$ and $Q(n)$, Mat. Sb. (N.S.) 123(165) (1984), 422--430. English translation, Math. USSR-Sb. 51 (1985), 419--427. \href{https://www.mathnet.ru/eng/sm2029}{[Math-Net]} \href{https://doi.org/10.1070/sm1985v051n02abeh002867}{[English DOI]}
\bibitem{TravkinYang23} R.~Travkin and R.~Yang, Twisted Gaiotto equivalence for $\mathrm{GL}(M|N)$, \href{https://arxiv.org/abs/2306.09556v5}{arXiv:2306.09556v5}.
\bibitem{Turaev90} V.~Turaev, Operator invariants of tangles, and $R$-matrices, Izv. Akad. Nauk SSSR 53 (1989), 1073--1107. English translation, Math. USSR-Izv. 35 (1990), 411--444. \href{https://www.mathnet.ru/eng/im1288}{[Math-Net]} \href{https://doi.org/10.1070/im1990v035n02abeh000711}{[English DOI]}
\bibitem{Yamane94} H.~Yamane, Quantized enveloping algebras associated with simple Lie superalgebras and their universal $R$-matrices, Publ. Res. Inst. Math. Sci. 30 (1994), 15--87. \href{https://doi.org/10.2977/prims/1195166275}{[DOI]}
\bibitem{ZhangC12} C.~Zhang, On the quantum superalgebra $U_q(\gl(m,n))$ and its representations at roots of 1, \href{https://arxiv.org/abs/1211.4115v7}{arXiv:1211.4115v7}.
\bibitem{ZhangC14} C.~Zhang, The simplicity of Kac modules for the quantum superalgebra $U_q(\gl(m,n))$, \href{https://arxiv.org/abs/1404.7344}{arXiv:1404.7344}.
\bibitem{ZhangL08} L.~Zhang, Vertex tensor category structure on a category of Kazhdan--Lusztig, New York J. Math. 14 (2008), 261--284. \href{https://nyjm.albany.edu/j/2008/14-12.pdf}{[Journal PDF]} \href{https://arxiv.org/abs/math/0701260}{arXiv:math/0701260}.
\bibitem{Zhang93} R.~B.~Zhang, Finite dimensional irreducible representations of the quantum supergroup $U_q(\gl(m/n))$, J. Math. Phys. 34 (1993), 1236--1254. \href{https://doi.org/10.1063/1.530198}{[DOI]}
\bibitem{ZhangY17} Y.~Zhang, The first and second fundamental theorems of invariant theory for the quantum general linear supergroup, J. Pure Appl. Algebra 224 (2020), 106411. \href{https://doi.org/10.1016/j.jpaa.2020.106411}{[DOI]} \href{https://arxiv.org/abs/1703.01848}{arXiv:1703.01848}.
\bibitem{Companion} K.~Oseledets, \emph{Simple modules, fusion rules and braid centralizers for affine $\gl(m|1)$}, unpublished companion manuscript, December 2026.
\bibitem{Huang25} Y.-Z.~Huang, On the applicability of logarithmic tensor category theory, New York J. Math. 31 (2025), 902--910. \href{https://nyjm.albany.edu/j/2025/31-34p.pdf}{[Journal PDF]} \href{https://arxiv.org/abs/1702.00133}{arXiv:1702.00133}.
\bibitem{MousaaidSavage21} Y.~Mousaaid and A.~Savage, Affinization of monoidal categories, J. \'Ec. polytech. Math. 8 (2021), 791--829. \href{https://doi.org/10.5802/jep.158}{[DOI]} \href{https://arxiv.org/abs/2010.13598}{arXiv:2010.13598}.
\bibitem{Mathas04} A.~Mathas, The representation theory of the Ariki--Koike and cyclotomic $q$-Schur algebras, in Representation theory of algebraic groups and quantum groups, Adv. Stud. Pure Math. 40, Math. Soc. Japan, Tokyo, 2004, 261--320. \href{https://doi.org/10.2969/aspm/04010261}{[DOI]} \href{https://arxiv.org/abs/math/0204025}{arXiv:math/0204025}.
\bibitem{Tanisaki18} T.~Tanisaki, Characters of integrable highest weight modules over a quantum group, Int. Math. Res. Not. IMRN 2018, no.~3, 677--698. \href{https://doi.org/10.1093/imrn/rnw229}{[DOI]} \href{https://arxiv.org/abs/1506.00826}{arXiv:1506.00826}.
\bibitem{HolmesZhang20} R.~R.~Holmes and C.~Zhang, Simplicity of Kac modules for the quantum general linear superalgebra, Algebr. Represent. Theory 23 (2020), 1737--1760. \href{https://doi.org/10.1007/s10468-019-09910-7}{[DOI]}
\bibitem{CreutzigNiu25} T.~Creutzig and W.~Niu, Kazhdan--Lusztig correspondence for vertex operator superalgebras from abelian gauge theories, J. Lond. Math. Soc. (2) 112 (2025), no.~4, Paper No.~e70328. \href{https://doi.org/10.1112/jlms.70328}{[DOI]} \href{https://arxiv.org/abs/2403.02403}{arXiv:2403.02403}.
\bibitem{HuangC1} Y.-Z.~Huang, $C_1$-cofiniteness and vertex tensor categories, preprint (2025), \href{https://arxiv.org/abs/2509.20737}{arXiv:2509.20737}.
\bibitem{CMOY26} T.~Creutzig, R.~McRae, F.~Orosz Hunziker, and J.~Yang, $N=1$ super Virasoro tensor categories, Comm. Math. Phys. 407 (2026), no.~4, Paper No.~73. \href{https://doi.org/10.1007/s00220-026-05564-x}{[DOI]} \href{https://arxiv.org/abs/2412.18127v3}{arXiv:2412.18127v3}.
\bibitem{LiWonderful} L.~Li, Wonderful compactification of an arrangement of subvarieties, Michigan Math. J. 58 (2009), no.~2, 535--563. \href{https://doi.org/10.1307/mmj/1250169076}{[DOI]} \href{https://arxiv.org/abs/math/0611412v2}{arXiv:math/0611412v2}.
\bibitem{Nahm94} W.~Nahm, Quasi-rational fusion products, Internat. J. Modern Phys. B 8 (1994), 3693--3702. \href{https://doi.org/10.1142/S0217979294001597}{[DOI]} \href{https://arxiv.org/abs/hep-th/9402039}{arXiv:hep-th/9402039}. Page numbers refer to the preprint.
\bibitem{McRaeSopin24} R.~McRae and V.~Sopin, Fusion and (non)-rigidity of Virasoro Kac modules in logarithmic minimal models at $(p,q)$-central charge, Phys. Scr. 99 (2024), Paper No.~035233. \href{https://doi.org/10.1088/1402-4896/ad23aa}{[DOI]} \href{https://arxiv.org/abs/2302.08907}{arXiv:2302.08907}.
\bibitem{Zhang97} R.~B.~Zhang, Bott--Borel--Weil construction for quantum supergroup $U_q(\gl(m|n))$, J. Math. Phys. 38 (1997), 3863--3884. \href{https://doi.org/10.1063/1.532071}{[DOI]} \href{https://arxiv.org/abs/q-alg/9612016}{arXiv:q-alg/9612016}.
\end{thebibliography}
\end{document}